\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tabularx}
\usepackage{longtable}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\usepackage{thmtools}

\declaretheorem[numberwithin=section]{theorem}
\declaretheorem[sibling=theorem]{lemma}
\declaretheorem[sibling=theorem]{proposition}
\declaretheorem[sibling=theorem]{corollary}
\declaretheorem[sibling=theorem,style=definition]{definition}
\declaretheorem[sibling=theorem,style=remark]{remark}
\newtheorem*{theorem*}{Theorem}

\usepackage{newunicodechar}
\usepackage{accsupp}
\newcommand{\leanuchar}[2]{\BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}
\newunicodechar{₀}{\leanuchar{2080}{\textsubscript{0}}}
\newunicodechar{₁}{\leanuchar{2081}{\textsubscript{1}}}
\newunicodechar{₂}{\leanuchar{2082}{\textsubscript{2}}}
\newunicodechar{₃}{\leanuchar{2083}{\textsubscript{3}}}
\newunicodechar{α}{\leanuchar{03B1}{\ensuremath{\alpha}}}
\newunicodechar{β}{\leanuchar{03B2}{\ensuremath{\beta}}}
\newunicodechar{γ}{\leanuchar{03B3}{\ensuremath{\gamma}}}
\newunicodechar{δ}{\leanuchar{03B4}{\ensuremath{\delta}}}
\newunicodechar{ε}{\leanuchar{03B5}{\ensuremath{\varepsilon}}}
\newunicodechar{ζ}{\leanuchar{03B6}{\ensuremath{\zeta}}}
\newunicodechar{η}{\leanuchar{03B7}{\ensuremath{\eta}}}
\newunicodechar{κ}{\leanuchar{03BA}{\ensuremath{\kappa}}}
\newunicodechar{ν}{\leanuchar{03BD}{\ensuremath{\nu}}}
\newunicodechar{ξ}{\leanuchar{03BE}{\ensuremath{\xi}}}
\newunicodechar{σ}{\leanuchar{03C3}{\ensuremath{\sigma}}}
\newunicodechar{τ}{\leanuchar{03C4}{\ensuremath{\tau}}}
\newunicodechar{ℓ}{\leanuchar{2113}{\ensuremath{\ell}}}
\newunicodechar{ℕ}{\leanuchar{2115}{\ensuremath{\mathbb{N}}}}
\newunicodechar{ℚ}{\leanuchar{211A}{\ensuremath{\mathbb{Q}}}}
\newunicodechar{ℝ}{\leanuchar{211D}{\ensuremath{\mathbb{R}}}}
\newunicodechar{′}{\leanuchar{2032}{\ensuremath{'}}}
\ExplSyntaxOn
\tl_new:N \l__lean_name_tl
\cs_new_protected:Npn \__lean_catcodes:
  {
    \char_set_catcode_other:N \\
    \char_set_catcode_other:N \{
    \char_set_catcode_other:N \}
    \char_set_catcode_other:N \$
    \char_set_catcode_other:N \&
    \char_set_catcode_other:N \#
    \char_set_catcode_other:N \^
    \char_set_catcode_other:N \_
    \char_set_catcode_other:N \%
    \char_set_catcode_other:N \~
  }
\cs_new_protected:Npn \lean #1
  {
    \tl_set_rescan:Nnn \l__lean_name_tl { \__lean_catcodes: } {#1}
    \texttt { \l__lean_name_tl }
  }
\ExplSyntaxOff
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\left\lvert #1 \right\rvert}
\newcommand{\one}{\mathbf{1}}

\DeclareMathOperator{\tsp}{tsp}
\DeclareMathOperator{\odd}{odd}
\DeclareMathOperator{\price}{price}
\DeclareMathOperator{\eff}{eff}

\newcommand{\chg}{\operatorname{ch}}
\newcommand{\closeres}{\operatorname{close}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\el}{\operatorname{el}}
\newcommand{\Gh}{G^{+}}
\newcommand{\gtn}{\operatorname{gt}}
\newcommand{\jn}{\operatorname{join}}
\newcommand{\LE}{\operatorname{LE}}
\newcommand{\mbd}{\operatorname{bd}}
\newcommand{\menu}{\operatorname{menu}}
\newcommand{\mexc}{\operatorname{exc}}
\newcommand{\mshare}{\operatorname{sh}}
\newcommand{\nd}{\operatorname{nd}}
\newcommand{\nrm}{\operatorname{norm}}
\newcommand{\pos}{\operatorname{pos}}
\newcommand{\real}{\operatorname{real}}
\newcommand{\ReqSm}{\operatorname{ReqSm}}
\newcommand{\ReqTop}{\operatorname{ReqTop}}
\newcommand{\RS}{\mathrm{RS}}
\newcommand{\Solve}{\mathrm{Solve}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\TCnet}{\operatorname{TC}}
\newcommand{\tcres}{\operatorname{tc}}
\newcommand{\val}{\operatorname{val}}

\numberwithin{equation}{section}

\title{A $(4/3-\eps)$-approximation for graphic TSP%
\thanks{The proofs in this paper were found by AI models and are formally verified in Lean~4. The
  text was written by an AI model as a prose account of the formal proof; see
  Section~\ref{sec:history}. The formalization is at
  \url{https://github.com/epfl-thl2/graph-tsp-lean} and is registered in the Palomar registry
  as \mbox{PALOMAR-2026-12-18-000006}, \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-18-000006&version=1}.}}
\author{Rares-Darius Buhai\\ \normalsize EPFL \and David Steurer\\ \normalsize ETH Zurich
  \and Ola Svensson\\ \normalsize EPFL}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In graphic TSP the input is a connected graph $G$ and the task is to find a shortest closed walk
that visits every vertex, or equivalently a smallest connected multigraph with even degrees on
$V(G)$ whose edges are copies of edges of $G$. We give a deterministic polynomial-time algorithm
that, for an absolute constant $\eps>0$, outputs on every connected graph $G$ a closed walk visiting
every vertex of length at most $(4/3-\eps)\tsp(G)$, where $\tsp(G)$ is the length of a shortest one.
The subtour elimination relaxation, conjectured to have integrality gap $4/3$, has gap at least
$4/3$ already on graphic instances, so $4/3$ is the best ratio that an analysis relative to it can
give. The best ratio previously known for graphic TSP is $89/64\approx1.39$, relative to this
relaxation; our analysis compares with an optimal tour instead.

The theorem is formalized in Lean~4 and checked with only the standard axioms.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the \emph{graphic traveling salesman problem} we are given a connected graph $G$ and look for
a shortest closed walk that visits every vertex. Its length $\tsp(G)$ is also the least number of
edges of a connected multigraph with even degrees on $V(G)$ whose edges are copies of edges of
$G$, and the problem is the metric TSP on the shortest-path metric of $G$. Christofides~\cite{Chr76}
and, independently, Serdyukov~\cite{Ser78} (see~\cite{vBS20}) gave a $3/2$-approximation for
metric TSP, and Karlin, Klein and Oveis Gharan improved it to $3/2-\eps$ for some
$\eps>10^{-36}$~\cite{KKO21}. For graphic TSP, Oveis Gharan, Saberi and Singh were the first to
beat $3/2$~\cite{OSS11}. Mömke and Svensson~\cite{MS16} gave $1.461$, Mucha~\cite{Muc14} showed
that their algorithm achieves $13/9$, Sebő and Vygen~\cite{SV14} gave $7/5$, and Gupta, Sohrabi
and Tunçel~\cite{GST26} recently gave $89/64$, relative to the subtour elimination relaxation.
Metric TSP is NP-hard to approximate within $123/122$~\cite{KLS15}, and graphic TSP within
$535/534$, also on cubic graphs within $1153/1152$~\cite{KS15}.

The subtour elimination relaxation is conjectured to have integrality gap $4/3$ (see~\cite{Goe95}),
and the gap is at least $4/3$ already on graphic instances. Ratios at or below $4/3$ were known
only for restricted classes, among them $4/3$ for 2-connected subcubic graphs~\cite{MS16,BSSS14},
ratios down to $5/4$ for 2-connected cubic graphs~\cite{CLS15,vZ18,CL18,DKM17,WYY23}, and $13/10$
for 4-regular 4-vertex-connected graphs~\cite{GST26}. To our knowledge, the following is the
first ratio below $4/3$ for graphic TSP on all connected graphs.

\begin{theorem*}[Main theorem; \cref{thm:main}]
There are an absolute constant $\eps>0$ and a deterministic polynomial-time algorithm that, on
every connected simple graph $G$ with at least two vertices, outputs a closed walk in $G$ that
visits every vertex and has length at most $(4/3-\eps)\tsp(G)$.
\end{theorem*}

We do not make $\eps$ explicit. It is a composition of the constants provided by the transfer
theorem, the repair theorem and the six-cycle theorem, which the proofs give in the form ``for
every $\xi>0$ there is $\eta>0$ such that \dots'', and it is very small. Since the comparison is
with an optimal tour, the theorem says nothing about the integrality gap of the subtour
relaxation.

\subsection{Overview}\label{sec:overview}

Write $n=|V(G)|$, $T=\tsp(G)$ and $D=T-n\ge0$. We use multisets of edges of $G$ that need not
have even degrees: for such an $F$ let $\odd(F)$ be its set of odd-degree vertices and $c(F)$ its
number of components, isolated vertices included, and let $\price(F)=|F|+2(c(F)-1)$, the cost of
connecting $F$ by doubled edges.

\paragraph{Boxes and the transfer.} A solver has the box guarantee $(\alpha,\eta)$ on $G$ if
its output $F$ has $|\odd(F)|\le\eta n$ and $\price(F)\le\alpha T+\eta n$
(\cref{def:red-box}). The transfer theorem (\cref{thm:transfer}) says that for every $\xi>0$
there is $\eta>0$ such that, for $1\le\alpha\le2$, a polynomial-time solver with the box guarantee
$(\alpha,\eta)$ on all simple connected graphs becomes a polynomial-time algorithm that outputs
tours of size at most $(\alpha+\xi)T$. So it suffices to find, for some $\alpha<4/3$ and every
small $\eta>0$, a solver with the box guarantee $(\alpha,\eta)$.

\paragraph{Reductions.} The reduction lemma (\cref{lem:reduce}) lets us assume that $G$ is
\emph{reduced} (\cref{def:reduced}): it has more than $3K+10$ vertices for a large constant $K$
and no cut vertex; every connected set of at most half of the vertices whose boundary lies in a
connected set of at most five of its vertices has at most $30$ vertices; and no connected set $W$
of $2$ to $30$ vertices is cheap to contract, in the sense that $131\,\ell(W)\ge100\,u(W)$ for
the prices $\ell$ and $u$ of \cref{sec:red}. The reduction solves graphs with at most $3K+10$
vertices exactly, contracts cheap sets, and splits along connected separators of at most five
vertices, at a cost absorbed by $\eta$.

\paragraph{Four candidates.} On a reduced graph the algorithm computes four candidates, discards
those that are not connected or have more than $\eta n$ odd vertices, and keeps the cheapest (a
doubled spanning tree if none is left). The analysis distinguishes cases by $D$ and by the
structure of an optimal tour; the algorithm does not.
\begin{enumerate}[label=(\roman*)]
\item \emph{Large $D$.} A weighted triangle-free $2$-matching in the metric closure gives a cover
  of $G$ by closed walks of total length $L\le T+\zeta n$ with at most $\zeta n$ defects
  (\cref{prop:walkcover}). The rounding theorem (\cref{thm:rounding}) turns it into a connected
  multigraph of size at most $\frac43L+37h-\frac{L-n}{270}$ with at most $16h$ odd vertices.
  This bound increases with $L$, so it is at most $\frac43T-\frac D{270}+39\zeta n$, and this
  candidate wins when $D\ge\delta n$.
\item \emph{Small $D$, many pentagons.} A $2$-matching $M$ of $G$ without triangles and squares
  has few paths when $D$ is small (\cref{prop:sqfree}). Its cycles give a cover by cycles
  (\cref{lem:cyclecover}), which the rounding theorem turns into a solution that saves $p/54$ for
  the $p$ pentagons of $M$; the repair theorem (\cref{thm:repair}) makes it a tour.
\item \emph{Small $D$, few pentagons, many long cycles or path vertices.} Then $M$ has few
  cycles, and the repair of $M$ itself, whose price counts each cycle and each path as one
  component to be joined by a doubled edge, is a tour of size at most $\frac43T$ minus a constant
  fraction of $n$.
\item \emph{Almost everything on six-cycles.} Then $T\le(1+t)n$ and the six-cycles of $M$ cover
  all but $tn$ vertices. A six-cycle plus a doubled attaching edge costs exactly eight, which is
  $4/3$ per vertex; instead the six-cycle theorem (\cref{thm:six}) routes paths through many
  six-cycles at a time and saves a constant fraction.
\end{enumerate}
The constants are fixed in this order: $t,\sigma,n_0$ from the six-cycle theorem, the repair
constant, then $\delta$, $\nu$ and $\alpha=4/3-\nu/2$, then $\eta$ from the transfer theorem at
$\xi=\nu/4$, then $\zeta$ and $K$; finally $\eps=\nu/4$ (\cref{sec:final}).

\paragraph{The rounding.} The heart of the proof is \cref{thm:rounding}. Contract each unit of
the cover to a vertex. The quotient can have cut vertices even when $G$ is two-connected, so the
algorithm passes once over a rooted tree of its blocks (\cref{lem:blocktree}), children first.
Each nonroot unit together with everything below it forms a \emph{piece}, summarized by a
\emph{result}: a \emph{parity network} (\cref{def:network}), that is, a small auxiliary
multigraph with an affine cost together with explicit rules that turn every admissible choice of
parities on its auxiliary edges and on the edges leaving the piece into a connected multiset of
edges of the piece within the cost. At a block, the results of the kids are combined along ears,
found with two disjoint paths (\cref{thm:paths}), into \emph{groups} attached to the parent unit
(\cref{lem:block}). At a unit, the walk of the unit has to close the parities requested by its
groups. For a cycle this is done by the ring algorithm (\cref{sec:ring}): it optimizes over a
circle network with the $2/3$ theorem (\cref{thm:twothirds}), and when the groups use the cycle
at few positions it returns results of special types that earn a discount at the next level
(\cref{thm:ring-outcome}). Walks with repeated vertices, doubled pendant edges, and subtrees of
at most $30$ vertices need separate constructions
(\cref{lem:splitwalk,lem:pendant,lem:smallpieces,lem:smallsubtree}); for the last, the algorithm
solves small pieces exactly. Every unit takes the best result of a short menu, and an accounting
by effective budgets, in which every unit receives a share of the saving, carries the savings up
the tree (\cref{lem:pass,lem:treecredit}).

\paragraph{Six-cycles.} At a six-cycle on a path, paying for the outgoing edge leaves seven edges
to visit its six vertices between prescribed ports, which saves one unless the ports are
opposite. A random-walk argument (\cref{lem:pathlemma}) finds either long paths with many savings
or many small sets of six-cycles that admit cheap replacements, as witnessed by an optimal tour.

\paragraph{Formal verification.} The main theorem is formalized in Lean~4~\cite{Lean4} with
Mathlib~\cite{Mathlib}, on multitape Turing machines with polynomial time as in CSLib and
cslib-frontier. The formal statement is \cref{thm:main} in that model, and its proof is checked by
the Lean kernel with only the standard axioms. The formalization proves its own versions of all
algorithmic tools we use, among them Edmonds' blossom algorithm with weights in binary, minimum
joins with signed weights, disjoint paths between a bounded number of terminals, and Euler
tours. This paper follows the
formalization: the algorithm described here is the one that is verified, and the proofs are the
formal ones, written out. Appendix~\ref{app:lean} describes the formalization and lists the Lean
declarations of the statements.

\paragraph{Organization.} \Cref{sec:prelim} fixes the model and the tools. \Cref{sec:red} proves
the reductions and \cref{sec:cov} constructs the covers. \Cref{sec:blk} introduces parity
networks and rounds one block, \cref{sec:ring} closes a walk with its attached groups, and
\cref{sec:mass1,sec:mass2} prove the rounding theorem. \Cref{sec:par} converts solutions with
few odd vertices into tours, \cref{sec:six} handles six-cycles, and \cref{sec:final} proves the
main theorem.

\subsection{Origin of this work and AI disclosure}\label{sec:history}

In 2013, the second and third authors studied graphic TSP on subcubic graphs. The known graphic
instances on which the subtour elimination (Held--Karp) relaxation has integrality gap close to
$4/3$ are subcubic, and in a note~\cite{SS13} they showed that on these instances a sum-of-squares
relaxation has integrality gap at most $4/3-\eps$, for a constant $\eps>0$. This did not, however,
give a $(4/3-\eps)$-approximation algorithm for subcubic graphs. In 2026, the first author prompted
\mbox{GPT-5.6} Sol (OpenAI) with this note as input, and it obtained a
$(4/3-\eps)$-approximation for subcubic graphs. The first author then prompted \mbox{GPT-6.3} Astra
(OpenAI) with the subcubic result, and it extended the result to all connected graphs; its
manuscript is included, unchanged, in the repository of the formalization. Starting from this
manuscript, Claude Opus 5.5 (Anthropic) formalized the result in Lean~4, filling gaps and in places
changing the arguments, and then wrote this paper as a prose account of the formal proof.

\section{Preliminaries}\label{sec:prelim}

This section fixes the model and collects the tools that the rest of the proof uses: tours and
their relation to the closed walks of the statement (\cref{lem:euler}), partial solutions and
their price (\cref{def:price}), the input encoding and polynomial time, minimum joins with
signed weights and fixed bits (\cref{thm:join}), the $2/3$ theorem (\cref{thm:twothirds}),
disjoint paths (\cref{thm:paths}), blocks and breadth-first search, exact solvers for
constant-size instances, and bounded local search. Edmonds' blossom algorithm and Menger's
theorem are classical; for them we state precisely what is used and how the formalization
obtains it. Everything else is proved here, briefly where the argument is standard.

\subsection{Graphs, multigraphs and tours}\label{sec:prelim-graphs}

All multigraphs are finite and loopless; parallel edges are allowed and are distinct edges.
For a multigraph $H$ we write $V(H)$, $E(H)$, $n_H=\abs{V(H)}$ and $\deg_H(v)$ for the number
of edges at $v$. For $W\subseteq V(H)$, $E_H(W)$ is the set of edges with both ends in $W$,
$\delta_H(W)$ the set of edges with exactly one end in $W$, and $H[W]$ the subgraph induced by
$W$. The \emph{boundary} $\partial_H W$ is the set of vertices of $W$ with a neighbor outside
$W$. A \emph{path} is a nonempty sequence of distinct vertices, consecutive ones adjacent; a
single vertex is a path. A simple graph is a multigraph without parallel edges. The input graph
$G$ is simple and connected, with $n=\abs{V(G)}\ge2$; we identify it with the multigraph on
$\{0,\dots,n-1\}$ that has one edge for every adjacent pair.

For a set $S\subseteq E(H)$, two vertices are \emph{linked by $S$} if a path of $H$ using only
edges of $S$ joins them; this is an equivalence relation on $V(H)$, and $S$ \emph{connects} a
set $U$ of vertices if it links every two of them. $H$ is connected if $E(H)$ connects $V(H)$.
We say that $H$ \emph{has no bridges} if for every edge $e=uv$ the vertices $u$ and $v$ are
linked by $E(H)\setminus\{e\}$ (we do not require $H$ to be connected), and that $H$ is
\emph{bridgeless} if moreover it is connected. $H$ is \emph{nonseparable} if it is connected
and, when $n_H\ge3$, $H-z$ is connected for every vertex $z$; two vertices joined by parallel
edges form a nonseparable multigraph.

A \emph{multiset of edges} of $H$ is a map $F\colon E(H)\to\N$. We write $\abs F=\sum_eF(e)$
for its size, $\deg_F(v)=\sum_{e\ni v}F(e)$ for the degree of $v$, $\supp F=\{e:F(e)>0\}$ for
its support, and $F+X$ and $2X$ for pointwise sums. An edge set is identified with its
indicator. $F$ \emph{lies inside} $W$ if every edge of $\supp F$ has both ends in $W$. An edge
set $C$ is \emph{even} if $\deg_C(v)$ is even for every vertex $v$; for weights
$w\colon E(H)\to\mathbb Q$ we write $w(C)=\sum_{e\in C}w_e$ and $w(E)=w(E(H))$.

\begin{definition}[Tours]\label{def:tour}
A \emph{tour} of a multigraph $H$ is a multiset of edges $F$ of $H$ such that $\deg_F(v)$ is
even for every vertex $v$ and $\supp F$ connects $V(H)$: a connected Eulerian multigraph on
$V(H)$ whose edges are copies of edges of $H$. Its size is $\abs F$, which counts copies. We
write $\tsp(H)$ for the least size of a tour of $H$ (and $\tsp(H)=0$ if $H$ has no tour).
\end{definition}

The statement of the main theorem uses closed walks instead. For a simple graph $G$ on the
vertex set $\{0,\dots,n-1\}$, a list $l=(v_0,\dots,v_{k-1})$ of vertices is a \emph{tour in
the vertex-list sense} if it is nonempty, every vertex of $G$ occurs in it, and consecutive
entries are adjacent cyclically, $v_{k-1}$ to $v_0$ included. It describes the closed walk
$v_0v_1\cdots v_{k-1}v_0$, whose length is $k$, the number of entries. Vertices and edges may
repeat. The statement measures an algorithm against the least length of such a list, and the
output of the algorithm is such a list, given by the numbers of its vertices. A graph with one
vertex is excluded from the statement: its only closed walk has length $0$, and the list $(v)$
would describe a step from $v$ to itself.

\begin{lemma}[Euler~\cite{Eul41}, Hierholzer~\cite{HW1873}]\label{lem:euler}
Let $H$ be a multigraph with $n_H\ge2$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-euler-walk} If $v_0v_1\cdots v_{k-1}v_0$ is a closed walk of $H$ that visits
  every vertex, then $H$ has a tour of size $k$.
\item\label{it:prelim-euler-tour} Conversely, from a tour $F$ of $H$ one computes a closed walk that
  visits every vertex and traverses every edge $e$ exactly $F(e)$ times, so with $\abs F$
  steps. The computation makes $2\abs F+1$ iterations of a step that is polynomial in the size
  of $H$, so it runs in time polynomial in the size of $H$ and in $\abs F$.
\end{enumerate}
In particular, for a simple graph $G$ with $n\ge2$ vertices, the least length of a tour in the
vertex-list sense equals $\tsp(G)$, and the vertex list of the walk computed in
\ref{it:prelim-euler-tour} from a tour $F$ of $G$ is a tour of $G$ in the vertex-list sense, of
length $\abs F$.
\end{lemma}

\begin{proof}
\ref{it:prelim-euler-walk} For every $j$ choose an edge $e_j$ joining $v_j$ and $v_{j+1}$ (indices
modulo $k$), and let $F(e)$ be the number of indices $j$ with $e_j=e$. Then $\abs F=k$. Since
$H$ has no loops, $v_j\ne v_{j+1}$, so every index $j$ with $v_j=v$ contributes exactly two to
$\deg_F(v)$, through $e_{j-1}$ and $e_j$, and nothing else contributes: $\deg_F(v)$ is twice the
number of visits of $v$, which is even. The walk links every visited vertex to $v_0$ by edges of
$\supp F$, and it visits every vertex, so $\supp F$ connects $V(H)$.

\ref{it:prelim-euler-tour} We use Hierholzer's algorithm with a stack. The state consists of the
remaining multiset $R$ (initially $F$), a stack of vertices (initially the first vertex $s_0$
of $H$) and an output list (initially empty). A step looks at the top $t$ of the stack. If some
edge at $t$ has $R(e)>0$, it takes the first such edge in the edge list, lowers $R(e)$ by one
and pushes the other end of $e$; otherwise it moves $t$ from the stack to the output. Each step
lowers $2\abs R+(\text{length of the stack})$ by exactly one while the stack is nonempty, and
a step on an empty stack changes nothing, so after $2\abs F+1$ steps the stack is empty.

Correctness is the classical argument, which the formalization carries out with an explicit
invariant. Call \emph{anchor} the vertex that was on top of the stack right after the last
move to the output (initially $s_0$). While the stack is nonempty, the following hold.
\begin{enumerate}[label=(\alph*)]
\item The stack, read from the bottom, is a walk from $s_0$; the anchor followed by the moved
  vertices, the most recent first, is a walk ending at $s_0$; and every removed copy is a step
  of exactly one of these two walks.
\item Every degree of $R$ is even except at the anchor and at the top of the stack, which have
  odd degree when they differ.
\item No moved vertex has a remaining edge.
\end{enumerate}
Initially $R=F$ is even and the anchor is the top, so (a)--(c) hold. A push removes a copy of an
edge $tw$, appends the step $tw$ to the stack walk, lowers the remaining degrees of $t$ and $w$
by one and makes $w$ the top, which keeps (a)--(c). If the top $t$ has no remaining edge, its
remaining degree $0$ is even, so $t$ is the anchor by (b). Moving it to the output keeps (c). If
a vertex $u$ remains below it, the step $ut$ leaves the stack walk and becomes the first step of
the walk of (a), whose new first vertex $u$ is the new anchor and the new top; as the old anchor
was the old top, all degrees of $R$ are even, so (a) and (b) hold again. When the stack becomes
empty, the vertex moved last is its bottom $s_0$, so the moved vertices, the most recent first,
form a closed walk from $s_0$ to $s_0$ whose steps are exactly the removed copies, and by (c) no
moved vertex has a remaining edge. If an edge $e$ of $\supp F$ has a moved end, then $R(e)=0$, so
all copies of $e$ are steps of this walk and its other end is moved too. As $\supp F$ connects
$V(H)$, every vertex is moved, and then $R=0$. So the output has $\abs F+1$ entries, with $s_0$
at both ends, and after dropping the last one it describes a closed walk that visits every
vertex and traverses each edge $e$ exactly $F(e)$ times. The polynomial bound holds because the
multiplicities are given in unary (\cref{sec:prelim-time}).

For a simple graph $G$, a vertex list $(v_0,\dots,v_{k-1})$ is a tour in the vertex-list sense
exactly when $v_0\cdots v_{k-1}v_0$ is a closed walk of $G$ visiting every vertex. By
\ref{it:prelim-euler-walk} and \ref{it:prelim-euler-tour} the sizes of tours of $G$ are exactly the
lengths of such walks, so the two minima agree.
\end{proof}

The final algorithm computes a tour $F$ of $G$ (as a multiset of edges) and outputs the vertex
list of the walk of \cref{lem:euler}\ref{it:prelim-euler-tour}; by the lemma, its length is $\abs F$
and $\abs F$ is compared with $\tsp(G)$ of \cref{def:tour}. From now on a tour is always a
multiset of edges.

\begin{lemma}\label{lem:prelim-two}
Let $H$ be a multigraph and $F$ a multiset of edges, and let $F'(e)$ be $0$, $1$ or $2$
according as $F(e)$ is zero, odd, or even and positive. Then $F'$ has the same support as $F$,
$\deg_{F'}(v)\equiv\deg_F(v)\pmod 2$ for every $v$, and $\abs{F'}\le\abs F$. In particular, if
$F$ is a tour then so is $F'$, and if $H$ has a tour then some tour of size $\tsp(H)$ has all
multiplicities in $\{0,1,2\}$.
\end{lemma}

\begin{proof}
$F'(e)\le F(e)$, $F'(e)>0$ iff $F(e)>0$, and $F(e)-F'(e)$ is even for every edge.
\end{proof}

\begin{lemma}\label{lem:prelim-tspbounds}
If $H$ is connected and $n_H\ge2$, then $n_H\le\tsp(H)\le2(n_H-1)$.
\end{lemma}

\begin{proof}
Two copies of each edge of a spanning tree form a tour of size $2(n_H-1)$. In a tour $F$ every
vertex is linked by $\supp F$ to another vertex, so it has an edge of $\supp F$, hence even
positive degree, so $2\abs F=\sum_v\deg_F(v)\ge2n_H$.
\end{proof}

\subsection{Partial solutions and their price}\label{sec:prelim-price}

The algorithm builds tours from intermediate objects that may be disconnected and may have odd
vertices. Connecting components costs two edges per component, and this is built into the
following measure.

\begin{definition}[Partial solutions and price]\label{def:price}
A \emph{partial solution} of a multigraph $H$ is a multiset of edges $F$ of $H$. Its \emph{odd
set} $\odd(F)$ is the set of vertices of odd degree in $F$, $c(F)$ is the number of components
of the spanning subgraph $(V(H),\supp F)$, isolated vertices included, and its \emph{price} is
\[
  \price(F)=\abs F+2\bigl(c(F)-1\bigr).
\]
$F$ is \emph{connected} if $\supp F$ connects $V(H)$, that is, if $c(F)\le1$.
\end{definition}

A tour is a connected partial solution with $\odd(F)=\emptyset$, and its price is its size.

\begin{lemma}\label{lem:prelim-price}
Let $H$ be a multigraph with at least one vertex and $F$, $X$ partial solutions.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-price-size} $\abs F\le\price(F)$, with equality if and only if $F$ is
  connected.
\item\label{it:prelim-price-add} $\price(F+X)\le\price(F)+\abs X$.
\item\label{it:prelim-price-odd} $\odd(F+X)=\odd(F)\mathbin{\triangle}\odd(X)$; in particular
  $\odd(F+2X)=\odd(F)$. The set $\odd(F)$ has even size.
\item\label{it:prelim-price-low} $\price(F)\ge n_H-1$, and $\price(0)=2(n_H-1)$.
\item\label{it:prelim-price-connect} \emph{(Connecting at price.)} If $H$ is connected, one computes
  in polynomial time a set $D$ of $c(F)-1$ edges, each joining two different components of
  $\supp F$, such that $F'=F+2D$ is connected. Then $\abs{F'}=\price(F)$,
  $\odd(F')=\odd(F)$, $F'=F$ if $F$ is connected, and $F'$ has multiplicity $2$ on $D$ and
  agrees with $F$ elsewhere; so if all multiplicities of $F$ are at most $2$, so are those of
  $F'$.
\item\label{it:prelim-price-tsp} If $H$ is connected and $\odd(F)=\emptyset$, then
  $\tsp(H)\le\price(F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:prelim-price-size} holds because $c(F)\ge1$. \ref{it:prelim-price-add}: adding edges does
not increase the number of components, so
$\price(F+X)=\abs F+\abs X+2(c(F+X)-1)\le\price(F)+\abs X$. \ref{it:prelim-price-odd}: degrees
are additive, so parities add modulo two; the sum of all degrees is $2\abs F$, so the number of
odd vertices is even. \ref{it:prelim-price-low}: starting from no edges ($n_H$ components) and
adding the edges of $\supp F$ one by one, each edge merges at most two components, so
$n_H\le c(F)+\abs{\supp F}\le c(F)+\abs F$, whence
$\price(F)\ge n_H+c(F)-2\ge n_H-1$; with no edges $c(0)=n_H$.

\ref{it:prelim-price-connect}: label the components of $\supp F$, then scan all edges of $H$ in
order and select an edge whenever its ends carry different labels, merging the two classes
(Kruskal's greedy on the quotient of $H$ by the components of $\supp F$). Since $H$ is
connected, the scan ends with one class, and each selection lowers the number of classes by one,
so $D$ has $c(F)-1$ edges. A selected edge joins two different classes, so it is not in
$\supp F$. Adding $2D$ changes degrees by even numbers and merges all components, which gives
the claims. \ref{it:prelim-price-tsp} follows from \ref{it:prelim-price-connect}: $F'$ is a tour of
size $\price(F)$.
\end{proof}

Exact costs of small subproblems are measured by the following quantity.

\begin{definition}[Exact cost]\label{def:prelim-cw}
For $W\subseteq V(H)$ and $X\subseteq V(H)$, let $c_W(X)$ be the least size of a multiset of
edges that lies inside $W$, connects $W$, and whose odd vertices in $W$ are exactly those of $X$
(that is, its odd set is $X\cap W$); we set $c_W(X)=0$ if there is no such multiset.
\end{definition}

For $W=V(H)$ and $X=\emptyset$ these multisets are the tours of $H$, so
$c_{V(H)}(\emptyset)=\tsp(H)$. By \cref{lem:prelim-two} the minimum, when it exists, is
attained with multiplicities in $\{0,1,2\}$.

\subsection{Input, output and polynomial time}\label{sec:prelim-time}

\paragraph{The statement.} The input for a graph $G$ on the vertices $0,\dots,n-1$ is the pair
$(n,a)$, with $n$ in binary and $a$ the list of the $n(n-1)/2$ adjacency bits, one for each pair
$i<j$ in lexicographic order. Pairs, lists, numbers and bits are encoded as bit strings by
self-delimiting frames, so the encoded length $N$ of the input is $\Theta(n^2)$ for $n\ge2$.
The output is a list of natural numbers, each in binary. An algorithm $A$ \emph{runs in
polynomial time} if for some constants $c$ and $d$ a deterministic multitape Turing machine with
finitely many states computes $A(x)$ from the encoding of $x$ within $c(N+2)^d$ steps and
$c(N+2)^d$ work-tape cells, on every input $x$. The machines are those of CSLib; every algorithm
of the formalization is certified with the polynomial-time framework of cslib-frontier, whose
notion (polynomially bounded time and space) implies this one.
The main theorem asks for one such algorithm whose output, on the input of every connected
simple graph $G$ with $n\ge2$, is a tour of $G$ in the vertex-list sense of length at most
$(4/3-\eps)\tsp(G)$.

\paragraph{Internal data.} Inside the algorithm a multigraph is a list of vertex numbers
without repetitions and a list of edges, each a pair of distinct listed vertices; parallel
edges are repeated pairs, and edges are referred to by their positions in the list. Vertex
numbers need not be consecutive, so deleting vertices or adding fresh ones needs no
renumbering. A partial solution is a list of multiplicities aligned with the edge list. Vertex
numbers, edge indices, multiplicities and counts are written in unary; weights and costs are
rationals written in binary. Unary numbers cost nothing as long as they stay polynomial in the
input size, and the algorithm keeps them so: multiplicities are normalized to $\{0,1,2\}$ where
needed (\cref{lem:prelim-two,lem:prelim-price}), and the size of every intermediate object is
bounded by an explicit invariant.

\paragraph{How running times are proved.} Every algorithm is written as a composition of list
operations and of loops with an explicit, polynomially bounded number of iterations, each
iteration polynomial, with the state bounded by an invariant. Recursions over trees of
subproblems are run by a generic evaluator with an explicit stack, whose number of steps is at
most twice the number of nodes of the tree. In the sections that follow, running-time
paragraphs state what an algorithm computes and why it is polynomial at this level.

\paragraph{Safeguards.} The statement requires polynomial time on every input, including pairs
$(n,a)$ that encode no graph and intermediate instances that violate an algorithm's
preconditions. The formalization makes every algorithm total and polynomial on every input. The
decoder takes $\min(n,\abs a+2)$ vertices, which is $n$ on the input of a graph, and reads the
edges from the bits; so the decoded graph has polynomial size on every input. Algorithms that
rely on a precondition check their result at run time and fall back to a safe answer when the
check fails (the join algorithm of \cref{thm:join} is an example), enumerations carry their
caps inside
(\cref{lem:prelim-exact}), and numbers that could grow are clamped to bounds that are never
reached on valid runs (the duals of Edmonds' algorithm below). We mention such safeguards
briefly where they occur.

\subsection{Weighted perfect matching}\label{sec:prelim-matching}

Let $K$ be a multigraph with costs $c\colon E(K)\to\N$. A \emph{dual solution} is a finite
family $\pi$ of pairs $(S,\pi_S)$, where $S\subseteq V(K)$ has odd size and $\pi_S\in\mathbb Q$,
with $\pi_S\ge0$ whenever $\abs S\ge3$ (a set may occur several times; its values add up).
Singletons carry vertex potentials of any sign. The \emph{load} of an edge $e$ is
$\sum_{S:\,e\in\delta(S)}\pi_S$, and $\pi$ is \emph{feasible} if the load of every edge is at most
its cost. A perfect matching $M$ is \emph{certified} by $\pi$ if $\pi$ is feasible and
$c(M)=\sum_S\pi_S$.

\begin{lemma}[Weak duality]\label{lem:prelim-weakdual}
Let $\pi$ be a feasible dual solution for $(K,c)$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-wd-pm} $\sum_S\pi_S\le c(N)$ for every perfect matching $N$ of $K$; hence a
  certified perfect matching has least cost.
\item\label{it:prelim-wd-third} If $K$ is cubic and $\abs{\delta(S)}\ge3$ for every odd set $S$ with
  $\abs S\ge3$, then $3\sum_S\pi_S\le c(E(K))$; hence a certified perfect matching $M$ has
  $3c(M)\le c(E(K))$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:prelim-wd-pm} Summing the loads over $N$, $c(N)\ge\sum_S\pi_S\abs{N\cap\delta(S)}$. A
perfect matching meets $\delta(\{v\})$ exactly once, and meets $\delta(S)$ at least once when
$\abs S$ is odd, since $S$ cannot be matched within itself. As $\pi_S\ge0$ when $\abs S\ge3$,
the sum is at least $\sum_S\pi_S$. \ref{it:prelim-wd-third} Summing the loads over all edges,
$c(E(K))\ge\sum_S\pi_S\abs{\delta(S)}$, and $\abs{\delta(\{v\})}=3$ while
$\abs{\delta(S)}\ge3$ and $\pi_S\ge0$ for larger $S$. This is weak duality against the
fractional perfect matching with value $1/3$ on every edge.
\end{proof}

\begin{theorem}[Edmonds~\cite{Edm65a,Edm65b}]\label{thm:prelim-edmonds}
There is an algorithm that, on a multigraph $K$ with costs $c\colon E(K)\to\N$ written in
binary, runs in time polynomial in the size of $K$ and the bit length of $c$, and, whenever $K$
has a perfect matching, outputs a perfect matching of $K$ that is certified by some feasible
dual solution.
\end{theorem}

The dual solution is not part of the output; it is used only in proofs, through
\cref{lem:prelim-weakdual}. The formalization implements the weighted blossom algorithm in the
version of Schrijver's notes~\cite[Section~5.3]{Sch17} and proves both halves of the theorem;
we do not reproduce the proof. The algorithm keeps a nested family of blossoms, a dual solution
supported on it, a matching of tight edges in the shrunk graph and an alternating forest; each
iteration changes the duals and then performs one of the events grow, augment, shrink or expand.
Correctness is an invariant (feasibility of the duals, tightness of the matching and of the
blossom circuits, the forest structure) together with a potential argument showing that
$(2n_K+1)(n_K+1)$ iterations suffice; the final expansion yields a perfect matching of tight edges
that meets the cut of every blossom exactly once, so that the dual solution certifies it.
Costs are doubled internally to keep the duals integral. For the running time, the number of
iterations does not depend on the costs, and the duals are clamped to an interval $[-K_0,K_0]$
whose bound has polynomially many bits; the clamp never acts on the states that the algorithm
actually reaches.

\subsection{Minimum joins with signed weights and fixed bits}\label{sec:prelim-join}

For a multigraph $H$ and a set $X$ of vertices, an \emph{$X$-join} is an edge set $J\subseteq
E(H)$ with $\odd(J)=X\cap V(H)$ (these are classically called $T$-joins). A \emph{join query}
consists of $H$, a set $X$, rational weights $w\colon E(H)\to\mathbb Q$ of any sign, and a list
of \emph{fixed bits}, pairs $(e,b)$ of an edge and a value $b\in\{0,1\}$. A \emph{feasible
join} for the query is an $X$-join $J$ with $[e\in J]=b$ for every fixed bit $(e,b)$.

\begin{theorem}\label{thm:join}
There is a polynomial-time algorithm that, given a join query, either returns a feasible join of
least weight, or reports correctly that no feasible join exists.
\end{theorem}

The weights are rationals in binary, and the running time is polynomial in the encoded length of
the query. We prove the theorem by the classical reduction of minimum joins to minimum-cost
perfect matching~\cite{EJ73}, in two steps.

\begin{lemma}[Signs and fixed bits]\label{lem:prelim-signs}
For a join query, call an edge \emph{fixed} if some fixed bit mentions it, and \emph{free}
otherwise. Let $B$ be the edge set containing a fixed edge iff some fixed bit gives it the value
$1$, and a free edge $e$ iff $w_e<0$. Let $X'$ be the set of vertices $v$ with
$[v\in X]\ne\deg_B(v)\bmod2$, and let $H_0$ be the spanning subgraph of the free edges. Then for
every feasible join $J$, the set $J\mathbin{\triangle}B$ is an $X'$-join of $H_0$ and
\begin{equation}\label{eq:prelim-signs}
  w(J)=w(B)+\sum_{e\in J\triangle B}\abs{w_e}.
\end{equation}
Conversely, if some feasible join exists, then for every $X'$-join $K$ of $H_0$ the set
$K\mathbin{\triangle}B$ is a feasible join, of weight $w(B)+\sum_{e\in K}\abs{w_e}$.
\end{lemma}

\begin{proof}
A feasible join agrees with $B$ on fixed edges, so $K=J\mathbin{\triangle}B$ consists of free
edges. Degrees of a symmetric difference add modulo two, so $\odd(K)=\odd(J)\mathbin\triangle
\odd(B)=X'$. On a free edge with $w_e<0$ we have $e\in B$, and $e\in J$ iff $e\notin K$, so
$w_e[e\in J]=w_e+\abs{w_e}[e\in K]$; on a free edge with $w_e\ge0$, $e\notin B$ and
$w_e[e\in J]=\abs{w_e}[e\in K]$; on fixed edges $J$ agrees with $B$. Summing gives
\eqref{eq:prelim-signs}. For the converse, the fixed bits are consistent (a feasible join
satisfies them all), so $B$ agrees with every fixed bit; $K\mathbin{\triangle}B$ agrees with
$B$ on fixed edges, and the same computations apply.
\end{proof}

\begin{lemma}[The gadget]\label{lem:prelim-gadget}
Let $H_0$ be a multigraph, $X'$ a set of vertices and $c\colon E(H_0)\to\N$. Build $\hat H$ as
follows. Every edge $e=uv$ of $H_0$ gives two \emph{ports}, one at $u$ and one at $v$, joined by
the \emph{port edge} of $e$, of cost $c_e$. At every vertex $v$ add a dummy vertex when
$\deg_{H_0}(v)+[v\in X']$ is odd. The \emph{items} at $v$ are its ports and its dummy; join every
two items at $v$ by an edge of cost $0$. Then a perfect matching $M$ of $\hat H$ restricts on
the port edges to an $X'$-join of $H_0$ of the same cost, and every $X'$-join of $H_0$ is the
restriction of a perfect matching of the same cost.
\end{lemma}

\begin{proof}
The number of items at $v$ is $\deg_{H_0}(v)$ plus one if there is a dummy, so it has the
parity of $[v\in X']$. In $M$ every item at $v$ is matched either along a port edge (ports
only) or along an edge between two items at $v$; the latter come in pairs. The ports at $v$
matched along port edges correspond to the edges of the restriction at $v$, one port per edge as
$H_0$ has no loops, so the restriction has degree $\equiv[v\in X']$ at $v$. Conversely, given an
$X'$-join $K$, take the port edges of $K$; at every $v$ the items not covered are even in number
($\#\text{items}-\deg_K(v)\equiv0$), and we pair them by edges between items at $v$. Edges
between items cost $0$, so costs agree.
\end{proof}

\begin{proof}[Proof of \cref{thm:join}]
The algorithm computes $B$, $H_0$ and $X'$ of \cref{lem:prelim-signs}; scales the weights
$\abs{w_e}$ of the free edges to natural numbers by multiplying them by the product of all
denominators (computed in binary, so of polynomial bit length); builds the gadget $\hat H$ of
\cref{lem:prelim-gadget} with these costs; runs the algorithm of \cref{thm:prelim-edmonds} on
it; restricts its output to the port edges, obtaining an edge set $K$ of $H_0$; and forms the
candidate $J=K\mathbin{\triangle}B$. Finally it checks at run time whether $J$ is a feasible
join, and returns $J$ if so, and ``no feasible join'' otherwise.

If no feasible join exists, the check fails, and the answer is correct. If a feasible join
exists, then by \cref{lem:prelim-signs} $H_0$ has an $X'$-join, so by \cref{lem:prelim-gadget}
$\hat H$ has a perfect matching, and the output of Edmonds' algorithm is a certified perfect
matching, of least cost by \cref{lem:prelim-weakdual}\ref{it:prelim-wd-pm}. Since every $X'$-join is
the restriction of a perfect matching of the same cost, $K$ is an $X'$-join of least cost
$\sum_{e\in K}\abs{w_e}$ (up to the common scaling factor), and by \cref{lem:prelim-signs}
$J$ is a feasible join of least weight. In particular the check passes.

The gadget has $O(\abs{E(H)}+\abs{V(H)})$ vertices and $O(\abs{E(H)}^2+\abs{V(H)})$ edges, and
the scaled costs have polynomial bit length, so the algorithm runs in polynomial time. The
run-time check is what makes the answer ``no feasible join'' correct without a separate
feasibility criterion, and it also handles inconsistent fixed bits.
\end{proof}

\subsection{The two-thirds theorem}\label{sec:prelim-twothirds}

\begin{theorem}[The $2/3$ theorem in min form]\label{thm:twothirds}
Let $H$ be a multigraph without bridges, $w\colon E(H)\to\mathbb Q$ weights of any sign, and $D$
a set of vertices of degree three in $H$. Call an edge set $C$ \emph{admissible} if it is even
and $\deg_C(v)=2$ for every $v\in D$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:prelim-tt-min} Some admissible $C$ has $3w(C)\le2w(E)$.
\item\label{it:prelim-tt-fix} For every edge $f$ there are admissible sets $C_0\not\ni f$ and
  $C_1\ni f$ with $w(C_0)+2w(C_1)\le2w(E)$.
\end{enumerate}
\end{theorem}

Since \ref{it:prelim-tt-min} holds for every $w$, it is equivalent, by the separation theorem, to
saying that the vector with all entries $2/3$ lies in the convex hull of the indicator vectors
of admissible sets; likewise \ref{it:prelim-tt-fix} says that this vector is $\frac13y_0+\frac23y_1$
with $y_0$ and $y_1$ in the convex hulls of the admissible sets avoiding and containing $f$. We
only use the min form. The proof goes through
the cubic case, which rests on Edmonds' certificate; no polyhedral theorem is used.

Let $K$ be a cubic multigraph. Its \emph{truncation} $K^\Delta$ has as vertices the ports of $K$
(one for each end of each edge, as in \cref{lem:prelim-gadget}); its edges are the port edges,
one for each edge of $K$, and, for every vertex $v$, a triangle on the three ports at $v$.

\begin{lemma}[Truncation]\label{lem:prelim-trunc}
Let $K$ be a cubic multigraph.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-trunc-pm} $K^\Delta$ is a cubic multigraph. The port edges of a perfect
  matching of $K^\Delta$ form a $V(K)$-join of $K$, and the port edges of all edges of $K$ form a
  perfect matching of $K^\Delta$.
\item\label{it:prelim-trunc-cut} If $K$ has no bridges, then $\abs{\delta(S)}\ge3$ for every set $S$
  of an odd number of vertices of $K^\Delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:prelim-trunc-pm} Every port lies on one port edge and two triangle edges. In a perfect
matching, the number of ports of $v$ covered by port edges is $3$ minus twice the number of triangle
edges used, so it is $1$ or $3$, which is odd.

\ref{it:prelim-trunc-cut} Summing degrees over $S$ gives $3\abs S=2\abs{E(S)}+\abs{\delta(S)}$, so
$\abs{\delta(S)}$ is odd. Suppose $\delta(S)=\{g\}$. A triangle with vertices on both sides of
$S$ would contribute two edges to $\delta(S)$, so every triangle lies on one side, and $g$ is
the port edge of an edge $e=uv$ of $K$. Color a vertex of $K$ by the side of its triangle. Then
$e$ is the only edge of $K$ whose ends have different colors, so $u$ and $v$ are not linked in
$K-e$, and $e$ is a bridge.
\end{proof}

\begin{lemma}[The cubic case]\label{lem:prelim-cubic}
Let $K$ be a cubic multigraph without bridges and $f\colon E(K)\to\mathbb Q$. Then some
$V(K)$-join $J$ has $f(E)\le3f(J)$. Consequently $C=E(K)\setminus J$ is an even edge set, with
degree $0$ or $2$ at every vertex, and $3f(C)\le2f(E)$.
\end{lemma}

\begin{proof}
Choose an integer $d>0$ such that $F=df$ is integral, and let $W_0=\sum_e\abs{F_e}$. Give the port
edge of $e$ the cost $W_0-F_e\ge0$ and the triangle edges cost $0$. By
\cref{lem:prelim-trunc}\ref{it:prelim-trunc-pm} the truncation has a perfect matching, so
\cref{thm:prelim-edmonds} provides a perfect matching $M$ of $K^\Delta$ certified by a feasible
dual solution. (Only the existence of a certified perfect matching is used here.) By
\cref{lem:prelim-trunc} and \cref{lem:prelim-weakdual}\ref{it:prelim-wd-third}, $3c(M)\le
c(E(K^\Delta))$. Let $J$ be the $V(K)$-join formed by the port edges of $M$. Then
\[
  3\bigl(W_0\abs J-F(J)\bigr)\le W_0\abs{E(K)}-F(E).
\]
Every vertex has degree at least one in $J$, so $2\abs J\ge\abs{V(K)}$, while
$2\abs{E(K)}=3\abs{V(K)}$; hence $\abs{E(K)}\le3\abs J$ and $W_0\abs{E(K)}\le3W_0\abs J$. So
$F(E)\le3F(J)$, and dividing by $d$ gives $f(E)\le3f(J)$. Every degree of $J$ is $1$ or $3$, so
every degree of $C$ is $2$ or $0$, and $3f(C)=3f(E)-3f(J)\le2f(E)$.
\end{proof}

Let $H$ be a multigraph without bridges. Then no vertex has degree one, since its edge would be
a bridge. The \emph{inflation} $H^\circ$ of $H$ has as vertices the ports of $H$. Its edges are
the \emph{original edges}, the port edges of the edges of $H$, and the \emph{cycle edges}: for
every vertex $v$ with ports $p_1<\dots<p_d$ ($d=\deg_H(v)$), the cycle $p_1p_2\cdots p_dp_1$,
which for $d=2$ consists of two parallel edges $p_1p_2$ (isolated vertices give nothing).

\begin{lemma}[Inflation]\label{lem:prelim-inflate}
Let $H$ be a multigraph without bridges. Then $H^\circ$ is a cubic multigraph without bridges.
If $C^\circ$ is an even edge set of $H^\circ$, the set $C$ of edges of $H$ whose original edges
lie in $C^\circ$ is an even edge set of $H$.
\end{lemma}

\begin{proof}
Each port lies on one original edge and on two edges of the cycle of its vertex, which has
length $d\ge2$; there are no loops. An original edge of $e=uv$ is not a bridge: $u$ and $v$ are
linked in $H-e$, and a path from $u$ to $v$ in $H-e$ lifts to a walk in $H^\circ$ minus that
original edge, which follows the original edges of the edges of the path and moves between
ports of a vertex along its cycle. A cycle edge is not a bridge because the cycle minus one edge
still connects the ports of its vertex. For the last claim, $\deg_C(v)$ is the number of
original edges of $C^\circ$ at the ports of $v$, which has the parity of
$\sum_p\deg_{C^\circ}(p)$ over the ports $p$ of $v$, because each cycle edge of $v$ in $C^\circ$
is counted twice in that sum; this sum is even.
\end{proof}

\begin{proof}[Proof of \cref{thm:twothirds}]
\emph{Case $D=\emptyset$ of \ref{it:prelim-tt-min}.} Give the original edges of $H^\circ$ the
weights of their edges and the cycle edges weight $0$. \Cref{lem:prelim-inflate,lem:prelim-cubic}
give an even set $C^\circ$ of $H^\circ$ with $3w(C^\circ)\le2w(E(H^\circ))$, and its
restriction $C$ is even in $H$ with $w(C)=w(C^\circ)$ and $w(E(H))=w(E(H^\circ))$.

\emph{General $D$.} Let $A=\sum_e\abs{w_e}$, $M_0=A+1$, let $n_D(e)$ be the number of ends of
$e$ in $D$, and apply the previous case to $w'=w-M_0n_D$. It gives an even $C$ with
$3w'(C)\le2w'(E)$. For $v\in D$, $\deg_C(v)$ is even and at most three, so $0$ or $2$. Writing
$\Sigma=\sum_{v\in D}\deg_C(v)=\sum_{e\in C}n_D(e)$ and using $\sum_en_D(e)=3\abs D$, the
inequality reads
\[
  3w(C)-2w(E)\le3M_0\bigl(\Sigma-2\abs D\bigr).
\]
The left side is at least $-5A$. If some $v\in D$ had $\deg_C(v)=0$, then $\Sigma\le2\abs D-2$
and the right side would be at most $-6M_0<-5A$. So $\Sigma=2\abs D$, $C$ is admissible, and
$3w(C)\le2w(E)$.

\ref{it:prelim-tt-fix} Applying \ref{it:prelim-tt-min} to the weight $-1$ on $f$ and $0$ elsewhere
gives an admissible set with $3w(C)\le-2$, which contains $f$; the weight $+1$ gives one with
$3w(C)\le2$, which avoids $f$. So for $b\in\{0,1\}$ the admissible sets with $[f\in C]=b$
form a nonempty finite family; let $C_b$ have least weight in it, and $m_b=w(C_b)$. Apply
\ref{it:prelim-tt-min} to $w''=w+(m_0-m_1)\one_f$. Every admissible set $C$ has $w''(C)\ge m_0$: if
$f\notin C$ then $w''(C)=w(C)\ge m_0$, and if $f\in C$ then $w''(C)=w(C)+m_0-m_1\ge m_0$. Hence
$3m_0\le2w''(E)=2w(E)+2m_0-2m_1$, that is, $m_0+2m_1\le2w(E)$.
\end{proof}

The minimum in \cref{thm:twothirds} can be computed with \cref{thm:join}, with the degree
condition enforced by the same large coefficient.

\begin{corollary}\label{cor:prelim-mineven}
Given a multigraph $H$, weights $w\colon E(H)\to\mathbb Q$, a set $D$ of vertices of degree at
most three, and fixed bits, one computes in polynomial time an even edge set that agrees with
the fixed bits, has degree two at every vertex of $D$, and has least weight among such sets, or
reports correctly that there is none. If $H$ has no bridges and the vertices of $D$ have degree
three, then without fixed bits the result $C$ has $3w(C)\le2w(E)$, and with a single fixed bit
on an edge $f$ the results $C_0$ (bit $0$) and $C_1$ (bit $1$) exist and satisfy
$w(C_0)+2w(C_1)\le2w(E)$.
\end{corollary}

\begin{proof}
Let $A$, $M_0$ and $n_D$ be as in the proof of \cref{thm:twothirds} and ask \cref{thm:join}
for an $\emptyset$-join (an even set) agreeing with the fixed bits, of least weight under
$w-M_0n_D$. If there is none, there is no admissible set either. Otherwise let $C$ be the
answer. Even sets have degree $0$ or $2$ on $D$. An admissible $C^*$ has weight at most
$A-2M_0\abs D$, while an even set with degree $0$ somewhere on $D$ has weight at least
$-A-2M_0\abs D+2M_0$, which is larger. So if an admissible set agreeing with the bits exists,
$C$ is admissible, and, as all admissible sets lose the same $2M_0\abs D$, it has least $w$
among them; and if $C$ is not admissible, none exists. The bounds of the second sentence follow
from \cref{thm:twothirds}, since a least-weight set weighs at most any admissible set with the
same bit.
\end{proof}

\subsection{Disjoint paths}\label{sec:prelim-paths}

For vertex sets $A$ and $B$ of a multigraph $H$, an \emph{$A$--$B$ path} is a path whose first
vertex is in $A$ and whose last vertex is in $B$ (a single vertex of $A\cap B$ is one). A set
$Y$ of vertices \emph{separates} $A$ from $B$ if every $A$--$B$ path contains a vertex of $Y$.

\begin{theorem}[Menger~\cite{Men27}]\label{thm:paths}
Let $H$ be a multigraph and $A,B\subseteq V(H)$.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-paths-menger} $H$ has $k$ pairwise vertex-disjoint $A$--$B$ paths if and only
  if every set separating $A$ from $B$ has at least $k$ vertices.
\item\label{it:prelim-paths-alg} For every fixed $k$ there is a polynomial-time algorithm that,
  given $H$, $A$ and $B$, returns $k$ pairwise vertex-disjoint $A$--$B$ paths, or reports correctly
  that some set of fewer than $k$ vertices separates $A$ from $B$.
\end{enumerate}
\end{theorem}

Part \ref{it:prelim-paths-menger} is Menger's theorem in its set-to-set
form~\cite[Section~3.3]{Die17} (parallel edges play no role); the formalization takes it from
cslib-frontier and transfers it to multigraphs. Part \ref{it:prelim-paths-alg} is used for constant
$k$ only, and the formalization proves it by a self-reduction on a separator test, without flows.

\begin{proof}[Proof of \ref{it:prelim-paths-alg}]
We work in the simple graph underlying $H$. Say that a subgraph $H'$ (on all vertices) is
\emph{good} if no set of fewer than $k$ vertices separates $A$ from $B$ in $H'$; this is tested
by trying all at most $(n_H+1)^{k-1}$ such sets $Y$ and searching, for each, whether $B$ is
reachable from $A$ in $H'-Y$. If $H$ is not good, answer that a small separator exists.
Otherwise delete the edges of $H$ one at a time, keeping each deletion only if the graph stays
good. Goodness is inherited by supergraphs, so in the final graph $H'$ every edge is
\emph{critical}: deleting it makes the graph not good.

By \ref{it:prelim-paths-menger}, $H'$ has $k$ disjoint $A$--$B$ paths $Q_1,\dots,Q_k$. For every
edge $xy$ of $H'$ and every $i$, $x\in Q_i$ iff $y\in Q_i$: otherwise no $Q_j$ uses $xy$ (an edge of
$Q_j$ has both ends on $Q_j$), so the $Q_j$ survive the deletion of $xy$ and the graph stays good
by the easy direction of \ref{it:prelim-paths-menger}, contradicting criticality. So no edge of $H'$
leaves $V(Q_i)$. Now the algorithm grows, from every $a\in A$ that reaches $B$, a path greedily:
while the current end is not in $B$, extend it by the first neighbor off the path from which $B$
is reachable avoiding the path (such a neighbor exists by induction, and at most $n_H$ steps are
made). It keeps a grown path if it meets no earlier kept path, and returns the first $k$ kept
paths. Each $Q_i$ contains the path grown from its first vertex, since that path cannot leave
$V(Q_i)$. Either that path is kept, or it meets an earlier kept path, which then meets $V(Q_i)$
and so lies in it. Thus every $Q_i$ contains a kept path, and distinct $Q_i$ contain distinct
ones, so at least $k$ paths are kept; they are pairwise disjoint $A$--$B$ paths by construction.
The running time is $n_H^{O(k)}$ times a polynomial, which is polynomial for fixed $k$.
\end{proof}

\subsection{Blocks, breadth-first search and shortest paths}\label{sec:prelim-blocks}

\begin{lemma}[Rooted blocks]\label{lem:prelim-blocks}
Let $H$ be a connected multigraph and $r\in V(H)$. One computes in polynomial time a list
$(a_1,V_1,E_1),\dots,(a_q,V_q,E_q)$ of \emph{blocks}, each with an \emph{attachment} vertex
$a_i$, such that:
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-blk-nonsep} $\abs{V_i}\ge2$, $a_i\in V_i$, every edge of $E_i$ has both ends
  in $V_i$, and the multigraph $(V_i,E_i)$ is nonseparable;
\item\label{it:prelim-blk-edges} $E_1,\dots,E_q$ partition $E(H)$;
\item\label{it:prelim-blk-verts} every vertex other than $r$ lies in $V_i\setminus\{a_i\}$ for
  exactly one $i$, and $r$ for none;
\item\label{it:prelim-blk-sep} $a_i$ separates $V_i\setminus\{a_i\}$ from $r$: every path from a
  vertex of $V_i\setminus\{a_i\}$ to $r$ passes through $a_i$;
\item\label{it:prelim-blk-order} if $a_j\in V_i$ and $a_j\ne a_i$, then $j<i$ (blocks hanging below
  a block come before it).
\end{enumerate}
\end{lemma}

In the usual terminology the $(V_i,E_i)$ are the blocks of $H$, which form the block-cut
tree~\cite[Section~3.1]{Die17}, each attached at its vertex closest to $r$ and listed children
first; only \ref{it:prelim-blk-nonsep}--\ref{it:prelim-blk-order} are used below. The
formalization computes the blocks from reachability alone, as follows.

\begin{proof}
For vertices $x\ne v$, say that $x$ \emph{dominates} $v$ if every $v$--$r$ path passes through
$x$, that is, if $v$ and $r$ are not linked in $H-x$. No vertex dominates $r$, and $r$ dominates
every other vertex. We use four facts.
\begin{enumerate}[label=(D\arabic*)]
\item\label{it:prelim-dom-anti} \emph{No two vertices dominate each other.} If $x$ dominates $v$,
  then some $r$--$v$ path passes through $x$, and its part from $r$ to $x$ avoids $v$, so $v$
  does not dominate $x$.
\item\label{it:prelim-dom-trans} \emph{Transitivity.} If $x$ dominates $y$ and $y$ dominates $v$,
  then $x$ dominates $v$: $x\ne v$ by \ref{it:prelim-dom-anti}, every $v$--$r$ path passes
  through $y$, and its part from $y$ to $r$ passes through $x$.
\item\label{it:prelim-dom-chain} \emph{Chain.} If $x\ne y$ both dominate $v$, then one of them
  dominates the other. Let $x$ come before $y$ on a $v$--$r$ path $P$. An $x$--$r$ path avoiding
  $y$ would complete the part of $P$ before $x$ to a $v$--$r$ walk avoiding $y$; so $y$
  dominates $x$.
\item\label{it:prelim-dom-edge} \emph{Edges.} If $xy$ is an edge, $z$ dominates $x$ and
  $z\ne y$, then $z$ dominates $y$: a $y$--$r$ path avoiding $z$, preceded by the edge $xy$,
  would be an $x$--$r$ walk avoiding $z$.
\end{enumerate}
By \ref{it:prelim-dom-anti}--\ref{it:prelim-dom-chain}, the dominators of a vertex $v\ne r$ form
a nonempty finite set (it contains $r$) on which domination is a strict total order. So $v$ has
a unique \emph{immediate dominator} $a(v)$, a dominator of $v$ that is dominated by every other
dominator of $v$. Two vertices $u,v\ne r$ are \emph{equivalent} if $a(u)=a(v)$ and $u$ and $v$
are linked in $H-a(v)$; this is an equivalence relation on $V(H)\setminus\{r\}$ (note
$v\ne a(v)$), and its classes are the \emph{classes}. A class $C$ whose vertices have the
immediate dominator $a$ yields the block $V=\{a\}\cup C$ with attachment $a$ and the edges with
both ends in $V$. The blocks are listed by decreasing number of dominators of their attachments.
We fix a class $C$ with attachment $a$ and its block $B=\{a\}\cup C$, and prove two claims.

\emph{Claim 1: if $w\in C$ and $wy$ is an edge with $y\notin B$, then $w$ dominates $y$.}
Suppose not. As $y\ne a$ and $a$ dominates $w$, $a$ dominates $y$ by \ref{it:prelim-dom-edge};
in particular $y\ne r$. Then $y$ does not dominate $w$: otherwise $y$, a dominator of $w$ other
than $a=a(w)$, would dominate $a$, contradicting \ref{it:prelim-dom-anti}. By
\ref{it:prelim-dom-edge}, applied to $wy$ in both directions, $w$ and $y$ have the same
dominators, so $a(y)=a$; and $w$, $y$ are linked in $H-a$ by the edge $wy$. So $y\in C$, a
contradiction.

\emph{Claim 2: no vertex $c\in C$ dominates a vertex $u\in B$.} For $u=a$ this is
\ref{it:prelim-dom-anti}, as $a$ dominates $c$. If $u\in C$ and $c$ dominated $u$, then $c\ne a$
would dominate $a=a(u)$, again contradicting \ref{it:prelim-dom-anti}.

\emph{Properties \ref{it:prelim-blk-verts}--\ref{it:prelim-blk-order}.} The classes partition
$V(H)\setminus\{r\}$, and $V\setminus\{a\}=C$; this is \ref{it:prelim-blk-verts}. The
attachment $a$ dominates every vertex of $C$, which is \ref{it:prelim-blk-sep}. If $a_j\in V_i$
and $a_j\ne a_i$, then $a_i$ dominates $a_j$, so by \ref{it:prelim-dom-trans} the dominators of
$a_j$ include $a_i$ and all dominators of $a_i$; hence $a_j$ has more dominators than $a_i$, and
$j<i$ by the order of the list. This is \ref{it:prelim-blk-order}.

\emph{Property \ref{it:prelim-blk-edges}.} Let $xy$ be an edge. If $x$ dominates $y$, then every
other dominator of $y$ dominates $x$ by \ref{it:prelim-dom-edge}, so $x=a(y)$ and $x,y$ lie in the
block of the class of $y$; symmetrically if $y$ dominates $x$. Otherwise $x\ne r$, as $r$
dominates $y$, and by Claim~1 $y$ lies in the block of the class of $x$. So every edge lies in some
block. Two blocks $\{a\}\cup C$ and $\{a'\}\cup C'$ of different classes share at most one vertex:
as $C\cap C'=\emptyset$, a common vertex is $a$ or $a'$, and if $a\ne a'$ were both common, then
$a'\in C$ and $a\in C'$, so $a$ and $a'$ would dominate each other. Hence every edge lies in
exactly one block.

\emph{Property \ref{it:prelim-blk-nonsep}.} We have $a\in V$, $\abs V\ge2$ and the edges lie
inside $V$. For a vertex $x$ of $H$ let its \emph{projection} $\pi(x)$ be $x$ if $x\in B$;
otherwise the vertex of $C$ that dominates $x$ if there is one (it is unique by
\ref{it:prelim-dom-chain} and Claim~2); otherwise $a$. We claim that for every edge $xy$ of $H$,
either $\pi(x)=\pi(y)$ or $x,y\in B$. By symmetry let $y\notin B$. If $x\in C$, then $x$
dominates $y$ by Claim~1, so $\pi(y)=x=\pi(x)$. If $x=a$, then no $c\in C$ dominates $y$, since by
\ref{it:prelim-dom-edge} it would dominate $a$, contradicting Claim~2; so $\pi(y)=a=\pi(x)$. If
$x\notin B$, then by \ref{it:prelim-dom-edge} a vertex $c\in C$ dominates $x$ if and only if it
dominates $y$, so $\pi(x)=\pi(y)$. Consequently, along a walk of $H$ that starts in $B$, the
projection changes only at steps with both ends in $B$, where it follows the step; so the
projections form a walk of the block whose vertices are vertices of the given walk. Now let
$u,w\in B$. A $u$--$w$ walk of $H$ projects to a $u$--$w$ walk of the block, so the block is
connected. Let $z\in B$ and $u,w\ne z$. Then $u$ and $w$ are linked in $H-z$: if $z=a$, both lie
in the class $C$ and are linked in $H-a$ by definition; if $z\in C$, then $z$ dominates neither
of them by Claim~2, so both are linked to $r$ in $H-z$. The projection of a $u$--$w$ walk of $H-z$
is a $u$--$w$ walk of the block avoiding $z$. So the block is nonseparable.

\emph{Running time.} Each domination test is a reachability search in $H-x$. The immediate
dominators, the classes, the blocks and their order are obtained by filtering the vertex and
edge lists with such tests, so the computation is polynomial.
\end{proof}

\begin{lemma}[Breadth-first search]\label{lem:prelim-bfs}
For a multigraph $H$ the following are computable in polynomial time.
\begin{enumerate}[label=(\roman*)]
\item\label{it:prelim-bfs-path} Given vertices $u$ and $v$: a $u$--$v$ path with the least number of
  vertices, or the answer that $u$ and $v$ are not linked.
\item\label{it:prelim-bfs-comp} Given an edge set $Q$: a label for every vertex such that two
  vertices have the same label if and only if they are linked by $Q$.
\item\label{it:prelim-bfs-dist} Given a set $S$ of vertices, an edge set $Q$ and numbers $k$ and
  $M$: the set of vertices reached from $S$ by a walk of at most $k$ edges of $Q$ (the ball of
  radius $k$), and the distance $\dist_H(u,v)$ (the number of edges of a shortest $u$--$v$ path)
  truncated at $M$, that is, $\min(\dist_H(u,v),M)$, with the value $M$ if $u$ and $v$ are not
  linked.
\end{enumerate}
\end{lemma}

\begin{proof}
Breadth-first search: the ball of radius $k+1$ is the ball of radius $k$ together with the
neighbors of its vertices, and $n_H-1$ rounds reach every linked vertex. A shortest path is
recovered backwards through the layers, and the label of a vertex is the first vertex, in the
order of the vertex list, of its component.
\end{proof}

\subsection{Exact solutions of constant-size instances}\label{sec:prelim-exact}

\begin{lemma}[Capped exact solver]\label{lem:prelim-exact}
For every constant $c_0$ there is an algorithm, polynomial on every input, that, given a
multigraph $H$, a set $W\subseteq V(H)$ with $\abs{E_H(W)}\le c_0$, and a set $X$, returns a
multiset of edges that lies inside $W$, connects $W$, has odd set $X\cap W$, has all
multiplicities at most $2$, and has size $c_W(X)$ (\cref{def:prelim-cw}); or reports correctly
that no multiset lies inside $W$, connects $W$ and has odd set $X\cap W$. For $W=V(H)$ and
$X=\emptyset$ it returns a tour of size $\tsp(H)$ for every multigraph with at most $c_0$ edges
that has a tour.
\end{lemma}

\begin{proof}
By \cref{lem:prelim-two}, which keeps the support (hence the property of lying inside $W$ and
the linkage) and the parities of the degrees, some optimal multiset has multiplicities in
$\{0,1,2\}$. The algorithm enumerates the $3^{\abs{E_H(W)}}\le3^{c_0}$ vectors in
$\{0,1,2\}^{E_H(W)}$, keeps those whose support connects $W$ (component labels by Kruskal's
greedy) and whose odd vertices in $W$ are those of $X$, and returns one of least size. The cap is
part of the algorithm: if $W$ has more than $c_0$ inside edges it answers ``none'' at once. (The
formalization lists the vectors among all lists of length at most $c_0$ with entries in
$\{0,1,2\}$, of which there are at most $4^{c_0}$ on every input.) So the number of candidates
is bounded by a constant, each is checked in polynomial time, and the algorithm is polynomial on
every input.
\end{proof}

\subsection{Bounded local search}\label{sec:prelim-search}

Several subroutines improve a solution by local moves until no move helps. They all use one
generic procedure. Let $N$ assign to every state $X$ a finite list $N(X)$ of
\emph{neighbors}, let some states be \emph{good}, and let $\mathrm{wt}$ be an integer weight.
A \emph{round} moves from $X$ to the first good $Y\in N(X)$ with $\mathrm{wt}(Y)>\mathrm{wt}(X)$,
and stays at $X$ if there is none. A state $X$ is a \emph{local optimum} if no good neighbor
is strictly heavier.

\begin{lemma}[Bounded local search]\label{lem:prelim-search}
Suppose $X_0$ is good and $\mathrm{wt}(Y)\le W_1$ for every good $Y$ (or only for the good $Y$
satisfying an invariant that $X_0$ satisfies and that improving moves keep). If
$c>W_1-\mathrm{wt}(X_0)$, then after $c$ rounds from $X_0$ the state is good, at least as heavy as
$X_0$ (and satisfies the invariant), and is a local optimum. The rounds run in polynomial time
when $c$ is polynomial, the neighbors are listed in polynomial time and are polynomially many,
goodness and weights are decided in polynomial time, and the states stay polynomially bounded.
\end{lemma}

\begin{proof}
A round either stays at a local optimum, after which every later round stays too, or moves to a
good state heavier by at least one (which keeps the invariant). If all $c$ rounds moved, the
final state would be good with weight at least $\mathrm{wt}(X_0)+c>W_1$, which is impossible.
\end{proof}

The typical neighborhoods are Hamming balls: for an edge set given as a $0/1$ vector of length
$m$, the vectors that differ from it in at most $K$ positions, at most $(m+1)^K$ of them, which
is polynomial for constant $K$; the invariant is then the length of the vector.

\section{Reductions}\label{sec:red}

The algorithm of \cref{sec:final} works on \emph{reduced} graphs: graphs with many vertices, no
cut vertex, no large set cut off by a small connected set, and no small connected set that is
cheap to contract. This section shows that the restriction costs only a small error term. We
define the guarantee that solvers exchange, the box guarantee (\cref{def:red-box}), and prove the
reduction lemma (\cref{lem:reduce}): a polynomial-time solver with the box guarantee on reduced
graphs yields one with a slightly weaker box guarantee on all simple connected graphs. The
reduction solves graphs with at most $3K+10$ vertices exactly, contracts cheap sets, splits along
connected separators of at most five vertices, and calls the given solver on the graphs where
none of this applies. These graphs are reduced (\cref{cor:red-stop}); the key property is the
small-boundary lemma (\cref{lem:smallbdry}): a connected set with at most half of the vertices
whose boundary lies in a connected set of at most five of its vertices has at most $30$ vertices.

\paragraph{Conventions.} In this section graphs are finite and loopless, and all graphs at which
the algorithm runs are simple. Let $G$ be a graph. For $W\subseteq V(G)$, $G[W]$ is the induced
subgraph; $W$ is \emph{connected} if $W\ne\emptyset$ and $G[W]$ is connected, and \emph{proper}
if $W\ne V(G)$. The \emph{boundary} $\partial W$ is the set of vertices of $W$ with a neighbor
outside $W$. An edge is \emph{inside} $W$ if both of its ends are in $W$. If $G$ is connected and
$W$ is nonempty and proper, then $\partial W\ne\emptyset$: a path from $W$ to a vertex outside
$W$ leaves $W$ along an edge whose end in $W$ lies in $\partial W$.

For a partial solution $F$ of $G$, that is, a multiset of edges of $G$, $\deg_F(v)$ is the number
of copies at $v$ and $\supp F$ is the set of edges with at least one copy. $F$ \emph{links} $u$
and $v$ if they lie in one component of $(V(G),\supp F)$. $F$ is \emph{inside} $W$ if every edge
of $\supp F$ is inside $W$; it \emph{connects} $W$ if it links every two vertices of $W$; and it
is \emph{connected} if it connects $V(G)$, in which case $c(F)=1$ and $\price(F)=|F|$
(\cref{def:price}). Sums $F+F'$ add multiplicities, so $\odd(F+F')=\odd(F)\triangle\odd(F')$.
By the handshake lemma $\lvert\odd(F)\rvert$ is even, and $\odd(F)\subseteq W$ if $F$ is inside
$W$. A tour (\cref{def:tour}) is a connected partial solution without odd vertices.

\paragraph{Two normalizations.} The \emph{normalization} $\bar F$ of a partial solution $F$
replaces every odd multiplicity by $1$ and every positive even multiplicity by $2$; by
\cref{lem:prelim-two} it has the same support and the same odd set as $F$, and $|\bar F|\le|F|$.
If $G$ is connected, \emph{connecting $F$ at its price} means adding two copies of each edge of
the set $D$ of \cref{lem:prelim-price}\ref{it:prelim-price-connect}. The result is connected,
has the same odd set as $F$, and has size $\price(F)$.

\subsection{Prices of a vertex set}\label{sec:red-prices}

Let $W$ be a connected proper set of a connected graph $G$. The copies of edges inside $W$ in a
tour of $G$ form a partial solution whose odd vertices lie in $\partial W$ and whose components
all reach $\partial W$. The price $\ell(W)$ below bounds from below what a tour spends inside
$W$; the price $u(W)$ bounds from above what it costs to complete a solution inside $W$, whatever
the parities on $\partial W$.

\begin{definition}[Exact costs and prices]\label{def:red-prices}
Let $W$ be a connected set of a graph $G$.
\begin{enumerate}[label=(\roman*)]
\item For $X\subseteq W$ with $|X|$ even, the \emph{exact cost} $c_W(X)$ is the least size of a
  partial solution inside $W$ that connects $W$ and has odd set $X$ (as in
  \cref{def:prelim-cw}).
\item $u(W)=\max\{c_W(X):X\subseteq\partial W,\ |X|\text{ even}\}$.
\item Suppose $\partial W\ne\emptyset$. A partial solution is \emph{admissible} for $W$ if it is
  inside $W$, its odd vertices lie in $\partial W$, and it links every vertex of $W$ to a vertex
  of $\partial W$. Then $\ell(W)$ is the least size of an admissible partial solution.
\end{enumerate}
\end{definition}

By \cref{lem:red-prices}\,(a) below, $c_W(X)$ is well defined, and $\ell(W)$ is well defined
because a partial solution attaining $c_W(\emptyset)$ is admissible
(\cref{lem:red-prices}\,(c)). The formalization defines the three quantities for arbitrary
vertex lists, as an infimum or a supremum over $\N$; where the definition above applies, the two
agree.

\begin{lemma}[Prices]\label{lem:red-prices}
Let $W$ be a connected set of a graph $G$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Tree joins.)} For every $X\subseteq W$ with $|X|$ even there is a partial solution
  inside $W$ that connects $W$, has odd set $X$, and has size at most $2(|W|-1)$. Hence
  $c_W(X)\le2(|W|-1)$ and $u(W)\le2(|W|-1)$.
\item \emph{(Multiplicities at most two.)} If a partial solution is inside $W$ and connects $W$,
  or is admissible for $W$, then so is its normalization, which has the same odd set. Hence
  $c_W(X)$ and $\ell(W)$ are attained by partial solutions with multiplicities in $\{0,1,2\}$.
\item Suppose $\partial W\ne\emptyset$. Then $\ell(W)\le c_W(\emptyset)\le u(W)$, and
  \emph{(forest bound)} $|W|\le\ell(W)+|\partial W|$.
\item Suppose $\partial W\ne\emptyset$ and $\partial W\subseteq S$ for a connected set
  $S\subseteq W$. Then $u(W)\le\ell(W)+2(|S|-1)$. In particular, $u(W)\le\ell(W)$ if
  $\partial W=\{v\}$ for a vertex $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Z$ be a spanning tree of $G[W]$. Put an edge $e$ of $Z$ into $J$ if the two components
of $Z-e$ contain an odd number of vertices of $X$ each (as $|X|$ is even, one of them does if and
only if the other does). Let $v\in W$. An edge $vy$ of $Z$ is in $J$ if and only if the component
of $Z-v$ containing $y$ contains an odd number of vertices of $X$, and these components together
contain $|X|-[v\in X]$ vertices of $X$; so $\deg_J(v)$ is odd if and only if $v\in X$. Take every
edge of $J$ once and every other edge of $Z$ twice. The result is inside $W$, its support $E(Z)$
connects $W$, its degrees have the parities of those of $J$, and its size is at most
$2|E(Z)|=2(|W|-1)$. The bound on $u(W)$ follows since $\partial W\subseteq W$.

(b) Normalization keeps the support, hence being inside $W$ and all linkage, and it keeps the
odd set. It does not increase the size, so the minima are attained by normalized partial
solutions.

(c) Let $F$ attain $c_W(\emptyset)$. It has no odd vertex, and since it connects $W$ and
$\partial W\ne\emptyset$, it links every vertex of $W$ to a vertex of $\partial W$. So $F$ is
admissible and $\ell(W)\le c_W(\emptyset)$, and $c_W(\emptyset)\le u(W)$ by definition. For the
forest bound let $F$ be admissible with $|F|=\ell(W)$. The graph $(W,\supp F)$ has $|W|$ vertices
and at most $|F|$ edges, and each of its components contains a vertex of $\partial W$, so it has
at most $|\partial W|$ components. A graph with $k$ vertices and $c$ components has at least
$k-c$ edges. Hence $|W|-|\partial W|\le|F|=\ell(W)$.

(d) Let $F$ be admissible with $|F|=\ell(W)$, and let $X\subseteq\partial W$ with $|X|$ even.
Let $Y=\odd(F)\triangle X$. Then $Y\subseteq\partial W\subseteq S$, and $|Y|$ is even because
$\lvert\odd(F)\rvert$ and $|X|$ are. By (a), applied to the connected set $S$, there is a
partial solution $F_S$ inside $S$ that connects $S$, has odd set $Y$, and has size at most
$2(|S|-1)$. The sum
$F+F_S$ is inside $W$ and has odd set $\odd(F)\triangle Y=X$. It connects $W$: every vertex of
$W$ is linked by $F$ to a vertex of $\partial W\subseteq S$, and $F_S$ connects $S$. Hence
$c_W(X)\le\ell(W)+2(|S|-1)$; the maximum over $X$ gives the claim. If $\partial W=\{v\}$, take
$S=\{v\}$.
\end{proof}

\subsection{Reduced graphs and the reduction lemma}\label{sec:red-lemma}

\begin{definition}[Reduced graphs]\label{def:reduced}
Let $K\ge30$ be an integer. A graph $G$ with $n$ vertices is \emph{$K$-reduced} if the following
hold.
\begin{enumerate}[label=(R\arabic*)]
\item\label{it:red-simple} $G$ is simple and connected, and $n>3K+10$.
\item\label{it:red-cut} $G$ has no cut vertex: $G-v$ is connected for every $v\in V(G)$.
\item\label{it:red-bdry} \emph{(Small boundaries.)} If $W\subseteq V(G)$ is connected,
  $2|W|\le n$, and $\partial W\subseteq S$ for a connected set $S\subseteq W$ with $|S|\le5$, then
  $|W|\le30$.
\item\label{it:red-cheap} \emph{(No cheap set.)} $131\,\ell(W)<100\,u(W)$ for every connected
  proper set $W$ with $2\le|W|\le30$.
\end{enumerate}
\end{definition}

When $K$ is fixed we simply say \emph{reduced}. These four properties are all that the later
sections use about reduced graphs. Since
$n>3K+10\ge100$, \ref{it:red-cut} says that $G$ is $2$-connected. The constant $30$ in
\ref{it:red-bdry} and \ref{it:red-cheap} does not depend on $K$.

A \emph{solver} is a map $\mathcal S$ that assigns to every graph $G$ a partial solution
$\mathcal S(G)$ of $G$. It runs in polynomial time if it is computable in polynomial time in the
encoding of \cref{sec:prelim-time}.

\begin{definition}[Box guarantee]\label{def:red-box}
Let $\alpha,\eta\in\mathbb{Q}$ and let $G$ be a graph with $n$ vertices. A partial solution $F$ of
$G$ has the \emph{box guarantee} $(\alpha,\eta)$ if
\[
  \lvert\odd(F)\rvert\le\eta n\qquad\text{and}\qquad\price(F)\le\alpha\tsp(G)+\eta n.
\]
A solver has the box guarantee $(\alpha,\eta)$ on a class of graphs if its output on every graph
of the class has it.
\end{definition}

\begin{lemma}[Reduction]\label{lem:reduce}
For every integer $K\ge30$ there is a map $\RS_K$ from solvers to solvers with the following
properties.
\begin{enumerate}[label=(\alph*)]
\item If $\mathcal S$ runs in polynomial time, then so does $\RS_K(\mathcal S)$.
\item Let $\alpha,\tau\in\mathbb{Q}$ with $131/100\le\alpha\le2$ and $\tau\ge0$. If $\mathcal S$
  has the box guarantee $(\alpha,\tau)$ on all $K$-reduced graphs, then $\RS_K(\mathcal S)$ has
  the box guarantee
  \[
    \Bigl(\alpha,\ 2\tau+\frac{64}{K-10}\Bigr)
  \]
  on all simple connected graphs with at least two vertices.
\end{enumerate}
\end{lemma}

The map $\RS_K$ does not depend on $\alpha$ and $\tau$. Its output on a simple connected graph is
in fact connected, so its price is its size. The proof is in \cref{sec:red-proof}, after the
two operations of the reduction, contractions and splits, have been analyzed.

\subsection{Contractions}\label{sec:red-contract}

Vertex sets and edge sets of graphs come in a fixed order (that of the input), and ``first''
refers to this order.

\begin{definition}[Contraction]\label{def:red-contract}
Let $G$ be a simple graph, $W\subseteq V(G)$ and $w\in W$. Let $\phi$ map every vertex of $W$ to
$w$ and fix every other vertex. The \emph{contraction} $G/W$ has vertex set
$(V(G)\setminus W)\cup\{w\}$. Every edge $ab$ of $G$ that is not inside $W$ gives the pair
$\phi(a)\phi(b)$, which is not a loop; $G/W$ has one edge for each such pair, and its
\emph{representative} is the first edge of $G$ that gives the pair.
\end{definition}

An edge of $G$ with no end in $W$ is its own representative. Several edges of $G$ give the same
pair $wx$ when $x$ has several neighbors in $W$; only one of them is kept.

\begin{lemma}[Contraction]\label{lem:red-contract}
Let $G$ be a simple connected graph, let $W\subseteq V(G)$ be connected and proper, let $w\in W$,
and let $G'=G/W$.
\begin{enumerate}[label=(\alph*)]
\item $G'$ is simple and connected and has $|V(G)|-|W|+1\ge2$ vertices.
\item $\tsp(G')+\ell(W)\le\tsp(G)$.
\item Let $F'$ be a connected partial solution of $G'$. Let $F_0$ be the partial solution of $G$
  that gives the representative of every edge of $G'$ the multiplicity of that edge in $F'$, and
  all other edges multiplicity $0$. Let $X$ be the set of vertices of $\partial W$ of odd degree
  in $F_0$; let $X'=X$ if $|X|$ is even, and $X'=X\setminus\{x_0\}$ for the first vertex $x_0$ of
  $X$ otherwise. Let $F_W$ attain $c_W(X')$. Then the \emph{lift} $F=F_0+F_W$ is a connected
  partial solution of $G$ with
  \[
    \lvert\odd(F)\rvert\le\lvert\odd(F')\rvert\qquad\text{and}\qquad|F|\le|F'|+u(W).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
We use two facts about degrees. Let $x\notin W$. An edge at $x$ is not inside $W$, and its image
pair is at $x$; conversely, an image pair at $x$ comes only from edges at $x$, since
$\phi^{-1}(x)=\{x\}$. Second, the edges of $G$ whose image pair is at $w$ are exactly those with
one end in $W$ and one outside.

(a) $G'$ has no loops and at most one edge per pair, so it is simple. Its vertex count is clear,
and it is at least $2$ because $W$ is proper. For every edge $ab$ of $G$, the vertices $\phi(a)$
and $\phi(b)$ are equal or adjacent in $G'$. So $\phi$ maps paths of $G$ to walks of $G'$, and
$G'$ is connected because $G$ is and every vertex of $G'$ is its own image.

(b) Let $F$ be a tour of $G$ with $|F|=\tsp(G)$, and write $F=F_{\mathrm{in}}+F_{\mathrm{out}}$,
where $F_{\mathrm{in}}$ consists of the copies of edges inside $W$.

First, $F_{\mathrm{in}}$ is admissible for $W$ ($\partial W\ne\emptyset$ as $G$ is connected and
$W$ proper). It is inside $W$. A vertex $v\in W\setminus\partial W$ has all its edges inside $W$,
so $\deg_{F_{\mathrm{in}}}(v)=\deg_F(v)$ is even; thus the odd vertices lie in $\partial W$. Let
$v\in W$ and let $C$ be the set of vertices linked to $v$ by $F_{\mathrm{in}}$; then $C\subseteq
W$. Suppose that $C\cap\partial W=\emptyset$. An edge of $\supp F$ with an end $c\in C$ is inside
$W$, because $c\notin\partial W$; so it lies in $\supp F_{\mathrm{in}}$, and its other end lies in
$C$. Hence no edge of $\supp F$ leaves $C$, and since $F$ is connected, $C=V(G)$, contradicting
that $W$ is proper. So $|F_{\mathrm{in}}|\ge\ell(W)$.

Second, let $F'$ be the partial solution of $G'$ in which every edge has the total multiplicity in
$F_{\mathrm{out}}$ of the edges of $G$ with its pair. Then $|F'|=|F_{\mathrm{out}}|$. For
$x\notin W$, every copy of $F$ at $x$ belongs to $F_{\mathrm{out}}$, so
$\deg_{F'}(x)=\deg_F(x)$ is even by the first fact; then $\deg_{F'}(w)$ is even by the handshake
lemma. If $F$ links $u$ and $v$, then $F'$ links $\phi(u)$ and $\phi(v)$: along a path in $\supp
F$, an edge inside $W$ has both ends mapped to $w$, and any other edge is mapped to an edge of
$\supp F'$. So $F'$ is a tour of $G'$, and
$\tsp(G')\le|F_{\mathrm{out}}|=\tsp(G)-|F_{\mathrm{in}}|\le\tsp(G)-\ell(W)$.

(c) Since $W$ is connected and $X'$ is an even subset of $\partial W\subseteq W$, the exact cost
$c_W(X')$ is attained (\cref{lem:red-prices}\,(a)). The edges of $\supp F_0$ are representatives,
so none of them is inside $W$.

\emph{Size.} $|F_0|=|F'|$ and $|F_W|=c_W(X')\le u(W)$, as $X'\subseteq\partial W$ is even.

\emph{Connectivity.} $F_W$ connects $W$, so $F$ links every vertex $a$ to $\phi(a)$. For an edge
$xy$ of $\supp F'$ with representative $ab$, where $\phi(a)=x$ and $\phi(b)=y$, the edge $ab$ is
in $\supp F_0$; so $F$ links $x$ and $y$. Since $F'$ connects $G'$, $F$ links $\phi(u)$ and
$\phi(v)$ for all $u,v\in V(G)$, and therefore $u$ and $v$.

\emph{Odd vertices.} For $x\notin W$, $\deg_{F_W}(x)=0$, and the copies of $F_0$ at $x$
correspond to the copies of $F'$ at $x$ by the first fact; so $x$ is odd in $F$ if and only if it
is odd in $F'$. A vertex $v\in W\setminus\partial W$ has all its edges inside $W$, so
$\deg_{F_0}(v)=0$, and $\deg_{F_W}(v)$ is even because $v\notin X'$. For $v\in\partial W$,
$\deg_{F_0}(v)$ is odd if and only if $v\in X$, and $\deg_{F_W}(v)$ is odd if and only if $v\in
X'$. Hence $\odd(F)\cap W=X\triangle X'$, which is empty if $|X|$ is even and equals $\{x_0\}$
otherwise. In the latter case $w$ is odd in $F'$: by the second fact, every copy of $F_0$ at a
vertex of $W$ has exactly one end in $W$ and corresponds to one copy of $F'$ at $w$, so
\[
  \deg_{F'}(w)=\sum_{v\in W}\deg_{F_0}(v)\equiv|X|\equiv1\pmod 2.
\]
Thus $\lvert\odd(F)\cap W\rvert\le\lvert\odd(F')\cap\{w\}\rvert$, and with the vertices outside $W$,
$\lvert\odd(F)\rvert\le\lvert\odd(F')\rvert$.
\end{proof}

\subsection{Splits}\label{sec:red-split}

\begin{definition}[Splits and cheap sets]\label{def:red-split}
Let $G$ be a graph and $K\ge0$ an integer.
\begin{enumerate}[label=(\roman*)]
\item A \emph{split} of $G$ is a triple $(S,A,B)$ of pairwise disjoint sets with union $V(G)$
  such that $S$ is connected, $A$ and $B$ are nonempty, and no edge joins $A$ and $B$. It is a
  \emph{$K$-split} if moreover $|S|\le5$, $|A|\ge K$ and $|B|\ge K$.
\item A \emph{cheap set} (for $K$) is a connected proper set $W$ with $2\le|W|\le K+5$ and
  $100\,u(W)\le131\,\ell(W)$.
\end{enumerate}
\end{definition}

\begin{lemma}[Split]\label{lem:red-split}
Let $G$ be a simple connected graph and $(S,A,B)$ a split of $G$. Let $G_A=G[A\cup S]$ and
$G_B=G[B\cup S]$.
\begin{enumerate}[label=(\alph*)]
\item $G_A$ and $G_B$ are simple and connected, with $|A|+|S|$ and $|B|+|S|$ vertices.
\item $\tsp(G_A)+\tsp(G_B)\le\tsp(G)+4(|S|-1)$.
\item If $F_A$ and $F_B$ are connected partial solutions of $G_A$ and $G_B$, then $F=F_A+F_B$,
  read as a partial solution of $G$, is connected,
  $\lvert\odd(F)\rvert\le\lvert\odd(F_A)\rvert+\lvert\odd(F_B)\rvert$, and $|F|=|F_A|+|F_B|$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Induced subgraphs of simple graphs are simple. Let $a\in A$ and $b\in B$, and follow a path
of $G$ from $a$ to $b$ up to its first vertex outside $A$. That vertex is adjacent to a vertex of
$A$, so it is not in $B$; it is in $S$. Hence every vertex of $A$ is joined to $S$ in $G_A$, and
$G_A$ is connected because $S$ is. It has at least two vertices because $A$ and $S$ are nonempty.
The same holds for $G_B$.

(b) Let $F$ be a tour of $G$ with $|F|=\tsp(G)$. Since no edge joins $A$ and $B$, every edge is
inside $A\cup S$ or inside $B\cup S$, and an edge inside both is inside $S$. Let $F_1$ consist of
the copies of edges inside $A\cup S$, and $F_2$ of the copies of edges inside $B\cup S$ but not
inside $S$; then $F=F_1+F_2$. We show $\tsp(G_A)\le|F_1|+2(|S|-1)$.

An edge at a vertex of $A$ is inside $A\cup S$, so $F_1$ contains every copy of $F$ at a vertex of
$A$, and $\deg_{F_1}(a)=\deg_F(a)$ is even for $a\in A$. Hence $Y=\odd(F_1)$ is an even subset of
$S$. Every $a\in A$ is linked to $S$ by $F_1$: let $C$ be the set of vertices linked to $a$ by
$F_1$, and suppose $C\cap S=\emptyset$. Then $C\subseteq A$, as $F_1$ is inside $A\cup S$. Every
edge of $\supp F$ with an end in $C$ has this end in $A$, so it lies in $\supp F_1$ and its other
end lies in $C$. As $F$ is connected, $C=V(G)$, which contradicts $B\ne\emptyset$. By
\cref{lem:red-prices}\,(a), applied to the connected set $S$, there is a partial solution $F_S$
inside $S$ that connects $S$, has odd set $Y$, and has size at most $2(|S|-1)$. Then $F_1+F_S$ is
a partial solution of $G_A$ without odd vertices; it is connected, since every vertex of $A$ is
linked to $S$ by $F_1$ and $F_S$ connects $S$. So it is a tour of $G_A$, and
$\tsp(G_A)\le|F_1|+2(|S|-1)$.

The same argument applies to $G_B$ and $F_2$: an edge at a vertex of $B$ is inside $B\cup S$ and
not inside $S$, so $F_2$ contains every copy of $F$ at a vertex of $B$. Hence
$\tsp(G_B)\le|F_2|+2(|S|-1)$, and adding the two bounds proves (b).

(c) Fix $s_0\in S$. $F_A$ links every vertex of $A\cup S$ to $s_0$, and $F_B$ links every vertex
of $B$ to $s_0$; so $F$ is connected. For every $v$, $\deg_F(v)=\deg_{F_A}(v)+\deg_{F_B}(v)$, so
an odd vertex of $F$ is odd in $F_A$ or in $F_B$. The sizes add.
\end{proof}

To find splits, the algorithm groups the components of $G-S$ with the following rule. Let
$C_1,\dots,C_r$ be pairwise disjoint finite sets (the components) and $K\ge1$. The \emph{greedy
rule} forms a candidate partition $(\mathcal P,\mathcal Q)$ of the components:
\begin{itemize}
\item if some $C_i$ has at least $K$ elements, $\mathcal P=\{C_i\}$ for the first such $i$, and
  $\mathcal Q$ consists of the others;
\item otherwise $\mathcal P=\{C_1,\dots,C_j\}$ for the least $j$ with $|C_1|+\dots+|C_j|\ge K$
  ($j=r$ if there is none), and $\mathcal Q=\{C_{j+1},\dots,C_r\}$.
\end{itemize}
It \emph{accepts} if both groups have at least $K$ elements in total.

\begin{lemma}[Greedy rule]\label{lem:red-greedy}
Let $K\ge1$ and let $C_1,\dots,C_r$ be pairwise disjoint finite sets with
$N=|C_1|+\dots+|C_r|\ge3K-2$. The greedy rule accepts if and only if the components can be
partitioned into two groups with at least $K$ elements each; when it accepts, its candidate is
such a partition.
\end{lemma}

\begin{proof}
If the rule accepts, its candidate is such a partition. Conversely, suppose that such a partition
exists. If some component has at least $K$ elements, let $C_i$ be the first one. If the other
components had fewer than $K$ elements in total, a group not containing $C_i$ would have fewer
than $K$ elements, and so would the complement of a group containing $C_i$; so no partition would
exist. Hence the rule accepts. If every component has fewer than $K$ elements, then $N\ge K$
implies that the prefix $C_1,\dots,C_j$ reaches $K$; its first $j-1$ components have fewer than
$K$ elements in total and $C_j$ has at most $K-1$, so the prefix has at most $2K-2$ elements and
the rest has at least $N-(2K-2)\ge K$. The rule accepts.
\end{proof}

\subsection{Graphs without cheap sets and splits}\label{sec:red-stop}

The recursion stops at graphs with more than $3K+10$ vertices, no cheap set, and no $K$-split.
We show that they are $K$-reduced.

\begin{lemma}[No cut vertex]\label{lem:red-cut}
Let $K\ge0$, and let $G$ be a simple connected graph with no cheap set and no $K$-split. Then $G$
has no cut vertex.
\end{lemma}

\begin{proof}
Suppose that $x$ and $y$ lie in different components of $G-v$, and let $C_x$ be the vertex set of
the component of $x$. We claim that $|C_x|\ge K+5$. Otherwise let $W=C_x\cup\{v\}$. A path of $G$
from $x$ to $y$ leaves $C_x$ through $v$, so $v$ has a neighbor in $C_x$ and $W$ is connected.
Also $2\le|W|\le K+5$, $W$ is proper because $y\notin W$, and $\partial W=\{v\}$, since the
neighbors of a vertex of $C_x$ lie in $C_x\cup\{v\}$ and $\partial W\ne\emptyset$. By
\cref{lem:red-prices}\,(d), $u(W)\le\ell(W)$, so $100\,u(W)\le131\,\ell(W)$ and $W$ is a cheap
set, a contradiction. By symmetry the component $C_y$ of $y$ also has at least $K+5$ vertices.
Now $(\{v\},C_x,V(G)\setminus(C_x\cup\{v\}))$ is a split, as no edge leaves $C_x$ except to
$v$, and its last part contains $C_y$. It is a $K$-split, a contradiction.
\end{proof}

\begin{lemma}[Small boundaries]\label{lem:smallbdry}
Let $K\ge0$, and let $G$ be a simple connected graph with $n>3K+10$ vertices, no cheap set and no
$K$-split. Let $W\subseteq V(G)$ be connected with $2|W|\le n$, and let $S\subseteq W$ be
connected with $|S|\le5$ and $\partial W\subseteq S$. Then $|W|\le30$.
\end{lemma}

\begin{proof}
Let $A=W\setminus S$ and $B=V(G)\setminus W$. If $A=\emptyset$, then $|W|=|S|\le5$. Otherwise
$(S,A,B)$ is a split: an edge from $a\in A$ to a vertex outside $W$ would put $a$ in
$\partial W\subseteq S$. Moreover $|B|=n-|W|\ge n/2>(3K+10)/2\ge K$. As $G$ has no $K$-split,
$|A|<K$, and so $|W|\le|A|+|S|\le K+4$.

We may assume $|W|\ge2$. Then $W$ is a connected proper set (as $B\ne\emptyset$) with
$2\le|W|\le K+5$, and it is not cheap, so $131\,\ell(W)<100\,u(W)$. Also $\partial W\ne\emptyset$
since $G$ is connected. By \cref{lem:red-prices}\,(d), $u(W)\le\ell(W)+2(|S|-1)\le\ell(W)+8$.
Hence $131\,\ell(W)<100\,\ell(W)+800$, so $31\,\ell(W)<800$ and $\ell(W)\le25$. The forest bound
(\cref{lem:red-prices}\,(c)) gives $|W|\le\ell(W)+|\partial W|\le25+|S|\le30$.
\end{proof}

\begin{corollary}[Stopping graphs are reduced]\label{cor:red-stop}
Let $K\ge30$, and let $G$ be a simple connected graph with more than $3K+10$ vertices, no cheap
set and no $K$-split. Then $G$ is $K$-reduced.
\end{corollary}

\begin{proof}
\ref{it:red-simple} holds by assumption, \ref{it:red-cut} by \cref{lem:red-cut}, and
\ref{it:red-bdry} by \cref{lem:smallbdry}. For \ref{it:red-cheap}, a connected proper set $W$ with
$2\le|W|\le30\le K+5$ is not cheap, so $131\,\ell(W)<100\,u(W)$.
\end{proof}

\subsection{The algorithm and the proof of the reduction lemma}\label{sec:red-proof}

Both searches and the exact leaves use the capped exact solver of \cref{lem:prelim-exact}. For a
fixed cap $c_0$ it runs in polynomial time on every input. Given a graph $G$, a vertex set $W$
with at most $c_0$ edges inside $W$, and a set $X\subseteq W$, it returns a partial solution of
size $c_W(X)$ that is inside $W$, connects $W$ and has odd set $X$, or reports correctly that
there is none; it answers ``none'' at once if more than $c_0$ edges lie inside $W$.

\begin{lemma}[The two searches]\label{lem:red-search}
Let $K\ge30$ and let $H$ be a simple connected graph with $m$ vertices.
\begin{enumerate}[label=(\alph*)]
\item The \emph{contraction search} goes through the vertex sets $W$ of $H$ with $|W|\le K+5$ and
  returns the first one that is connected, satisfies $2\le|W|<m$, and passes the test
  $100\,u(W)\le131\,\ell(W)$, with $\ell(W)$ and $u(W)$ computed by enumeration. It returns a
  cheap set if $H$ has one, and nothing otherwise.
\item The \emph{split search} goes through the vertex sets $S$ of $H$ with $|S|\le5$. At the first
  nonempty connected $S$ at which the greedy rule, applied to the vertex sets of the components of
  $H-S$, accepts with groups $\mathcal P$ and $\mathcal Q$, it returns
  $(S,\bigcup\mathcal P,\bigcup\mathcal Q)$, which is a $K$-split. If $m\ge3K+3$ and it returns
  nothing, then $H$ has no $K$-split.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $W$ be connected and proper with $|W|\le K+5$. Since $H$ is simple, at most
$(K+5)(K+4)/2$ edges lie inside $W$; this is the cap. Since $H$ is connected,
$\partial W\ne\emptyset$. By \cref{lem:red-prices}\,(b), $\ell(W)$ is the least size of an
admissible vector in $\{0,1,2\}$ on the edges inside $W$, found by enumeration (admissibility is
read off from the degrees and the component labels of the support). The value $u(W)$ is the
largest of the values $c_W(X)$ over the even subsets $X$ of $\partial W$, each computed by the
exact solver. So the test is exact, and the search returns precisely the first cheap set.

(b) Let $S$ be connected with $|S|\le5$. The components of $H-S$ partition $V(H)\setminus S$, and
no edge joins two of them. If the greedy rule accepts, $\bigcup\mathcal P$ and $\bigcup\mathcal Q$
partition $V(H)\setminus S$, each has at least $K\ge1$ vertices, and no edge joins them; so the
triple is a $K$-split. Conversely, let $(S,A,B)$ be a $K$-split. Each component of $H-S$ is
connected and no edge joins $A$ and $B$, so each component lies in $A$ or in $B$; this groups
the components into two groups with $|A|\ge K$ and $|B|\ge K$ vertices. They have
$m-|S|\ge3K-2$ vertices in total, so by \cref{lem:red-greedy} the greedy rule accepts at $S$.
Hence the search returns a split (at $S$ or at an earlier set).
\end{proof}

\paragraph{The algorithm.} Fix $K\ge30$ and a solver $\mathcal S$, and let $N_0=3K+10$. On an
input graph $G$, the algorithm $\RS_K(\mathcal S)$ first checks that $G$ is simple and connected
with at least two vertices; if not, it replaces $G$ by a fixed graph with a single edge (the
output then does not matter). It returns $\Solve(G)$, where $\Solve(H)$, for a simple connected
graph $H$ with $m\ge2$ vertices, is defined by the following recursion.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Exact leaf.} If $m\le N_0$, return a minimum tour of $H$, computed by the exact
  solver with $W=V(H)$, $X=\emptyset$ and cap $N_0^2$.
\item \emph{Contraction.} Otherwise, if the contraction search returns a cheap set $W$, let $w$ be
  its first vertex and $F'=\Solve(H/W)$, and return the lift of $F'$
  (\cref{lem:red-contract}\,(c)), with $F_W$ computed by the exact solver with cap
  $(K+5)(K+4)/2$.
\item \emph{Split.} Otherwise, if the split search returns a $K$-split $(S,A,B)$, let
  $F_A=\Solve(H[A\cup S])$ and $F_B=\Solve(H[B\cup S])$, and return $F_A+F_B$, read as a partial
  solution of $H$.
\item \emph{Reduced leaf.} Otherwise, return $\mathcal S(H)$ connected at its price.
\end{enumerate}
Every value is normalized before it is returned. The graphs on which $\Solve(H)$ calls itself
are the \emph{children} of $H$. In the exact leaf, a partial solution inside $V(H)$ that connects
$V(H)$ and has no odd vertex is a tour, so the exact solver returns a tour of size
$c_{V(H)}(\emptyset)=\tsp(H)$; the cap suffices because $H$ has at most $N_0(N_0-1)/2$ edges.

\begin{lemma}[Shape of the recursion]\label{lem:red-tree}
Let $K\ge30$ and let $H$ be a simple connected graph with $m\ge2$ vertices. The children of $H$
are simple and connected and have fewer than $m$ vertices, and the squares of their numbers of
vertices add up to at most $m^2$. Their vertices are vertices of $H$, and they have at most as
many edges as $H$.
\end{lemma}

\begin{proof}
Leaves have no children. A contraction has the single child $H/W$, where $W$ is a cheap set, so
it is connected and proper with $|W|\ge2$. By \cref{lem:red-contract}\,(a), $H/W$ is simple and
connected with $m-|W|+1<m$ vertices; its edges correspond to their representatives, which are
distinct edges of $H$. A split has the children $H[A\cup S]$ and $H[B\cup S]$, which are simple
and connected by \cref{lem:red-split}\,(a). With $a=|A|$, $b=|B|$ and $s=|S|$ we have $m=a+b+s$,
$a,b\ge K\ge30$ and $1\le s\le5$. Each child has fewer than $m$ vertices, and
\[
  (a+b+s)^2-(a+s)^2-(b+s)^2=2ab-s^2>0,
\]
since $s^2\le ab$. Induced subgraphs have at most as many edges as $H$.
\end{proof}

Let $p(m)=\max\{0,2m-K\}$, and for $\tau\ge0$ let $\beta=\max\{\tau,32/(K-10)\}$. Note that $p$
is nondecreasing, $p(m)\le2m$, $p(m)\ge m$ for $m\ge K$, and $\beta\le\tau+32/(K-10)$.

\begin{lemma}[Invariant]\label{lem:red-invariant}
Let $K\ge30$, let $\alpha,\tau\in\mathbb{Q}$ with $131/100\le\alpha\le2$ and $\tau\ge0$, and
suppose that $\mathcal S$ has the box guarantee $(\alpha,\tau)$ on all $K$-reduced graphs. For
every simple connected graph $H$ with $m\ge2$ vertices, $F=\Solve(H)$ is a connected partial
solution of $H$ with
\[
  \lvert\odd(F)\rvert\le\tau\,p(m)\qquad\text{and}\qquad|F|\le\alpha\tsp(H)+\beta\,p(m).
\]
\end{lemma}

\begin{proof}
By induction on $m$; by \cref{lem:red-tree} the children are simple connected graphs with fewer
vertices, so the claim holds for them. Normalization keeps the support and the odd set and does
not increase the size, so it suffices to prove the bounds before normalization. Write
$T=\tsp(H)$.

\emph{Exact leaf.} $F$ is a tour with $|F|=T$. As $\alpha\ge1$ and $\beta,p(m)\ge0$, both bounds
hold.

\emph{Reduced leaf.} Here $m>3K+10$, the contraction search found no cheap set, and the split
search found no $K$-split, so by \cref{lem:red-search} and \cref{cor:red-stop} $H$ is $K$-reduced.
So $F_0=\mathcal S(H)$ has $\lvert\odd(F_0)\rvert\le\tau m$ and
$\price(F_0)\le\alpha T+\tau m$. Connecting at the price
(\cref{lem:prelim-price}\ref{it:prelim-price-connect}) gives a connected $F$ with
$\odd(F)=\odd(F_0)$ and $|F|=\price(F_0)$. Since $m\ge K$, $\tau m\le\tau p(m)$ and
$\tau m\le\beta p(m)$.

\emph{Contraction.} Let $H'=H/W$ with $m'=m-|W|+1\le m$ vertices, and $F'=\Solve(H')$. By
\cref{lem:red-contract}\,(c) the lift $F$ is connected and, using induction, $p(m')\le p(m)$,
$100\,u(W)\le131\,\ell(W)\le100\,\alpha\,\ell(W)$ and \cref{lem:red-contract}\,(b),
\begin{gather*}
  \lvert\odd(F)\rvert\le\lvert\odd(F')\rvert\le\tau\,p(m')\le\tau\,p(m),\\
  |F|\le|F'|+u(W)\le\alpha\tsp(H')+\beta\,p(m')+\alpha\,\ell(W)\le\alpha T+\beta\,p(m).
\end{gather*}

\emph{Split.} Let $a,b,s$ be as in the proof of \cref{lem:red-tree}, and let $T_A,T_B$ be the
optima of the children and $F_A,F_B$ their values. The numbers $a+s$, $b+s$ and $m$ are at least
$K/2$, so
\[
  p(a+s)+p(b+s)=2(a+b+2s)-2K=p(m)-(K-2s).
\]
By \cref{lem:red-split}\,(c) $F$ is connected. Since $K-2s\ge K-10>0$,
\[
  \lvert\odd(F)\rvert\le\lvert\odd(F_A)\rvert+\lvert\odd(F_B)\rvert
  \le\tau\bigl(p(a+s)+p(b+s)\bigr)\le\tau\,p(m).
\]
By \cref{lem:red-split}\,(b), $T_A+T_B\le T+4(s-1)$, and
\[
  |F|=|F_A|+|F_B|\le\alpha(T_A+T_B)+\beta\bigl(p(m)-(K-2s)\bigr)
  \le\alpha T+4\alpha(s-1)+\beta\,p(m)-\beta(K-10).
\]
Finally $4\alpha(s-1)\le4\cdot2\cdot4=32$ and $\beta(K-10)\ge32$ by the choice of $\beta$.
\end{proof}

\begin{proof}[Proof of \cref{lem:reduce}]
(b) Let $G$ be a simple connected graph with $n\ge2$ vertices. Then $\RS_K(\mathcal S)$ returns
$F=\Solve(G)$, and by \cref{lem:red-invariant} $F$ is connected, so $\price(F)=|F|$, and
\begin{gather*}
  \lvert\odd(F)\rvert\le\tau\,p(n)\le2\tau n\le\Bigl(2\tau+\frac{64}{K-10}\Bigr)n,\\
  \price(F)\le\alpha\tsp(G)+\beta\,p(n)
  \le\alpha\tsp(G)+\Bigl(\tau+\frac{32}{K-10}\Bigr)2n
  =\alpha\tsp(G)+\Bigl(2\tau+\frac{64}{K-10}\Bigr)n.
\end{gather*}

(a) Checking whether the input is simple and connected takes polynomial time. Let $n$ be the
number of vertices of the graph on which $\Solve$ is started. By
\cref{lem:red-tree}, every node of the recursion is a simple connected graph, children have
fewer vertices (so the depth is less than $n$), and with $\mu(H)=|V(H)|^2$ the children of every
node $H$ have $1\le\mu<\mu(H)$ and total $\mu$ at most $\mu(H)$. If $N(H)$ denotes the number of
nodes below and including $H$, induction gives
\[
  N(H)\le1+\sum_{H'}\mu(H')^2\le1+(\mu(H)-1)\sum_{H'}\mu(H')\le1+(\mu(H)-1)\mu(H)\le\mu(H)^2,
\]
the sums over the children $H'$ of $H$. So there are at most $n^4$ nodes. Every node has its
vertices among those of the input and at most as many edges, so its encoding is polynomial in
the input. At a node with $m$ vertices, the contraction search examines at most $(m+1)^{K+5}$
vertex sets $W$. For each it computes $\ell(W)$ by an enumeration as in \cref{lem:prelim-exact},
with the cap $(K+5)(K+4)/2$, and $u(W)$ by one call of the exact solver with the same cap for
each of the at most $2^{K+5}$ even subsets of $\partial W$; the number of candidates in these
enumerations is bounded in terms of $K$ alone, and each candidate is checked in polynomial time.
The split search examines at most $(m+1)^5$ sets $S$, and for each computes the components of
$H-S$ (\cref{lem:prelim-bfs}) and applies the greedy rule. Combining the values costs one call
of the exact solver with the fixed cap $N_0^2$ or $(K+5)(K+4)/2$, one call of $\mathcal S$
followed by connecting at the price, or a sum of two partial solutions. For fixed $K$ all of
this is polynomial when $\mathcal S$ is. Because every value is normalized, it has one
entry in $\{0,1,2\}$ per edge of its node, so the values passed up the recursion stay small; this
normalization, the caps of the exact solver, and the replacement of invalid inputs by a fixed
graph are the safeguards that make the running time polynomial on every input. The
formalization evaluates the recursion with a generic evaluator of bounded trees, given one
expansion step and one combination step, and the bounds above are its hypotheses.
\end{proof}

\section{The two covers}\label{sec:cov}

The rounding theorem (\cref{thm:rounding}) starts from a cover of $G$: a partition of $V(G)$
into units, each traversed by a closed walk, some of whose steps may be artificial. This section
constructs the two covers that the algorithm rounds. The \emph{walk cover}
(\cref{prop:walkcover}) comes from a triangle-free $2$-matching of large weight in the metric
closure of $G$, and its total length exceeds $\tsp(G)$ by at most $\zeta n$. The \emph{cycle
cover} (\cref{lem:cyclecover}) comes from a $2$-matching of $G$ without triangles and squares
that has few paths when $\tsp(G)$ is close to $n$ (\cref{prop:sqfree}). Both $2$-matchings are
found by local search with changes of bounded size. Local search gives polynomial-time
approximation schemes for the maximum weight triangle-free $2$-matching~\cite{BGKN26} and for
the maximum square-free $2$-matching~\cite{NT26}. We need additive guarantees with explicit
radii, in the form ``if the current solution is far from optimal, then an improving change of
bounded size exists'', and we prove them in full (\cref{prop:cov-tf2m,prop:cov-sqlocal}).

Throughout, $G$ is a simple connected graph with $n$ vertices, $T=\tsp(G)$, and $\dist(u,v)$ is
the distance in $G$. For sets $X,Y$ we write $X\triangle Y$ for the symmetric difference.

\subsection{Units, covers and artificial edges}\label{sec:cov-units}

\begin{definition}[Units and covers]\label{def:cov-cover}
A \emph{unit} $U$ is a closed walk given by its positions $x_0,\dots,x_{k-1}$, where $k=k(U)\ge1$
is its \emph{length}; step $i$ goes from $x_i$ to $x_{i+1}$, indices modulo $k$. Every step is
labeled \emph{real} or \emph{artificial}, and the unit is labeled \emph{exceptional} or not. We
write $V(U)=\{x_0,\dots,x_{k-1}\}$, $n_v=\abs{V(U)}$ for the number of its actual vertices and
$d=k-n_v$ for its number of repeated visits. A step with $x_i=x_{i+1}$ is a \emph{loop}.

A \emph{cover of $G$ with $h$ defects} is a list of units with the following properties.
\begin{enumerate}[label=(U\arabic*),ref=(U\arabic*),leftmargin=*]
\item\label{it:cov-u1} Every unit has length $k\ge4$.
\item\label{it:cov-u2} Every real step joins two adjacent vertices of $G$.
\item\label{it:cov-u3} The sets $V(U)$ partition $V(G)$.
\item\label{it:cov-u4} Every $V(U)$ induces a connected subgraph of $G$.
\item\label{it:cov-u5} A nonexceptional unit has no artificial step.
\item\label{it:cov-u6} A unit with $n_v\le3$ is exceptional and has length exactly $4$.
\item\label{it:cov-u7} A unit with $n_v\ge4$ has length $k\le2n_v$.
\item\label{it:cov-u8} There are at most $h$ exceptional units and at most $4h$ artificial steps.
\end{enumerate}
Its \emph{total length} is $L=\sum_Uk(U)$. The cover is in the \emph{walk case} if every
nonexceptional unit has $n_v\ge4$, and in the \emph{cycle case} if every nonexceptional unit is a
cycle of $G$ of length at least five, that is, its positions are distinct and $k\ge5$. A
\emph{pentagon} is a nonexceptional unit of length five. The \emph{artificial edges} of the cover
are its artificial steps that are not loops, one edge $x_ix_{i+1}$ for each such step, and the
\emph{host graph} is $G$ with the artificial edges added as new edges.
\end{definition}

In our constructions a step is artificial exactly when its two ends are not adjacent in $G$; in
particular every loop is artificial.

\begin{lemma}[Bookkeeping]\label{lem:cov-basic}
For every cover of $G$:
\begin{enumerate}[label=(\roman*)]
\item every unit has $k\le4n_v$, and every nonexceptional unit has $n_v\ge4$ and $d\le n_v$; in
  particular every cover is in the walk case;
\item $\sum_Un_v=n$, $\sum_Ud=L-n$ and $n\le L$.
\end{enumerate}
\end{lemma}

\begin{proof}
A unit with $n_v\le3$ is exceptional and has $k=4\le4n_v$ by \ref{it:cov-u6} (and $n_v\ge1$). A
unit with $n_v\ge4$ has $k\le2n_v$ by \ref{it:cov-u7}, so $d\le n_v$. This gives (i), and (ii)
follows from \ref{it:cov-u3} and $d=k-n_v\ge0$.
\end{proof}

So the walk case is no restriction. We keep the name because the rounding theorem
(\cref{thm:rounding}) has one version for each case, and the cycle case is a genuine restriction.

The rounding works in the host graph and must finally remove the artificial edges.

\begin{lemma}[Removing artificial edges]\label{lem:cov-dropart}
Let $A$ be a list of $a$ pairs of distinct vertices of $G$, and let $G^+$ be $G$ with the pairs
of $A$ added as new edges. From a multiset $m$ of edges of $G^+$ whose support connects $V(G)$ one
computes in polynomial time a multiset $m'$ of edges of $G$ whose support connects $V(G)$, with
\[
  \abs{m'}\le\abs m+2a\qquad\text{and}\qquad\abs{\odd(m')}\le\abs{\odd(m)}+2a .
\]
For the artificial edges of a cover with $h$ defects, $a\le4h$.
\end{lemma}

\begin{proof}
Let $m_0$ be the restriction of $m$ to $E(G)$: all copies of the added edges are deleted. The
support of $m$ is connected, and deleting the at most $a$ added edges from it increases the
number of components by at most $a$, so $c(m_0)\le1+a$. Degrees change only at the ends of the
added edges, so $\abs{\odd(m_0)}\le\abs{\odd(m)}+2a$. Let $m'$ be $m_0$ connected at price in
$G$ (\cref{lem:prelim-price}\ref{it:prelim-price-connect}), which adds two copies of each of
$c(m_0)-1$ edges of $G$. Since $G$ is connected, the support of $m'$ connects $V(G)$, the doubled
edges do not change parities, and $\abs{m'}=\price(m_0)=\abs{m_0}+2(c(m_0)-1)\le\abs m+2a$. The
last claim is \ref{it:cov-u8}.
\end{proof}

\subsection{Bounded local search}\label{sec:cov-search}

Both $2$-matchings are found by the bounded local search of \cref{lem:prelim-search}, with
Hamming balls as neighborhoods. The states are $0/1$ vectors indexed by a fixed list of $m$ items
(pairs of vertices, or edges of $G$), that is, sets of items, and the neighbors of $X$ are the at
most $(m+1)^K$ sets $Y$ with $\abs{X\triangle Y}\le K$, for a constant radius $K$. A round moves
to the first neighbor that passes a test (the good states) and has larger integer weight. If the
start passes the test, the weights of the good states lie in $\{0,\dots,W\}$, and the number of
rounds exceeds $W$, then the result passes the test and is \emph{$K$-locally optimal}: no good
$Y$ with $\abs{X\triangle Y}\le K$ is heavier. The analysis of each search therefore consists in
showing that a good state far from optimal admits an improving change of size at most $K$.

\subsection{Weighted triangle-free 2-matchings}\label{sec:cov-weighted}

Let $V$ be a set of $n$ vertices. In this subsection an \emph{edge} is an unordered pair of
distinct vertices of $V$, a \emph{$2$-matching on $V$} is a set of edges in which every vertex
lies in at most two edges, and it is \emph{triangle-free} if it contains no three edges
$ab,bc,ca$. A $2$-matching on $V$ has at most $n$ edges. Let $w$ assign to every edge an integer
weight $w(e)\in\{0,\dots,M\}$, and let $w(X)=\sum_{e\in X}w(e)$.

\begin{proposition}[A bounded improving move]\label{prop:cov-tf2m}
Let $s\ge1$, and let $F$ and $O$ be triangle-free $2$-matchings on $V$. There are pairwise
disjoint sets $B_1,\dots,B_r\subseteq F\triangle O$ of at most $3s$ edges each such that every
$F\triangle B_i$ is a triangle-free $2$-matching and
\begin{equation}\label{eq:cov-moves}
  s\bigl(w(O)-w(F)\bigr)\le s\sum_{i=1}^r\bigl(w(F\triangle B_i)-w(F)\bigr)+8Mn .
\end{equation}
In particular, if $w(O)>w(F)+8Mn/s$, then some triangle-free $2$-matching $Y$ on $V$ with
$\abs{F\triangle Y}\le3s$ has $w(Y)>w(F)$. Hence if $F$ is $3s$-locally optimal, then
$w(O)\le w(F)+8Mn/s$ for every triangle-free $2$-matching $O$ on $V$.
\end{proposition}

The two last sentences follow from~\eqref{eq:cov-moves}: if no move improves $F$, every summand
is at most zero, and $Y=F\triangle B_i$ has $\abs{F\triangle Y}=\abs{B_i}\le3s$. The rest of this
subsection proves~\eqref{eq:cov-moves}. Fix $F$ and $O$. The edges of $F\cap O$ are
\emph{common}, those of $F\setminus O$ are \emph{red} and those of $O\setminus F$ are
\emph{blue}. For a set $B$ of edges, its \emph{gain} is
$g(B)=w(F\triangle B)-w(F)=w(B\setminus F)-w(B\cap F)$; gains of disjoint sets add up, and
$g(F\triangle O)=w(O)-w(F)$.

The difficulty is that a switch of a part of $F\triangle O$ can create triangles that use edges
of both $F$ and $O$. We first replace $F\triangle O$ by a system of \emph{objects}, some of which
stand for several edges, with constraints between them, until no triangle constraint is left.

\paragraph{Objects and states.} An \emph{object} is an edge or a \emph{loop}, which is a pair
$(y,\kappa)$ of a vertex $y$ and a color $\kappa\in\{\text{red},\text{blue}\}$. An edge object is
blue if it lies in $O$ and red otherwise; a loop has its own color; $\bar\kappa$ is the other
color. Every object has two \emph{ends}: an edge has one end at each of its vertices, a loop has
both ends at its vertex. For a set $Q$ of objects, $\deg_Q(v)$ is the number of ends at $v$ of
objects of $Q$, so a loop at $v$ counts twice. A \emph{state} consists of a set $\mathcal C$ of
\emph{common} objects, a set $\mathcal K$ of \emph{colored} objects, a \emph{bundle}
$\mathrm{bun}(o)\subseteq F\triangle O$ for every $o\in\mathcal K$, a set $\mathcal P$ of
\emph{pairs}, each a set of two ends, and a set $\mathcal L$ of \emph{listed triangles}, each a
set of three vertices. A \emph{configuration} is a set $\sigma\subseteq\mathcal K$ of switched
objects; its \emph{present set} and its \emph{lift} are
\[
  \mathrm{pres}(\sigma)=\mathcal C\cup\{o\in\mathcal K\text{ blue}:o\in\sigma\}
    \cup\{o\in\mathcal K\text{ red}:o\notin\sigma\},
  \qquad\mathrm{lift}(\sigma)=F\triangle\bigcup_{o\in\sigma}\mathrm{bun}(o).
\]
A set $Q$ of objects is \emph{admissible} if $\deg_Q(v)\le2$ for every $v$, no listed triangle
has all three of its edges in $Q$, and no pair has both of its objects in $Q$. The \emph{side} of
a color $\kappa$ is $\mathrm{side}(\kappa)=\mathcal C\cup\{o\in\mathcal K:o\text{ has color
}\kappa\}$; thus $\mathrm{side}(\text{red})=\mathrm{pres}(\emptyset)$ and
$\mathrm{side}(\text{blue})=\mathrm{pres}(\mathcal K)$. The \emph{invariant} of a state is:
\begin{enumerate}[label=(I\arabic*),ref=(I\arabic*),leftmargin=*]
\item\label{it:cov-i1} for every configuration $\sigma$ with $\mathrm{pres}(\sigma)$ admissible,
  $\mathrm{lift}(\sigma)$ is a triangle-free $2$-matching on $V$;
\item\label{it:cov-i2} both sides are admissible;
\item\label{it:cov-i3} $\mathcal C\cap\mathcal K=\emptyset$;
\item\label{it:cov-i4} every pair consists of two ends at one vertex of two objects of
  $\mathcal K$ of different colors, and every end lies in at most one pair;
\item\label{it:cov-i5} the three edges of a listed triangle are objects of
  $\mathcal C\cup\mathcal K$ and belong to no pair;
\item\label{it:cov-i6} $\mathrm{bun}(e)=\{e\}$ for every edge $e\in\mathcal K$; every
  $o\in\mathcal K$ has $\abs{\mathrm{bun}(o)}\le3$ and $g(\mathrm{bun}(o))\le2M$; the bundles of
  distinct objects of $\mathcal K$ are disjoint with union $F\triangle O$; and
  $\abs{\mathcal K}\le\abs{F\triangle O}$.
\end{enumerate}
By \ref{it:cov-i2}, no listed triangle has its three edges in one side; by \ref{it:cov-i3}
and~\ref{it:cov-i4}, the two objects of a pair never lie in the same side.

\begin{lemma}[Initial state]\label{lem:cov-init}
The state with $\mathcal C=F\cap O$, $\mathcal K=F\triangle O$, $\mathrm{bun}(e)=\{e\}$,
$\mathcal P=\emptyset$, and $\mathcal L$ the set of triangles of $F\cup O$ satisfies the
invariant.
\end{lemma}

\begin{proof}
For $\sigma\subseteq\mathcal K$, $\mathrm{pres}(\sigma)$ is the edge set $F\triangle\sigma=
\mathrm{lift}(\sigma)$: a common edge lies in $F$ and not in $\sigma$, a red edge is present
exactly when it is not switched, a blue edge exactly when it is. If $\mathrm{pres}(\sigma)$ is
admissible, $\mathrm{lift}(\sigma)$ has degrees at most two, and a triangle in it would be a
triangle of $F\cup O$, hence listed; this is~\ref{it:cov-i1}. The sides are $F$ and $O$,
giving~\ref{it:cov-i2}. Properties \ref{it:cov-i3}--\ref{it:cov-i5} are clear, and
\ref{it:cov-i6} holds since $g(\{e\})=\pm w(e)$.
\end{proof}

\begin{lemma}[Adding pairs and dropping triangles]\label{lem:cov-drop}
Let a state satisfy the invariant, let $\mathcal P'\supseteq\mathcal P$ satisfy~\ref{it:cov-i4},
and let $\mathcal L'\subseteq\mathcal L$. Suppose that
(a)~for every $t\in\mathcal L\setminus\mathcal L'$ and every set $Q\supseteq\mathcal C$ of
objects with all degrees at most two and no pair of $\mathcal P'$ in $Q$, some edge of $t$ is
not in $Q$; and (b)~no edge of a triangle of $\mathcal L'$ belongs to a pair of $\mathcal P'$.
Then the state with $\mathcal P'$ and $\mathcal L'$ in place of $\mathcal P$ and $\mathcal L$
satisfies the invariant.
\end{lemma}

\begin{proof}
If $\mathrm{pres}(\sigma)$ is admissible for the new state, it is admissible for the old one:
degrees are unchanged, $\mathcal P\subseteq\mathcal P'$, the triangles of $\mathcal L'$ are
excluded, and those of $\mathcal L\setminus\mathcal L'$ by~(a), as
$\mathrm{pres}(\sigma)\supseteq\mathcal C$. This gives~\ref{it:cov-i1}. The sides keep their
degrees, avoid $\mathcal L'\subseteq\mathcal L$ and contain no pair, which
gives~\ref{it:cov-i2}; \ref{it:cov-i5} is~(b), and the rest is unchanged.
\end{proof}

\begin{lemma}[Reduction]\label{lem:cov-reduce}
From a state satisfying the invariant with $\mathcal L\ne\emptyset$ one obtains a state
satisfying the invariant with fewer listed triangles.
\end{lemma}

\begin{proof}
We use three rules; the first that applies is used.

\emph{Rule 1: a listed triangle $\{x,y,z\}$ with $xy\in\mathcal C$.} Then $xz,yz\in\mathcal K$
with different colors: if $xz\in\mathcal C$ or $yz\in\mathcal C$, or if both have color
$\kappa$, the triangle lies in a side. Add the pair of the ends of $xz$ and $yz$ at $z$, which
are unpaired by~\ref{it:cov-i5}, and drop the listed triangles containing $\{x,z\}$ or
$\{y,z\}$. We check \cref{lem:cov-drop}. For~(a), let $Q\supseteq\mathcal C$ have degrees at
most two and contain no pair. The triangle $\{x,y,z\}$ is not in $Q$ because of the new pair. A
triangle $\{x,z,u\}$ with $u\ne y$ and all edges in $Q$ would give $Q$ the three edges
$xy,xz,xu$ at $x$, and similarly for $\{y,z,u\}$. For~(b), the remaining triangles use neither
$xz$ nor $yz$, and their edges avoid the old pairs by~\ref{it:cov-i5}.

\emph{Rule 2: a listed triangle $\{x,y,z\}$ with $xy,yz\in\mathcal K$ of color $\kappa$,
$xz\in\mathcal K$ of color $\bar\kappa$, and no listed triangle $\{x,z,u\}$ with $u\ne y$ whose
edges $xu$ and $zu$ both lie in $\mathrm{side}(\kappa)$.} Let $\ell$ be the loop $(y,\kappa)$.
The new state has $\mathcal C'=\mathcal C\cup\{xz\}$,
$\mathcal K'=(\mathcal K\setminus\{xy,yz,xz\})\cup\{\ell\}$,
$\mathrm{bun}'(\ell)=\{xy,yz,xz\}$ and $\mathrm{bun}'=\mathrm{bun}$ otherwise, the same pairs,
and $\mathcal L'$ obtained by dropping the listed triangles that contain $\{x,y\}$ or $\{y,z\}$.
The loop $\ell$ is a new object: in $\mathcal C\cup\mathcal K$ it would lie in
$\mathrm{side}(\kappa)$ together with $xy$ and $yz$, giving degree four at $y$. By~\ref{it:cov-i5}
the edges $xy,yz,xz$ belong to no pair. At every vertex, the ends of $xy$ and $yz$ are as many as
those of $xz$ and $\ell$ (one at $x$, two at $y$, one at $z$).

\ref{it:cov-i1}: let $\sigma'\subseteq\mathcal K'$ have an admissible present set
$\mathrm{pres}'(\sigma')$ in the new state, and let $\sigma=\sigma'$ if $\ell\notin\sigma'$ and
$\sigma=(\sigma'\setminus\{\ell\})\cup\{xy,yz,xz\}$ otherwise. Off the four objects $xy,yz,xz,
\ell$ the two present sets agree. The edge $xz$ is always in $\mathrm{pres}'(\sigma')$. If
$\ell\in\mathrm{pres}'(\sigma')$, then $xy,yz\in\mathrm{pres}(\sigma)$ and
$xz\notin\mathrm{pres}(\sigma)$; otherwise $xz\in\mathrm{pres}(\sigma)$ and
$xy,yz\notin\mathrm{pres}(\sigma)$. So the degrees agree, the pairs (which avoid the four objects)
are avoided, and a triangle of $\mathcal L'$ present in $\mathrm{pres}(\sigma)$ would be present
in $\mathrm{pres}'(\sigma')$. A dropped triangle present in $\mathrm{pres}(\sigma)$ would use
$xy$ or $yz$, so both are present and $xz$ is not; it is not $\{x,y,z\}$, so it has a third edge
at $y$, a contradiction. Hence $\mathrm{pres}(\sigma)$ is admissible in the old state, and
$\mathrm{lift}'(\sigma')=\mathrm{lift}(\sigma)$ since $\mathrm{bun}'(\ell)$ is the union of the
three singleton bundles.

\ref{it:cov-i2}: the new $\mathrm{side}(\bar\kappa)$ is the old one, with $xz$ now common. The
new $\mathrm{side}(\kappa)$ is the old one with $xy,yz$ replaced by $xz,\ell$, which has the same
degrees and contains no pair. A triangle of $\mathcal L'$ in it containing $x$ and $z$ is
$\{x,z,u\}$ with $u\ne y$, and then $xu,zu$ lie in the old $\mathrm{side}(\kappa)$, which the
hypothesis excludes; any other triangle of $\mathcal L'$ in it lies in the old side.

\ref{it:cov-i3}--\ref{it:cov-i5} are immediate. \ref{it:cov-i6}: the bundles of
$xy,yz,xz$ are merged into that of $\ell$, and $\abs{\mathcal K'}=\abs{\mathcal K}-2$. If
$\kappa$ is red, $g(\mathrm{bun}'(\ell))=w(xz)-w(xy)-w(yz)\le M$; if $\kappa$ is blue, it is
$w(xy)+w(yz)-w(xz)\le2M$.

\emph{Rule 3: neither rule applies.} Take a listed triangle. Its edges are colored, not all of
one color, so we may name it $\{a,b,c\}$ with $ab,bc$ of color $\kappa$ and $ac$ of color
$\bar\kappa$. Since rule~2 does not apply to it, there is $d\ne b$ with $\{a,c,d\}$ listed and
$ad,cd\in\mathrm{side}(\kappa)$; as rule~1 does not apply, $ad,cd$ are colored $\kappa$. So
$a,b,c,d$ are distinct, the \emph{square} $ab,bc,cd,da$ has color $\kappa$, the diagonal $ac$ has
color $\bar\kappa$, and $\{a,b,c\}$, $\{a,c,d\}$ are listed. Since $\mathrm{side}(\kappa)$ has
degree at most two, its only edges at $a$ are $ab,ad$, at $b$ they are $ab,bc$, at $c$ they are
$bc,cd$, and at $d$ they are $ad,cd$. We derive:
\begin{enumerate}[label=(\roman*)]
\item The listed triangles containing $a$ and $c$ are $\{a,b,c\}$ and $\{a,c,d\}$. For a listed
  $\{a,c,u\}$ with $u\notin\{b,d\}$, the edges $au,cu$ are objects not in
  $\mathrm{side}(\kappa)$, hence of color $\bar\kappa$, and with $ac$ the triangle lies in
  $\mathrm{side}(\bar\kappa)$.
\item If $bd$ is an object, it has color $\bar\kappa$, since it is not in $\mathrm{side}(\kappa)$.
  As in~(i), the listed triangles containing $b$ and $d$ are among $\{a,b,d\}$ and $\{b,c,d\}$.
\item A listed triangle containing $a$ and $b$ contains $c$ or $d$. Otherwise it is $\{a,b,u\}$
  with $u\notin\{c,d\}$, so $au,bu$ are objects not in $\mathrm{side}(\kappa)$, of color
  $\bar\kappa$, while $ab$ has color $\kappa$. Rule~2 does not apply to it
  with the roles $(x,y,z)=(a,u,b)$, so there is $w\ne u$ with $\{a,b,w\}$ listed and
  $aw,bw\in\mathrm{side}(\bar\kappa)$. Then $w\ne c$, because $bc$ has color $\kappa$, and
  $\mathrm{side}(\bar\kappa)$ has the three edges $ac,au,aw$ at $a$. By the symmetry of the
  square, a listed triangle containing $c$ and $d$ contains $a$ or $b$.
\end{enumerate}
Add the pairs $\{ac@a,ab@a\}$ and $\{ac@c,cd@c\}$, where $e@v$ denotes the end of $e$ at $v$, and
drop the listed triangles containing $\{a,c\}$. If some listed triangle contains $b$ and $d$,
also add $\{bd@b,ab@b\}$ and $\{bd@d,cd@d\}$ and drop the triangles containing $\{b,d\}$. The
new ends are distinct and unpaired by~\ref{it:cov-i5}, and each new pair joins objects of colors
$\kappa$ and $\bar\kappa$ (by~(ii) for $bd$). We check \cref{lem:cov-drop}. For~(a), by~(i)
and~(ii) the dropped triangles are among $\{a,b,c\}$, $\{a,c,d\}$, $\{a,b,d\}$, $\{b,c,d\}$, and
each contains both objects of a new pair: $ab,ac$; $ac,cd$; $ab,bd$; $bd,cd$. For~(b), a
remaining triangle contains neither $\{a,c\}$ nor $\{b,d\}$, so it does not use $ac$ or $bd$,
and by~(iii) it uses neither $ab$ nor $cd$.

Each rule drops the triangle it starts from.
\end{proof}

\begin{lemma}[Final states]\label{lem:cov-final}
There is a state satisfying the invariant with $\mathcal L=\emptyset$, and a set
$\mathcal P^*\supseteq\mathcal P$ of pairs satisfying~\ref{it:cov-i4} that is \emph{maximal}:
no two unpaired ends at one vertex belong to objects of $\mathcal K$ of different colors. For
every configuration $\sigma$ such that no pair of $\mathcal P^*$ has both objects in
$\mathrm{pres}(\sigma)$, $\mathrm{lift}(\sigma)$ is a triangle-free $2$-matching on $V$.
\end{lemma}

\begin{proof}
Starting from \cref{lem:cov-init}, apply \cref{lem:cov-reduce} until no triangle is listed, and
take for $\mathcal P^*$ an inclusion-maximal set of pairs that satisfies~\ref{it:cov-i4} and
contains $\mathcal P$; then no further pair can be added. Let $Q=\mathrm{pres}(\sigma)$ and fix a
vertex $v$. By maximality there is a color $\kappa$ such that all ends at $v$ of objects of
$\mathcal K$ of color $\kappa$ are paired. The objects of $Q$ that are not colored $\kappa$ lie in
$\mathrm{side}(\bar\kappa)$. Each end at $v$ of an object of $Q$ of color $\kappa$ is paired with
an end at $v$ of an object of color $\bar\kappa$ that is not in $Q$, and distinct ends have
distinct partners. Hence $\deg_Q(v)\le\deg_{\mathrm{side}(\bar\kappa)}(v)\le2$. So $Q$ is
admissible: there are no listed triangles and $\mathcal P\subseteq\mathcal P^*$.
By~\ref{it:cov-i1}, $\mathrm{lift}(\sigma)$ is a triangle-free $2$-matching.
\end{proof}

\begin{lemma}[Cutting]\label{lem:cov-cut}
Let $A$ be a finite set and $\Pi$ a finite set of \emph{links}, each joining two elements of $A$,
such that every element lies in at most two links. For every $s\ge1$ there is a partition of $A$
into classes of at most $s$ elements such that at most $2\abs A/s$ links join different classes.
\end{lemma}

\begin{proof}
By induction on $\abs A$; let $A\ne\emptyset$. Grow a set $S$ from one element: while
$\abs S<s$ and some link leaves $S$ (joins $S$ to $A\setminus S$), add its other end $o$ to $S$.
This does not increase the number of links leaving $S$: the chosen link stops leaving, and at
most one other link at $o$ starts leaving. Initially at most two links leave, so at the end at
most two links leave $S$, and none does unless $\abs S=s$. Make $S$ a class and recurse on
$A\setminus S$ with the links inside it. If no link leaves $S$, the bound follows from the
induction; otherwise $\abs S=s$ and the cut links number at most
$2+2\abs{A\setminus S}/s=2\abs A/s$.
\end{proof}

\begin{proof}[Proof of \cref{prop:cov-tf2m}]
Take the final state and $\mathcal P^*$ of \cref{lem:cov-final}. Each object of $\mathcal K$ lies
in at most two pairs of $\mathcal P^*$, one per end, and the two objects of a pair are distinct.
Apply \cref{lem:cov-cut} to $A=\mathcal K$ with the pairs as links, giving classes
$\mathcal K_1,\dots,\mathcal K_r$. Let $D$ be the set of blue objects of the pairs whose objects
lie in different classes; $\abs D\le2\abs{\mathcal K}/s\le4n/s$, as $\abs{\mathcal K}\le
\abs{F\triangle O}\le\abs F+\abs O\le2n$. For each class let $\sigma_i=\mathcal K_i\setminus D$
and $B_i=\bigcup_{o\in\sigma_i}\mathrm{bun}(o)$, so that $\mathrm{lift}(\sigma_i)=F\triangle B_i$,
$B_i\subseteq F\triangle O$, the $B_i$ are disjoint, and $\abs{B_i}\le3\abs{\sigma_i}\le3s$.

No pair of $\mathcal P^*$ has both objects in $\mathrm{pres}(\sigma_i)$. Let the pair have the
red object $r$ and the blue object $b$. If $b$ is present, then $b\in\mathcal K_i\setminus D$;
if $r$ is present, then $r\notin\sigma_i$, and since $D$ contains only blue objects,
$r\notin\mathcal K_i$. Then the pair joins different classes, so $b\in D$, a contradiction. By
\cref{lem:cov-final}, $F\triangle B_i$ is a triangle-free $2$-matching.

By~\ref{it:cov-i6} the bundles partition $F\triangle O$, so
\begin{align*}
  w(O)-w(F)&=\sum_{o\in\mathcal K}g(\mathrm{bun}(o))
   =\sum_i\sum_{o\in\sigma_i}g(\mathrm{bun}(o))+\sum_{o\in D}g(\mathrm{bun}(o))\\
   &\le\sum_i\bigl(w(F\triangle B_i)-w(F)\bigr)+2M\abs D,
\end{align*}
and $s\cdot2M\abs D\le8Mn$ gives~\eqref{eq:cov-moves}.
\end{proof}

\subsection{The walk cover}\label{sec:cov-walk}

The walk cover uses the \emph{metric closure} of $G$: the complete graph on $V(G)$ in which the
pair $uv$ has length $\dist(u,v)$. For an integer $M\ge1$ the \emph{closure weight} of a pair is
\[
  w_M(uv)=M-\min\{\dist(u,v),M\}\in\{0,\dots,M\}.
\]
For a set $X$ of pairs let $L_0(X)=\sum_{uv\in X}\dist(u,v)$ be its length in the closure.

\begin{lemma}[Shortcutting an optimal tour]\label{lem:cov-closure}
If $n\ge4$, there is a triangle-free $2$-matching $O$ on $V(G)$ with $w_M(O)\ge Mn-T$.
\end{lemma}

\begin{proof}
By \cref{lem:euler}\ref{it:prelim-euler-tour}, applied to a tour of size $T$, there is a closed
walk $y_0y_1\cdots y_{T-1}y_0$ of length $T$ that visits every vertex. Keep the first visit of
every vertex, and let $\pi_0=y_0,\pi_1,\dots,\pi_{n-1}$ be the kept vertices in the order of
the walk. The pieces of the walk from $\pi_j$ to $\pi_{j+1}$, and from $\pi_{n-1}$ back to
$y_0$, are disjoint, so $\sum_j\dist(\pi_j,\pi_{j+1})\le T$, indices modulo $n$. The $n$ pairs
$\pi_j\pi_{j+1}$ are distinct and form a Hamilton cycle of the closure, which for $n\ge4$
contains no triangle. Each has weight at least $M-\dist(\pi_j,\pi_{j+1})$.
\end{proof}

\begin{lemma}[The walk matching]\label{lem:cov-walkmatch}
Let $n\ge4$ and $M,s\ge1$, and let $X$ be a triangle-free $2$-matching on $V(G)$ with
$w_M(O)\le w_M(X)+8Mn/s$ for every triangle-free $2$-matching $O$ on $V(G)$. Let $X'$ be the set
of pairs of $X$ of positive weight and $h=n-\abs{X'}$. Then $X'$ is a triangle-free
$2$-matching, every pair of $X'$ has distance less than $M$, and
\[
  Mh+L_0(X')\le T+8Mn/s .
\]
If moreover $0<\zeta\le1$, $M=\lceil4/\zeta\rceil$ and $s=\lceil16M/\zeta\rceil$, then
$Mh+L_0(X')\le T+\zeta n/2$ and $h\le\zeta n$.
\end{lemma}

\begin{proof}
A pair of positive weight has $\dist(u,v)<M$ and weight $M-\dist(u,v)$, so
$w_M(X)=w_M(X')=M\abs{X'}-L_0(X')$. With $O$ from \cref{lem:cov-closure},
$Mn-T\le M\abs{X'}-L_0(X')+8Mn/s$, which is the first bound. For the constants,
$8Mn/s\le\zeta n/2$ since $s\ge16M/\zeta$. Also $T\le2n$ (\cref{lem:prelim-tspbounds}) and
$L_0(X')\ge0$, so $Mh\le2n+\zeta n/2$, and $M\ge4/\zeta$ gives
$h\le\zeta n/2+\zeta^2n/8\le\zeta n$.
\end{proof}

Next we turn a triangle-free $2$-matching $X$ on $V(G)$ into units. For $v\in V(G)$ let
$\deg_X(v)\in\{0,1,2\}$ be the number of pairs of $X$ at $v$.

\begin{lemma}[Walk units]\label{lem:cov-walkunits}
Let $X$ be a triangle-free $2$-matching on $V(G)$ and $h=n-\abs X$. The construction below gives,
in polynomial time, a cover of $G$ in the walk case with $h$ defects and total length
$L\le L_0(X)+4h$.
\end{lemma}

\paragraph{Construction.} For every pair $uv\in X$ fix a shortest $u$--$v$ path of $G$ (by
breadth-first search, \cref{lem:prelim-bfs}), and let $\Gamma$ be the multigraph on $V(G)$
whose edges are the edges of all these paths, with repetitions; $\abs{E(\Gamma)}=L_0(X)$. For
each component $C$ of $\Gamma$ (isolated vertices included) build one unit:
\begin{enumerate}[label=(\alph*)]
\item List the vertices of $C$ of odd degree in $\Gamma$ in some order and join the first to
  the second, the third to the fourth, and so on, by new \emph{closure} edges. The result
  $\Gamma_C^+$, the subgraph of $\Gamma$ induced by $C$ plus the closure edges, is connected with
  all degrees even; let $W_C$ be an Euler walk of it that traverses every edge once
  (\cref{lem:euler}). It is needed only when $\abs C\ge4$.
\item The positions of the unit are: if $\abs C\le3$, the vertices of $C$ followed by copies of
  the first one up to length four; otherwise $W_C$ if $\abs{W_C}\le2\abs C$; otherwise an Euler
  walk of a doubled spanning tree of $G[C]$.
\item A step is artificial exactly when its two ends are not adjacent in $G$. The unit is
  exceptional exactly when some vertex of $C$ lies in fewer than two pairs of $X$.
\end{enumerate}

\begin{proof}[Proof of \cref{lem:cov-walkunits}]
\emph{Parities and components.} A shortest path has distinct vertices, so it contributes two to
the degree of each inner vertex and one to each end. Hence $\deg_\Gamma(v)\equiv\deg_X(v)$
modulo two, and the odd vertices of $\Gamma$ are those in exactly one pair. The two ends of a
pair lie in the same component, so every pair at a vertex of a component $C$ lies inside $C$.
Let $X_C$ be the set of these pairs. Then $\sum_{v\in C}\deg_X(v)=2\abs{X_C}$, and since
$\deg_X(v)+[\deg_X(v)=1]\le2$, the number $o_C$ of odd vertices in $C$ satisfies
$o_C+2\abs{X_C}\le2\abs C$. So there are $o_C/2\le\abs C-\abs{X_C}$ closure edges. Since the
edges of $\Gamma$ are edges of $G$, $C$ induces a connected subgraph of $G$.

\emph{Nonexceptional components.} If every vertex of $C$ lies in two pairs, then $o_C=0$ and
$\abs C\ge4$: a vertex $v$ has pair partners $a\ne b$, the vertex $a$ has a partner $c\ne v$, and
$c\ne b$ because $X$ has no triangle. Then $W_C$ uses only edges of $\Gamma$, and the tree walk
only edges of $G$, so no step is artificial. If some vertex of $C$ lies in fewer than two pairs,
then $2\abs{X_C}=\sum_{v\in C}\deg_X(v)<2\abs C$, so $\abs C-\abs{X_C}\ge1$.

\emph{Per unit.} We claim $k\le\abs{E(\Gamma[C])}+4(\abs C-\abs{X_C})$, and that the unit has at
most $4(\abs C-\abs{X_C})$ artificial steps and none if it is nonexceptional. If $\abs C\le3$ the
unit is exceptional, so $\abs C-\abs{X_C}\ge1$, and $k=4$, so there are at most four steps. The
walk $W_C$ has length $\abs{E(\Gamma[C])}+o_C/2$, and only its closure steps can join
nonadjacent vertices. The tree walk is used only when $\abs{W_C}>2\abs C$; it has length
$2(\abs C-1)<\abs{W_C}$ and only real steps.

\emph{The properties.} The positions of the unit of $C$ are exactly the vertices of $C$, so
\ref{it:cov-u3} and~\ref{it:cov-u4} hold, and $k\ge4$ since a walk through at least four vertices
has length at least four. \ref{it:cov-u2} holds by the labeling, \ref{it:cov-u5} and the walk case
by the previous paragraphs, \ref{it:cov-u6} because a unit with $\abs C\le3$ is exceptional, and
\ref{it:cov-u7} by the choice of positions. Summing over the components, $\sum_C\abs C=n$,
$\sum_C\abs{X_C}=\abs X$ and $\sum_C\abs{E(\Gamma[C])}=L_0(X)$. Hence $L\le L_0(X)+4h$, there
are at most $4h$ artificial steps, and, as each exceptional unit has $\abs C-\abs{X_C}\ge1$, at
most $h$ exceptional units.
\end{proof}

\begin{proposition}[The walk cover]\label{prop:walkcover}
For every $\zeta>0$ there is a polynomial-time algorithm that, given a simple connected graph $G$
with $n\ge5$ vertices, outputs a cover of $G$ in the walk case with $h\le\zeta n$ defects and
total length $L\le\tsp(G)+\zeta n$.
\end{proposition}

\paragraph{Algorithm.} Let $\zeta'=\min\{\zeta,1\}$, $M=\lceil4/\zeta'\rceil$ and
$s=\lceil16M/\zeta'\rceil$. Compute the closure weights $w_M$ by breadth-first search truncated
at depth $M$. Run the local search of \cref{sec:cov-search} on the sets of pairs of distinct
vertices of $G$, with the test ``is a triangle-free $2$-matching on $V(G)$'', the weight $w_M$,
radius $3s$, the empty set as start, and $Mn+1$ rounds. Let $X$ be the result, $X'$ its pairs of
positive weight, and output the cover of $X'$ of \cref{lem:cov-walkunits}.

\begin{proof}[Proof of \cref{prop:walkcover}]
Every triangle-free $2$-matching has at most $n$ pairs and weight at most $Mn$, so $X$ is a
triangle-free $2$-matching that is $3s$-locally optimal. By \cref{prop:cov-tf2m},
$w_M(O)\le w_M(X)+8Mn/s$ for every triangle-free $2$-matching $O$, and \cref{lem:cov-walkmatch}
with $\zeta'$ gives $Mh+L_0(X')\le T+\zeta'n/2$ and $h\le\zeta'n\le\zeta n$ for
$h=n-\abs{X'}$. The cover of $X'$ is in the walk case with $h$ defects and
$L\le L_0(X')+4h\le T+\zeta'n/2-(M-4)h\le T+\zeta n$, as $M\ge4/\zeta'\ge4$.

The constants $M$, $s$ are fixed, so the local search runs $Mn+1$ rounds over Hamming balls of
radius $3s$ in vectors of length $n(n-1)/2$, each with polynomially many vectors and polynomial
tests. Breadth-first search, components, Euler walks and spanning trees are polynomial.
\end{proof}

\subsection{Square-free 2-matchings}\label{sec:cov-sqfree}

A \emph{square-free $2$-matching} of $G$ is a set $X\subseteq E(G)$ with $\deg_X(v)\le2$ for
every $v$ that contains no triangle and no \emph{square}, that is, no four edges $ab,bc,cd,da$
on four distinct vertices. In this subsection \emph{feasible} means square-free $2$-matching.
The components of a feasible $X$ are paths, isolated vertices included, and cycles of length at
least five, and the number of its paths is $n-\abs X$.

\begin{proposition}[A bounded improving change]\label{prop:cov-sqlocal}
Let $\lambda>0$ and $R=\lceil2\cdot5^6/\lambda\rceil+1$. If $X$ and $O$ are square-free
$2$-matchings of a simple graph $G$ with $\abs O>\abs X+\lambda n$, then there is a square-free
$2$-matching $Y$ with $\abs{X\triangle Y}\le3^R$ and $\abs Y=\abs X+1$. Hence if $X$ is
$3^R$-locally optimal for the size, then $\abs O\le\abs X+\lambda n$ for every square-free
$2$-matching $O$.
\end{proposition}

Fix feasible $X$ and $O$. A vertex $u$ is \emph{deficient} for $X$ if $\deg_X(u)<\deg_O(u)$. There
are at least $\abs O-\abs X$ deficient vertices, since
$\sum_v(\deg_O(v)-\deg_X(v))=2(\abs O-\abs X)$ and each positive term is at most two. The
\emph{potential} is
\[
  \Phi(X)=\abs{X\cap O}+\abs{\{v:\deg_{X\cap O}(v)=2\}}\le2n .
\]
A pair $uv$ \emph{closes} a set $Z$ of edges if $Z$ contains a path $v,x,u$, or a path
$v,x,y,u$ with $x\ne u$ and $y\ne v$. If $Z\subseteq X$, $uv\in E(G)$, all degrees of
$Z\cup\{uv\}$ are at most two and $uv$ does not close $Z$, then $Z\cup\{uv\}$ is feasible: a
triangle or square in it would contain $uv$, and the rest of it would be such a path in $Z$.

\begin{lemma}[Exchange]\label{lem:cov-exchange}
Let $u$ be deficient for $X$. Then either $X\cup\{uv\}$ is feasible for some $uv\in O\setminus X$,
or there are $uv\in O\setminus X$ and $vw\in X$ such that $X'=X\cup\{uv\}\setminus\{vw\}$ is
feasible and $\Phi(X')>\Phi(X)$.
\end{lemma}

\begin{proof}
As $\deg_X(u)<\deg_O(u)\le2$, there is a \emph{candidate} $uv_0\in O\setminus X$, and
$\deg_X(u)\le1$. If $X'\cap O=(X\cap O)\cup\{uv\}$, then $\Phi(X')>\Phi(X)$: the first term grows
and no degree in $X\cap O$ drops, while all are at most two. We call this a \emph{gaining
exchange}; it occurs when $vw\notin O$.

\emph{Case 1: some candidate $uv$ does not close $X$.} If $\deg_X(v)\le1$, then $X\cup\{uv\}$ is
feasible. Otherwise one of the two edges of $X$ at $v$, say $vw$, is not in $O$, since $uv\in O$
and $\deg_O(v)\le2$; then $X\cup\{uv\}\setminus\{vw\}$ is feasible and the exchange is gaining.

\emph{Case 2: every candidate closes $X$.} Then $\deg_X(u)=1$; let $p$ be the neighbor of $u$
in $X$. Every candidate $v$ has a \emph{triangle witness}, $vp\in X$, or a \emph{square witness}
$x\ne u$ with $vx,xp\in X$ and $v\ne p$. Two exchanges are always feasible:
\begin{itemize}
\item if $vp\in X$, then $X\cup\{uv\}\setminus\{vp\}$: a closing path $v,x,u$ would have $x=p$,
  but $vp$ is gone; a closing path $v,x,p,u$ would give $p$ the three neighbors $u,v,x$ in $X$;
\item if $x$ is a square witness of $v$, then $X\cup\{uv\}\setminus\{vx\}$: a closing path
  $v,p,u$ gives $p$ the neighbors $u,x,v$; a closing path $v,x',p,u$ has $x'\ne x$ since $vx$ is
  gone, and gives $p$ the neighbors $u,x,x'$.
\end{itemize}
In both, the degrees stay at most two. If one of them is gaining we are done, so assume that
$vp\in O$ for every candidate $v$ with a triangle witness, and $vx\in O$ for every square witness
$x$ of a candidate $v$.

We claim that $up\in O$. Since $\deg_O(u)>1$, $u$ has a second edge $uz\in O$, $z\ne v_0$; if
$uz\in X$ then $z=p$. Otherwise $z$ is a candidate too. If both $v_0,z$ have triangle witnesses,
$p$ has the neighbors $u,v_0,z$ in $X$. If $v_0p\in X$ and $z$ has a square witness $x'$, then
$x'=v_0$, as otherwise $p$ has the neighbors $u,v_0,x'$; then $zv_0,v_0p\in O$ and $v_0$ has the
neighbors $u,p,z$ in $O$. The case with the roles of $v_0,z$ exchanged is symmetric. If both have
square witnesses $x,x'$, then $x=x'$ by the degree of $p$, and $x$ has the neighbors $v_0,z,p$ in
$X$. Each case contradicts a degree bound, so $up\in O$.

If $v_0$ has a triangle witness, then $v_0p\in O$ and $O$ contains the triangle $u,v_0,p$. So
$v_0$ has a square witness $x$, with $v_0x\in O$. Then $xp\notin O$, as otherwise $O$ contains the
square $u,p,x,v_0$. Take $X'=X\cup\{uv_0\}\setminus\{v_0x\}$, which is feasible. Now
$\abs{X'\cap O}=\abs{X\cap O}$. In $X\cap O$, the degree of $u$ rises from one (the edge $up$) to
two, that of $v_0$ is unchanged, and that of $x$ drops, but it was at most one since
$xp\in X\setminus O$. So $\Phi(X')=\Phi(X)+1$.
\end{proof}

For the rest of this subsection fix feasible $F$ and $O$, and let $H=F\cup O$; it has maximum
degree four, and distances are taken in $H$. A \emph{constraint} is the degree bound at a vertex,
a triangle of $H$, or a square of $H$. A set $Y\subseteq H$ is feasible exactly when it satisfies
every constraint: its degrees are at most two and it does not contain all edges of a triangle or
square of $H$. A set $B$ \emph{avoids} a constraint if no edge of $B$ is at the vertex,
respectively among the edges of the triangle or square. Two sets $A,B\subseteq H$ are
\emph{independent} if every constraint is avoided by $A$ or by $B$; then they are disjoint, and a
set independent of $B$ and of $B'$ is independent of $B\cup B'$.

\begin{lemma}[Independent changes]\label{lem:cov-indep}
Let $Z,A,B\subseteq H$ with $A,B$ independent.
\begin{enumerate}[label=(\roman*)]
\item $Z\triangle A\triangle B$ and $Z$ are both feasible if and only if $Z\triangle A$ and
  $Z\triangle B$ are.
\item $\Phi(Z\triangle A\triangle B)+\Phi(Z)=\Phi(Z\triangle A)+\Phi(Z\triangle B)$, and
  $\abs{Z\triangle A\triangle B}+\abs Z=\abs{Z\triangle A}+\abs{Z\triangle B}$.
\item If every end of every edge of $A$ is within distance two of a vertex $u$, and every edge
  of $B$ has an end at distance more than three from $u$, then $A$ and $B$ are independent.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) If $B$ avoids a constraint, then $Z\triangle A\triangle B$ and $Z\triangle A$ agree on it, and
so do $Z$ and $Z\triangle B$; if $A$ avoids it, $Z\triangle A\triangle B$ agrees with
$Z\triangle B$ and $Z$ with $Z\triangle A$. Either way the constraint holds for both sets on the
left if and only if it holds for both on the right.
(ii) The sizes are additive since $A,B$ are disjoint, and so are the sizes of the intersections
with $O$. At every vertex one of $A,B$ has no edge, so as in~(i) the degrees in $(\cdot)\cap O$
of the four sets agree in pairs, and the counts of vertices of degree two add up.
(iii) An edge of $B$ at an end of an edge of $A$ would have both ends within distance three of
$u$. A triangle or square of $H$ with an edge in $A$ has every vertex within distance three of
$u$, since every vertex is an end of that edge or adjacent to one; so none of its edges is in
$B$.
\end{proof}

An \emph{exchange at $u$} for a feasible $X\subseteq H$ is a set $E\subseteq H$ of at most two
edges whose ends are all within distance two of $u$, such that $X\triangle E$ is feasible,
$\abs{X\triangle E}=\abs X$ and $\Phi(X\triangle E)>\Phi(X)$. The second alternative of
\cref{lem:cov-exchange} is an exchange $E=\{uv,vw\}$ at $u$. A set $S$ of vertices is
\emph{separated} if distinct members are at distance more than six.

\begin{lemma}[Rounds]\label{lem:cov-rounds}
Let $X\subseteq H$ be feasible, $S$ separated, and $E_u$ an exchange at $u$ for $X$, for each
$u\in S$. Write $E(S')=\bigcup_{u\in S'}E_u$.
\begin{enumerate}[label=(\roman*)]
\item Every set $\mathcal D$ of vertices contains a separated $S$ with
  $\abs{\mathcal D}\le5^6\abs S$.
\item For every $S'\subseteq S$, $X\triangle E(S')$ is feasible, has size $\abs X$, and
  $\Phi(X\triangle E(S'))\ge\Phi(X)+\abs{S'}$.
\item Let $X^\circ=X\triangle E(S)$. If $J'\subseteq H$, $X^\circ\triangle J'$ is feasible and
  $\abs{X^\circ\triangle J'}=\abs X+1$, then there is $J\subseteq H$ with $\abs J\le3\abs{J'}$
  such that $X\triangle J$ is feasible and $\abs{X\triangle J}=\abs X+1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Take a maximal separated $S\subseteq\mathcal D$. Every vertex of $\mathcal D$ is within
distance six of some member of $S$, and a ball of radius $r$ in a graph of maximum degree four has
at most $5^r$ vertices.

For $u\ne u'$ in $S$, $E_u$ and $E_{u'}$ are independent by \cref{lem:cov-indep}(iii): an end of
an edge of $E_{u'}$ is within distance two of $u'$, so it is at distance more than three from
$u$.

(ii) By induction on $S'$. Adding $u$ to $S'$, the sets $E(S')$ and $E_u$ are independent, so
$X\triangle E(S')\triangle E_u$ is feasible by \cref{lem:cov-indep}(i), and its size and
potential follow from \cref{lem:cov-indep}(ii).

(iii) Let $I$ be the set of $u\in S$ such that some edge of $J'$ has both ends within distance
three of $u$, and $\bar I=S\setminus I$. By \cref{lem:cov-indep}(iii), $J'$ is independent of
$E(\bar I)$, and $E(I)$ is independent of $E(\bar I)$. Let $Z=X^\circ\triangle J'$, which is
feasible. Then $Z\triangle J'=X^\circ$ and $Z\triangle J'\triangle E(\bar I)=X\triangle E(I)$,
which is feasible by~(ii). By \cref{lem:cov-indep}(i),
$Z\triangle E(\bar I)=X\triangle J$ is feasible for $J=J'\triangle E(I)\subseteq H$, and by
\cref{lem:cov-indep}(ii), $\abs{X\triangle J}=\abs{Z}+\abs{X\triangle E(I)}-\abs{X^\circ}=
\abs X+1$. Assign to each $u\in I$ an edge of $J'$ with both ends within distance three of $u$;
two members of $I$ with the same edge are within distance six, hence equal. So
$\abs I\le\abs{J'}$ and $\abs J\le\abs{J'}+2\abs I\le3\abs{J'}$.
\end{proof}

\begin{lemma}[Improvement]\label{lem:cov-improve}
For every $j\ge0$ and every feasible $X\subseteq H$ with $\abs X=\abs F$ and
$2\cdot5^6n<5^6\Phi(X)+j(\abs O-\abs F)$, there is $J\subseteq H$ with $\abs J\le3^j$ such that
$X\triangle J$ is feasible and $\abs{X\triangle J}=\abs X+1$.
\end{lemma}

\begin{proof}
By induction on $j$. For $j=0$ the hypothesis contradicts $\Phi\le2n$. Let $j\ge1$ and let
$\mathcal D$ be the set of deficient vertices of $X$, with $\abs{\mathcal D}\ge\abs O-\abs F$. If
$X\cup\{uv\}$ is feasible for some $u\in\mathcal D$ and $uv\in O\setminus X$, take
$J=\{uv\}$. Otherwise \cref{lem:cov-exchange} gives an exchange $E_u$ at every $u\in\mathcal D$.
Choose a separated $S\subseteq\mathcal D$ with $\abs{\mathcal D}\le5^6\abs S$
(\cref{lem:cov-rounds}(i)) and let $X^\circ=X\triangle E(S)$. By \cref{lem:cov-rounds}(ii),
$X^\circ\subseteq H$ is feasible, $\abs{X^\circ}=\abs F$, and
\[
  5^6\Phi(X^\circ)+(j-1)(\abs O-\abs F)\ge5^6\Phi(X)+\abs{\mathcal D}+(j-1)(\abs O-\abs F)
  \ge5^6\Phi(X)+j(\abs O-\abs F)>2\cdot5^6n .
\]
The induction gives $J'$ with $\abs{J'}\le3^{j-1}$ for $X^\circ$, and
\cref{lem:cov-rounds}(iii) gives $J$ with $\abs J\le3^j$.
\end{proof}

\begin{proof}[Proof of \cref{prop:cov-sqlocal}]
Apply \cref{lem:cov-improve} with $F=X$ and $j=R$: as $R\lambda\ge2\cdot5^6$ and
$\abs O-\abs X>\lambda n$, we have $2\cdot5^6n\le R\lambda n<R(\abs O-\abs X)\le
5^6\Phi(X)+R(\abs O-\abs X)$. Take $Y=X\triangle J$.
\end{proof}

\begin{lemma}[The linear forest of an optimal tour]\label{lem:cov-forest}
If $n\ge5$, $G$ has a square-free $2$-matching with at least $2n-T$ edges.
\end{lemma}

\begin{proof}
By \cref{lem:euler}\ref{it:prelim-euler-tour} take a closed walk $y_0\cdots y_{T-1}y_0$ of
length $T$ visiting every vertex; $T\ge n\ge5$ by \cref{lem:prelim-tspbounds}. Indices are taken
in $\Z/T$, and the first visit of each vertex is its \emph{position}; there are $n$ positions.
Let $Y$ consist of the edges $y_iy_{i+1}$ of $G$ for which both $i$ and $i+1$ are positions.
A vertex with position $i$ lies in at most two edges of $Y$, namely $y_{i-1}y_i$ and
$y_iy_{i+1}$. Two vertices joined by an edge of $Y$ have positions differing by $\pm1$, so a
triangle or square of $Y$ would be a closed walk of three or four steps $\pm1$ in $\Z/T$ through
distinct positions. This is impossible for $T\ge5$: three steps sum to $\pm1$ or $\pm3$, and four
steps either sum to $\pm2$ or $\pm4$ or contain a step followed by its reverse, which returns to
a position after two steps. Distinct $i$ give distinct edges, as $T\ge3$. Among the $n$
positions $i$, those with $i+1$ not a position number at most $T-n$, since $i\mapsto i+1$ is
injective. Hence $\abs Y\ge n-(T-n)=2n-T$.
\end{proof}

\begin{proposition}[The square-free $2$-matching]\label{prop:sqfree}
For every $\zeta>0$ there is a polynomial-time algorithm that, given a simple connected graph $G$
with $n\ge5$ vertices, outputs a square-free $2$-matching of $G$, as the list of its cycles (each
of length at least five) and its paths (a single vertex being a path), with at most
$(\tsp(G)-n)+\zeta n$ paths.
\end{proposition}

\paragraph{Algorithm.} Let $R=\lceil2\cdot5^6/\zeta\rceil+1$. Run the local search of
\cref{sec:cov-search} on the subsets of $E(G)$ with the test ``is a square-free $2$-matching'',
the size as weight, radius $3^R$, the empty set as start, and $\abs{E(G)}+1$ rounds. Output the
components of the result: each component in which every vertex has degree two is a cycle, read
off by an Euler walk; each other component is a path, read off by closing it with the pair of its
ends and opening the Euler walk there.

\begin{proof}[Proof of \cref{prop:sqfree}]
The result $X$ is feasible and $3^R$-locally optimal for the size, since sizes are at most
$\abs{E(G)}$. By \cref{prop:cov-sqlocal} with $\lambda=\zeta$ and $O$ from
\cref{lem:cov-forest}, $\abs X\ge2n-T-\zeta n$. The components of $X$ are cycles of length at
least five and paths, and the number of paths is $n-\abs X\le(T-n)+\zeta n$. For fixed $\zeta$
the radius $3^R$ is a constant (an astronomically large one), so each of the $\abs{E(G)}+1$
rounds examines polynomially many sets; the test checks degrees, triangles and squares by
enumeration.
\end{proof}

\subsection{The cycle cover}\label{sec:cov-cycle}

A \emph{$2$-matching of $G$ with long cycles} is a list of cycles of $G$ of length at least five
and of paths of $G$ (a single vertex being a path), with pairwise disjoint vertex sets covering
$V(G)$; \cref{prop:sqfree} outputs one. Its \emph{edge set} consists of the edges between
consecutive vertices of its cycles, cyclically, and of its paths.

\begin{lemma}[The cycle cover]\label{lem:cyclecover}
Let $\mathcal M$ be a $2$-matching of $G$ with long cycles, with $h$ paths, and let $p$ be the
number of its cycles of length five. One computes in polynomial time a cover of $G$ in the cycle
case with $h$ defects, total length $L\le n+3h$ and exactly $p$ pentagons: one nonexceptional
unit per cycle, the cycle itself, and one exceptional unit per path $P$, whose positions are the
vertices of $P$ in order, followed by copies of its first vertex up to length four.
\end{lemma}

\begin{proof}
Label a step artificial exactly when its ends are not adjacent in $G$. A cycle unit traverses
edges of $G$ only, so it has no artificial step; its positions are distinct and $k\ge5$. A path
unit on $m\ge4$ vertices has $k=m$ and at most one artificial step, the closing step from the
last vertex to the first; a path unit on $m\le3$ vertices has $k=4$ and at most four artificial
steps. So \ref{it:cov-u1}, \ref{it:cov-u2}, \ref{it:cov-u5}, \ref{it:cov-u8} hold, with exactly
$h$ exceptional units. Every unit's vertex set is its cycle or path, which is connected in $G$,
giving \ref{it:cov-u3} and~\ref{it:cov-u4}. A unit with $n_v\le3$ comes from a path and has
$k=4$, and a unit with $n_v\ge4$ has $k=n_v$, giving \ref{it:cov-u6} and~\ref{it:cov-u7}. A path
unit has $k=\max\{m,4\}\le m+3$, so $L\le n+3h$. The pentagons are the cycle units of length
five.
\end{proof}

The third candidate of the algorithm uses the $2$-matching itself as a solution.

\begin{lemma}[The price of a $2$-matching]\label{lem:cov-price}
Let $\mathcal M$ be a $2$-matching of $G$ with long cycles, with $q$ cycles and $h$ paths, and
let $F$ be its edge set, each edge once. Then $\price(F)=n-h+2(q+h-1)$ and
$\abs{\odd(F)}\le2h$, and $F$ is computed from $\mathcal M$ in polynomial time.
\end{lemma}

\begin{proof}
A cycle on $m\ge5$ vertices has $m$ distinct edges and a path on $m$ vertices has $m-1$; the
cycles and paths are vertex-disjoint, so $\abs F=n-h$. The components of $(V(G),F)$ are the
$q+h\ge1$ cycles and paths, so $c(F)=q+h$. Every vertex of a cycle and every inner vertex of a
path has degree two, so the odd vertices are ends of paths, at most two per path.
\end{proof}

\paragraph{Running time.} For fixed $\zeta$ all constants of this section ($M$, $s$, $R$) are
fixed, and each algorithm is a fixed sequence of polynomial steps; in particular each local
search runs a fixed polynomial number of rounds on every input, whether or not the input
satisfies the hypotheses. The routines are total: the shortest-path routine returns the pair
itself when no path exists (which cannot happen on connected inputs), and the extraction of a
path returns the vertex list of a component that is not of the expected form.

\section{Parity networks and rounding one block}\label{sec:blk}

The rounding of \cref{sec:mass1} works up the tree of blocks of the quotient of a cover. What a
processed part of the graph hands to the next level is a \emph{parity network}
(\cref{def:network}): a small auxiliary multigraph with an affine cost, together with explicit
rules that turn every choice of bits on the auxiliary edges and on the edges leaving the part,
even at every auxiliary vertex, into a connected multiset of edges inside the part with the
parities prescribed by the bits and of size at most the cost. \Cref{sec:blk-net} defines networks
and the language of their rules, and shows how to glue them, how to optimize over them, and how to
build the circle network of a closed walk. \Cref{sec:blk-results} defines the three types of
results of a piece and the groups that a block returns to its parent unit. \Cref{sec:blk-tree}
computes the tree of blocks (\cref{lem:blocktree}), and
\cref{sec:blk-round,sec:blk-ears,sec:blk-stages,sec:blk-groups,sec:blk-charge,sec:blk-time}
round one block (\cref{lem:block}).

\paragraph{Conventions.} We use the conventions of \cref{sec:prelim-graphs} for multigraphs,
multisets of edges, and the notions ``inside'', ``connects'', ``even'', ``has no bridges'',
``bridgeless'' and ``nonseparable''. Outside \cref{sec:blk-tree}, $G$ denotes any loopless
multigraph, the \emph{host}, whose edges we call \emph{host edges}; in the application it is the
host graph of a cover (\cref{sec:mass1}). For a statement $\phi$, $[\phi]\in\{0,1\}$ is its
truth value.

\subsection{Parity networks}\label{sec:blk-net}

Networks speak about bits through \emph{names}. A \emph{selection} is a map $y$ from names to
$\{0,1\}$, and a name $s$ is \emph{selected} if $y(s)=1$. Names are global: every auxiliary
edge and every edge leaving a piece carries one, the name of an edge leaving a piece depends only
on the host edge, and combining networks never renames anything.

\begin{definition}[Clauses and rules]\label{def:blk-rules}
Let $y$ be a selection.
\begin{enumerate}[label=(\roman*)]
\item An \emph{XOR clause} $(S,b)$ consists of a list $S$ of names and a bit $b$. It \emph{holds}
  if $\bigoplus_{s\in S}y(s)=b$. A \emph{literal} is an XOR clause with $|S|=1$.
\item A \emph{threshold clause} $(S,\mathcal T,\theta,b)$ consists of a list $S$ of names, a list
  $\mathcal T$ of \emph{XOR terms}, each a pair $(L,c)$ of a list $L$ of names and a bit $c$, an
  integer $\theta\ge1$ and a bit $b$. A term holds if $\bigoplus_{s\in L}y(s)=c$. The clause
  holds if
  \[
    \bigl[\,|\{s\in S:y(s)=1\}|+|\{(L,c)\in\mathcal T:(L,c)\text{ holds}\}|<\theta\,\bigr]=b,
  \]
  where both sets are counted with multiplicity.
\item A \emph{rule} consists of a list of clauses, its \emph{guard}, and a list of pairs
  $(e,\delta)$ of a host edge $e$ and an integer $\delta$. It \emph{fires} under $y$ if every
  clause of its guard holds.
\item The \emph{realization} of a list $\mathcal R$ of rules under $y$ is the map
  $\mathcal R_y\colon E(G)\to\Z$ whose value at $e$ is the sum of all $\delta$ over the pairs
  $(e,\delta)$ of the rules of $\mathcal R$ that fire.
\end{enumerate}
\end{definition}

The language is small, but it expresses everything the proof needs. A rule with an empty guard
adds a fixed multiset. A rule guarded by the literal $(s,1)$ with the pair $(e,1)$ uses $e$
\emph{once if $s$ is selected}; guarded by $(s,0)$ with the pair $(e,2)$ it uses $e$ \emph{twice
unless $s$ is selected}, which we call a \emph{reservation} of $e$. Guards made of literals are the
rows of lookup tables, so any map from the bits of a bounded number of names to multisets can be
tabulated, and two rules guarded by $(s,0)$ and $(s,1)$ switch between two multisets. A single
threshold clause says that at least half of a list of names are selected; the circle network
(\cref{lem:blk-circle}) uses it to choose the cheaper of two joins. Thresholds over XOR terms
count how many of several parities hold; the far network of \cref{sec:ring}
(\cref{def:ring-far}) uses them to count the positions of a circle at which a join, given by
prefix parities of the incidence bits, takes a prescribed value. Evaluating a list of rules at a
selection takes polynomial time, since every clause is a parity or a count.

\begin{definition}[Parity network]\label{def:network}
A \emph{parity network} $N$ consists of
\begin{enumerate}[label=(\roman*)]
\item an \emph{auxiliary} loopless multigraph $H(N)$, each edge $f$ of which has a name and a
  coefficient $c_f\in\mathbb Q$;
\item a list of \emph{external incidences}: an incidence $j$ is a host edge $e_j$ with a
  \emph{port} $p_j$ and a \emph{far end} $q_j$, its two ends, together with an \emph{attachment}
  $a_j\in V(H(N))$ and a coefficient $c_j\in\mathbb Q$; the name of $j$ is that of $e_j$;
\item a constant $c_0(N)\in\mathbb Q$ and a list of rules.
\end{enumerate}
The names of the auxiliary edges and of the incidences are pairwise distinct. For $W\subseteq
V(G)$, the incidences are \emph{valid for $W$} if they lie on distinct host edges and each runs
from a port in $W$ to a far end outside $W$. For a selection $y$ and an incidence $j$ we write
$y(j)$ for the value of $y$ at the name of $j$, the \emph{bit} of $j$.
\begin{itemize}
\item $y$ is \emph{even} if at every vertex $x$ of $H(N)$ the number of selected auxiliary
  edges at $x$ plus the number of selected incidences attached at $x$ is even.
\item The \emph{cost} of $y$ is $\cost_N(y)=c_0(N)+\sum_fc_fy(f)+\sum_jc_jy(j)$,
  the sums running over the auxiliary edges and over the incidences. The \emph{value} of $N$ is
  the cost at the constant vector $2/3$,
  \[ \val(N)=c_0(N)+\tfrac23\Bigl(\sum_fc_f+\sum_jc_j\Bigr). \]
\item The \emph{realization} $R_N(y)$ is the realization of the rules of $N$ under
  $y$.
\end{itemize}
$N$ is \emph{sound on $W$} if for every even selection $y$ the realization $R_N(y)$ is
a multiset (it has no negative entry) that is inside $W$ and connects $W$, a vertex $v\in W$ has
odd degree in $R_N(y)$ if and only if an odd number of incidences with port $v$ are
selected, and $|R_N(y)|\le\cost_N(y)$. The \emph{closure} $\bar H(N)$ is $H(N)$ with one new
vertex $z$ joined to the attachment $a_j$ of every incidence $j$.
\end{definition}

The guarantee is pointwise: every even selection is realized within its own cost. The bits of
the incidences prescribe the parities at the ports: adding the host edge of every selected
incidence once to $R_N(y)$ makes every degree in $W$ even. The edges of $\bar H(N)$ correspond
to the names of $N$, an auxiliary edge to its own name and the edge $a_jz$ to the name of $j$.
Under this correspondence the even selections are exactly the even edge sets of $\bar H(N)$, since
the degree of $z$ is even once all other degrees are. In the formalization a name is a natural
number, the incidence along the host edge with index $e$ is named $2e$, and auxiliary names are
odd numbers derived from an owner tag, so that names never clash when networks are combined.

\begin{lemma}[Parity optimization]\label{lem:blk-opt}
Let $N$ be a network, $\Phi$ a list of pairs of a name of $N$ and a bit, and $D$ a set of
vertices of $H(N)$ of degree at most three in $\bar H(N)$. Call an even selection
\emph{admissible} if it agrees with $\Phi$ and selects exactly two names at every vertex of $D$,
counting the auxiliary edges at the vertex and the incidences attached to it. There is a
polynomial-time algorithm that, given $N$, $\Phi$ and $D$, returns an admissible selection of
least cost whenever an admissible selection exists. Moreover:
\begin{enumerate}[label=(\alph*)]
\item if $\bar H(N)$ has no bridges, $\Phi$ is empty, and every vertex of $D$ has degree three
  in $\bar H(N)$, the algorithm returns an admissible selection of cost at most $\val(N)$;
\item if $H(N)$ has no bridges, $\Phi$ sets every incidence bit to $0$, and every vertex of $D$
  has degree three in $H(N)$ and no incidence attached to it, the algorithm returns an
  admissible selection of cost at most $c_0(N)+\frac23\sum_fc_f$, which is at most $\val(N)$ if
  all incidence coefficients are nonnegative.
\end{enumerate}
\end{lemma}

\begin{proof}
Through the correspondence above, selections restricted to the names of $N$ are edge sets $C$
of $\bar H(N)$: even selections are even edge sets, a selection agrees with $\Phi$ exactly when
its edge set agrees with the corresponding fixed bits, and the number of names selected at a
vertex $x$ of $H(N)$ is $\deg_C(x)$. Weight every edge of $\bar H(N)$ by the coefficient $w$ of its
name; then $\cost_N(y)=c_0(N)+w(C)$ and $\val(N)=c_0(N)+\frac23w(E)$. So the admissible
selections are the even edge sets of $\bar H(N)$ that agree with the fixed bits and have degree
two at every vertex of $D$, and their cost is $c_0(N)$ plus their weight. The algorithm is the one
of \cref{cor:prelim-mineven} on $\bar H(N)$ with the weights $w$, the set $D$ and the fixed bits
of $\Phi$: one call of the algorithm of \cref{thm:join} with $X=\emptyset$, the bits of $\Phi$
fixed, and the weights $w$ lowered by a large constant for every end of an edge in $D$. It returns
the selection of the edge set it finds.

For (a), the second sentence of \cref{cor:prelim-mineven} gives cost at most
$c_0(N)+\frac23w(E)=\val(N)$. For (b), every vertex of $D$ has degree three in $\bar H(N)$ as well,
since no closure edge ends there. \Cref{thm:twothirds} applied to $H(N)$ with the weights $c_f$
gives an even edge set $C\subseteq E(H(N))$ with degree two at every vertex of $D$ and
$3\sum_{f\in C}c_f\le2\sum_fc_f$. With all incidence bits $0$ it is an admissible selection, of
cost $c_0(N)+\sum_{f\in C}c_f\le c_0(N)+\frac23\sum_fc_f$, and the algorithm returns one of at
most this cost. The last claim follows from the definition of the value.
\end{proof}

The formalization proves the first statement under the weaker hypothesis that every even
selection agreeing with $\Phi$ selects at most three names at each vertex of $D$, which is all
the large constant needs.

\paragraph{Gluing.} Networks of disjoint pieces are combined by concatenation, turning the two
incidences along a host edge between two pieces into one auxiliary edge.

\begin{definition}[Gluing]\label{def:blk-glue}
Let $(N_1,W_1),\dots,(N_l,W_l)$ be networks with \emph{pieces} $W_i\subseteq V(G)$ such that the
pieces are pairwise disjoint, the auxiliary graphs have pairwise disjoint vertex sets, the
auxiliary names of all $N_i$ are pairwise distinct and differ from all incidence names, and the
incidences of each $N_i$ are valid for $W_i$. Let $\mathcal G$ be a set of host edges each of
which carries exactly two incidences of the parts, every other host edge carrying at most one;
let $\lambda\colon\mathcal G\to\mathbb Q$, $c\in\mathbb Q$, and let $\mathcal R$ be a list of rules.
The \emph{glued network} has
\begin{itemize}
\item as auxiliary graph the disjoint union of the $H(N_i)$ together with, for every
  $e\in\mathcal G$, an auxiliary edge with the name of $e$ joining the attachments of the two
  incidences $j,j'$ along $e$, with coefficient $\lambda(e)+c_j+c_{j'}$;
\item as incidences those of the parts along host edges outside $\mathcal G$, with their
  attachments and coefficients;
\item the constant $c+\sum_ic_0(N_i)$, and the rules of $N_1,\dots,N_l$ followed by $\mathcal R$.
\end{itemize}
The \emph{standard gluing} with the \emph{reserved} edges $\mathcal S\subseteq\mathcal G$ takes
$\lambda=-1$ on $\mathcal S$ and $\lambda=1$ on $\mathcal G\setminus\mathcal S$, $c=2|\mathcal S|$,
and as $\mathcal R$ the rules ``$e$ once if selected'' for $e\in\mathcal G$ and the reservations
of the edges of $\mathcal S$.
\end{definition}

An incidence of $N_i$ has its port in $W_i$ and its far end outside, so the two incidences along
an edge of $\mathcal G$ belong to two different parts. In the standard gluing,
$\mathcal R_y(e)=y(e)+2[e\in\mathcal S](1-y(e))$ for $e\in\mathcal G$, and
$\mathcal R_y(e)=0$ for every other host edge.

\begin{lemma}[Gluing]\label{lem:blk-glue}
In the setting of \cref{def:blk-glue}, let $N$ be the glued network and $W=W_1\cup\dots\cup W_l$.
\begin{enumerate}[label=(\alph*)]
\item A selection is even for $N$ if and only if it is even for every $N_i$. For every selection,
  $\cost_N(y)=\sum_i\cost_{N_i}(y)+c+\sum_{e\in\mathcal G}\lambda(e)y(e)$ and
  $R_N(y)=\sum_iR_{N_i}(y)+\mathcal R_y$; and
  $\val(N)=\sum_i\val(N_i)+c+\frac23\sum_{e\in\mathcal G}\lambda(e)$.
\item Suppose every $N_i$ is sound on $W_i$, and for every selection $y$ that is even for all
  parts: $\mathcal R_y$ is nonnegative, vanishes outside $\mathcal G$, and has
  $\mathcal R_y(e)\equiv y(e)\pmod2$ for $e\in\mathcal G$; the parts are connected under
  the relation ``$N_i$ and $N_{i'}$ carry the two incidences along some $e\in\mathcal G$ with
  $\mathcal R_y(e)>0$''; and $\sum_{e\in\mathcal G}\mathcal R_y(e)\le
  c+\sum_{e\in\mathcal G}\lambda(e)y(e)$. Then $N$ is sound on $W$.
\item A standard gluing of networks $N_i$ sound on $W_i$ whose reserved edges connect the parts
  (under the relation of (b) restricted to $\mathcal S$) is sound on $W$, and its value is
  $\sum_i\val(N_i)+\frac23\bigl(|\mathcal G|+|\mathcal S|\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a vertex $x$ of $H(N_i)$, evenness for $N$ counts the auxiliary edges of $H(N_i)$ at
$x$, the incidences of $N_i$ attached at $x$ along host edges outside $\mathcal G$, and the new
auxiliary edges at $x$, which carry the names of the incidences of $N_i$ along edges of $\mathcal
G$ attached at $x$. These are the names that evenness for $N_i$ counts at $x$. The coefficient of
the new edge for $e$ collects $\lambda(e)$ and the coefficients of the two incidences along $e$,
which have the same name, so the cost and the value add up as claimed; the realization does
because the rules of $N$ are those of the parts followed by $\mathcal R$.

(b) Let $y$ be even for $N$, hence for every part, and write
$F=R_N(y)=\sum_iF_i+\mathcal R_y$ with $F_i=R_{N_i}(y)$. Then $F$ is a multiset.
Each $F_i$ is inside $W_i$, and an edge $e\in\mathcal G$ joins the ports of its two incidences,
which lie in $W$; so $F$ is inside $W$. Each $F_i$ connects $W_i$, and an edge $e\in\mathcal G$ with
$\mathcal R_y(e)>0$ joins the pieces of the two parts carrying it, so $F$ connects $W$ by the
connectivity hypothesis. Let $v\in W_i$. The multisets $F_{i'}$ with $i'\ne i$ are inside their
pieces and miss $v$. An edge $e\in\mathcal G$ at $v$ is carried by an incidence of $N_i$ with
port $v$, because the ports of the two incidences along $e$ are the ends of $e$ and the pieces are
disjoint; it adds $\mathcal R_y(e)\equiv y(e)$ to the degree of $v$. By soundness of
$N_i$, $\deg_{F_i}(v)$ is odd if and only if an odd number of incidences of $N_i$ with port $v$
are selected. Hence $\deg_F(v)$ is odd if and only if an odd number of incidences of $N_i$ with
port $v$ along host edges outside $\mathcal G$ are selected, and these are the incidences of $N$
with port $v$. Finally, by (a),
$|F|=\sum_i|F_i|+\sum_{e\in\mathcal G}\mathcal R_y(e)\le\sum_i\cost_{N_i}(y)+c+
\sum_e\lambda(e)y(e)=\cost_N(y)$.

(c) The standard rules give $\mathcal R_y(e)=y(e)+2[e\in\mathcal S](1-y(e))$ on
$\mathcal G$ and $0$ elsewhere: nonnegative, of the parity of $y(e)$, and positive on every
reserved edge, so the parts are connected. The total is
$\sum_{e\in\mathcal G}y(e)+2|\mathcal S|-2\sum_{e\in\mathcal S}y(e)=c+\sum_e\lambda(e)
y(e)$. So (b) applies, and by (a) the value is $\sum_i\val(N_i)+2|\mathcal
S|+\frac23(|\mathcal G|-2|\mathcal S|)$.
\end{proof}

\begin{lemma}[Bridgeless gluing]\label{lem:blk-gluebridge}
In the setting of \cref{def:blk-glue}, let $K$ be the closure of the glued network. Suppose that
the closure of every part has no bridge, that $K$ is connected, and that for every $i$ any two
vertices of $K$ outside $V(H(N_i))$ are joined by a walk in $K$ avoiding $V(H(N_i))$. Then $K$
is bridgeless.
\end{lemma}

\begin{proof}
Every edge of $K$ has an end in some $V(H(N_i))$: the auxiliary edges of a part have both ends
there, a new edge for $e\in\mathcal G$ joins two attachments, and a closure edge joins an
attachment to the new vertex. Fix a part $i$, let $B=V(H(N_i))$ and let $z_i$ be the new vertex of
$\bar H(N_i)$. The edges of $K$ with an end in $B$ correspond through their names to the edges of
$\bar H(N_i)$, and mapping every vertex outside $B$ to $z_i$ maps the ends of each such edge to the
ends of its partner: an edge of $H(N_i)$ is its own partner, and an edge of $K$ with the name of
an incidence $j$ of $N_i$, the new edge for $e_j\in\mathcal G$ or the closure edge at $a_j$, joins
$a_j$ to a vertex outside $B$ and corresponds to $a_jz_i$.

Let $f$ be an edge of $K$ with an end in $B$. Its partner lies on a cycle of $\bar H(N_i)$, so the
images of the ends of $f$ are joined in $\bar H(N_i)$ by a walk avoiding the partner. Replace every
step of this walk by its partner in $K$. Where the walk passes through $z_i$, it enters by an edge
whose end outside $B$ is some $x$ and leaves by an edge whose end outside $B$ is some $y$; join
$x$ to $y$ by a walk avoiding $B$, which exists by hypothesis. Likewise, if an end of $f$ lies
outside $B$, join it outside $B$ to the end of the first or last lifted step. The added walks
avoid $f$, which has an end in $B$, and the lifted steps differ from $f$, so the ends of $f$ are
joined in $K-f$. Hence no edge of $K$ is a bridge, and $K$ is connected by hypothesis.
\end{proof}

\paragraph{The circle of a closed walk.} A closed walk is turned into a network whose auxiliary
graph is the circle of its positions. The realization of a selection uses one of the two joins
of the circle with the prescribed parities: the set $J$ of unselected circle edges or its
complement, whichever is smaller.

\begin{lemma}[The circle network]\label{lem:blk-circle}
Let $x_0,\dots,x_{k-1}$ be a closed walk in $G$ of length $k\ge4$, with step $i$ along a host edge
$e_i$ from $x_i$ to $x_{i+1}$ (indices modulo $k$; vertices may repeat). Let $W$ be its set of
vertices and $I$ a list of incidences along distinct host edges with ports in $W$. The
\emph{circle network} $N$ has as auxiliary graph the $k$-cycle on the positions $0,\dots,k-1$,
whose edge $i$ joins positions $i$ and $i+1$ and carries a fresh name; every incidence attached
at the first position of its port, the \emph{site} of the port; the constant $2k-4$; the
coefficient $4/k-1$ on every circle edge and $0$ on every incidence; and the following rules. Let
$h$ be the threshold clause ``at least half of the circle edges are selected''. If $h$ holds,
step $i$ is used once if circle edge $i$ is selected and twice if it is not, except that the
step of the first unselected circle edge, the one of least index, is not used. If $h$ fails,
step $i$ is used once if circle edge $i$ is unselected and twice if it is selected, except that
the step of the first selected circle edge is not used. These are six rules per step, guarded by
$h$ or its negation and by literals. Then:
\begin{enumerate}[label=(\alph*)]
\item for every selection $y$, even or not, $\cost_N(y)=k+(1-4/k)\,j_y$, where $j_y$ is the
  number of unselected circle edges, and $R_N(y)$ is a multiset with $|R_N(y)|\le\cost_N(y)$;
  and $\val(N)=\frac43k-\frac43$;
\item $N$ is sound on $W$, and $H(N)$ is bridgeless;
\item the \emph{closed circle} $F_C$, which uses every step once, is inside $W$, connects $W$,
  has even degrees and has size $k$. If the incidences are valid for $W$, then $N$ with the closed
  solution $F_C$ is a valid result of type (A) for $W$ (\cref{def:blk-result}), and if $k\ge6$
  its budget is $\frac43k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The cost is $2k-4+(4/k-1)(k-j_y)=k+(1-4/k)j_y$, and the value is
$2k-4+\frac23k(4/k-1)=\frac43k-\frac43$. Let $y_i$ be the bit of circle edge $i$, $s$ the number
of selected circle edges and $j=k-s=j_y$, and let $m_i\in\{0,1,2\}$ be the number of copies of
step $i$ that the rules add; then $R_N(y)$ is the sum of $m_i$ copies of the host edge of step
$i$ over all $i$, a multiset of size $\sum_im_i$. If $2s\ge k$, the size is $s+2(j-1)=k+j-2$ if
$j\ge1$ and $k$ if $j=0$, and since $j\le k/2$ we have $4j/k\le2$ and the size is at most
$k+j-4j/k=\cost_N(y)$. If $2s<k$, the size is $j+2(s-1)=2k-j-2$ if $s\ge1$, and then
$\cost_N(y)-(2k-j-2)=(k-2)(2j/k-1)>0$ because $2j>k$; if $s=0$ the size is $k\le2k-4=
\cost_N(y)$.

(b) Let $y$ be even, with $y_i$, $s$ and $m_i$ as in (a). If $2s\ge k$, then $m_i\equiv y_i
\pmod2$, and if $2s<k$, then $m_i\equiv1-y_i$. In both cases at most one step is unused, so the
support contains a walk through all positions and $R_N(y)$ connects $W$; it is inside $W$. The
two ends of a step are distinct vertices, since $G$ has no loops, so the degree of $v\in W$ is
the sum of $m_{i-1}+m_i$ over the positions $i$ with $x_i=v$. In both cases $m_{i-1}+m_i\equiv
y_{i-1}+y_i$, which by evenness at position $i$ is congruent to the number of selected incidences
attached at $i$. All incidences with port $v$ are attached at its site, so $\deg(v)$ is odd if
and only if an odd number of them are selected. A cycle is bridgeless.

(c) Every position has degree two in $F_C$, so every vertex of $W$ has even degree; $F_C$ is
inside $W$, connects $W$ and has size $k$. The incidence coefficients are $0$ and $H(N)$ is
bridgeless, so with valid incidences this is a valid result of type (A). For $k\ge6$ we have
$k+2\le\frac43k$, so its budget is $\max\{\val(N)+\frac43,|F_C|+2\}=\frac43k$.
\end{proof}

\subsection{Results of pieces and groups}\label{sec:blk-results}

A piece of the graph hands one of three kinds of guarantee to its block.

\begin{definition}[Results]\label{def:blk-result}
Let $W\subseteq V(G)$. A \emph{result} $r$ for $W$ consists of a \emph{type} (A), (S) or (P),
a network $N(r)$, and, according to the type, a multiset $Z(r)$ of host edges, the \emph{closed
solution} (type (A)); a \emph{side} in $\{0,1\}$ for every incidence (type (S)); or a list of
\emph{compatible pairs} of incidences (type (P)). The result is \emph{valid} for $W$ if $N(r)$ is
sound on $W$, its incidences are valid for $W$, its incidence coefficients are nonnegative, and:
\begin{description}
\item[(A)] $H(N(r))$ is bridgeless, and $Z(r)$ is inside $W$, connects $W$ and has even degree at
  every vertex of $W$;
\item[(S)] $H(N(r))$ consists of two vertices $a\ne b$ joined by one edge of coefficient $-1$,
  every incidence coefficient is $0$, the incidences of side $0$ are attached at $a$ and those of
  side $1$ at $b$, and both sides are nonempty;
\item[(P)] $H(N(r))$ is a single vertex, every incidence coefficient is $0$, there are at least
  two incidences, the two incidences of a compatible pair have different ports, the graph on the
  incidences whose edges are the compatible pairs is connected, and for every compatible pair
  $\{j,j'\}$ and every selection $y$ that selects $j$ and $j'$ and no other incidence,
  $|R_{N(r)}(y)|\le c_0(N(r))-1$.
\end{description}
The \emph{budget} of $r$ is
\[
  \beta(r)=\max\bigl\{\val(N(r))+\tfrac43,\;|Z(r)|+2\bigr\},\qquad c_0(N(r))+\tfrac43,\qquad
  c_0(N(r))+\tfrac53
\]
for the types (A), (S) and (P), and its \emph{effective budget} is
$\eff(r)=\beta(r)-\frac19[\text{$r$ has type (P)}]$.
\end{definition}

For type (S), a selection is even exactly when the auxiliary edge is selected if and only if an
odd number of incidences of side $0$ are selected, and if and only if an odd number of incidences
of side $1$ are selected; so the cost is $c_0(N(r))$, or $c_0(N(r))-1$ when the selected
incidences of each side are odd in number, and the value is $c_0(N(r))-\frac23$. For type (P),
a selection is even exactly when an even number of incidences are selected, the cost is always
$c_0(N(r))$, and so is the value; the compatible pairs are the cheaper prescriptions. A piece
whose block reaches it by ears contributes its network at its value, and one that is not
reached contributes its closed solution and two copies of an edge; the budgets are what makes
both possible (\cref{sec:blk-charge}).

A block returns its pieces to its parent unit grouped together. A \emph{variable} group is a
network whose incidences, the \emph{links}, end at the parent unit; whoever closes the parent unit
decides which links are used. A \emph{fixed} group is a multiset that needs nothing from the
parent unit.

\begin{definition}[Groups]\label{def:blk-group}
Let $V\subseteq V(G)$. A \emph{group at $V$} consists of a nonempty set $U(\gamma)\subseteq
V(G)\setminus V$ and either
\begin{itemize}
\item a network $N(\gamma)$ (the group is \emph{variable}) that is sound on $U(\gamma)$, has at
  least one incidence, whose incidences, the \emph{links}, are valid for $U(\gamma)$ and have their
  far ends in $V$, and such that $H(N(\gamma))$ is connected and $\bar H(N(\gamma))$ is
  bridgeless; or
\item a multiset $\mathrm{fix}(\gamma)$ of host edges (the group is \emph{fixed}), each edge of
  which has an end in $U(\gamma)$ and both ends in $U(\gamma)\cup V$, that connects $U(\gamma)$,
  has even degree at every vertex of $U(\gamma)\cup V$, and contains an edge with an end in $V$.
\end{itemize}
The \emph{charge} of a variable group is $\chg(\gamma)=\val(N(\gamma))+\frac23(\ell+1)$, where
$\ell$ is its number of links, and that of a fixed group is $\chg(\gamma)=|\mathrm{fix}(\gamma)|$.
\end{definition}

The realizations of a variable group never contain the links themselves. Its user adds every
selected link once and reserves one link, as in the standard gluing of \cref{def:blk-glue}; by
\cref{lem:blk-glue}(c) every link adds $\frac23$ to the value and the reserved link another
$\frac23$, which is the charge.

\subsection{The tree of blocks}\label{sec:blk-tree}

In this subsection $G$ is the input graph and $\mathcal C$ a cover of $G$ (\cref{def:cov-cover}).
The \emph{quotient} $Q$ has the units as vertices and one edge for every edge of $G$ between
different units; it is a loopless multigraph, connected because $G$ is.

\begin{lemma}[The tree of blocks]\label{lem:blocktree}
Let $G$ be a reduced graph (\cref{def:reduced}) and $\mathcal C$ a cover of $G$. One computes in
polynomial time a root unit $r$ and a list of \emph{blocks}, each with a \emph{parent} unit, a
nonempty list of \emph{kid} units, all distinct from each other and from the parent, and a set of
edges of $Q$ between units of the block, such that:
\begin{enumerate}[label=(B\arabic*)]
\item\label{it:blk-b1} every nonroot unit is a kid of exactly one block, and the root is a kid
  of none;
\item\label{it:blk-b2} the blocks are listed children first: a block whose parent is $u$ comes
  before the block having $u$ as a kid;
\item\label{it:blk-b3} the units of each block with its edges form a nonseparable multigraph, and
  the edge sets of the blocks partition $E(Q)$;
\end{enumerate}
and, writing $W_u=\bigcup_xV(x)$ for the \emph{piece} of $u$, the union over the
\emph{descendants} $x$ of $u$ ($u$ itself and the descendants of the kids of the blocks whose
parent is $u$), for every nonroot unit $u$:
\begin{enumerate}[label=(B\arabic*),resume]
\item\label{it:blk-b4} $2|W_u|\le n$;
\item\label{it:blk-b5} every edge of $G$ with exactly one end in $W_u$ is an edge of the block
  having $u$ as a kid and has an end in $V(u)$;
\item\label{it:blk-b6} if $|W_u|\ge2$, the boundary $\partial W_u$ has at least two vertices.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The algorithm.} For every unit $r$ in turn, apply \cref{lem:prelim-blocks} to $Q$ with
root $r$, and turn every block $(a_i,V_i,E_i)$ into a block with parent $a_i$, kids
$V_i\setminus\{a_i\}$ and edges $E_i$. Compute the descendants of every unit by a closure
(starting from the unit, add the kids of every block whose parent has been added, as long as
something changes), and output the first root for which $2|W_u|\le n$ for every nonroot unit
$u$. We show that such a root exists and that the output has all properties.

\emph{Properties \ref{it:blk-b1}--\ref{it:blk-b3}} hold for every root $r$. Item
\ref{it:prelim-blk-verts} of \cref{lem:prelim-blocks} gives \ref{it:blk-b1}; the kids of a block
are nonempty and distinct from the parent because $|V_i|\ge2$ and $a_i\in V_i$. If $a_j=u$ and
$u\in V_i\setminus\{a_i\}$, then $a_j\in V_i$ and $a_j\ne a_i$, so $j<i$ by
\ref{it:prelim-blk-order}; this is \ref{it:blk-b2}. Items \ref{it:prelim-blk-nonsep} and
\ref{it:prelim-blk-edges} give \ref{it:blk-b3}. By \ref{it:blk-b1} and \ref{it:blk-b2} the
parent relation is a rooted tree on the units, so descendants are well defined, and the closure
computes them.

\emph{Descendants are separation.} Let $u\ne r$. We claim that the descendants of $u$ are exactly
the units $x$ such that every path of $Q$ from $x$ to $r$ passes through $u$; call this set
$D_r(u)$. If $x$ is a kid of a block with parent $y$, every path from $x$ to $r$ passes through
$y$ by \ref{it:prelim-blk-sep}; and if every path from $x$ to $r$ passes through $y$ and every
path from $y$ to $r$ through $u$, then every path from $x$ to $r$ passes through $u$. So
descendants lie in $D_r(u)$. Conversely, let $x\in D_r(u)$ and let $x=a_0,a_1,\dots,a_m=r$ be the
chain of parents: $a_{i-1}$ is a kid of a block $b_i$ with parent $a_i$. If $u$ is none of
$a_0,\dots,a_{m-1}$, join $a_{i-1}$ to $a_i$ inside $b_i$ avoiding $u$, which is possible since
$b_i$ is nonseparable and, if it has only two units, does not contain $u$. This gives a walk from
$x$ to $r$ avoiding $u$, a contradiction. So $u=a_i$ for some $i$, and $x$ is a descendant of $u$.
In particular the pieces depend only on the root: $W_u=\bigcup_{x\in D_r(u)}V(x)$.

\emph{A centroid exists.} Write $w(X)=\sum_{x\in X}|V(x)|$ for a set $X$ of units, so that
$w(\mathcal C)=n$ and $w(X)<w(X')$ whenever $X\subsetneq X'$. Call $D_r(u)$, for units $r\ne u$,
\emph{heavy} if $2w(D_r(u))>n$. If there is no heavy set, every root works. Otherwise choose a
heavy $D_r(u)$ of least weight; we show that $u$ is a valid root. Suppose $D_u(v)$ is heavy for
some $v\ne u$. If $v\notin D_r(u)$, then $D_u(v)$ and $D_r(u)$ are disjoint: a unit $x\in
D_r(u)$, $x\ne u$, lies in a component of $Q-u$ that avoids $r$, hence avoids $v$ (otherwise $v$
would be in $D_r(u)$), and $x$ reaches $u$ inside this component and avoids $v$; and $u\notin
D_u(v)$. Two disjoint heavy sets weigh more than $n$, which is impossible. So $v\in D_r(u)$.
Then $D_u(v)\subseteq D_r(u)$: let $x\in D_u(v)$ and suppose that some path $\pi$ from $x$ to $r$
avoids $u$. Take a shortest path $\sigma$ from $r$ to $u$. The walk $\pi\sigma$ from $x$ to $u$
passes through $v$. If $v$ is on $\pi$, the part of $\pi$ from $v$ to $r$ avoids $u$; if $v$ is
on $\sigma$, the part of $\sigma$ from $r$ to $v$ avoids $u$. Both contradict $v\in D_r(u)$. As
$u\notin D_u(v)$, the heavy set $D_u(v)$ is strictly lighter than $D_r(u)$, a contradiction. So
the algorithm finds a root, and \ref{it:blk-b4} holds.

\emph{Leaving edges.} Let $u\ne r$ and let $e$ be an edge of $G$ from $p\in W_u$ to
$q\notin W_u$, with $p\in V(x)$, $q\in V(y)$, $x\in D_r(u)$ and $y\notin D_r(u)$. Then $y$ reaches
$r$ avoiding $u$, and so does $x$ through the edge $e$ unless $x=u$; hence $x=u$ and $p\in V(u)$.
The edge $e$ of $Q$ lies in some block $b$, which contains $u$ and $y$. If $u$ were the parent of
$b$, then $y$, a kid of $b$, would be in $D_r(u)$. So $u$ is a kid of $b$, which is
\ref{it:blk-b5}.

\emph{Two ports.} Let $u\ne r$ with $|W_u|\ge2$. Since $2|W_u|\le n$ and $G$ is connected,
$\partial W_u$ is nonempty. If it were a single vertex $z$, every edge from $W_u\setminus\{z\}$
to $V(G)\setminus W_u$ would start at $z$, so $z$ would separate the nonempty sets
$W_u\setminus\{z\}$ and $V(G)\setminus W_u$, and $z$ would be a cut vertex. This is
\ref{it:blk-b6}.

\emph{Running time.} The algorithm makes at most one block computation and one closure per unit,
and each closure runs for at most as many rounds as there are units.
\end{proof}

The proof uses about $G$ only that it is simple, connected and without a cut vertex
(\ref{it:red-simple} and \ref{it:red-cut}), and about $\mathcal C$ only that the sets $V(u)$ are
nonempty and partition $V(G)$.

\subsection{Rounding one block}\label{sec:blk-round}

\begin{definition}[Block inputs]\label{def:blk-blockin}
A \emph{block input} in the host $G$ consists of a nonempty set $P\subseteq V(G)$, the actual
vertices of the \emph{parent}; a nonempty list of \emph{kids} $x$, each with nonempty sets
$V_x\subseteq W_x\subseteq V(G)$, its actual vertices and its \emph{piece}, and a result $r_x$;
and a list $E_b$ of distinct host edges, the \emph{block edges}. The \emph{members} of the block
are the parent and the kids, with vertex sets $P$ and $V_x$. We require:
\begin{enumerate}[label=(\roman*)]
\item the sets $P$ and $W_x$ are pairwise disjoint;
\item every $r_x$ is valid for $W_x$, its incidences are the block edges with an end in $V_x$,
  each once, and every host edge with exactly one end in $W_x$ is a block edge;
\item every block edge joins vertices of two different members;
\item the \emph{block multigraph} $Q_b$, with a vertex for every member and an edge for every
  block edge between the members of its ends, is nonseparable;
\item the auxiliary names of the kids' networks are distinct and differ from all incidence names
  and from the fresh names of the block, and every auxiliary vertex of $N(r_x)$ is named after a
  vertex of $W_x$; in particular, by (i), the auxiliary multigraphs of different kids have
  disjoint vertex sets.
\end{enumerate}
\end{definition}

The last condition is bookkeeping: every block draws fresh names from a tag of its own, and the
proof below uses only that the names are distinct and that the auxiliary multigraphs of different
kids are disjoint. In the formalization the naming of the auxiliary vertices is a separate
hypothesis of the algorithm, next to the validity of the input.
By (ii), the incidences of $r_x$ have their ports in $V_x$. For the quotient of a cover and its
tree of blocks, a block of \cref{lem:blocktree} with the pieces of its kids and results valid for
them, whose incidences are the outer incidences of the pieces, is a block input, by
\ref{it:blk-b3} and \ref{it:blk-b5}.

\begin{lemma}[Rounding one block]\label{lem:block}
There is a polynomial-time algorithm that, given a host $G$ and a block input, returns a list of
groups at $P$ such that:
\begin{enumerate}[label=(\roman*)]
\item\label{it:blk-valid} every group is valid at $P$;
\item\label{it:blk-part} the sets $U(\gamma)$ of the groups partition $\bigcup_xW_x$;
\item\label{it:blk-links} every link of a variable group is a block edge;
\item\label{it:blk-charge} the charges satisfy
  \[
    \sum_\gamma\chg(\gamma)\le\sum_x\eff(r_x)=\sum_x\beta(r_x)-\frac p9,
  \]
  where $p$ is the number of kids of type (P);
\item\label{it:blk-allA} if every kid has type (A), every group is fixed.
\end{enumerate}
The auxiliary names of the variable groups are distinct, differ from their incidence names, and
are names of the kids' networks or fresh names of the block; the auxiliary vertices of every
variable group $\gamma$ are named after vertices of $U(\gamma)$; and if the constants and
incidence coefficients of the kids' networks are multiples of $\frac13$, so are those of the
variable groups. Finally, measure a list of results or of groups by its encoding length plus
sixteen times the encoding lengths of the attachment lists of its networks. On every input, valid
or not, whose kids' networks have constants and incidence coefficients in $\frac13\Z$ and
auxiliary vertices named after vertices of the kids' pieces, the measure of the output exceeds
that of the kids' results by at most a polynomial in the encoding length of the rest of the
input: the host, the parent, the block edges, the tag and the vertex sets of the kids.
\end{lemma}

The rest of this section proves \cref{lem:block}. We fix a block input and write $Q=Q_b$, with
the parent as vertex $\rho$; $s$ and $p$ are the numbers of kids of type (S) and (P). The
algorithm grows \emph{ears} in a subdivision of $Q$, starting from the parent, in two stages. The
first stage reaches every kid of type (S) with block edges of both of its sides, using at most one
ear per such kid. The second reaches every kid of type (P), using at most a third of an ear per such
kid plus one ear per such kid that ends up with exactly a compatible pair of reached edges. The
reached kids are glued along the reached edges into one variable group; the kids that are not
reached all have type (A), and they are hung on the reached members by a forest and contribute
their closed solutions. The kids of type (A) cost their block what their budget allows; every kid
of type (S) or (P) saves at least $\frac23$ or $\frac29$ against its effective budget, and every
ear costs $\frac23$. The counting of the second stage, which charges the ears to the savings,
is where the $\frac19$ per kid of type (P) is earned.

\subsection{Ears}\label{sec:blk-ears}

The \emph{subdivision} $S$ of $Q$ has a \emph{member node} for every member and an \emph{edge
node} for every block edge, and joins every edge node to the member nodes of its two ends. We use
the same letters for members and block edges and their nodes. Every edge node has exactly two
neighbors, since $Q$ is loopless. A set $X$ of nodes is \emph{$2$-connected} if $S[X]$ is
connected and $S[X]-x$ is connected for every $x\in X$. The edges at a member $w$ are its edge
nodes; for a kid $x$ they correspond to the incidences of $r_x$, by \cref{def:blk-blockin}(ii).

\begin{lemma}\label{lem:blk-sq}
If $Q$ has at least two edges or at least three vertices, the node set of $S$ is
$2$-connected. Otherwise $Q$ has one kid with one incidence, and this kid has type (A).
\end{lemma}

\begin{proof}
$Q$ has at least two vertices, as the list of kids is nonempty, and it is connected, so $S$ is
connected. Deleting a member node $v$: if $Q$ has at least three vertices, $Q-v$ is connected and
every edge node at $v$ keeps its other end; if $Q$ has two vertices, $S-v$ is a star. Deleting
an edge node $e$: if $Q$ has at least three vertices, $Q-e$ is connected, since an edge whose
deletion disconnects a nonseparable multigraph with at least three vertices would make one of its
ends a cut vertex; if $Q$ has two vertices and at least two edges, $Q-e$ is connected too. In both
cases the other edge nodes keep their ends. Finally, if $Q$ has two vertices and one edge, the
only kid has one incidence, while results of types (S) and (P) have at least two.
\end{proof}

A \emph{reached set} is a $2$-connected set $R$ of nodes that contains $\rho$ and is
\emph{closed}: with every edge node it contains both of its ends. The set $\{\rho\}$ is reached.
A member, or block edge, is \emph{reached} if its node is in $R$.

\begin{definition}[Ears]\label{def:blk-ear}
An \emph{ear} relative to a reached set $R$ is a walk $a,I,b$ in $S$ with $a,b\in R$ and a
nonempty sequence $I$, the \emph{interior}, of distinct nodes outside $R$, such that $a\ne b$,
or $R=\{\rho\}$, $a=b=\rho$ and $I$ has at least three nodes. Adding the ear means replacing $R$
by $R\cup I$.
\end{definition}

\begin{lemma}\label{lem:blk-ear}
Let $a,I,b$ be an ear relative to a reached set $R$. Then $a$ and $b$ are member nodes, $R\cup I$
is a reached set, and $I$ contains exactly one more edge node than member nodes. Hence, if $R$
arises from $\{\rho\}$ by adding $r$ ears and contains $m+1$ member nodes, it contains exactly
$m+r$ edge nodes.
\end{lemma}

\begin{proof}
If $a$ were an edge node, its neighbor on the ear, the first node of $I$, would be one of its
ends, hence in $R$ by closedness. So $a$, and likewise $b$, is a member node. Every node of $I$
has its two neighbors on the ear among its own neighbors in $S$, and they are distinct, because
$I$ consists of distinct nodes outside $R$ and $|I|\ge3$ when $a=b$. So an edge node of $I$ has
both ends in $R\cup I$, and $R\cup I$ is closed. It is $2$-connected by the usual ear argument:
$S[R\cup I]$ is connected, and after deleting a node $x$, the rest of $R$ is connected, while the
rest of the ear is one or two walks each of which ends in $R\setminus\{x\}$ (if $x=\rho=a=b$,
then $R=\{\rho\}$ and the rest of the ear is a single walk). Since member and edge nodes alternate
along the ear and $a,b$ are member nodes, $I$ begins and ends with an edge node and has one more
edge node than member nodes. The count follows by induction.
\end{proof}

\paragraph{Routing.} The algorithm finds ears with the algorithm of \cref{thm:paths} for two
disjoint paths. The \emph{targets} of a reached set $R$ are $T(R)=R$ if $R\ne\{\rho\}$, and
$T(\{\rho\})=\{\rho\}$ together with the edge nodes at $\rho$. \emph{Routing} a walk $c$ inside a
node set $X$ to $T$ asks for two vertex-disjoint paths in $S[X]$ from the first and the last node
of $c$ to $T$, cuts each path at its first node in $T$, and returns the first path reversed,
followed by $c$, followed by the second path. If $T=T(\{\rho\})$ and the result does not start
or end at $\rho$, it is closed through $\rho$ at that end.

Two nodes $a,b$ of $X$ are \emph{blocked} (in $X$, for $T$) if some single node lies on every
path of $S[X]$ from $a$ or $b$ to $T$. By \cref{thm:paths}\ref{it:prelim-paths-menger}, two
distinct nodes $a,b$ that are not blocked have two disjoint paths to $T$, one from each, and then
the routing of any walk from $a$ to $b$ succeeds.

\begin{lemma}\label{lem:blk-blocked}
Let $Y\subseteq X$ be a set of nodes each of which has a path in $S[X]$ to $T$. Then being
blocked is an equivalence relation on $Y$.
\end{lemma}

\begin{proof}
Reflexivity and symmetry are clear. Let $a,b$ be blocked by $y_1$ and $b,c$ by $y_2$, and let
$\pi$ be a path from $b$ to $T$, so that $y_1$ and $y_2$ lie on $\pi$. By symmetry we may assume
that $y_1$ comes no later than $y_2$ along $\pi$; we show that $y_2$ blocks $a$ and $c$. A path
from $c$ to $T$ contains $y_2$. Let $\sigma$ be a path from $a$ to $T$; it contains $y_1$. Let
$x$ be the first node of $\pi$ that lies on $\sigma$ at or after $y_1$; it comes no later than
$y_1$ on $\pi$. Following $\pi$ from $b$ to $x$ and then $\sigma$ from $x$ gives a path from $b$
to $T$, which contains $y_2$. If $y_2$ is not on $\sigma$, it lies on $\pi$ before $x$, hence
no later than $y_1$, so $y_2=y_1$, which is on $\sigma$. So $y_2\in\sigma$.
\end{proof}

\begin{lemma}[Turning at a kid]\label{lem:blk-turn}
Assume that $S$ is $2$-connected. Let $R$ be a reached set, $w$ an unreached kid, and $\mathcal P$
a set of pairs of distinct edges at $w$ such that the graph on the edges at $w$ with edge set
$\mathcal P$ is connected. Then for some pair $\{e,e'\}\in\mathcal P$ the routing of $e,w,e'$
inside $S-w$ to $T(R)$ succeeds, and it returns an ear relative to $R$ that contains $e,w,e'$ as
consecutive nodes. The algorithm tries the pairs in order and takes the first that succeeds.
\end{lemma}

\begin{proof}
Let $X=V(S)\setminus\{w\}$ and $T=T(R)$. Then $w\notin T$, $T$ has at least two nodes (if
$R\ne\{\rho\}$, then $R$ has a node other than $\rho$; otherwise $\rho$ has an edge node), and
$S-w$ is connected, so every edge node at $w$ has a path in $S-w$ to $T$. No single node $y$
separates the set $Y$ of edge nodes at $w$ from $T$ in $S-w$: every path of $S$ from $w$ to $T$
starts with an edge of $Y$, so $y$ would separate $w$ from $T\setminus\{y\}\ne\emptyset$ in $S-y$,
while $S-y$ is connected. By \cref{thm:paths}\ref{it:prelim-paths-menger} there are two disjoint
paths from $Y$ to $T$ in $S-w$, from distinct nodes $e_1,e_2\in Y$, so $e_1$ and $e_2$ are not
blocked. If every pair of $\mathcal P$ were blocked, then by \cref{lem:blk-blocked} and the
connectivity of $\mathcal P$, all of $Y$ would be blocked with each other, $e_1$ and $e_2$
included. So some pair $\{e,e'\}\in\mathcal P$ is not blocked, and its routing succeeds.

Whenever the routing of $e,w,e'$ succeeds, the two paths are disjoint, avoid $w$, and meet $T$
only at their last nodes. A node of $R$ lies in $T$, so the result is a walk whose interior avoids
$R$ and consists of distinct nodes, from a node of $R$ to a node of $R$. If $R\ne\{\rho\}$, its ends
are distinct. If $R=\{\rho\}$, at most one path ends at $\rho$, and a path ending at an edge
node at $\rho$ is closed through $\rho$; the result is a closed walk through $\rho$ whose
interior contains the three nodes $e,w,e'$.
\end{proof}

\begin{lemma}[Extending back]\label{lem:blk-extend}
Let $R'\subseteq R$ be reached sets with $R\ne\{\rho\}$ and let $E$ be an ear relative to $R$.
Orient $E$ so that it does not end at $\rho$. Then the routing of $E$ inside $R$ to $T(R')$
succeeds and returns an ear $E'$ relative to $R'$ that contains $E$ as a consecutive part and
whose interior contains every node of $E$ outside $R'$.
\end{lemma}

\begin{proof}
The ends $a\ne b$ of $E$ lie in $R$, and $T(R')\cap R$ has at least two nodes: if
$R'=\{\rho\}$, the node $\rho$ has a neighbor in the connected set $R\ne\{\rho\}$, an edge node
at $\rho$. For a node $y$, $S[R]-y$ is connected and contains one of $a,b$ and a node of
$T(R')\cap R$ other than $y$; so no single node separates $\{a,b\}$ from $T(R')$ in $S[R]$, and by
\cref{thm:paths}\ref{it:prelim-paths-menger} there are two disjoint paths from $a$ and $b$ to
$T(R')$ inside $R$. The routing succeeds. The interior of $E$ lies outside $R$, the two paths lie
inside $R$, are disjoint, and meet $T(R')\supseteq R'$ only at their last nodes. An end of $E$
outside $R'$ is not in $T(R')$, because $T(R')\setminus R'$ consists of edge nodes while the ends
of $E$ are member nodes; so its path is nontrivial and the end becomes interior. Hence the result
is an ear relative to $R'$, as in the proof of \cref{lem:blk-turn}. If $R'=\{\rho\}$, the
orientation puts an end equal to $\rho$ first, so that it is not duplicated when the walk is
closed through $\rho$, and the interior contains the interior of $E$, the end of $E$ other than
$\rho$, and the edge node at which the path from that end stops.
\end{proof}

\begin{lemma}[Completing at a kid]\label{lem:blk-complete}
Assume that $S$ is $2$-connected. Let $R$ be a reached set, $v\ne\rho$ a reached kid, $e$ an
unreached edge at $v$, and $u$ its other end. Then the routing of $v,e,u$ inside $S-e$ to $R$
succeeds and returns an ear relative to $R$ that starts with $v,e$.
\end{lemma}

\begin{proof}
The path from $v\in R$ is the single node $v$, so the routing amounts to a path from $u$ to $R$
in $S-e-v$. Such a path exists: $S-v$ is connected and contains $u$ and $\rho\in R$, and a path
of $S-v$ from $u$ cannot use $e$, whose only other neighbor is $v$. The result is $v,e$ followed
by this path; its interior consists of $e$ and the nodes of the path before $R$, and its ends are
$v$ and a node of $R$ other than $v$.
\end{proof}

\subsection{The two stages}\label{sec:blk-stages}

For a kid $x$ of type (S), let $A_x$ and $B_x$ be the edges at $x$ whose incidences have side
$0$ and side $1$; both are nonempty and together they are all edges at $x$. For a kid $x$ of type
(P), its compatible pairs are pairs of distinct edges at $x$, and they form a connected graph on
the edges at $x$. A reached kid $x$ has at least two reached edges: its reached neighbors in $S$
are edge nodes, and if there were only one, deleting it would separate $x$ from $\rho$ in the
reached set.

\paragraph{First stage.} Start with $R=\{\rho\}$ and go through the kids $x$ of type (S) in
order. If $x$ is unreached, add the ear of \cref{lem:blk-turn} at $x$ with the pairs
$A_x\times B_x$. If $x$ is reached but $A_x$ (or else $B_x$) has no reached edge, add the ear of
\cref{lem:blk-complete} along the first edge of $A_x$ (or of $B_x$). Otherwise do nothing.

\begin{lemma}\label{lem:blk-stage1}
If $S$ is $2$-connected, the first stage adds at most $s$ ears and ends with a reached set in
which every kid of type (S) is reached together with an edge of $A_x$ and an edge of $B_x$.
\end{lemma}

\begin{proof}
The graph $A_x\times B_x$ is complete bipartite with both sides nonempty, hence connected, and
the turn at $x$ uses an edge of each side. A reached kid has two reached edges; if all of them
lie on one side, the completion adds an edge of the other. Each kid adds at most one ear, and
reached sets only grow, so the property of a kid persists.
\end{proof}

\paragraph{Second stage.} Let $R_1$ be the reached set after the first stage. The \emph{class}
of an ear $E$ is $\mathrm{cl}(E)=\min\{3,q\}$, where $q$ is the number of kids of type (P) in its
interior. The second stage maintains a list $L=(E_1,\dots,E_\ell)$ of ears, each with a class
and a \emph{mark}, a kid of type (P); we write $L_j$ for its first $j$ entries and $R(L_j)$ for
$R_1$ together with the interiors of $E_1,\dots,E_j$. Let $E$ be an ear relative to $R(L)$, of
class $c$, with ends $a$ and $b$. The \emph{tests} are:
\begin{enumerate}[label=(T\arabic*)]
\item\label{it:blk-t1} some ear of $L$ has class less than $c$; it \emph{fires} at the first
  such ear;
\item\label{it:blk-t2} $c\le2$ and some ear of $L$ of class $c$ has its mark at $a$ or $b$; it
  fires at the first such ear;
\item\label{it:blk-t3} $c=1$ and both $a$ and $b$ are marks of ears of $L$ of class $2$; it
  fires at the first ear of class $2$ whose mark is $a$ or $b$.
\end{enumerate}
If a test fires at $E_{j+1}$, the algorithm discards $E_{j+1},\dots,E_\ell$, replacing $L$ by
$L_j$, and replaces $E$ by its extension back to $R(L_j)$ (\cref{lem:blk-extend} with
$R'=R(L_j)$ and $R=R(L)$; here $L\ne\emptyset$, so $R(L)\ne\{\rho\}$). \emph{Settling} $E$
applies the first test that applies, as long as one does. The second stage starts with the empty
list and, as long as some kid of type (P) is unreached, takes the first such kid $w$, turns at $w$
through its compatible pairs (\cref{lem:blk-turn}), settles the ear, and appends it with its
class and the mark $w$.

Call $L$ \emph{good} if every $E_i$ satisfies, with respect to $L_{i-1}$:
\begin{enumerate}[label=(G\arabic*)]
\item\label{it:blk-g1} $E_i$ is an ear relative to $R(L_{i-1})$, and $1\le\mathrm{cl}(E_i)\le
  \mathrm{cl}(E_k)$ for every $k<i$;
\item\label{it:blk-g2} its mark $w$ is in its interior, and $E_i$ contains $e,w,e'$ as
  consecutive nodes for a compatible pair $\{e,e'\}$ of $w$;
\item\label{it:blk-g3} if some $E_k$, $k<i$, of class at most $2$ has its mark at an end of
  $E_i$, then $\mathrm{cl}(E_k)=2$ and $\mathrm{cl}(E_i)=1$;
\item\label{it:blk-g4} if $\mathrm{cl}(E_i)=1$, the ends of $E_i$ are not both marks of earlier
  ears of class $2$.
\end{enumerate}
The interiors of the ears of $L$ are disjoint and outside $R_1$, so the marks are distinct.

\begin{lemma}[Settling]\label{lem:blk-settle}
Assume that $S$ is $2$-connected. Let $L$ be good, $w$ an unreached kid of type (P), and $E$ an
ear relative to $R(L)$ that contains $e,w,e'$ consecutively for a compatible pair $\{e,e'\}$ of
$w$. Settling $E$ stops after at most $\ell=|L|$ firings, with a prefix $L'$ of $L$ and an ear
$E'$ relative to $R(L')$ such that $L'$ followed by $E'$ with mark $w$ is good, and the class of
$E'$ is larger than the class of every discarded ear.
\end{lemma}

\begin{proof}
Every firing shortens the list, so there are at most $\ell$ of them, and each extension exists
by \cref{lem:blk-extend}. Every extension contains the previous ear, hence the nodes $e,w,e'$,
and its interior contains every node of the previous ear outside the new reached set. So the
interior always contains $w$, which is unreached, and the class never decreases and is at least
$1$. When no test applies, \ref{it:blk-g1} holds because \ref{it:blk-t1} does not apply,
\ref{it:blk-g2} by the above, \ref{it:blk-g4} because \ref{it:blk-t3} does not apply, and
\ref{it:blk-g3} because an earlier ear $E_k$ of class at most $2$ with its mark at an end has
class at least $c=\mathrm{cl}(E')$ by \ref{it:blk-g1}, and class exactly $c\le2$ is excluded
since \ref{it:blk-t2} does not apply.

Consider one firing at $E_{j+1}$ on an ear $E$ of class $c$; we show that the extension has a
class larger than that of every discarded ear, which suffices since classes do not decrease. If
\ref{it:blk-t1} fires, the discarded ears have class less than $c$, as classes are nonincreasing
along $L$. If \ref{it:blk-t2} fires, the discarded ears have class at most $c$, and the end of
$E$ that is the mark of $E_{j+1}$ lies in the interior of $E_{j+1}$, hence outside $R(L_j)$; it
joins the interior of the extension, together with the $c$ kids of type (P) of the interior of
$E$, so the extension has class at least $c+1$. If \ref{it:blk-t3} fires, both ends of $E$ are
marks of ears among $E_{j+1},\dots,E_\ell$, so both join the interior of the extension, whose
class is then $3$, while the discarded ears have class at most $2$.
\end{proof}

\begin{lemma}[Second stage]\label{lem:blk-stage2}
If $S$ is $2$-connected, the second stage ends after at most $(p+1)^3-1$ rounds with a good list
and with every kid of type (P) reached.
\end{lemma}

\begin{proof}
Each round appends a settled ear, and the list stays good by \cref{lem:blk-turn} and
\cref{lem:blk-settle}. In a good list the interiors are disjoint and each contains a kid of
type (P), so the list has at most $p$ ears. Let $\phi(L)=\sum_{E\in L}(p+1)^{\mathrm{cl}(E)-1}$.
Then $\phi(L)\le p(p+1)^2<(p+1)^3$. A round that keeps a prefix $L'$ and appends an ear of class
$c$ changes $\phi$ by $(p+1)^{c-1}$ minus the contribution of the discarded ears; these are at most
$p$ ears of class at most $c-1$, so they contribute at most $p(p+1)^{c-2}<(p+1)^{c-1}$ (and nothing
if $c=1$). So $\phi$ increases in every round, and there are fewer than $(p+1)^3$ rounds. The
stage ends only when every kid of type (P) is reached.
\end{proof}

The ears appended later can only destroy what an ear of class $1$ or $2$ gains through its mark,
and the tests limit this. Call an ear $E$ of a good list $L$ a \emph{survivor} if it has class at
most $2$ and its mark is not an end of any ear of $L$. Let $t$ be the number of kids $w$ of type
(P) whose reached edges are exactly the two edges of a compatible pair of $w$.

\begin{lemma}[Counting the ears]\label{lem:blk-count}
Let $L$ be a good list, with $\sigma$ survivors, $\sigma_2$ of them of class $2$, and let $t$ be
taken with respect to $R(L)$. Then
\[
  3|L|+2\sigma_2\le\sum_{E\in L}\mathrm{cl}(E)+3\sigma,\qquad\sum_{E\in L}\mathrm{cl}(E)\le p,
  \qquad\sigma\le t,
\]
and hence $3|L|\le p+3t$.
\end{lemma}

\begin{proof}
The first inequality holds for the empty list; we show that it is preserved when an ear $E$ of
class $c$ is appended to a good list. The mark of $E$ lies in its interior, which is outside the
reached set before $E$, so it is an end of no ear; thus $E$ is a survivor if $c\le2$. An earlier
survivor stops being one exactly when its mark is an end of $E$; by \ref{it:blk-g3} this
happens only if $c=1$ and the survivor has class $2$, and by \ref{it:blk-g4} and the
distinctness of marks for at most one survivor. If $c=3$, the left side grows by $3$ and so does
the right side. If $c=2$, the left side grows by $3+2$, and the right side by $2+3$. If $c=1$ and
$\kappa\le1$ survivors of class $2$ are lost, the left side grows by $3-2\kappa$ and the right
side by $1+3(1-\kappa)$, which is at least as much.

The second inequality holds since the interiors are disjoint and each class is at most the
number of kids of type (P) in the interior. For the third, the marks of survivors are distinct
kids of type (P); let $E$ be a survivor with mark $w$, which by \ref{it:blk-g2} lies in its
interior between the two edges $e,e'$ of a compatible pair. Let $f$ be a reached edge at $w$. It
is not in $R_1$, which is closed and does not contain $w$, so it lies in the interior of some ear
$E_k$ of $L$, where its two neighbors are its ends; so $w$ lies on $E_k$. As $w$ is in the
interior of $E$ and is an end of no ear, $E_k=E$, and $f$ is a neighbor of $w$ on $E$, which
occurs only once on $E$; so $f\in\{e,e'\}$. Hence $w$ is counted in $t$.
\end{proof}

\begin{lemma}[The reached set]\label{lem:blk-reach}
If $S$ is $2$-connected or $s=p=0$, the two stages produce a reached set $R$ by adding $r$ ears
to $\{\rho\}$, such that every kid of type (S) is reached with an edge of each of its sides,
every kid of type (P) is reached, and
\[ 3r\le3s+p+3t. \]
If $R$ has $m$ reached kids, it has $m+r$ reached edges. If $s=p=0$, then $R=\{\rho\}$ and
$r=0$.
\end{lemma}

\begin{proof}
If $s=p=0$, neither stage adds an ear. Otherwise $S$ is $2$-connected, and the claims follow from
\cref{lem:blk-stage1,lem:blk-stage2,lem:blk-count,lem:blk-ear}, with at most $s$ ears in the first
stage and $|L|$ in the second.
\end{proof}

By \cref{lem:blk-sq}, the hypothesis of \cref{lem:blk-reach} always holds: if $S$ is not
$2$-connected, the only kid has type (A).

\subsection{The groups}\label{sec:blk-groups}

Let $R$ be the reached set of \cref{lem:blk-reach}, $K$ the set of reached kids, $m=|K|$, and
$E_R$ the set of reached edges. Every reached edge joins two reached members.

\paragraph{The spanning tree and the forest.} As $R$ is $2$-connected, $S[R]-\rho$ is connected,
so the reached edges between reached kids connect $K$; let $T_R$ be a spanning tree of $K$ made
of such edges, with $m-1$ edges if $m\ge1$. The \emph{forest} is grown from the reached members:
as long as some kid is not in it, add an unreached kid $y$ together with a block edge $f_y$ from
$y$ to a member already in the forest. Since $Q$ is connected, every unreached kid is added. Each
unreached kid $y$ has an \emph{anchor}, the reached member at the root of its tree, and if the
anchor is the parent, the \emph{top} of $y$ is the kid of its tree whose edge goes to the parent.
By \cref{lem:blk-reach}, every unreached kid has type (A).

\paragraph{The parts.} For a reached kid $x$, let $Y_x$ be the set of unreached kids anchored at
$x$, $F_x=\sum_{y\in Y_x}(Z(r_y)+2f_y)$, and $W'_x=W_x\cup\bigcup_{y\in Y_x}W_y$. Call $x$
\emph{marked} if it has type (P) and its reached edges are exactly the two edges of a compatible
pair. The \emph{part} $N'_x$ is obtained from $N=N(r_x)$ as follows.
\begin{enumerate}[label=(\alph*)]
\item Keep the incidences along reached edges and delete the others; delete their names from every
  clause and XOR term of the rules, which amounts to evaluating the rules with their bits set to
  $0$.
\item If $x$ is marked, lower the coefficient of its first kept incidence by $1$, to $-1$.
\item Add $|F_x|$ to the constant and a rule with an empty guard that adds $F_x$.
\end{enumerate}
The auxiliary multigraph and the auxiliary edges do not change. Let $\mathrm{sl}_x$, the
\emph{slack} of $x$, be $0$ for type (A), $\frac23$ for type (S), and $\frac29$ or $\frac29+\frac23$
for type (P), according to whether $x$ is unmarked or marked.

\begin{lemma}[Parts]\label{lem:blk-part}
For every reached kid $x$: $N'_x$ is sound on $W'_x$, its incidences are valid for $W'_x$, the
multigraph $H(N'_x)$ is connected and $\bar H(N'_x)$ has no bridges, and
\[
  \val(N'_x)-|F_x|+\tfrac43+\mathrm{sl}_x\le\eff(r_x),
\]
with equality if $x$ has type (S) or (P).
\end{lemma}

\begin{proof}
\emph{Soundness.} Let $y$ be an even selection of $N'_x$, and let $\bar y$ agree with $y$ except
that it is $0$ on the deleted incidences. Deleted incidences are not selected, so $\bar y$ is even
for $N$, and $R_{N'_x}(y)=R_N(\bar y)+F_x$. The multiset $F_x$ is inside $W'_x$, as the forest
edge $f_y$ joins $V_y$ to the actual vertices of a member of the tree of $y$ or of $x$; it connects
every $W_y$, $y\in Y_x$, to the member above it; and it is even at every vertex, since each
$Z(r_y)$ is even on $W_y$ and inside it. With the soundness of $N$ on $W_x$, $R_{N'_x}(y)$ is a
multiset inside $W'_x$ that connects $W'_x$, and a vertex of $W'_x$ is odd in it exactly when it
is a vertex of $W_x$ at which an odd number of kept incidences are selected. For the size,
$|R_N(\bar y)|\le\cost_N(\bar y)$, and $\cost_{N'_x}(y)=\cost_N(\bar y)+|F_x|$ unless $x$ is
marked and its first kept incidence $j$ is selected, in which case it is one less. Then the
single auxiliary vertex of $N$ forces the other kept incidence $j'$ to be selected, and
$\{j,j'\}$ is a compatible pair; so $\bar y$ selects exactly $j$ and $j'$ among the incidences,
and $|R_N(\bar y)|\le c_0(N)-1=\cost_N(\bar y)-1$ by \cref{def:blk-result}(P). The kept incidences
run along reached edges from $V_x$ to reached members other than $x$, hence out of $W'_x$.

\emph{Bridges.} $H(N)$ is connected: it is bridgeless for type (A), a single edge for type (S)
and a single vertex for type (P). As $x$ has at least two reached edges, it keeps at least two
incidences, so the new vertex $z$ of the closure has degree at least two, and every closure edge
$a_jz$ lies on a cycle through another closure edge and a path of $H(N)$. An auxiliary edge lies
on a cycle of $H(N)$ for type (A); for type (S), both sides have a reached edge
(\cref{lem:blk-reach}), so both ends of the auxiliary edge are attachments of kept incidences,
and the edge lies on a triangle through $z$; type (P) has no auxiliary edge.

\emph{Value.} Deleting incidences of nonnegative coefficients does not increase the value, so
$\val(N'_x)-|F_x|\le\val(N)-\frac23[x\text{ marked}]$, with equality for types (S) and (P), whose
incidence coefficients are $0$. For type (A), $\val(N)+\frac43\le\beta(r_x)=\eff(r_x)$. For type
(S), $\val(N)=c_0(N)-\frac23$ and $c_0(N)-\frac23+\frac43+\frac23=\beta(r_x)$. For type (P),
$\val(N)=c_0(N)$ and $c_0(N)+\frac43+\frac29=c_0(N)+\frac53-\frac19=\eff(r_x)$; a marked kid loses
$\frac23$ in value and gains $\frac23$ in slack.
\end{proof}

\paragraph{The variable group.} If $K\ne\emptyset$, glue the parts $N'_x$, $x\in K$, with their
pieces $W'_x$ by the standard gluing of \cref{def:blk-glue}, with $\mathcal G$ the set of
reached edges between two reached kids and the reserved edges $\mathcal S=T_R$. The result
$N^\star$, with $U^\star=\bigcup_{x\in K}W'_x$, is the network of the \emph{variable group}
$\gamma^\star$. Its links are the
kept incidences along reached edges at the parent.

\begin{lemma}[The variable group]\label{lem:blk-var}
If $K\ne\emptyset$, the gluing is well defined, $\gamma^\star$ is a valid variable group at $P$
whose links are block edges, and
\[
  \val(N^\star)=\sum_{x\in K}\val(N'_x)+\tfrac23\bigl(|\mathcal G|+m-1\bigr).
\]
\end{lemma}

\begin{proof}
The pieces $W'_x$ are disjoint, the auxiliary multigraphs are disjoint, and the names are
distinct, by \cref{def:blk-blockin}. A reached edge between two reached kids carries the kept
incidences of both. Every other host edge carries at most one kept incidence: the incidences of a
kid lie on distinct host edges, and a host edge with kept incidences of two parts joins their
ports, so it is a reached edge between two reached kids. The reserved edges
connect the parts, so $N^\star$ is sound on $U^\star$ by \cref{lem:blk-glue}(c), with the stated
value. The links are the kept incidences along reached edges between a reached kid and the
parent: they are block edges from $U^\star$ to $P$, valid for $U^\star$, and there is at least
one, since $\rho$ has a neighbor in the connected set $R\ne\{\rho\}$.

$H(N^\star)$ is connected, since every $H(N'_x)$ is and the glued edges connect $K$. Its closure
$\bar H(N^\star)$ is bridgeless by \cref{lem:blk-gluebridge}: the closures of the parts have no
bridges by \cref{lem:blk-part}, $\bar H(N^\star)$ is connected, and for every $x\in K$, two
vertices of $\bar H(N^\star)$ outside $H(N'_x)$ are joined avoiding it. For the last point, map a
path of $S[R]-x$ to $\bar H(N^\star)$: a reached kid $x'\ne x$ to the connected multigraph
$H(N'_{x'})$, the parent to the new vertex $z$, an edge between two reached kids to its glued
auxiliary edge, and an edge between a reached kid and the parent to the closure edge of its link.
Since $S[R]-x$ is connected, this joins any two vertices outside $H(N'_x)$.
\end{proof}

\paragraph{The fixed groups.} For every top $t$, let $Y_t$ be the set of unreached kids with top
$t$, $U_t=\bigcup_{y\in Y_t}W_y$ and $\mathrm{fix}_t=\sum_{y\in Y_t}(Z(r_y)+2f_y)$.

\begin{lemma}[Fixed groups]\label{lem:blk-fix}
For every top $t$, $(U_t,\mathrm{fix}_t)$ is a valid fixed group at $P$ of charge
$\sum_{y\in Y_t}(|Z(r_y)|+2)$.
\end{lemma}

\begin{proof}
Each $Z(r_y)$ is inside $W_y$, connects it and is even there. The forest edge $f_y$ joins $V_y$
to the actual vertices of the next member towards the parent, which is in $Y_t$ or, for $y=t$,
the parent; so every edge has an end in $U_t$ and both ends in $U_t\cup P$, the multiset connects
$U_t$, is even everywhere, and $f_t$ has an end in $P$.
\end{proof}

\subsection{The charges}\label{sec:blk-charge}

\begin{proof}[Proof of \cref{lem:block}]
The algorithm computes $Q$ and $S$, runs the two stages, and returns the variable group if
$K\ne\emptyset$ together with the fixed groups of all tops. The groups are valid by
\cref{lem:blk-var,lem:blk-fix}, which is \ref{it:blk-valid}; their sets partition the pieces,
since every kid is reached, anchored at a reached kid, or anchored at the parent with a unique
top, which is \ref{it:blk-part}; and the links are block edges, which is \ref{it:blk-links}. If
every kid has type (A), then $s=p=0$, no ear is added, $K=\emptyset$, and all groups are fixed,
which is \ref{it:blk-allA}. The variable group uses as auxiliary names the names of the kids'
auxiliary edges and the names of the glued edges, which are incidence names of the kids, and its
links are not glued. Its auxiliary multigraph is the disjoint union of the multigraphs
$H(N(r_x))$, $x\in K$, whose vertices are named after vertices of $W_x\subseteq U^\star$. Its
constant is the sum of the constants of the kids' networks plus an integer, and its incidence
coefficients are those of the kids' networks or $-1$; so they are multiples of $\frac13$ if those
of the kids are.

For \ref{it:blk-charge}, let $r$ be the number of ears, and let $\bar K$ be the set of unreached
kids. Every unreached kid $y$ has type (A), so $|Z(r_y)|+2\le\beta(r_y)=\eff(r_y)$, and each
$y\in\bar K$ contributes $|Z(r_y)|+2$ either to some $|F_x|$ or to a fixed group. If
$K=\emptyset$, all groups are fixed and the total charge is
$\sum_{y\in\bar K}(|Z(r_y)|+2)\le\sum_x\eff(r_x)$. Otherwise every reached edge either joins
two reached kids or is a link, so by \cref{lem:blk-reach} the variable group has
$\ell=m+r-|\mathcal G|$ links, and by \cref{lem:blk-var,lem:blk-part}
\[
  \chg(\gamma^\star)=\sum_{x\in K}\val(N'_x)+\tfrac23\bigl(|\mathcal G|+m-1+\ell+1\bigr)
  \le\sum_{x\in K}\Bigl(\eff(r_x)-\tfrac43-\mathrm{sl}_x+|F_x|\Bigr)+\tfrac23(2m+r).
\]
Adding the fixed groups,
\[
  \sum_\gamma\chg(\gamma)\le\sum_x\eff(r_x)+\tfrac23r-\sum_{x\in K}\mathrm{sl}_x .
\]
Every kid of type (S) or (P) is reached, so $\sum_{x\in K}\mathrm{sl}_x=\frac23s+\frac29p+\frac23t$,
where $t$ is the number of marked kids, which is the number $t$ of \cref{lem:blk-reach}. Hence
\[
  \sum_\gamma\chg(\gamma)\le\sum_x\eff(r_x)+\tfrac23(r-s-t)-\tfrac29p\le\sum_x\eff(r_x),
\]
because $3r\le3s+p+3t$. Finally $\sum_x\eff(r_x)=\sum_x\beta(r_x)-\frac p9$ by definition.
\end{proof}

The proof shows where the constants come from. In the total, every reached kid costs the value
of its part plus $\frac43$, and every ear costs $\frac23$. A kid of type (S) has budget
$c_0+\frac43$ and costs $(c_0-\frac23)+\frac43$, which leaves $\frac23$ for an ear. A kid of type
(P) has budget $c_0+\frac53$ and costs $c_0+\frac43$; of the difference $\frac13$, $\frac19$
remains in its effective budget and $\frac29$ pays for a third of an ear, and the part of a
marked kid is $\frac23$ cheaper, which pays for a whole ear. The tests of the second stage,
including \ref{it:blk-t3}, make the counting of \cref{lem:blk-count} work.

\subsection{Running time and safeguards}\label{sec:blk-time}

The block multigraph and its subdivision are computed directly. The first stage makes at most
$s$ turns or completions; a turn tries the given pairs in order, each with one call to the
algorithm of \cref{thm:paths}\ref{it:prelim-paths-alg} for $k=2$, and a completion or an
extension makes one call. The algorithm bounds the second stage by $(p+1)^3+1$ rounds and each
settling by $|L|+1$ steps; by \cref{lem:blk-settle,lem:blk-stage2} these bounds are never
reached on block inputs. The tree, the forest, the parts
and the gluing take polynomial time in the size of the input. The join algorithm is not used.

Two safeguards make the running time polynomial on every input, not only on block inputs, and
change nothing on block inputs. First, every path returned by the disjoint-paths algorithm is
\emph{cleaned}: restricted to the nodes of the queried graph and the sources, with repetitions
removed. A correct answer is unchanged by this, so the cleaned algorithm is again an algorithm
for \cref{thm:paths}\ref{it:prelim-paths-alg}; and on every input every route has no repeated
node and lies among the queried nodes and the sources, which bounds the length of every ear, and
hence of all lists, by the size of $S$. Second, the algorithm first checks that the block edges
are distinct and that in every kid's network the lists of names, coefficients and attachments
have matching lengths and the incidence names are distinct, and returns no group otherwise; block
inputs pass the check. When all kids have type (A), no ear is grown and no path is computed, and
every group is fixed. Finally, the parts reuse the kids' networks, with names deleted from rules,
and the gluing and the fixed groups add objects of size polynomial in the host and the block.
Gluing writes the attachments of the two incidences along a glued edge into the auxiliary
multigraph, one level of framing deeper than in the attachment lists; the weight sixteen on the
attachment lists in the measure of \cref{lem:block} pays for this, and constants in $\frac13\Z$
keep the sums of constants short. This gives the additive bound of \cref{lem:block}, which is
what keeps the sizes polynomial along the tree of blocks (\cref{sec:mass1-time}).

\section{Closing a circle with attached groups}\label{sec:ring}

This section treats a unit whose walk is a simple cycle $Q$ of length $k\ge4$, together with the
groups attached to it by the rounding of its child blocks (\cref{lem:block}). Let $W$ be the set
of vertices of the cycle and of the groups, and $F$ the total charge of the groups. The
\emph{generic network}, the circle network of $Q$ combined with the groups, has value
$\frac43k+F-\frac43$ (\cref{lem:ring-generic}), as a result of type (A) with budget
$\frac43k+F$ requires. The difficulty is the closed solution, which must have size at most
$\frac43k+F-2$.

We first simplify the groups (\cref{sec:ring-simplify}): groups using one site of the cycle are
fixed, groups using two sites become \emph{binary links}, and cycles of binary links are fixed;
the charge does not increase. With at least three used sites, a closed solution of the right size
comes from the $2/3$ theorem applied to a \emph{connector network} (\cref{lem:ring}). With at most
two used sites, the best closed solution is explicit and has an integer size $C$. Either $C$ is
small enough, or the configuration lies in one of a few rows (\cref{lem:twosite}). In the rows
with $k\ge6$ we produce a result of type (S) instead (\cref{lem:ring-far}). In the rows with
$k\le5$ we record exact costs, and the port test (\cref{lem:porttest}) turns them into savings
when the graph is reduced. \Cref{thm:ring-outcome} collects what the ring algorithm guarantees.

\paragraph{Conventions.} The host $\Gh$ is a loopless multigraph; in \cref{sec:mass1} it is the
input graph with the artificial edges added. Networks, selections, costs, values, soundness,
results of types (A), (S) and (P), budgets, groups, charges and combining are as in
\cref{def:network,def:blk-result,def:blk-group} and \cref{sec:mass1-combine}. For a network $N$
we write $H(N)$ for its auxiliary multigraph, $c_0(N)$ for its constant, $\cost_N(\sigma)$ for the
cost of a selection $\sigma$, $\val(N)$ for its value, and $\real_N(\sigma)$ for the partial
solution of $\Gh$ realized by $\sigma$. We identify a selection with the set of auxiliary edges
and incidences it selects. For a variable group $\gamma$, $N_\gamma$ is its network, its links
are the incidences of $N_\gamma$, $c_j$ is the coefficient of the link $j$, and the
\emph{closing graph} $\hat H(\gamma)$ is $H(N_\gamma)$ with one new vertex joined to the
attachment of every link. By validity $H(N_\gamma)$ is connected and $\hat H(\gamma)$ is
bridgeless. For partial solutions (multisets of host edges) we use \emph{inside}, \emph{links},
\emph{connects}, normalization and the exact costs $c_W(X)$ of \cref{sec:red}; they make sense
in multigraphs. A partial solution \emph{attaches} a set $U$ to a set $V$ if its support links every
vertex of $U$ to a vertex of $V$. All networks below take their fresh signal names from the tag of
the input and name their auxiliary vertices after vertices of the piece, as admissibility requires
(\cref{sec:mass1-contracts}); we do not mention names again.

\subsection{Ring inputs and attached realizations}\label{sec:ring-input}

\begin{definition}[Ring inputs]\label{def:ring-input}
A \emph{ring input} consists of a cycle $Q$ of $\Gh$, given by its vertices $z_0,\dots,z_{k-1}$
and its edges $c_0,\dots,c_{k-1}$, where $c_i$ joins $z_i$ and $z_{i+1}$; a list $I$ of
incidences, each an edge of $\Gh$ from a \emph{port} to a \emph{far end}; a list $\Gamma$ of
groups; and a tag. Its \emph{piece} is $W=V(Q)\cup\bigcup_{\gamma\in\Gamma}U(\gamma)$, its
\emph{charge} is $F=\chg(\Gamma)$, and $P$ is the set of ports of the incidences of $I$. The input
is \emph{valid} if
\begin{enumerate}[label=(\roman*)]
\item $k\ge4$, the vertices $z_i$ are distinct, and the edges $c_i$ are distinct;
\item every group of $\Gamma$ is valid at $V(Q)$ (\cref{def:blk-group}), and the sets
  $V(Q)$ and $U(\gamma)$, $\gamma\in\Gamma$, are pairwise disjoint;
\item the edges of $I$ are distinct, each goes from a port in $V(Q)$ to a far end outside $W$,
  and every edge of $\Gh$ with exactly one end in $W$ is in $I$;
\item the auxiliary vertices of every variable group are named after its own vertices, and the
  auxiliary names of the variable groups are distinct and differ from the fresh names of the tag,
  from the names of all links and from the names of the incidences of $I$.
\end{enumerate}
\end{definition}

Indices of the $z_i$ and $c_i$ are taken modulo $k$. The elements of $\Z_k$ are called
\emph{positions}; when we speak of the order of positions, of the least element $\min R$ of a set
$R$ of positions, or of positions ``at most $i$'', we compare them as the integers
$0,\dots,k-1$. For $v\in V(Q)$, $\pos(v)$ is its position. The \emph{site} of a link is the
position of its far end, and the \emph{sites} of a variable group are those of its links. In
\cref{sec:mass1-menu}, the ring input of a unit whose walk is a cycle consists of the cycle, the
outer incidences of its piece, the groups waiting at the unit and the tag of the unit; it is
valid when the groups are admissible.

For a variable group $\gamma$, a selection $\sigma$ of $N_\gamma$, a link $d$ of $\gamma$ (the
\emph{designated} link) and a flag $\pi\in\{0,1\}$, the \emph{attached realization} is
\[
  R_\gamma(\sigma;d,\pi)=\real_{N_\gamma}(\sigma)+\sum_{j\in\sigma\text{ a link}}j
  +2\,[\pi=1\text{ and }d\notin\sigma]\,d .
\]
The \emph{provision} of $d$ is \emph{used} if $\pi=1$ and $d\notin\sigma$: as in combining
(\cref{def:mass1-combine}), it pays for two copies of the designated link when that link is not
selected. Let $\lambda_\gamma(\sigma)$ be the number of selected links.

\begin{lemma}[Attached realizations]\label{lem:ring-attach}
Let $\gamma$ be a variable group valid at $V(Q)$, $\sigma$ an even selection of $N_\gamma$, and
$R=R_\gamma(\sigma;d,\pi)$.
\begin{enumerate}[label=(\alph*)]
\item $R$ is inside $U(\gamma)\cup V(Q)$, and $|R|\le\cost_{N_\gamma}(\sigma)+\lambda_\gamma(\sigma)
  +2[\text{the provision is used}]$.
\item $R$ has even degree at every vertex of $U(\gamma)$; at $v\in V(Q)$ its degree has the parity
  of the number of selected links with far end $v$.
\item $R$ connects $U(\gamma)$. If the provision is used or some link is selected, $R$ attaches
  $U(\gamma)$ to $V(Q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By soundness of $N_\gamma$ on $U(\gamma)$, the partial solution $\real_{N_\gamma}(\sigma)$ is inside
$U(\gamma)$, connects $U(\gamma)$, has size at most $\cost_{N_\gamma}(\sigma)$, and is odd exactly
at the ports where an odd number of selected links start. Every link goes from its port in
$U(\gamma)$ to its far end in $V(Q)$. Adding each selected link once makes every vertex of
$U(\gamma)$ even and adds one to the degree of $v\in V(Q)$ for each selected link ending at $v$;
the two copies of $d$ change no parity. A selected link, or the doubled designated link, joins
the connected set $U(\gamma)$ to $V(Q)$.
\end{proof}

\subsection{Partial solutions on the circle}\label{sec:ring-circle}

Fix a valid ring input. For $c\colon\Z_k\to\N$ let $Q[c]$ be the partial solution with $c(i)$
copies of $c_i$. It is inside $V(Q)$, $|Q[c]|=\sum_ic(i)$, the degree of $z_i$ is $c(i)+c(i-1)$,
and $Q[c]$ connects $V(Q)$ if $c(i)=0$ for at most one $i$.

A set $J\subseteq\Z_k$ stands for the circle edges $c_i$, $i\in J$; we write
$\bar J=\Z_k\setminus J$ and let $\odd(J)$ be the set of positions $i$ with $[i\in J]\ne[i-1\in J]$,
the positions of the odd vertices of these edges. Thus $\odd(\bar J)=\odd(J)$, and $|\odd(J)|$ is
even. For an even set $Y\subseteq\Z_k$, the \emph{join} $\jn(Y)$ is the set of positions $i$ such
that an odd number of elements of $Y$ are at most $i$. For $\Omega\subseteq J$ let $Q[J;\Omega]$
be $Q[c]$ with $c=2$ on $J\setminus\Omega$, $c=0$ on $\Omega$ and $c=1$ on $\bar J$. We use four
such partial solutions.
\begin{itemize}
\item $Q_1(J)=Q[J;\{\min J\}]$ for $J\ne\emptyset$, and $Q_1(\emptyset)=Q[\emptyset;\emptyset]$,
  the cycle once.
\item $Q_{\min}(J)=Q_1(J)$ if $2|J|\le k$, and $Q_{\min}(J)=Q_1(\bar J)$ otherwise.
\item $Q-c_q=Q[\{q\};\{q\}]$, the cycle without $c_q$.
\item Two positions $s_1<s_2$ split $\Z_k$ into the \emph{arcs} $\Lambda_1=\{s_1,\dots,s_2-1\}$ and
  $\Lambda_2=\Z_k\setminus\Lambda_1$; the edges of $\Lambda_1$ form the path of $Q$ from $z_{s_1}$
  to $z_{s_2}$ through increasing positions. A set $R$ \emph{meets both arcs} if it meets
  $\Lambda_1$ and $\Lambda_2$, and then $Q_2(R)=Q[R;\{\min(R\cap\Lambda_1),\min(R\cap\Lambda_2)\}]$.
\end{itemize}

\begin{lemma}[Joins and partial solutions on the circle]\label{lem:ring-circle}
Let $J,R\subseteq\Z_k$, and let $Y\subseteq\Z_k$ be even.
\begin{enumerate}[label=(\alph*)]
\item $\odd(\jn(Y))=Y$, and $\jn(Y)$ and its complement are the only sets $J$ with $\odd(J)=Y$.
\item $Q[J;\Omega]$ has odd vertices $\{z_i:i\in\odd(J)\}$ and size $k+|J|-2|\Omega|$.
\item $Q_1(J)$ and $Q_{\min}(J)$ have odd vertices $\{z_i:i\in\odd(J)\}$ and connect $V(Q)$. Let
  $\mu=\min(|J|,k-|J|)$. Then $|Q_{\min}(J)|=k+\mu-2$ if $\mu\ge1$ and $|Q_{\min}(J)|=k$ if
  $\mu=0$. In particular $|Q_{\min}(J)|\le k$ if $k\le5$.
\item $Q-c_q$ has odd vertices $z_q,z_{q+1}$, size $k-1$, and connects $V(Q)$.
\item If $R$ meets both arcs of $s_1<s_2$, then $Q_2(R)$ has odd vertices
  $\{z_i:i\in\odd(R)\}$ and size $k+|R|-4$, and $Q_2(R)+F_0$ connects $V(Q)$ for every partial
  solution $F_0$ whose support links $z_{s_1}$ and $z_{s_2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $i\ge1$, the sets of elements of $Y$ at most $i$ and at most $i-1$ differ by $Y\cap\{i\}$,
so $[i\in\jn(Y)]\ne[i-1\in\jn(Y)]$ if and only if $i\in Y$. For $i=0$, $[0\in\jn(Y)]=[0\in Y]$,
and $k-1\notin\jn(Y)$ since $|Y|$ is even. If $\odd(J)=\odd(J')$, then the edges of $J\triangle
J'$ have no odd vertex; the only such edge sets of a cycle are $\emptyset$ and $\Z_k$.

(b) The multiplicity of $c_i$ is odd exactly for $i\in\bar J$, so $z_i$ is odd if and only if
$i\in\odd(\bar J)=\odd(J)$. The size is $2(|J|-|\Omega|)+(k-|J|)$.

(c) By (b) and $\odd(\bar J)=\odd(J)$, both have the stated odd vertices, and they have at most
one edge of multiplicity zero, so they connect $V(Q)$. $Q_{\min}(J)=Q_1(J_0)$ for the one of
$J,\bar J$ with $|J_0|=\mu$, which gives its size. If $k\le5$ then $\mu\le2$.

(d) follows from (b).

(e) The odd vertices and the size follow from (b). The two omitted edges lie in different arcs,
so the cycle without them consists of two paths, one through $z_{s_1}$ and one through $z_{s_2}$,
and all other edges have positive multiplicity; $F_0$ joins the two paths.
\end{proof}

\paragraph{The circle network.} For a list $I'$ of incidences of $\Gh$ along distinct edges,
with ports in $V(Q)$ and far ends outside $V(Q)$, the \emph{circle network} $N_Q(I')$ is the
circle network of \cref{lem:blk-circle} for the closed walk $z_0,\dots,z_{k-1}$ with steps
$c_0,\dots,c_{k-1}$ and the incidences $I'$, with fresh names from the tag of the input. Its
auxiliary multigraph is the cycle $\kappa_0\cdots\kappa_{k-1}$ on the positions, with edges
$e_i=\kappa_i\kappa_{i+1}$ of coefficient $\frac4k-1$; as the vertices of $Q$ are distinct, an
incidence with port $p$ is attached at $\kappa_{\pos(p)}$, with coefficient $0$; and its constant
is $2k-4$. For a selection $\sigma$ let $J(\sigma)=\{i:e_i\notin\sigma\}$ be the set of
\emph{missing} circle edges.

\begin{lemma}[The circle network]\label{lem:ring-circlenet}
$N_Q(I')$ is a well-formed network sound on $V(Q)$, its auxiliary multigraph is bridgeless, and
$\val(N_Q(I'))=\frac43k-\frac43$. For every selection $\sigma$, even or not,
$\cost(\sigma)=k+(1-\frac4k)|J(\sigma)|$, the realization of $\sigma$ is $Q_{\min}(J(\sigma))$, and
$|Q_{\min}(J(\sigma))|\le\cost(\sigma)$.
\end{lemma}

\begin{proof}
The names are distinct since the edges of $I'$ are and the circle names are fresh. Everything
else except the form of the realization is \cref{lem:blk-circle}(a),(b). If at least half of
the circle edges are selected, that is, if $2|J(\sigma)|\le k$, the rules use every selected step
once and every missing step twice, except the first missing one, which is not used; this is
$Q_1(J(\sigma))=Q_{\min}(J(\sigma))$. Otherwise they use every missing step once and every
selected step twice, except the first selected one; this is
$Q_1(\overline{J(\sigma)})=Q_{\min}(J(\sigma))$.
\end{proof}

\subsection{Simplifying the groups}\label{sec:ring-simplify}

\begin{definition}[Fixed pieces, binary links and configurations]\label{def:ring-config}
Fix a valid ring input.
\begin{enumerate}[label=(\roman*)]
\item A \emph{fixed piece} attaching $U'\subseteq W$ is a partial solution inside $W$, even
  at every vertex of $W$, that attaches $U'$ to $V(Q)$.
\item A \emph{binary link} $b$ consists of two distinct positions $x_b,y_b$ (its \emph{sites}), a
  set $U_b\subseteq W\setminus V(Q)$, and two partial solutions $m_0(b),m_1(b)$ of sizes
  $C_0(b)>C_1(b)$, such that for $\beta\in\{0,1\}$ the partial solution $m_\beta(b)$ is inside
  $U_b\cup V(Q)$, even at every vertex of $U_b$, odd at $z_i$ exactly when $\beta=1$ and
  $i\in\{x_b,y_b\}$, and attaches $U_b$ to $V(Q)$, and $m_1(b)$ links $z_{x_b}$ and $z_{y_b}$.
  Its \emph{value} is $\val(b)=\frac13(C_0(b)+2C_1(b))$, the cost $C_0-(C_0-C_1)y$ at
  $y=\frac23$.
\item A \emph{configuration} $(D,U_D,\mathcal B,\Gamma')$ consists of a fixed piece $D$ attaching
  $U_D$, a list $\mathcal B$ of binary links, and a list $\Gamma'$ of variable groups valid at
  $V(Q)$ with $U(\gamma)\subseteq W$ and at least three sites each, such that $V(Q)$, $U_D$, the
  sets $U_b$ and the sets $U(\gamma)$ cover $W$. Its \emph{charge} is
  $F'=|D|+\sum_{b\in\mathcal B}\val(b)+\chg(\Gamma')$.
\item The \emph{used sites} are the sites of the binary links and of the groups of $\Gamma'$; let
  $u_0<\dots<u_{m-1}$ be the used sites. The \emph{segments} are the pairs $(u_j,u_{j+1})$,
  $j\in\Z_m$, and a binary link \emph{spans} a segment if its sites are the two ends of the
  segment. The configuration is \emph{simplified} if $m\le2$ implies that $\Gamma'=\emptyset$ and
  $|\mathcal B|\le1$, and $m\ge3$ implies that some segment is spanned by no binary link.
\end{enumerate}
\end{definition}

A binary link has two distinct sites and a group of $\Gamma'$ at least three, so $m\ne1$. A fixed
group $\gamma$ of a valid input gives the fixed piece $\mathrm{fix}(\gamma)$ attaching $U(\gamma)$,
of size $\chg(\gamma)$: by validity it is inside $U(\gamma)\cup V(Q)$, even there, connected on
$U(\gamma)$ and has an edge to $V(Q)$. Sums of fixed pieces are fixed pieces, attaching the union
of the attached sets.

\begin{lemma}[Groups at one site]\label{lem:ring-onesite}
Let $\gamma$ be a variable group valid at $V(Q)$ whose designated link $d$ is its first link.
Weight the edges of $\hat H(\gamma)$ by $w$: an auxiliary edge by its coefficient, and a link $j$
by $c_j+1-2[j=d]$. For an edge set $K$ of $\hat H(\gamma)$ let $\sigma_K$ be the selection of
$N_\gamma$ that selects the auxiliary edges and links in $K$. Then
\begin{equation}\label{eq:ring-costid}
  \cost_{N_\gamma}(\sigma_K)+\lambda_\gamma(\sigma_K)+2[d\notin K]=c_0(N_\gamma)+2+w(K),
  \qquad c_0(N_\gamma)+2+\tfrac23w(E)=\chg(\gamma),
\end{equation}
where $E$ is the edge set of $\hat H(\gamma)$. If $K$ is even, then $\sigma_K$ is even and selects
an even number of links. If $K$ is an even set of least weight, then
$|R_\gamma(\sigma_K;d,1)|\le\chg(\gamma)$; if moreover all links of $\gamma$ end at one vertex,
$R_\gamma(\sigma_K;d,1)$ is a fixed piece attaching $U(\gamma)$.
\end{lemma}

\begin{proof}
The cost of $\sigma_K$ is $c_0(N_\gamma)$ plus the coefficients of the auxiliary edges and links in
$K$; adding one per link of $K$ and $2-2[d\in K]$ gives $c_0(N_\gamma)+2+w(K)$. With $L$ links,
$w(E)$ is the sum of all coefficients of $N_\gamma$ plus $L-2$, so
$c_0(N_\gamma)+2+\frac23w(E)=\val(N_\gamma)+\frac23(L+1)=\chg(\gamma)$. At an auxiliary vertex the
edges of $\hat H(\gamma)$ are its auxiliary edges and the links attached there, so evenness of $K$
there is evenness of $\sigma_K$; at the new vertex it says that $K$ contains an even number of
links. Since $\hat H(\gamma)$ is bridgeless, \cref{thm:twothirds}(a) with $D=\emptyset$ gives an
even set of weight at most $\frac23w(E)$, so $w(K)\le\frac23w(E)$, and by
\cref{lem:ring-attach}(a) and \eqref{eq:ring-costid},
$|R_\gamma(\sigma_K;d,1)|\le c_0(N_\gamma)+2+w(K)\le\chg(\gamma)$. If all links end at one vertex
$z$, then by \cref{lem:ring-attach}(b) the realization is even on $U(\gamma)$ and at $z$, and it
has no edge at the other vertices of $W$. It attaches $U(\gamma)$ to $V(Q)$ by
\cref{lem:ring-attach}(c), since either some link is selected or $d\notin K$.
\end{proof}

\begin{lemma}[Groups at two sites]\label{lem:ring-bin}
Let $\gamma$ be a variable group valid at $V(Q)$ whose links end at exactly two vertices: the far
end $z_D$ of its designated link $d$, the first link, and $z_E\ne z_D$. Let $\hat H_2(\gamma)$ be
$H(N_\gamma)$ with two new vertices $\rho,\rho'$, an edge from the attachment of each link $j$ to
$\rho$ if $j$ ends at $z_D$ and to $\rho'$ otherwise, and an edge $f=\rho\rho'$; weight it as in
\cref{lem:ring-onesite}, with $w(f)=0$.
\begin{enumerate}[label=(\alph*)]
\item $\hat H_2(\gamma)$ is bridgeless.
\item For $\beta\in\{0,1\}$ let $K_\beta$ be an even edge set of least weight with
  $[f\in K_\beta]=\beta$, and $m_\beta=R_\gamma(\sigma_{K_\beta};d,1)$. Then
  $|m_0|+2|m_1|\le3\chg(\gamma)$.
\item $m_\beta$ is inside $U(\gamma)\cup V(Q)$ and even on $U(\gamma)$, it is odd at a vertex of
  $V(Q)$ exactly when $\beta=1$ and the vertex is $z_D$ or $z_E$, it attaches $U(\gamma)$ to
  $V(Q)$, and $m_1$ links $z_D$ and $z_E$.
\end{enumerate}
Hence, if $|m_1|<|m_0|$, then $\pos(z_D),\pos(z_E),U(\gamma),m_0,m_1$ form a binary link of value
at most $\chg(\gamma)$; otherwise $m_0$ is a fixed piece attaching $U(\gamma)$ of size at most
$\chg(\gamma)$.
\end{lemma}

\begin{proof}
(a) Contracting $f$ turns $\hat H_2(\gamma)$ into $\hat H(\gamma)$. Let $e\ne f$. In the bridgeless
$\hat H(\gamma)$, $e$ lies on a cycle. If the cycle avoids the new vertex, it is a cycle of
$H(N_\gamma)$. Otherwise it passes the new vertex along two links; in $\hat H_2(\gamma)$ they end
at $\rho$ or $\rho'$, and the cycle lifts, through $f$ if they end at different vertices. For $f$:
the link $d$ ends at $\rho$, a link to $z_E$ ends at $\rho'$, and a path of the connected
$H(N_\gamma)$ between their attachments closes a cycle through $f$.

(b) By \cref{thm:twothirds}(b) with $D=\emptyset$ for the edge $f$, there are even sets
$K'_0\not\ni f$ and $K'_1\ni f$ with $w(K'_0)+2w(K'_1)\le2w(E)$, and $w(K_\beta)\le w(K'_\beta)$.
The identity
\eqref{eq:ring-costid} holds for $\hat H_2(\gamma)$ with the same proof, and $w(E)$ is the same as
for $\hat H(\gamma)$. Evenness of $K_\beta$ at the auxiliary vertices makes $\sigma_{K_\beta}$ even,
and with \cref{lem:ring-attach}(a),
$|m_0|+2|m_1|\le3(c_0(N_\gamma)+2)+2w(E)=3\chg(\gamma)$.

(c) Evenness at $\rho$ says that the number of selected links ending at $z_D$ has the parity of
$\beta$, and at $\rho'$ the same for $z_E$. \Cref{lem:ring-attach} gives the inside property and
the parities. If no link is selected, then $d\notin K_\beta$ and the provision is used; so
$m_\beta$ attaches $U(\gamma)$. For $\beta=1$, some selected link ends at $z_D$ and some at $z_E$,
and $m_1$ contains both and connects $U(\gamma)$.

For the last claim, $\val=\frac13(|m_0|+2|m_1|)\le\chg(\gamma)$, and if $|m_0|\le|m_1|$ then
$|m_0|\le\frac13(|m_0|+2|m_1|)$; $m_0$ is even at every vertex of $W$ by (c).
\end{proof}

\begin{lemma}[Simplification]\label{lem:ring-simplify}
There is a polynomial-time algorithm that, given a valid ring input, computes a simplified
configuration of charge $F'\le F$ whose variable groups are groups of $\Gamma$. Starting from
$D=0$ and empty lists, it does the following; whenever a partial solution of a group or binary
link is added to $D$, its vertex set is added to $U_D$.
\begin{enumerate}[label=(\arabic*)]
\item For every group $\gamma$ of $\Gamma$: if $\gamma$ is fixed, add $\mathrm{fix}(\gamma)$ to
  $D$. If $\gamma$ is variable and all its links end at one vertex, add the attached realization
  of \cref{lem:ring-onesite} to $D$. If its links end at exactly two vertices, compute $m_0,m_1$
  of \cref{lem:ring-bin}; append the binary link if $|m_1|<|m_0|$, and add $m_0$ to $D$
  otherwise. Otherwise append $\gamma$ to $\Gamma'$.
\item Normalize $D$ and every $m_\beta(b)$; then, for every binary link $b$ with
  $C_1(b)\ge C_0(b)$ after normalization, add $m_0(b)$ to $D$ and remove $b$.
\item Repeat at most $|\mathcal B|$ times: if $m\le2$, add $m_1(b)+m_1(b')$ to $D$ and remove
  $b,b'$ for disjoint pairs of binary links until at most one is left, and stop; if $m\ge3$ and
  every segment is spanned by a binary link, add $m_1(b)$ to $D$ and remove $b$, for the first
  binary link $b$ spanning each segment; otherwise stop.
\item Normalize $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
We show that the steps keep a configuration for the groups treated so far, with charge at most
their charge.

(1) A fixed group gives a fixed piece of size $\chg(\gamma)$, and
\cref{lem:ring-onesite,lem:ring-bin} treat groups at one or two vertices within their charge. The
remaining groups have links ending at three distinct vertices of $V(Q)$, hence three sites. Every
$U(\gamma)$ goes to $U_D$, to a binary link, or to $\Gamma'$, so the covering condition holds.

(2) Normalization keeps the support and the odd vertices and does not increase the size
(\cref{sec:red}). So $D$ stays a fixed piece, every $m_\beta(b)$ keeps the properties of
\cref{def:ring-config}(ii) except possibly $C_1(b)<C_0(b)$, and no value increases. If
$C_0(b)\le C_1(b)$ after normalization, $m_0(b)$ is a fixed piece attaching $U_b$ of size
$C_0(b)\le\val(b)$.

(3) If $m\le2$, every binary link has its two distinct sites among the used sites, so all binary
links have the same two sites, and $\Gamma'=\emptyset$ since a group of $\Gamma'$ has three sites.
Then $m_1(b)+m_1(b')$ is even at every vertex of $W$ and attaches $U_b\cup U_{b'}$, and its size
$C_1(b)+C_1(b')$ is less than $\val(b)+\val(b')$. At most one binary link remains, so the
configuration is simplified. If $m\ge3$, the $m$ segments have distinct pairs of ends, so the
chosen links are distinct, and every used site is an end of exactly two segments. Hence the sum of
their partial solutions $m_1$ is odd at no vertex of $V(Q)$; it is a fixed piece of size
$\sum C_1(b)\le\sum\val(b)$, attaching the sets $U_b$. Removing links never adds a used site. Each
round with $m\ge3$ removes at least three links, so after at most $|\mathcal B|$ rounds the loop
has stopped (with $m\le2$ and at most one link, or with an unspanned segment) or no link is left;
in the last case every segment is unspanned if $m\ge3$, and $\Gamma'=\emptyset$ and
$\mathcal B=\emptyset$ if $m\le2$. In all cases the configuration is simplified.

(4) is as in (2). The groups of $\Gamma'$ are groups of $\Gamma$, and the charge never increased.
Each step is polynomial: one or two calls of \cref{thm:join} per variable group (an even set of
least weight, with a fixed bit for the two-site groups), and at most $|\mathcal B|$ rounds.
\end{proof}

\begin{lemma}[Generic networks]\label{lem:ring-generic}
Fix a valid ring input.
\begin{enumerate}[label=(\alph*)]
\item Let $L_\Gamma$ list the links of the variable groups of $\Gamma$ viewed from the cycle (with
  port the far end in $V(Q)$). The \emph{generic network}
  $N_{\mathrm{gen}}=N_Q(I\cdot L_\Gamma)\oplus\Gamma$ (\cref{def:mass1-combine}) is well formed
  and sound on $W$, its incidences are those of $I$ with coefficient $0$, its auxiliary multigraph
  is bridgeless, and $\val(N_{\mathrm{gen}})=\frac43k-\frac43+F$.
\item Let $(D,U_D,\mathcal B,\emptyset)$ be a configuration without variable groups, of charge
  $F'$. Let $N_{\mathrm{bin}}$ be $N_Q(I)$ with, for every $b\in\mathcal B$, an auxiliary edge
  $\kappa_{x_b}\kappa_{y_b}$ (a \emph{chord}) of coefficient $C_1(b)-C_0(b)$ and the rule ``add
  $m_\beta(b)$ when the chord has bit $\beta$'', a constant rule adding $D$, and constant
  $2k-4+|D|+\sum_bC_0(b)$. Then $N_{\mathrm{bin}}$ is well formed and sound on $W$, its
  incidences are those of $I$ with coefficient $0$, its auxiliary multigraph is bridgeless, and
  $\val(N_{\mathrm{bin}})=\frac43k-\frac43+F'$.
\end{enumerate}
In both cases closing the network (\cref{lem:mass1-close}) gives a valid result of type (A) for
$W$ whose closed solution has size at most the value.
\end{lemma}

\begin{proof}
(a) We apply \cref{lem:mass1-combine} with $V=V(Q)$ and $N=N_Q(I\cdot L_\Gamma)$. By
\cref{def:ring-input}(ii), the groups of $\Gamma$ are valid at $V(Q)$, their vertex sets are
pairwise disjoint and disjoint from $V(Q)$, and $W=V(Q)\cup\bigcup_\gamma U(\gamma)$. By
\cref{lem:ring-circlenet}, $N$ is well formed and sound on $V(Q)$. Its incidences are those of $I$,
which go from ports in $V(Q)$ to far ends outside $W$ by \cref{def:ring-input}(iii), and the link
incidences of $\Gamma$, which go from $V(Q)$ to the vertex sets of the groups; they are distinct
edges, since the links of one group are distinct and the groups have disjoint vertex sets. The
auxiliary vertices of $N$ are named after vertices of $Q$ and those of every variable group after
its own vertices, and the auxiliary names are distinct and differ from all incidence names by
\cref{def:ring-input}(iv), the names of $N$ being fresh. So, by \cref{lem:mass1-combine}(a),
$N_{\mathrm{gen}}$ is well formed and sound on $W$, its incidences are those of $I$ with their
coefficients $0$ in $N$, and $\val(N_{\mathrm{gen}})=\val(N)+\chg(\Gamma)=\frac43k-\frac43+F$; by
\cref{lem:mass1-combine}(c), its auxiliary multigraph is bridgeless since that of $N$ is.

(b) The value is $2k-4+|D|+\sum_bC_0(b)+\frac23\bigl(4-k+\sum_b(C_1(b)-C_0(b))\bigr)$, which is
$\frac43k-\frac43+|D|+\sum_b\val(b)$. A chord joins two distinct vertices of the auxiliary cycle and
lies on a cycle with one of its arcs. Let $\sigma$ be even and $J$ its set of missing circle edges.
By \cref{lem:ring-circlenet}, applied to the restriction of $\sigma$ to the names of $N_Q(I)$,
which need not be even for $N_Q(I)$, the realization of $\sigma$ is
$R=Q_{\min}(J)+\sum_bm_{\sigma(b)}(b)+D$, and $|Q_{\min}(J)|\le k+(1-\frac4k)|J|$. At $\kappa_i$,
$[i\notin J]+[i-1\notin J]$, the selected chords at $i$ and the selected incidences at $z_i$ have
even total. So $R$ is odd at $z_i$ exactly when an odd number of selected incidences start there:
$Q_{\min}(J)$ is odd at $z_i$ for $i\in\odd(J)$, $m_{\sigma(b)}(b)$ is odd at the sites of $b$ when
the chord is selected, and $D$ is even. It is even on the sets $U_b$ and $U_D$. It connects $W$:
$Q_{\min}(J)$ connects $V(Q)$, each $m_\beta(b)$ attaches $U_b$, $D$ attaches $U_D$, and these
cover $W$. Its size is at most $k+(1-\frac4k)|J|+\sum_bC_{\sigma(b)}(b)+|D|$, the cost.

The closing claim is \cref{lem:mass1-close}, which applies since the incidence coefficients are
$0$; the incidences, those of $I$, are valid for $W$ by \cref{def:ring-input}(iii).
\end{proof}

\subsection{At least three used sites}\label{sec:ring-three}

Fix a valid ring input and a simplified configuration $(D,U_D,\mathcal B,\Gamma')$ with $m\ge3$
used sites $u_0<\dots<u_{m-1}$, whose groups are groups of $\Gamma$, and let $F'$ be its charge.
Let $(x,y)$ be the first segment spanned by no binary link. The used sites divide the circle into
$m$ \emph{arcs}; the arc of the segment $(u_j,u_{j+1})$ consists of the edges $c_{u_j},\dots,
c_{u_{j+1}-1}$ (indices modulo $k$), and its inner vertices are unused. For $\gamma\in\Gamma'$ let
$d_\gamma$ be its first link whose site is not in $\{x,y\}$; it exists because $\gamma$ has three
sites.

\begin{definition}[The connector network and its realizations]\label{def:ring-connector}
The \emph{connector network} $N_{\mathrm{con}}$ has no incidences. Its auxiliary multigraph has a
circle vertex $\kappa_i$ for every position $i$, a connector vertex $\nu_u$ for every used site
$u$, and the auxiliary vertices of the networks $N_\gamma$, $\gamma\in\Gamma'$. Its edges and
coefficients are:
\begin{itemize}
\item the circle edges $e_i=\kappa_i\kappa_{i+1}$, with coefficient $-1$, except $+1$ for
  $e_{x-1}$;
\item the connector edges $\kappa_u\nu_u$, with coefficient $-2$ for $u=y$ and $0$ otherwise;
\item an edge $\nu_{x_b}\nu_{y_b}$ for every $b\in\mathcal B$, with coefficient $C_1(b)-C_0(b)$;
\item for every $\gamma\in\Gamma'$, the auxiliary edges of $N_\gamma$ with their coefficients, and
  for each link $j$ an edge from its attachment to $\nu$ at its site, with coefficient
  $c_j+1-2[j=d_\gamma]$.
\end{itemize}
Its constant is $|D|+\sum_bC_0(b)+\sum_{\gamma\in\Gamma'}(c_0(N_\gamma)+2)+2k-2$. For a selection
$\sigma$, $\sigma_\gamma$ is the induced selection of $N_\gamma$ (a link gets the bit of its edge),
$s=[e_{x-1}\in\sigma]$ and $t=[\kappa_y\nu_y\in\sigma]$. We say that $\sigma$ is in \emph{case
(a)} if a binary link with a site at $x$ is selected, or some $\gamma\in\Gamma'$ has a selected
link with site $x$ and a selected link with site outside $\{x,y\}$; and in \emph{case (b)} if
$t=1$, $s=0$ and not case (a). In case (b), $\gamma^*$ is the first group of $\Gamma'$ with a
selected link with site $x$. The \emph{omitted} edges are $c_{x-1}$ if $s=0$, and, if $t=1$ and
($s=1$ or case (a)), the edge $c_y^*$, which is $c_{y-1}$ if $s=1$ and $e_y\in\sigma$, and $c_y$
otherwise. The \emph{realization} of $\sigma$ is
\[
  R(\sigma)=Q[c_\sigma]+\sum_{b\in\mathcal B}m_{[b\in\sigma]}(b)
  +\sum_{\gamma\in\Gamma'}R_\gamma(\sigma_\gamma;d_\gamma,\pi_\gamma)+D,
\]
where $c_\sigma(i)$ is $1$ if $e_i\in\sigma$, $0$ if $c_i$ is omitted, and $2$ otherwise, and
$\pi_\gamma=0$ exactly in case (b) for $\gamma=\gamma^*$.
\end{definition}

\begin{lemma}[At least three used sites]\label{lem:ring}
In this setting, $H(N_{\mathrm{con}})$ is bridgeless, every circle vertex $\kappa_u$ of a used site
has degree three, and $\val(N_{\mathrm{con}})=\frac43k+F'-2$. Let $\sigma$ be an even selection of
$N_{\mathrm{con}}$ with degree two at every $\kappa_u$, $u$ used. Then $R(\sigma)$ is inside $W$,
connects $W$, has all degrees even, and $|R(\sigma)|\le\cost(\sigma)$. Consequently the selection
$\sigma^*$ given by \cref{cor:prelim-mineven} yields, in polynomial time, a partial solution
$R(\sigma^*)$ inside $W$, connecting $W$, with all degrees even and
\[
  |R(\sigma^*)|\le\tfrac43k+F'-2 .
\]
\end{lemma}

\begin{proof}
\emph{Degrees.} At $\kappa_u$ the edges are $e_{u-1}$, $e_u$ and $\kappa_u\nu_u$, distinct since
$k\ge4$.

\emph{Value.} The circle coefficients sum to $2-k$ and the connector coefficients to $-2$, so the
circle part contributes $2k-2+\frac23(2-k-2)=\frac43k-2$. A binary link contributes
$C_0(b)+\frac23(C_1(b)-C_0(b))=\val(b)$. A group $\gamma$ with $L$ links contributes
$c_0(N_\gamma)+2+\frac23(\text{its coefficients}+L-2)=\chg(\gamma)$, and $D$ contributes $|D|$. The
sum is $\frac43k+F'-2$.

\emph{Bridges.} Circle edges lie on the circle. A binary link edge $\nu_{x_b}\nu_{y_b}$ lies on the
cycle through $\kappa_{x_b}$, an arc of the circle and $\kappa_{y_b}$. A connector edge
$\kappa_u\nu_u$: some binary link or group of $\Gamma'$ has a site at $u$. A binary link gives the
cycle above. A group has a link at $u$ and a link at another site $v$, and a path of the connected
$H(N_\gamma)$ between their attachments, $\nu_v\kappa_v$ and an arc of the circle close a cycle
through $\kappa_u\nu_u$. An edge of a group $\gamma$ (auxiliary or link) lies on a cycle of
$\hat H(\gamma)$; if the cycle passes the new vertex along two links, replace it by $\nu_u$ when
both links have site $u$, and otherwise by $\nu_u\kappa_u$, an arc from $\kappa_u$ to $\kappa_v$ and
$\kappa_v\nu_v$.

\emph{Cost.} Let $J$ be the set of unselected circle edges. The circle and connector edges
contribute $2k-2-(k-|J|)+2s-2t=k+|J|-2(1-s)-2t$ with the constant $2k-2$. By the identity
\eqref{eq:ring-costid}, the block of $\gamma$ with its share $c_0(N_\gamma)+2$ of the constant
contributes $\cost_{N_\gamma}(\sigma_\gamma)+\lambda_\gamma(\sigma_\gamma)+2[d_\gamma\notin\sigma]$.
Hence
\begin{equation}\label{eq:ring-concost}
  \cost(\sigma)=k+|J|-2(1-s)-2t+|D|+\sum_bC_{[b\in\sigma]}(b)+\sum_{\gamma}\bigl(
  \cost_{N_\gamma}(\sigma_\gamma)+\lambda_\gamma(\sigma_\gamma)+2[d_\gamma\notin\sigma]\bigr).
\end{equation}

\emph{Structure of $\sigma$.} (i) An unused position $p$ has $\kappa_p$ of degree two, so
$e_{p-1}\in\sigma$ if and only if $e_p\in\sigma$: each arc is selected or unselected as a whole.
(ii) At a used site $u$ exactly two of $e_{u-1},e_u,\kappa_u\nu_u$ are selected. (iii) At $\nu_u$,
the number of selected binary links and group links with site $u$ has the parity of
$[\kappa_u\nu_u\in\sigma]$. (iv) Each $\sigma_\gamma$ is even, since at an auxiliary vertex of
$N_\gamma$ the edges of $H(N_{\mathrm{con}})$ are those of $\hat H(\gamma)$ there.

\emph{The omitted edges.} If $s=0$, then $c_{x-1}$ is unselected. If $t=1$, then by (ii) exactly
one of $e_{y-1},e_y$ is selected. If moreover $s=1$, $c_y^*$ is the unselected one. If $s=0$, then
by (ii) at $x$, $e_x$ and $\kappa_x\nu_x$ are selected, so by (i) the whole arc from $x$ to $y$ is
selected, $e_{y-1}\in\sigma$, and $c_y^*=c_y$ is unselected. So omitted edges are unselected. Both
are omitted only if $s=0$, $t=1$ and case (a) holds, and then they are $c_{x-1}$ and $c_y$; they
differ, since $c_{x-1}=c_y$ would make the arcs from $x$ to $y$ and from $y$ to $x$ contain all
positions, leaving no third used site.

\emph{Case (b).} Here $s=0$, so as just shown $\kappa_x\nu_x$ is selected, and by (iii) an odd
number of binary links and group links with site $x$ is selected. No binary link at $x$ is
selected, since case (a) fails, so $\gamma^*$ exists. As case (a) fails, $\gamma^*$ has no selected
link with site outside $\{x,y\}$; in particular $d_{\gamma^*}\notin\sigma$.

\emph{Size.} The circle part has size $(k-|J|)+2|J|-2|\Omega|$, where
$|\Omega|=(1-s)+[t=1\text{ and }(s=1\text{ or case (a)})]$ is the number of omitted edges. By
\cref{lem:ring-attach}(a), the part of $\gamma$ has size at most
$\cost_{N_\gamma}(\sigma_\gamma)+\lambda_\gamma(\sigma_\gamma)+2[d_\gamma\notin\sigma]$, less $2$
for $\gamma^*$ in case (b), where the provision of the unselected $d_{\gamma^*}$ is dropped. Since
$t-[t=1\text{ and }(s=1\text{ or case (a)})]=[\text{case (b)}]$, comparison with
\eqref{eq:ring-concost} gives $|R(\sigma)|\le\cost(\sigma)$.

\emph{Parities.} Since $c_\sigma(i)$ is odd exactly when $e_i\in\sigma$, the circle part has degree
$\equiv[e_{p-1}\in\sigma]+[e_p\in\sigma]$ at $z_p$. At an unused $p$ this is even by (i), and no
binary link or group has a site at $p$. At a used site $u$ it is $\equiv[\kappa_u\nu_u\in\sigma]$
by (ii); the binary links add one for each selected link with a site at $u$, and the groups one for
each selected link with site $u$ (\cref{lem:ring-attach}(b)), which together have the same parity
by (iii). So every $z_p$ is even. The vertices of the sets $U_b$, $U(\gamma)$ and $U_D$ are even by
\cref{def:ring-config} and \cref{lem:ring-attach}(b), and $D$ is even on $W$.

\emph{Connectivity.} Each $m_\beta(b)$ attaches $U_b$ and $D$ attaches $U_D$. Each group is
attached by \cref{lem:ring-attach}(c): a group other than $\gamma^*$ uses its provision or selects
its designated link, and $\gamma^*$ has a selected link. As these sets and $V(Q)$ cover $W$, it
remains to link $V(Q)$. With at most one omitted edge, the circle part connects $V(Q)$. With two,
$s=0$, $t=1$ and case (a) holds; the circle part links the vertices of the arc from $x$ to $y$,
and those of the rest of the circle. In case (a), either a selected binary link $b$ has a site at
$x$, and $m_1(b)$ links $z_x$ to $z_{x'}$ for its other site $x'$, which is neither $y$ (no binary
link spans $(x,y)$) nor inside the arc from $x$ to $y$ (it is used); or a group has selected links
with sites $x$ and $v\notin\{x,y\}$, $v$ again outside that arc, and its part links $z_x$ and $z_v$
through $U(\gamma)$. Either way the two parts are linked.

\emph{Inside.} All parts are inside $W$.

\emph{Conclusion.} $H(N_{\mathrm{con}})$ is bridgeless and the vertices $\kappa_u$ have degree
three, so \cref{cor:prelim-mineven} computes in polynomial time an even selection $\sigma^*$ with
degree two at every $\kappa_u$ and $3w(\sigma^*)\le2w(E)$ for the coefficients $w$. As there are no
incidences, $\cost(\sigma^*)=c_0+w(\sigma^*)\le c_0+\frac23w(E)=\val(N_{\mathrm{con}})$, and the
claim follows from the first part.
\end{proof}

The connector network serves only to find the closed solution; the network of the result is the
generic network (\cref{thm:ring-outcome}).

\subsection{At most two used sites}\label{sec:ring-two}

Fix a valid ring input and a simplified configuration $(D,U_D,\mathcal B,\Gamma')$ with at most
two used sites. Then $\Gamma'=\emptyset$ and $|\mathcal B|\le1$. Let $S=|D|$, let $F'$ be the
charge and $B'=\frac43k+F'$. If there is a binary link $b$, let $s_1<s_2$ be its sites,
$\Lambda_1,\Lambda_2$ their arcs, $d=\min(s_2-s_1,k-s_2+s_1)$ the distance of the sites,
$C_\beta=C_\beta(b)$ and $a=C_0-C_1\ge1$. Define the integer
\[
  C=k+S\ \text{(no link)},\qquad C=k+S+\min(C_0,C_1+d-2)\ \text{(a link)},
\]
and the partial solution $R_{\mathrm{cl}}$: without a link, the cycle once plus $D$; with a link,
$Q_{\min}(\Lambda_1)+m_1(b)+D$ if $C_1+d-2<C_0$, and the cycle once plus $m_0(b)+D$ otherwise.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Configuration & Condition & $C$ & $B'-C$\\
\midrule
no link & $k=4$ & $k+S$ & $4/3$\\
no link & $k=5$ & $k+S$ & $5/3$\\
a link, opposite sites of a square & $d=2$, $k=4$, $a=1$ & $k+S+C_1$ & $5/3$\\
a link (far row) & $d\ge3$, $k=2d$, $a=d-1$ & $k+S+C_1+d-2$ & $5/3$\\
a link (far row) & $d\ge3$, $k=2d$, $a=d-2$ & $k+S+C_1+d-2$ & $4/3$\\
a link (far row) & $d\ge3$, $k=2d+1$, $a=d-2$ & $k+S+C_1+d-2$ & $5/3$\\
\bottomrule
\end{tabular}
\caption{The configurations with at most two used sites and $C>B'-2$
(\cref{lem:twosite}).}\label{tab:ring-rows}
\end{table}

\begin{lemma}[At most two used sites]\label{lem:twosite}
In this setting, $R_{\mathrm{cl}}$ is inside $W$, connects $W$, has all degrees even, and
$|R_{\mathrm{cl}}|=C$. If $C>B'-2$, the configuration is in a row of \cref{tab:ring-rows}; in
particular $B'-C\in\{\frac43,\frac53\}$, and:
\begin{enumerate}[label=(\alph*)]
\item If $k\le5$: $B'-C=\frac43$ implies $k=4$; $c_W(X)\le C$ in $\Gh$ for every even
  $X\subseteq V(Q)$; and $c_W(\{z_i,z_{i+1}\})\le C-1$ in $\Gh$ for every $i$.
\item If $k\ge6$: there is a link, $d\ge3$, $k\le2d+1$ and $C=k+S+C_1+d-2$. For every even
  $X\subseteq V(Q)$, with $Y=\pos(X)\triangle\{s_1,s_2\}$, the partial solution
  $R_X=D+m_1(b)+\Phi(Y)$, where $\Phi(Y)$ is defined in the proof, is inside $W$, connects $W$, has
  odd vertices exactly $X$, and satisfies $|R_X|\le C-[X\ne\emptyset]$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The closed solution.} Without a link, or with the link at state $0$, the parts are the cycle
once (even, connected), $m_0(b)$ (even on $W$, attaching $U_b$) and $D$, of total size
$k+C_0+S$ or $k+S$. With the link at state $1$: $\odd(\Lambda_1)=\{s_1,s_2\}$, so
$Q_{\min}(\Lambda_1)$ is odd exactly at $z_{s_1},z_{s_2}$, as is $m_1(b)$; the sum is even, and
connected since $Q_{\min}(\Lambda_1)$ connects $V(Q)$. Its size is
$k+\min(|\Lambda_1|,|\Lambda_2|)-2+C_1+S=k+d-2+C_1+S$ by \cref{lem:ring-circle}(c), as $d\ge1$. In
all cases $|R_{\mathrm{cl}}|=C$, and $U_b$, $U_D$ are attached.

\emph{Arithmetic.} Without a link, $F'=S$ and $B'-C=\frac k3$, which is at least $2$ for $k\ge6$
and gives the first two rows. With a link, $F'=S+\frac13(C_0+2C_1)$, so $3B'=4k+3S+3C_1+a$, and
$C-k-S-C_1=\min(a,d-2)$. Since $d\le\frac k2$, write $k=2d+z$ with $z\ge0$, and let $h=d-a$. Then
\[
  3(C-B'+2)=3\min(a,d-2)-a-k+6=\min(6-2h,\,h)-z ,
\]
as one checks separately for $h\ge2$ (where $\min(a,d-2)=a$) and $h\le1$ (where it is $d-2$). The
right side is at most $2-z$, and it is positive only if $h=1$ and $z=0$, or $h=2$ and $z\le1$. In
both cases $\min(a,d-2)=d-2$, so $C=k+S+C_1+d-2$. If $h=1$, then $a=d-1\ge1$ gives $d\ge2$, and
$B'-C=\frac53$. If $h=2$, then $a=d-2\ge1$ gives $d\ge3$, and $B'-C=\frac43+\frac z3$. With $d=2$
only $h=1$, $z=0$ and $k=4$ remain, which is the third row; $d\ge3$ gives the far rows, with
$k=2d+z\le2d+1$. As $d\le\frac k2$, the rows with $k\le5$ are the first three, and the rows with
$k\ge6$ are the far rows.

\emph{(a).} Let $\beta=0$ in the first two rows, with no link, and $\beta=1$ in the third row; let
$T=\emptyset$ or $T=\{s_1,s_2\}$ accordingly. In all three rows $C$ is $k+S$ plus the cost of the
link at state $\beta$ (zero without a link). For an even $X\subseteq V(Q)$, let
$Y=\pos(X)\triangle T$, which is even, and take $Q_{\min}(\jn(Y))+m_\beta(b)+D$ (without $m_\beta$
if there is no link). By \cref{lem:ring-circle}(a,c) its odd vertices are $Y\triangle T=X$, it
connects $W$ as before, and its size is at most $k+S+C_\beta=C$ since $k\le5$. For an adjacent
pair $X=\{z_i,z_{i+1}\}$ we use $Q-c_q$ instead, with $\{q,q+1\}=\pos(X)\triangle T$: without a
link $q=i$; in the third row $T=\{s_1,s_1+2\}$ is a color class of the square and $\pos(X)$ has one
position of each class, so $\pos(X)\triangle T$ is again a pair of adjacent positions (a finite
check). By \cref{lem:ring-circle}(d) the size is $k-1+S+C_\beta=C-1$. Finally $B'-C=\frac43$ only in
the first row.

\emph{(b).} Let $X$ be even and $Y=\pos(X)\triangle\{s_1,s_2\}$, which is even. Let $J=\jn(Y)$ and
$J_0$ the shorter of $J$ and $\bar J$ ($J$ if $2|J|\le k$), so $\odd(J_0)=Y$ and
$|J_0|\le\lfloor\frac k2\rfloor\le d$. Define
\[
  \Phi(Y)=\begin{cases}
    Q_2(J_0)&\text{if $J_0$ meets both arcs},\\
    Q_2(\bar J_0)&\text{else, if $\bar J_0$ meets both arcs and $|J_0|\ge d$},\\
    Q_{\min}(J)=Q_1(J_0)&\text{otherwise.}
  \end{cases}
\]
In each case $\Phi(Y)$ has odd vertices $Y$ by \cref{lem:ring-circle}. In the first two cases
$\Phi(Y)+m_1(b)$ connects $V(Q)$ by \cref{lem:ring-circle}(e), since $m_1(b)$ links $z_{s_1}$ and
$z_{s_2}$; in the third $\Phi(Y)$ itself does. Hence $R_X$ is inside $W$, connects $W$, and has odd
vertices $Y\triangle\{s_1,s_2\}=X$. It remains to show $|\Phi(Y)|\le k+d-2-[X\ne\emptyset]$. In
the first case $|\Phi(Y)|=k+|J_0|-4\le k+d-4$. In the second,
$|\Phi(Y)|=2k-|J_0|-4\le2k-d-4\le k+d-3$, as $k\le2d+1$. In the third, if $|J_0|<d$ then
$|\Phi(Y)|\le k+d-3$ (also when $J_0=\emptyset$, as $d\ge3$). Otherwise $|J_0|=d$, neither $J_0$
nor $\bar J_0$ meets both arcs, and both are nonempty; so each lies within one arc, and as they
cover $\Z_k$, $\{J_0,\bar J_0\}=\{\Lambda_1,\Lambda_2\}$. Then $Y=\odd(\Lambda_1)=\{s_1,s_2\}$, so
$X=\emptyset$, and $|\Phi(Y)|=k+d-2$.
\end{proof}

\subsection{The far row as a result of type (S)}\label{sec:ring-far}

In the far rows of \cref{tab:ring-rows}, the closed solution has size $C$ with $B'-C\ge\frac43$,
which is not enough for type (A), but \cref{lem:twosite}(b) realizes every parity pattern within
$C$, and within $C-1$ when some vertex is odd. This is exactly a result of type (S) with budget
$C+\frac43\le B'$. The network has to compute $\Phi(Y)$ from the incidence bits, which needs
threshold clauses over XOR terms (\cref{def:network}).

Assume the situation of \cref{lem:twosite}(b), and that the incidences of $I$ have at least two
distinct ports. Let $p_0$ be the port of the first incidence. For a selection $\sigma$ of the
incidences let $X(\sigma)$ be the set of vertices of $V(Q)$ at which an odd number of selected
incidences start, $Y(\sigma)=\pos(X(\sigma))\triangle\{s_1,s_2\}$, and for $i\in\Z_k$
\[
  j_i(\sigma)=\bigoplus_{\text{$q\in I$, $\pos(\text{port of }q)\le i$}}\sigma(q)
  \ \oplus\ [s_1\le i]\ \oplus\ [s_2\le i].
\]
The number of elements of $Y(\sigma)$ at most $i$ has the parity of $j_i(\sigma)$, so
$j_i(\sigma)=[i\in\jn(Y(\sigma))]$. Write $R_v=\{i:j_i(\sigma)=v\}$ for $v\in\{0,1\}$; thus
$R_1=\jn(Y)$ and $R_0$ is its complement. Each of the following is a threshold clause over the
XOR terms ``$j_i=v$'':
\begin{itemize}
\item the \emph{orientation} $o=[2|R_1|\le k]$: fewer than $\lfloor k/2\rfloor+1$ of the terms
  $j_i=1$, $i\in\Z_k$, hold; then $J_0=R_o$;
\item $R_v$ meets $\Lambda_1$ (or $\Lambda_2$): not fewer than one term $j_i=v$ with $i$ in that
  arc holds; $|R_v|\ge d$: not fewer than $d$ terms $j_i=v$ hold;
\item $l$ is the least element of $R_v$ in its arc (or in $\Z_k$): fewer than one term $j_i=v$
  holds with $i<l$ in the arc of $l$ (or with $i<l$).
\end{itemize}
For each orientation, the three cases of $\Phi$ are expressed by nine pairwise exclusive
conjunctions of these clauses (\emph{guards}): the first case by one guard, the second by two
(according to which arc $J_0$ misses), and the third by six. Each guard $g$ comes with a set
$R_{v_g}$ ($v_g=o$ for $J_0$, $v_g=1-o$ for $\bar J_0$) and a kind (two omissions or one).

\begin{definition}[The far network]\label{def:ring-far}
The \emph{far network} $N_{\mathrm{far}}$ has two auxiliary vertices $\alpha,\alpha'$ joined by
one edge $f$ of coefficient $-1$; each incidence of $I$ is attached at $\alpha'$ if its port is
$p_0$ and at $\alpha$ otherwise, with coefficient $0$; its constant is $C$. Its rules are a
constant rule adding $D+m_1(b)$ and, for every circle edge $c_l$: a rule adding one copy of $c_l$;
and for each of the $18$ guards $g$ (two orientations, nine guards each), a rule adding one copy
of $c_l$ when $g$ holds and $j_l=v_g$, and a rule removing two copies when moreover $l$ is the least
element of $R_{v_g}$ in its arc (two omissions) or in $\Z_k$ (one omission). The \emph{far result}
has type (S), network $N_{\mathrm{far}}$, and sides given by the attachment: side $1$, at
$\alpha'$, for the incidences with port $p_0$, and side $0$, at $\alpha$, for the others.
\end{definition}

\begin{lemma}[The far row]\label{lem:ring-far}
In this situation, every selection $\sigma$ realizes $D+m_1(b)+\Phi(Y(\sigma))$, and the far result
is valid for $W$ with budget $C+\frac43\le B'$. Its incidences are those of $I$.
\end{lemma}

\begin{proof}
Exactly one guard holds: the orientations exclude each other, and within one the nine guards
are exclusive and cover the three cases of $\Phi$. For that guard $g$ the rules give $c_l$
multiplicity $1$ if $l\notin R_{v_g}$, $2$ if $l\in R_{v_g}$ is not the least element (of its arc,
or of $\Z_k$), and $0$ if it is: the multiplicity of $c_l$ in $\Phi(Y(\sigma))$. This proves the
first claim.

Let $\sigma$ be even. Evenness at $\alpha'$ and at $\alpha$ says that $[f\in\sigma]$ has the parity
of the number of selected incidences at $p_0$, and also of the number at the other ports. So
$|X(\sigma)|$ is even, and $f\in\sigma$ implies $p_0\in X(\sigma)$, in particular
$X(\sigma)\ne\emptyset$. By \cref{lem:twosite}(b) the realization $R_{X(\sigma)}$ is inside $W$,
connects $W$, is odd exactly at the ports with an odd number of selected incidences, and has size
at most $C-[X(\sigma)\ne\emptyset]\le C-[f\in\sigma]=\cost(\sigma)$. So $N_{\mathrm{far}}$ is sound
on $W$. It has the shape of type (S) (\cref{def:blk-result}): two auxiliary vertices joined by one
edge of coefficient $-1$, zero incidence coefficients, and incidences attached by side, with both
sides nonempty because the first incidence has port $p_0$ and some incidence has another port.
Its incidences are those of $I$, distinct and leaving $W$. The budget of a result of type (S) is
$c_0+\frac43=C+\frac43$, and $B'-C\ge\frac43$.
\end{proof}

\subsection{The port test}\label{sec:ring-port}

In the rows of \cref{tab:ring-rows} with $k\le5$, \cref{lem:twosite}(a) bounds the exact costs of
the piece. The port test shows that in a reduced graph such bounds already give a saving: either
the empty prescription is cheap, or the prescriptions split into the two sides of a result of type
(S), or the cheap pairs of ports connect all ports, as type (P) needs. Here $G$ is a simple graph,
and $c_W$, $\ell(W)$, $u(W)$, $\partial W$ and admissibility are as in \cref{def:red-prices}.

\begin{lemma}[Walks and lower bounds]\label{lem:ring-walks}
Let $W\subseteq V(G)$ be connected with $\partial W\ne\emptyset$, and let $C\in\N$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Adding a walk.)} Let $F_0$ be inside $W$, and $v_0v_1\cdots v_r$ a walk in $G[W]$ such
  that $F_0$ links every vertex of $W$ to a vertex of the walk. Then
  $c_W(\odd(F_0)\triangle\{v_0\}\triangle\{v_r\})\le|F_0|+r$.
\item \emph{(Spanning walks.)} If a walk $v_0\cdots v_r$ in $G[W]$ visits every vertex of $W$ and
  $v_0\ne v_r$, then $c_W(\{v_0,v_r\})\le r$.
\item If $F_0$ is admissible for $W$ and $v\ne w$ are nonadjacent vertices of
  $W\setminus\partial W$, then $|F_0|\ge4$.
\item \emph{(Two ports.)} If $\partial W\subseteq\{p,q\}$, $prq$ is a path of $G[W]$, and
  $c_W(\emptyset)\ge C$ and $c_W(\{p,q\})\ge C$, then $C\le|F_0|+2$ for every admissible $F_0$.
\item \emph{(Three ports on a pentagon.)} If $abcde$ is a $5$-cycle of $G[W]$,
  $\partial W\subseteq\{a,b,d\}$, and $c_W(\emptyset)$, $c_W(\{a,d\})$ and $c_W(\{b,d\})$ are at
  least $C$, then $C\le|F_0|+3$ for every admissible $F_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Add the $r$ edges of the walk once. The sum is inside $W$, and it connects $W$, since every
vertex is linked to the walk. Every visit of the walk at an inner step adds two to a degree, and
the two ends add one each; so the odd set changes by $\{v_0\}\triangle\{v_r\}$.

(b) is (a) with $F_0=0$.

(c) The odd vertices of $F_0$ lie in $\partial W$, so $v$ and $w$ have even degree. Each has
positive degree, since $F_0$ links it to a vertex of $\partial W$, which is a different vertex. So
each has degree at least two, and no edge copy is counted at both, as $vw\notin E(G)$.

(d) $\odd(F_0)\subseteq\partial W\subseteq\{p,q\}$ has even size, so it is $\emptyset$ or
$\{p,q\}$. Every vertex of $W$ is linked by $F_0$ to $\partial W$, which lies on the walk $prq$. By
(a), $c_W(\odd(F_0)\triangle\{p,q\})\le|F_0|+2$, and $\odd(F_0)\triangle\{p,q\}$ is $\{p,q\}$ or
$\emptyset$, both of cost at least $C$.

(e) $\odd(F_0)$ is one of $\emptyset,\{a,b\},\{a,d\},\{b,d\}$. Both walks $dcba$ and $baed$ have
length three and contain $\partial W$. For the first three values, (a) with $dcba$ gives cost at
most $|F_0|+3$ for $\odd(F_0)\triangle\{a,d\}$, which is $\{a,d\}$, $\{b,d\}$ or $\emptyset$; for
$\odd(F_0)=\{b,d\}$, (a) with $baed$ gives the cost of $\emptyset$.
\end{proof}

\begin{lemma}[The port test]\label{lem:porttest}
Let $K\ge30$, let $G$ be $K$-reduced (\cref{def:reduced}) with $n$ vertices, and let $Q$ be a
cycle of $G$ of length $q\in\{4,5\}$ with vertices $z_0,\dots,z_{q-1}$ in order (indices modulo
$q$). Let $W\subseteq V(G)$ be connected with $V(Q)\subseteq W$, $2|W|\le n$, $\partial W\subseteq
V(Q)$ and $|\partial W|\ge2$. Let $C,L_W\in\N$ and $B=\frac43L_W$, and assume:
\begin{enumerate}[label=(\alph*)]
\item $W=V(Q)$ and $L_W=q$, or $L_W\ge q+4$;
\item $c_W(X)\le C$ for every $X\subseteq\partial W$ of even size;
\item $c_W(\{z_i,z_{i+1}\})\le C-1$ whenever $z_i,z_{i+1}\in\partial W$;
\item $B-C\in\{\frac43,\frac53,2\}$; $B-C=\frac43$ only if $q=4$; and $L_W\ne9$ if $B-C=2$ and
  $q=5$.
\end{enumerate}
Then one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item $c_W(\emptyset)\le C-1$.
\item $B-C=\frac43$, and $\partial W$ is the union of two disjoint nonempty sides $P_1,P_2$ such
  that $c_W(X)\le C-1$ for every $X\subseteq\partial W$ of even size with $|X\cap P_1|$ odd.
\item $B-C\ne\frac43$, and the graph on $\partial W$ in which distinct $p,p'$ are adjacent when
  $c_W(\{p,p'\})\le C-1$ (the \emph{cheap pairs}) is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
Assume $c_W(\emptyset)\ge C$. We show that $\partial W$ has sides $P_1,P_2$ as in (ii) when $q=4$,
and that the cheap pairs connect $\partial W$ in all cases; since $B-C=\frac43$ forces $q=4$, this
gives (ii) or (iii).

\emph{Standing facts.} By \ref{it:red-bdry} with the connected set $V(Q)$ of at most five vertices,
$|W|\le30$. Also $W\ne V(G)$ as $2|W|\le n$, and $|W|\ge|\partial W|\ge2$. So \ref{it:red-cheap}
gives $131\,\ell(W)<100\,u(W)\le100\,C$, using (b). Hence
\begin{equation}\label{eq:ring-nocheap}
  100\,C\le131\,\ell(W)\quad\text{is impossible.}
\end{equation}
As $\partial W\ne\emptyset$, some admissible $F_0$ has $|F_0|=\ell(W)$ (\cref{def:red-prices}).

\emph{Arithmetic.} Write $4L_W=3C+\delta$ with $\delta=3(B-C)\in\{4,5,6\}$. If $q=4$ and $W=V(Q)$,
then $16=3C+\delta$ forces $C=4$. If $q=4$ and $L_W\ge8$, then $3C\ge32-6$, so $C\ge9$. If $q=5$,
then $\delta\ne4$; for $W=V(Q)$, $20=3C+\delta$ forces $C=5$; for $L_W\ge9$, $L_W=9$ would need
$\delta=6$, which (d) excludes, $L_W=10$ is impossible, and $L_W\ge11$ gives $3C\ge38$, so $C\ge13$.
So $C=4$ for a lone square, $C=5$ for a lone pentagon, and otherwise $C\ge9$ for a square and
$C\ge13$ for a pentagon; here \emph{lone} means $W=V(Q)$.

\emph{Two contradictions.} (A) Suppose $\partial W\subseteq\{p,p'\}$ for a path $prp'$ of $G[W]$
with $c_W(\{p,p'\})\ge C$, and either $C\ge9$, or $C\le5$ and $W\setminus\partial W$ contains two
nonadjacent vertices. By \cref{lem:ring-walks}(d), $\ell(W)\ge C-2$; if $C\ge9$ then
$131(C-2)\ge100C$, and otherwise $\ell(W)\ge4$ by \cref{lem:ring-walks}(c) and
$100C\le500<131\cdot4$. Both contradict \eqref{eq:ring-nocheap}. (B) Likewise, for a $5$-cycle
$abcde$ with $\partial W\subseteq\{a,b,d\}$ and $c_W(\{a,d\}),c_W(\{b,d\})\ge C$, either $C\ge13$
(then $131(C-3)\ge100C$) or $C\le5$ with two nonadjacent vertices outside $\partial W$ gives a
contradiction by \cref{lem:ring-walks}(e,c).

By (c), adjacent ports form cheap pairs. So if any two ports are joined by an arc of $Q$ all of
whose vertices are ports (we say $\partial W$ is \emph{arc-connected}), the cheap pairs connect
$\partial W$.

\emph{The square.} By inspection of the subsets of at least two of the four positions, either both
color classes $\{z_0,z_2\}$ and $\{z_1,z_3\}$ meet $\partial W$ and $\partial W$ is arc-connected,
or $\partial W=\{z_a,z_{a+2}\}$ for some $a$. In the first case let $P_1=\partial W\cap\{z_0,z_2\}$
and $P_2=\partial W\cap\{z_1,z_3\}$. If $X\subseteq\partial W$ is even and $|X\cap P_1|$ is odd,
then $|X\cap P_1|=|X\cap P_2|=1$, so $X$ is a pair of adjacent ports and $c_W(X)\le C-1$ by (c).
In the second case, if $c_W(\partial W)\le C-1$, take $P_1=\{z_a\}$, $P_2=\{z_{a+2}\}$; the only
even $X$ with $|X\cap P_1|$ odd is $\partial W$, and the single cheap pair connects $\partial W$.
Otherwise apply (A) with the path $z_az_{a+1}z_{a+2}$. If $C\ge9$ we are done. For a lone square,
$z_{a+1}$ and $z_{a+3}$ are not ports, and they are not adjacent: otherwise
$z_az_{a+1}z_{a+3}z_{a+2}$ visits all of $W$, and \cref{lem:ring-walks}(b) gives
$c_W(\partial W)\le3=C-1$. So (A) applies.

\emph{The pentagon.} By inspection, either $\partial W$ is arc-connected, or
$\partial W=\{z_a,z_{a+2}\}$, or $\partial W=\{z_a,z_{a+1},z_{a+3}\}$ for some $a$. In the second
case, if $c_W(\partial W)\le C-1$ we are done; otherwise apply (A) with the path
$z_az_{a+1}z_{a+2}$. For a lone pentagon ($C=5$), the vertices $z_{a+1},z_{a+3},z_{a+4}$ are not
ports, and $z_{a+1}$ is not adjacent to both $z_{a+4}$ and $z_{a+3}$: otherwise
$z_az_{a+4}z_{a+1}z_{a+3}z_{a+2}$ visits all of $W$ and gives $c_W(\partial W)\le4=C-1$. So two
nonadjacent nonports exist. In the third case $\{z_a,z_{a+1}\}$ is a cheap pair, so we are done if
$\{z_a,z_{a+3}\}$ or $\{z_{a+1},z_{a+3}\}$ is cheap. Otherwise apply (B) with
$(a,b,c,d,e)=(z_a,z_{a+1},z_{a+2},z_{a+3},z_{a+4})$. For a lone pentagon, $z_{a+2}$ and $z_{a+4}$
are nonports, and they are not adjacent: otherwise $z_{a+3}z_{a+4}z_{a+2}z_{a+1}z_a$ visits all of
$W$ and gives $c_W(\{z_a,z_{a+3}\})\le4=C-1$.
\end{proof}

The classifications of the port sets of the square and the pentagon are finite checks over the
subsets of $\Z_4$ and $\Z_5$.

\subsection{The ring algorithm and its outcome}\label{sec:ring-outcome}

The \emph{ring algorithm} receives $\Gh$ and a ring input. It replaces every fixed group by its
normalization, which keeps it valid and does not increase its charge; let $\Gamma_N$ be the
resulting list and $F_N=\chg(\Gamma_N)\le F$. It computes the configuration of
\cref{lem:ring-simplify} for the given input, with $m$ used sites, and returns:
\begin{enumerate}[label=(\arabic*)]
\item if $m\ge3$ and a runtime check passes: the result $r_{\mathrm{gen}}$ obtained by closing the
  generic network of the input with $\Gamma_N$ (\cref{lem:ring-generic}(a)), and the result
  $r_{\mathrm{con}}$ with the same network and the normalization of $R(\sigma^*)$
  (\cref{lem:ring}) as closed solution; the check asks that there are at most $|V(\Gh)|$ groups,
  that the links are distinct, and that the networks of the variable groups are well aligned
  lists whose links are host edges ending on the cycle;
\item if $m\le2$ and $|\mathcal B|\le1$: the result $r_{\mathrm{bin}}$ obtained by closing
  $N_{\mathrm{bin}}$ (\cref{lem:ring-generic}(b)), the result $r_{\mathrm{two}}$ with the same
  network and the normalization of $R_{\mathrm{cl}}$ (\cref{lem:twosite}) as closed solution, and,
  if $k\ge6$, $|P|\ge2$ and $C>B'-2$, the far result (\cref{lem:ring-far});
\item no result otherwise.
\end{enumerate}

\begin{theorem}[The ring outcome]\label{thm:ring-outcome}
The ring algorithm runs in polynomial time. Measure results and lists of groups by their encoding
length plus sixteen times the encoding lengths of the attachment lists of their networks. On every
input, valid or not, whose variable groups have constants and incidence coefficients in
$\frac13\Z$ and auxiliary vertices named after their own vertices, the number of results is
bounded by a polynomial in the encoding length of the input without its groups, and the measure
of each result is at most that of the groups plus such a polynomial. Given a valid ring input, every
result is valid for $W$, its incidences are those of $I$ (up to order), its auxiliary names are
fresh names of the tag or names of the groups, its auxiliary vertices are named after vertices of
$W$, and its constants and incidence coefficients are multiples of $\frac13$ when those of the
groups are. Moreover there is $F'\le F$ such that, with $B'=\frac43k+F'$:
\begin{enumerate}[label=(O\arabic*)]
\item some result of type (A) has network value at most $B'-\frac43$;
\item either some result of type (A) has a closed solution of size at most $B'-2$, or there is an
  integer $C$ with $B'-C\in\{\frac43,\frac53\}$ such that
  \begin{enumerate}[label=(\alph*)]
  \item some result of type (A) has a closed solution of size at most $C$;
  \item if $k\ge6$ and $|P|\ge2$, some result of type (S) or (P) has budget at most $B'$;
  \item if $k\le5$, then $c_W(X)\le C$ in $\Gh$ for every even $X\subseteq P$,
    $c_W(\{z_i,z_{i+1}\})\le C-1$ in $\Gh$ whenever $z_i,z_{i+1}\in P$, and $B'-C=\frac43$
    only if $k=4$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Let the input be valid. Normalization keeps a fixed group valid, so the input with $\Gamma_N$ is
valid. The runtime check of (1) holds: the groups have disjoint nonempty vertex sets in $V(\Gh)$,
the links are distinct incidences of distinct groups, and validity gives the rest. By
\cref{lem:ring-simplify} the configuration is simplified, so $m\ne1$, and $|\mathcal B|\le1$ if
$m\le2$.

\emph{Case $m\ge3$.} Take $F'=F$. By \cref{lem:ring-generic}(a), $r_{\mathrm{gen}}$ is a valid
result of type (A) with incidences $I$ and value $\frac43k-\frac43+F_N\le B'-\frac43$, which is
(O1). The result $r_{\mathrm{con}}$ has the same network, and by \cref{lem:ring} its closed solution
is inside $W$, connects $W$ and is even (normalization keeps these properties), with size at most
$\frac43k+F'_{\mathrm{cfg}}-2\le B'-2$, where $F'_{\mathrm{cfg}}\le F$ is the charge of the
configuration. So $r_{\mathrm{con}}$ is valid and gives the first alternative of (O2).

\emph{Case $m\le2$.} Take $F'$ the charge of the configuration, at most $F$. By
\cref{lem:ring-generic}(b), $r_{\mathrm{bin}}$ is a valid result of type (A) of value
$B'-\frac43$, which is (O1), and $r_{\mathrm{two}}$ has the same network and, by \cref{lem:twosite},
a valid closed solution of size at most $C$. If $C\le B'-2$ this is the first alternative of (O2).
Otherwise $B'-C\in\{\frac43,\frac53\}$, (a) holds with $r_{\mathrm{two}}$, (c) is
\cref{lem:twosite}(a) restricted to $P$, and for (b), if $k\ge6$ and $|P|\ge2$, the algorithm
returns the far result, which has type (S) and budget at most $B'$ by \cref{lem:ring-far}.

The other properties of the results are bookkeeping: the generic networks keep the incidences
and the names of the groups and take their own names from the tag, and their constants are
integers plus charges, which are in thirds when the groups' constants are.

\emph{Running time and size.} The simplification is polynomial by \cref{lem:ring-simplify}.
Combining concatenates the group networks with a circle network of size polynomial in $k$
(\cref{def:mass1-combine}); closing uses one call of \cref{thm:join}; \cref{lem:ring} uses one call
of \cref{cor:prelim-mineven} on a multigraph of the size of the input; $R_{\mathrm{cl}}$ is
explicit; and the far network has $37$ rules for each of the $k$ circle edges, each guarded by at
most eight clauses, each a parity of at most $|I|$ incidence bits or a threshold over at most $k$
such parities. All partial solutions placed in results are normalized, so their multiplicities
are at most two, and the runtime checks of (1) and (2) bound the number of groups and links on
every input; on valid inputs they always pass. With these safeguards, each result consists of the
groups, which are copied, and polynomially many further entries of polynomial size. Combining
writes the two attachments of each link once more into the auxiliary multigraph, which the
weight on the attachment lists in the measure pays for, and constants in $\frac13\Z$ keep the
sums of constants short; this gives the bound on the measure.
\end{proof}

Together with \cref{lem:porttest}, \cref{thm:ring-outcome} is what the rounding of a cover uses from
this section (\cref{sec:mass1-menu,sec:mass2}).

\section{Rounding a cover}\label{sec:mass1}

This section and \cref{sec:mass2} prove the rounding theorem. It turns a cover of a reduced
graph, either the walk cover of \cref{prop:walkcover} or the cycle cover of \cref{lem:cyclecover},
into a multiset of edges of $G$ whose support connects $V(G)$ and whose size is $4/3$ of the length
of the cover, up to a correction for the defects, minus a saving. The saving is $(L-n)/270$ in
the walk case and $p/54$ for the $p$ pentagons in the cycle case.

\begin{theorem}[Rounding a cover]\label{thm:rounding}
There is a deterministic algorithm, polynomial on every input, that receives a bit telling the
walk case from the cycle case, a graph $G$ and a cover $\mathcal C$ of $G$, and outputs a
multiset $F$ of edges of $G$ with the following properties. Let $K\ge30$, let $G$ be reduced with
parameter $K$ (\cref{def:reduced}), and let $\mathcal C$ have total length $L$ and $h$ defects.
\begin{enumerate}[label=(\alph*)]
\item If the bit is the walk case and $\mathcal C$ is a cover of the walk case, then the support of
  $F$ connects $V(G)$, $|\odd(F)|\le16h$, and
  \[|F|\le\tfrac43L+37h-\tfrac{L-n}{270}.\]
\item If the bit is the cycle case and $\mathcal C$ is a cover of the cycle case with $p$
  nonexceptional units of length five, then the support of $F$ connects $V(G)$,
  $|\odd(F)|\le16h$, and
  \[|F|\le\tfrac43L+37h-\tfrac{p}{54}.\]
\end{enumerate}
\end{theorem}

Since the support of $F$ connects $V(G)$, $\price(F)=|F|$.

\paragraph{Plan.} The units of the cover are contracted, and the quotient is cut into blocks along a
rooted tree (\cref{lem:blocktree}). Each nonroot unit $u$, together with everything below it, forms
a \emph{piece} $W_u$, summarized by a \emph{result}: a parity network of one of the three types of
\cref{sec:blk}. The algorithm passes once over the blocks, children first. At a block it rounds the
kids' results into groups attached to the parent unit (\cref{lem:block}); at a unit it closes the
walk of the unit with the groups waiting there and produces the unit's result, chosen from a short
menu (\cref{sec:mass1-menu}). The root is closed by a single even multiset. The analysis gives each
unit a share of the saving and proves, by induction up the tree, that the effective budget of every
result stays below $4/3$ of the length below it, plus a surcharge per exceptional unit, minus the
shares below it (\cref{thm:mass1-accounting}). The local inequalities behind the induction are the
passing lemma (\cref{lem:pass}) for most units and the small-subtree lemma (\cref{lem:smallsubtree})
for subtrees of at most thirty vertices.

Throughout this section, $K\ge30$ and $G$ is reduced with parameter $K$, except in statements about
the running time, which hold on every input. In particular $G$ is simple, two-connected and has
$n>3K+10$ vertices.

\subsection{Units, the host graph and pieces}\label{sec:mass1-units}

\paragraph{Covers.} Recall from \cref{def:cov-cover} that a cover $\mathcal C$ of $G$ with $h$
\emph{defects} is a list of \emph{units}. A unit $U$ is a closed walk
$x_0\to x_1\to\dots\to x_{k-1}\to x_0$ of length $k=k(U)$ whose steps are labeled \emph{real} or
\emph{artificial}, and $U$ is labeled \emph{exceptional} or not. Its \emph{actual vertices} $V(U)$
are the distinct $x_i$; we write $n_v=n_v(U)=|V(U)|$ and $d=d(U)=k-n_v\ge0$ for the number of
repeated visits. We use the properties (U1)--(U8) of \cref{def:cov-cover} by their numbers: units
have length at least four (U1), real steps are edges of $G$ (U2), the sets $V(U)$ partition $V(G)$
(U3) and are connected in $G$ (U4), nonexceptional units have no artificial step (U5), units with
$n_v\le3$ are exceptional of length four (U6), units with $n_v\ge4$ have $k\le2n_v$ (U7), and there
are at most $h$ exceptional units and at most $4h$ artificial steps (U8). In the \emph{walk case}
every nonexceptional unit has $n_v\ge4$; in the \emph{cycle case} every nonexceptional unit is a
cycle of $G$ of length at least five, with distinct positions. The \emph{total length} is
$L=\sum_Uk(U)$, and $p$ is the number of \emph{pentagons}, the nonexceptional units of length five.

\begin{lemma}\label{lem:mass1-unitfacts}
Every unit $U$ satisfies $d(U)\le3n_v(U)$. A nonexceptional unit satisfies $d(U)\le n_v(U)$, and
$d(U)=0$ in the cycle case; its steps are real, are edges of $G$, and are not loops. Moreover
$\sum_Un_v(U)=n$ and $\sum_Ud(U)=L-n$.
\end{lemma}

\begin{proof}
If $n_v\le3$ then $k=4$ by (U6), so $d=4-n_v\le3\le3n_v$, since $n_v\ge1$. If $n_v\ge4$ then
$k\le2n_v$ by (U7), so $d\le n_v$ (\cref{lem:cov-basic}). A nonexceptional unit has $n_v\ge4$ in
the walk case and no repeated vertex in the cycle case, which gives the second statement. Its steps
are real by (U5), hence edges of the simple graph $G$ by (U2). The sums follow from (U3).
\end{proof}

\paragraph{The host graph.} Let $A$ be the list of the artificial edges, the artificial steps that
are not loops, and let $\Gh$ be the host graph, the multigraph $G$ with the edges of $A$ added;
the edges of $G$ keep their indices in $\Gh$. By (U5) an artificial edge joins two distinct actual
vertices of one exceptional unit, so $\Gh$ is loopless and every edge of $\Gh$ joining two
different units is an edge of $G$. By (U8), $|A|\le4h$. Every step of a unit that is not a loop
is an edge of $\Gh$, and we fix one such edge for each step. All networks, results and groups of
this section live in $\Gh$; the artificial edges are removed only at the very end.

\paragraph{The tree of blocks.} Let $Q$ be the quotient of $G$ by the cover: its vertices are the
units, and its edges are the edges of $G$ between different units. By \cref{lem:blocktree} we
compute in polynomial time a rooted tree of blocks $\mathcal T$: a root unit $r$, and a list of
blocks, each with a \emph{parent} unit, a nonempty list of \emph{kid} units, and a set of edges of
$G$ between units of the block. We use the following properties, which hold since $G$ is reduced.
\begin{enumerate}[label=(B\arabic*)]
\item Every nonroot unit is a kid of exactly one block, and the root is a kid of none.
\item The blocks are listed children first: a block whose parent is $u$ comes before the block
  having $u$ as a kid.
\item The units of each block with its edges form a nonseparable multigraph, and the edge sets of
  the blocks partition the edges of $Q$.
\item For every nonroot unit $u$, writing $W_u$ for its piece (defined below), $2|W_u|\le n$.
\item For every nonroot unit $u$, every edge of $G$ with exactly one end in $W_u$ is an edge of the
  block having $u$ as a kid and has an end in $V(u)$.
\item For every nonroot unit $u$ with $|W_u|\ge2$, the boundary $\partial W_u$ has at least two
  vertices.
\end{enumerate}
The \emph{child blocks} of a unit $u$ are the blocks whose parent is $u$. The \emph{descendants} of
$u$ are $u$ itself and the descendants of the kids of its child blocks; by (B1) and (B2) this
defines a rooted tree on the units, with root $r$. The \emph{piece} of $u$ is
$W_u=\bigcup_{x}V(x)$ over the descendants $x$ of $u$. By (U3) and (B1),
\begin{equation}\label{eq:mass1-piece}
  W_u=V(u)\sqcup\bigsqcup_{b}\bigsqcup_{x\in\mathrm{kids}(b)}W_x ,
\end{equation}
the union over the child blocks $b$ of $u$ being disjoint, $|W_u|=\sum_xn_v(x)$ over the
descendants $x$ of $u$, and $W_r=V(G)$.

The \emph{outer incidences} of $W_u$ are the edges of $\Gh$ with exactly one end in $W_u$, each
oriented from its end in $W_u$, its \emph{port}. Artificial edges never leave a piece, so by (B5)
the outer incidences of a nonroot piece $W_u$ are edges of the block having $u$ as a kid and have
their ports in $V(u)$; their ports are exactly the vertices of $\partial W_u$. The root piece has
no outer incidence.

\begin{lemma}\label{lem:mass1-piececonn}
Every piece $W_u$ induces a connected subgraph of $G$.
\end{lemma}

\begin{proof}
By induction from the leaves of the tree of units. The set $V(u)$ is connected by (U4), and each
$W_x$ in \eqref{eq:mass1-piece} is connected by induction and contains $V(x)$. Let $b$ be a child
block of $u$. Its units with its edges form a connected multigraph by (B3), and an edge of $b$
between units $y$ and $y'$ joins a vertex of $V(y)$ to a vertex of $V(y')$. Since $V(u)$ and the
$V(x)$, $x\in\mathrm{kids}(b)$, lie in the connected sets $V(u)$ and $W_x$, these edges link all
of them. So $W_u$ is connected.
\end{proof}

\subsection{Results, groups and what a unit delivers}\label{sec:mass1-contracts}

We recall the objects of \cref{sec:blk} in the form used here. A \emph{network} $N$
(\cref{def:network}) on a set $W$ of vertices of $\Gh$ has an auxiliary multigraph $H(N)$, whose
edges carry coefficients, a list of \emph{incidences} (edges of $\Gh$ from a port in $W$ to a
vertex outside $W$), each attached at a vertex of $H(N)$ and carrying a coefficient, a constant
$c_0(N)$, and explicit realization rules. It is \emph{well formed} if the names of its auxiliary
edges and incidences are pairwise distinct and the attachments and the ends of the auxiliary edges
are vertices of $H(N)$ (the remaining conditions only align the lists of the encoding). A
\emph{selection} $y$ gives a bit to every auxiliary
edge and every incidence; it is \emph{even} if at every vertex of $H(N)$ the selected auxiliary
edges and the selected incidences attached there have even total. Its \emph{cost} is $c_0(N)$ plus
the coefficients of the selected edges and incidences, and the \emph{value} $\val(N)$ is the cost at
the vector with all entries $2/3$. The network is \emph{sound on $W$} if every even selection
realizes a multiset of edges of $\Gh$ with both ends in $W$, connecting $W$, whose odd vertices in
$W$ are exactly the ports at which an odd number of selected incidences start, and whose size is at
most the cost.

A \emph{result} $r$ for a piece $W$ has a type, (A), (S) or (P), and a network $N(r)$; a result of
type (A) also carries a \emph{closed solution} $Z(r)$, one of type (S) a side in $\{0,1\}$ for
every incidence, and one of type (P) a list of compatible pairs of incidences. The result is
\emph{valid} for $W$ if $N(r)$ is well formed and sound on $W$, its incidences are valid for $W$
(distinct edges from a port in $W$ to a far end outside $W$), its incidence coefficients are
nonnegative, and, for type (A), the multigraph $H(N(r))$ is bridgeless and $Z(r)$ is a multiset of
edges inside $W$ connecting $W$ with all degrees even; for types (S) and (P) the network, the
sides and the compatible pairs have the special shapes of \cref{def:blk-result}. The
\emph{budget} of $r$ is
\[
  \beta(r)=\max\bigl(\val(N(r))+\tfrac43,\;|Z(r)|+2\bigr),\qquad c_0(N(r))+\tfrac43,\qquad
  c_0(N(r))+\tfrac53
\]
for types (A), (S) and (P), and its \emph{effective budget} is $\eff(r)=\beta(r)-\frac19$ if $r$ has
type (P) and $\eff(r)=\beta(r)$ otherwise.

A \emph{group} $\gamma$ at a unit with actual vertices $V$ has a nonempty vertex set $U(\gamma)$
disjoint from $V$ and is either \emph{variable} or \emph{fixed}. A variable group has a
well-formed network, sound on $U(\gamma)$, with at least one incidence; its incidences, the
\emph{links} of $\gamma$, are distinct edges from a port in $U(\gamma)$ to a far end in $V$; its
auxiliary multigraph is connected, and is bridgeless once one new vertex is joined to the
attachments of all links. Its realizations never contain the links themselves: the user of the
group adds every selected link once, and reserves one \emph{designated} link. A fixed group has a
multiset $\mathrm{fix}(\gamma)$ of edges of $\Gh$, each with an end in $U(\gamma)$ and both ends in
$U(\gamma)\cup V$, connecting $U(\gamma)$, even at every vertex of $U(\gamma)\cup V$, and
containing an edge with an end in $V$. The \emph{charge} of $\gamma$ is
\[
  \chg(\gamma)=\val+\tfrac23(\#\text{links}+1)\quad\text{(variable)},\qquad
  \chg(\gamma)=|\mathrm{fix}(\gamma)|\quad\text{(fixed)}.
\]
The \emph{total charge} of a list $\Gamma$ of groups is
$\chg(\Gamma)=\sum_{\gamma\in\Gamma}\chg(\gamma)$.
The rounding of one block (\cref{lem:block}) receives the actual vertices of the parent unit and,
for every kid $x$, its actual vertices, its piece $W_x$ and a valid result for $W_x$ whose
incidences are the edges of the block at $V(x)$. It returns groups at the parent unit that are
valid, whose vertex sets partition the union of the kids' pieces, whose links are edges of the
block, and whose total charge is at most the sum of the effective budgets of the kids' results.

\begin{definition}[Admissible results and groups]\label{def:mass1-admissible}
Let $u$ be a unit.
\begin{enumerate}[label=(\roman*)]
\item If $u$ is not the root, a result $r$ is \emph{admissible for $u$} if it is valid for $W_u$ in
  $\Gh$ and its incidences are the outer incidences of $W_u$, each once.
\item A list $\Gamma$ of groups is \emph{admissible at $u$} if every group of $\Gamma$ is valid at
  $V(u)$, the set $V(u)$ and the vertex sets $U(\gamma)$, $\gamma\in\Gamma$, partition $W_u$, and
  every link of a variable group of $\Gamma$ is an edge of a child block of $u$.
\end{enumerate}
\end{definition}

Both notions also contain bookkeeping that we do not spell out. Signals carry global names: the
incidence of an edge $e$ is named after $e$, and every unit and every block draws fresh names from
a tag of its own. An admissible result or list of groups uses only names owned by the units and
blocks of the subtree, so networks of disjoint subtrees never share a name and are combined without
renaming. Admissibility also asks that constants and incidence coefficients be multiples of $1/3$,
and that every auxiliary vertex be named after a vertex of the piece; these conditions only serve
to keep sizes additive (\cref{sec:mass1-time}).

\subsection{The pass over the tree of blocks}\label{sec:mass1-pass}

The pass is parametrized by a \emph{unit rule} $\rho$, which gives the result $\rho(w,\Gamma)$ of
a nonroot unit $w$ from the groups $\Gamma$ waiting at $w$. Its state is a list of entries
$(u,\Gamma)$: groups $\Gamma$ waiting for the unit $u$. It starts empty and processes the blocks in
their order. At a block $b$:
\begin{enumerate}[label=(\arabic*)]
\item for every kid $x$ of $b$ (repetitions removed), let $\Gamma_x$ be the concatenation of the
  groups of the entries with key $x$, and $r_x=\rho(x,\Gamma_x)$;
\item remove the entries whose key is a kid of $b$;
\item if every $r_x$ passes a runtime test (constants and incidence coefficients in thirds,
  auxiliary vertices named after vertices of $W_x$), call the block algorithm of \cref{lem:block}
  on $\Gh$, the actual vertices of the parent, the kids with their actual vertices, pieces and
  results $r_x$, the edges of $b$, and the tag of $b$; otherwise take no groups;
\item append the entry $(\mathrm{par}(b),\Gamma_b)$, where $\Gamma_b$ are the groups obtained.
\end{enumerate}
After the last block, $\Gamma_r$ is the concatenation of the groups waiting at the root. For every
unit $u$ let $\Gamma_u$ be the concatenation, in block order, of the lists $\Gamma_b$ over the child
blocks $b$ of $u$.

\begin{lemma}[The pass]\label{lem:mass1-fold}
Assume that $\rho(w,\Gamma)$ is admissible for $w$ whenever $w$ is a nonroot unit and $\Gamma$ is
admissible at $w$. Then, for every unit $u$, the groups collected at $u$ are $\Gamma_u$, the list
$\Gamma_u$ is admissible at $u$, and
\begin{equation}\label{eq:mass1-kideff}
  \chg(\Gamma_u)\le\sum_{b}\sum_{x\in\mathrm{kids}(b)}\eff(r_x),
\end{equation}
the first sum over the child blocks $b$ of $u$, where $r_x=\rho(x,\Gamma_x)$.
\end{lemma}

\begin{proof}
First we identify the waiting groups. Let $b$ be a block and $x$ a kid of $b$. Every child block of
$x$ comes before $b$ by (B2), and its entry has key $x$. An entry with key $x$ is removed only when
a block having $x$ as a kid is processed, and $b$ is the only such block by (B1). Hence, when $b$
is processed, the entries with key $x$ are exactly those of the child blocks of $x$, and the groups
collected at $x$ are $\Gamma_x$. Likewise the root is a kid of no block, so the groups collected at
the root are $\Gamma_r$.

We prove the remaining claims for $u$ by induction along the tree of units, from the leaves. Let
$b$ be a child block of $u$ and $x$ a kid of $b$. By induction $\Gamma_x$ is admissible at $x$, so
$r_x$ is admissible for $x$. The input of the block algorithm at $b$ is then valid: the pieces of
the kids are disjoint and avoid $V(u)$ by \eqref{eq:mass1-piece}; each $r_x$ is valid for $W_x$;
the incidences of $r_x$ are the outer incidences of $W_x$, which by (B5) are exactly the edges of
$b$ with an end in $V(x)$; and the multigraph of the block input on its members is the quotient
of $b$ relabeled, nonseparable by (B3). Admissible results pass the runtime test of step (3). By
\cref{lem:block}, the groups $\Gamma_b$ are valid at $V(u)$, their vertex sets partition
$\bigcup_{x\in\mathrm{kids}(b)}W_x$, their links are edges of $b$, and
$\chg(\Gamma_b)\le\sum_{x\in\mathrm{kids}(b)}\eff(r_x)$. Concatenating over the child blocks of
$u$, the groups of $\Gamma_u$ are valid at $V(u)$, their vertex sets together with $V(u)$
partition $W_u$ by \eqref{eq:mass1-piece}, their links are edges of child blocks of $u$, and
\eqref{eq:mass1-kideff} holds. The groups of different child blocks use names owned by different
blocks and subtrees, which gives the bookkeeping part of admissibility.
\end{proof}

\subsection{Combining a unit network with its groups, and closing}\label{sec:mass1-combine}

For a list $\Gamma$ of groups at a set $V$, the \emph{link incidences} of $\Gamma$ are the links of
the variable groups of $\Gamma$, viewed from $V$: the incidence along the link with port its end in
$V$. Let $w$ be a unit and $\Gamma$ admissible at $w$. A \emph{unit network} for $(w,\Gamma)$ is a
well-formed network $N$, sound on $V(w)$ in $\Gh$, whose incidences are the outer incidences of
$W_w$ followed by the link incidences of $\Gamma$ (at $V(w)$), and whose fresh names come from the
tag of $w$.

\begin{definition}[Combining]\label{def:mass1-combine}
Let $\Gamma$ be a list of groups at a set $V$ and $N$ a network among whose incidences are the link
incidences of $\Gamma$. The network $N\oplus\Gamma$ is the standard gluing (\cref{def:blk-glue}) of
$N$, with piece $V$, and of the networks of the variable groups of $\Gamma$, with pieces their
vertex sets, along the links, the reserved edges being the \emph{designated} links, the first link
of every variable group; followed by the fixed groups. Explicitly: every link $e$ is an incidence of
$N$ and an incidence of one group network, with the same name; the two are replaced by one
auxiliary edge between their attachments, named like them, whose coefficient is $\lambda_e$ plus
the coefficients of the two incidences, where $\lambda_e=-1$ if $e$ is designated and $\lambda_e=1$
otherwise, with the rule ``one copy of $e$ if selected''; every designated link adds $2$ to the
constant and the rule ``two copies of $e$ if not selected''. Finally every fixed group $\gamma$ of
$\Gamma$ adds a constant rule realizing $\mathrm{fix}(\gamma)$, and $|\mathrm{fix}(\gamma)|$ to the
constant.
\end{definition}

\begin{lemma}[Combining]\label{lem:mass1-combine}
Let $V$ be a set of vertices of $\Gh$, $\Gamma$ a list of groups valid at $V$ whose vertex sets are
pairwise disjoint and disjoint from $V$, and $W=V\cup\bigcup_{\gamma\in\Gamma}U(\gamma)$. Let $N$
be a well-formed network, sound on $V$ in $\Gh$, whose incidences are distinct edges from a port in
$V$ to a far end outside $V$; among them are the link incidences of $\Gamma$, and the far ends of
the others lie outside $W$. Assume that the auxiliary vertices of $N$ and of the network of every
variable group $\gamma$ are named after vertices of $V$ and of $U(\gamma)$, respectively, and that
the auxiliary names of all these networks are pairwise distinct and differ from the names of all
their incidences. Then:
\begin{enumerate}[label=(\alph*)]
\item $N\oplus\Gamma$ is well formed and sound on $W$ in $\Gh$; its incidences are those of $N$
  that are not links, with their coefficients in $N$, and they are valid for $W$; and
  \[\val(N\oplus\Gamma)=\val(N)+\chg(\Gamma).\]
  In particular, if the incidence coefficients of $N$ are nonnegative, so are those of
  $N\oplus\Gamma$.
\item Let $y$ be an even selection of $N\oplus\Gamma$ and $y_N$ the selection of $N$ that gives
  every link the bit of its glued edge and agrees with $y$ on the other names of $N$. Then $y_N$ is
  even; the difference $\cost(y)-\cost_N(y_N)$ depends only on the bits of the links and of the
  auxiliary edges of the group networks; and the realization of $y$ is $R_N(y_N)$ plus a multiset
  of size at most this difference.
\item If $H(N)$ is connected, then $H(N\oplus\Gamma)$ is connected, and every edge of
  $H(N\oplus\Gamma)$ that is not an edge of $H(N)$ lies on a cycle. In particular, if $H(N)$ is
  bridgeless, so is $H(N\oplus\Gamma)$.
\end{enumerate}
If $\Gamma$ is admissible at a unit $w$ and $N$ is a unit network for $(w,\Gamma)$, the hypotheses
hold with $V=V(w)$; then $W=W_w$, and the incidences of $N\oplus\Gamma$ are the outer incidences of
$W_w$.
\end{lemma}

\begin{proof}
A link of a variable group $\gamma$ has one end in $U(\gamma)$ and the other in $V$, so it is a
link of no other group, and it carries exactly two incidences of the parts: one of $N$ and one of
the network of $\gamma$. The parts have disjoint pieces and, by the naming assumption, disjoint
auxiliary vertices and distinct auxiliary names; so the standard gluing is defined, and by
\cref{lem:blk-glue}(a), with the fixed groups added to the constant and the rules,
\begin{align*}
  \cost(y)-\cost_N(y)&=\sum_\gamma\cost_\gamma(y)+\sum_{e\text{ link}}y_e
  +\sum_{e\text{ designated}}2(1-y_e)+\sum_{\gamma\text{ fixed}}|\mathrm{fix}(\gamma)|,\\
  R(y)&=R_N(y)+\sum_\gamma R_\gamma(y)+\sum_{e\text{ link},\,y_e=1}e+
  \sum_{e\text{ designated},\,y_e=0}2e+\sum_{\gamma\text{ fixed}}\mathrm{fix}(\gamma)
\end{align*}
for every selection $y$, the sums over $\gamma$ running over the variable groups; here a
selection of $N\oplus\Gamma$ is read on $N$ as $y_N$, since the glued edges keep the names of the
links, and $y$ is even if and only if it is even for every part.

\emph{Value.} A glued link that is not designated has total coefficient $1$ plus the coefficients
of its two incidences, so it adds $2/3$ to the value beyond what the two incidences contributed to
the values of the parts. A designated link adds $2-\frac23=\frac43$. A fixed group adds its size.
Summing, $\val(N\oplus\Gamma)$ is $\val(N)$ plus, for each variable group, its value plus
$\frac23(\#\text{links}+1)$, plus the sizes of the fixed groups, that is $\val(N)+\chg(\Gamma)$.

\emph{Soundness and (b).} Let $y$ be an even selection of $N\oplus\Gamma$. Then $y_N$ and the
induced selection of every group network are even, and by soundness $R_N=R_N(y_N)$ is inside $V$ and
connects $V$, and for every variable group $\gamma$ the multiset $R_\gamma$ is inside $U(\gamma)$,
connects $U(\gamma)$ and has size at most $\cost_\gamma(y)$. The display gives (b): the difference
of the costs involves only the bits of the links and of the group networks, and $R(y)-R_N$ has size
at most $\sum_\gamma\cost_\gamma(y)+\sum_{e\text{ link}}y_e
+\sum_{e\text{ designated}}2(1-y_e)+\sum|\mathrm{fix}(\gamma)|$, which is the difference. The edges
of $R(y)$ lie in $W$. It connects $W$: $R_N$ connects $V$; each variable group is connected by
$R_\gamma$ and joined to $V$ by its designated link, present once or twice; each fixed group is
connected and has an edge to $V$. For the parities, take $v\in V$. In $R_N$ the parity at $v$ is
that of the selected incidences of $N$ at $v$; the selected links themselves add one each, the
designated unselected links two, and the fixed groups an even number. So $v$ is odd exactly when an
odd number of selected incidences of $N$ that are not links start at $v$. At a vertex of a variable
group the selected links at $v$ appear in $R_\gamma$ and once more as edges, so the degree is even;
the vertices of fixed groups are even since $\mathrm{fix}(\gamma)$ is. No incidence of
$N\oplus\Gamma$ starts outside $V$. Finally
$|R(y)|\le\cost_N(y_N)+\bigl(\cost(y)-\cost_N(y_N)\bigr)=\cost(y)$. Well-formedness: the parts have
disjoint auxiliary vertices and distinct names, and each link is an incidence of exactly two parts.

\emph{Incidences.} After the links are glued, the remaining incidences are those of $N$ that are
not links, with the coefficients they had in $N$. They are distinct, have their ports in
$V\subseteq W$, and their far ends lie outside $W$ by assumption.

\emph{(c).} The graph $H(N\oplus\Gamma)$ is connected, since $H(N)$ and every group network are,
and every group network is joined to $H(N)$ by its links, of which it has at least one. Let $e$ be
an edge of $H(N\oplus\Gamma)$ that is not in $H(N)$. Then $e$ belongs to a variable group $\gamma$,
as an edge of its network or as a link. Join one new vertex $\rho$ to the attachments of the links
of $\gamma$ in its network; this graph is bridgeless, so $e$, or the edge from $\rho$ that stands
for the link $e$, lies on a cycle. If the cycle avoids $\rho$ it is a cycle of
$H(N\oplus\Gamma)$; otherwise it passes through $\rho$ along two links, and replacing $\rho$ by
these two glued edges and a path of the connected graph $H(N)$ between their ends in $N$ gives a
closed walk of $H(N\oplus\Gamma)$ through $e$ once. So $e$ is not a bridge. If $H(N)$ is
bridgeless, its edges lie on cycles of $H(N)$, and $H(N\oplus\Gamma)$ is bridgeless.

\emph{Units.} Let $\Gamma$ be admissible at $w$ and $N$ a unit network. The groups are valid at
$V(w)$ and their vertex sets partition $W_w\setminus V(w)$ (\cref{def:mass1-admissible}). The
outer incidences of $W_w$ are distinct edges with ports in $V(w)$ and far ends outside $W_w$; the
links are distinct edges from $V(w)$ to the vertex sets of the groups, so they differ from the
outer incidences and from each other. The naming assumptions are the bookkeeping part of
admissibility, with the fresh names of $w$ for $N$.
\end{proof}

\begin{lemma}[Closing a network]\label{lem:mass1-close}
Let $M$ be a well-formed network, sound on $W$, whose incidences are valid for $W$, with bridgeless
auxiliary multigraph and nonnegative incidence coefficients. Let $C^*$ be an even edge set of $H(M)$
of least weight for the weights given by the auxiliary coefficients; it is computed in polynomial
time as a minimum $\varnothing$-join (\cref{thm:join}). The selection $y^*$ of the edges of $C^*$,
with no incidence selected, is even, and it realizes a multiset $Z^*$ of edges inside $W$,
connecting $W$, with all degrees even and $|Z^*|\le\val(M)$. Hence $\closeres(M)$, the result of
type (A) with network $M$ and closed solution $Z^*$, is valid for $W$, and
$\beta(\closeres(M))\le\val(M)+2$.
\end{lemma}

\begin{proof}
At every vertex of $H(M)$ the set $C^*$ has even degree and no incidence is selected, so $y^*$ is
even. By the $2/3$ theorem (\cref{thm:twothirds}) some even edge set $C$ of the bridgeless
multigraph $H(M)$ has weight at most $\frac23$ of the total weight of the auxiliary coefficients,
and $C^*$ weighs at most $C$. The cost of $y^*$ is therefore at most
$c_0(M)+\frac23\sum_ec_e\le c_0(M)+\frac23\bigl(\sum_ec_e+\sum_jc_j\bigr)=\val(M)$, where the
$c_j\ge0$ are the incidence coefficients. Soundness gives the properties of $Z^*$, with no odd
vertex since no incidence is selected, and $|Z^*|$ is at most the cost. The other conditions of
validity for type (A) are the hypotheses on $M$. Then
$\beta=\max(\val(M)+\frac43,|Z^*|+2)\le\val(M)+2$.
\end{proof}

\paragraph{Normalization.} For a multiset $Z$ of edges let $\nrm(Z)$ replace every multiplicity
$m\ge1$ by $2-(m\bmod2)\in\{1,2\}$. It has the same support and the same parities as $Z$ and
$|\nrm(Z)|\le|Z|$. Normalizing the closed solution of a result keeps it valid and does not increase
$\beta$ or $\eff$; normalizing the multiset of a fixed group keeps the group valid and does not
increase its charge. All unit results of the algorithm are normalized, and the fixed groups are
normalized before a unit is rounded; this keeps sizes bounded (\cref{sec:mass1-time}).

\subsection{Tree credit}\label{sec:mass1-tree}

Tree credit is the universal fallback of the menu: it applies to every unit, exceptional or not,
and to the root.

\begin{definition}[Tree-credit network]\label{def:mass1-tcnet}
Let $U$ be a unit with walk $x_0\to\dots\to x_{k-1}\to x_0$. Delete the steps that are loops (they
are artificial); the remaining steps $s_1,\dots,s_{k'}$, $k'\le k$, still form a closed walk
through every actual vertex, starting at $x_0$. Call $s_i$ a \emph{tree step} if its end is
visited for the first time, that is, differs from $x_0$ and from the ends of $s_1,\dots,s_{i-1}$.
For a list $I$ of incidences with ports in $V(U)$, the \emph{tree-credit network} $\TCnet(U,I)$
has the auxiliary multigraph on $V(U)$ with edges $s_1,\dots,s_{k'}$, the incidences $I$ attached
at their ports with coefficient $0$, the coefficient $-1$ on tree steps and $+1$ on the other
steps, the constant $2$ per tree step, and the rules: a selected step contributes one copy of its
edge of $\Gh$, an unselected tree step two copies, an unselected other step nothing.
\end{definition}

\begin{lemma}\label{lem:mass1-tcnet}
The tree steps form a spanning tree of $V(U)$ with $n_v-1$ edges. The network $\TCnet(U,I)$ is
well formed and sound on $V(U)$ in $\Gh$ (for incidences $I$ leaving $V(U)$ with ports in
$V(U)$), its auxiliary multigraph is bridgeless, its incidence coefficients are zero, and
\[\val(\TCnet(U,I))\le\tfrac43k-\tfrac23(d+1).\]
\end{lemma}

\begin{proof}
Every actual vertex other than $x_0$ is the end of exactly one tree step, which joins it to a vertex
visited earlier; so the tree steps form a spanning tree with $n_v-1$ edges. For a selection $y$
the cost is $\sum_{\text{tree}}(2-y_s)+\sum_{\text{other}}y_s$, which is exactly the size of the
realization. The realization lies inside $V(U)$ and contains every tree step at least once, so it
connects $V(U)$. At a vertex $v$ the unselected tree steps contribute two each, so the degree of $v$
has the parity of the number of selected steps at $v$ (no step is a loop), which by evenness is the
parity of the number of selected incidences at $v$. The value is
$\frac43(n_v-1)+\frac23(k'-n_v+1)=\frac23k'+\frac23(n_v-1)\le\frac23k+\frac23(k-d-1)$. The
auxiliary multigraph is connected, as it contains a spanning tree, and every step lies on the closed
walk $s_1\dots s_{k'}$: after deleting $s_i$, the rest of the walk joins its two ends. So it is
bridgeless.
\end{proof}

For a unit $w$ and $\Gamma$ admissible at $w$, the \emph{tree-credit result} is
\[
  \tcres(w,\Gamma)=\nrm\bigl(\closeres\bigl(\TCnet(w,I_w\cdot L_\Gamma)\oplus\Gamma\bigr)\bigr),
\]
where $I_w$ are the outer incidences of $W_w$, $L_\Gamma$ the link
incidences of $\Gamma$, and $\nrm$ normalizes the closed solution.

\begin{lemma}[Tree credit]\label{lem:treecredit}
Let $w$ be a unit (the root allowed), $\Gamma$ admissible at $w$, $F=\chg(\Gamma)$, and let $k$,
$d$ be the length and the number of repeated visits of $w$. Then $\tcres(w,\Gamma)$ has type (A),
is valid for $W_w$ with the outer incidences of $W_w$ as incidences (so it is admissible for $w$
if $w$ is not the root), and
\[
  |Z(\tcres(w,\Gamma))|\le\val(N(\tcres(w,\Gamma)))\le\tfrac43k-\tfrac23(d+1)+F,\qquad
  \beta(\tcres(w,\Gamma))\le\tfrac43k-\tfrac23(d+1)+F+2.
\]
In particular, if $w$ is not the root and $w$ is exceptional or has $d\ge3$, then
$\ReqTop(w,F,\tcres(w,\Gamma))$ holds (\cref{def:mass1-req}).
\end{lemma}

\begin{proof}
By \cref{lem:mass1-tcnet}, $\TCnet(w,I_w\cdot L_\Gamma)$ is a unit network for $(w,\Gamma)$ with a
bridgeless auxiliary multigraph and zero incidence coefficients. By \cref{lem:mass1-combine} the
combination is sound on $W_w$, has the outer incidences of $W_w$ (valid for $W_w$), a bridgeless
auxiliary multigraph, nonnegative incidence coefficients, and value at most
$\frac43k-\frac23(d+1)+F$. \Cref{lem:mass1-close} gives validity, the bound on the closed solution
and the bound on $\beta$, and normalization keeps them. For the last claim: if $w$ is exceptional,
$\beta\le\frac43k+F+\frac43-\frac23d$, which is the exceptional case of $\ReqTop$. If $w$ is
nonexceptional with $d\ge3$, then $\eff=\beta\le\frac43k+F+\frac43-\frac23d\le\frac43k+F-\frac d9$,
since $\frac59d\ge\frac53\ge\frac43$.
\end{proof}

\subsection{Shares, marks and the classification of units}\label{sec:mass1-shares}

\begin{definition}[Shares and marks]\label{def:mass1-shares}
The \emph{share} of a unit $U$ is $\mshare(U)=d(U)/270$ in the walk case. In the cycle case it is
$\mshare(U)=1/54$ if $U$ is a nonexceptional unit of length five, and $0$ otherwise. A unit is
\emph{marked} if it is nonexceptional and has $d>0$ (walk case), or is nonexceptional of length five
(cycle case). For a unit $u$, write $L(W_u)$, $\mexc(W_u)$ and $S(W_u)$ for the total length, the
number of exceptional units and the total share of the descendants of $u$.
\end{definition}

\begin{lemma}\label{lem:mass1-shares}
\begin{enumerate}[label=(\alph*)]
\item The total share of all units is $(L-n)/270$ in the walk case and $p/54$ in the cycle case.
\item For every unit, $\mshare(U)\le n_v/90$ and $\mshare(U)\le\frac23(d+1)$. If $U$ is
  nonexceptional, $\mshare(U)\le n_v/270$; if $U$ is exceptional, $\mshare(U)\le d/270$; if
  $n_v\ge6$, $\mshare(U)\le d/9$.
\item A nonexceptional unit with positive share is marked.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from $\sum_Ud(U)=L-n$ (\cref{lem:mass1-unitfacts}) and the definition of $p$.
(b) In the walk case $\mshare=d/270$, and $d\le3n_v$ always, $d\le n_v$ for nonexceptional units
(\cref{lem:mass1-unitfacts}); $d/270\le d/9$ and $d/270\le\frac23(d+1)$. In the cycle case the
share is nonzero only for a nonexceptional pentagon, which has $n_v=5$ and share
$1/54=5/270$; for $n_v\ge6$ or exceptional units it is $0$. (c) is immediate.
\end{proof}

\begin{definition}[Classes of units]\label{def:mass1-classes}
A unit $u$ is \emph{small} if it is not the root and $n_v(u)\le5$; \emph{inner} if it is a strict
descendant of a small unit; a \emph{small root} if it is small and not inner; and \emph{top} if it
is neither small nor inner. The root is top.
\end{definition}

The subtrees of the small roots are disjoint, and every unit is top, a small root, or inner. Inner
units do not enter the accounting: their results only have to be admissible, and the small-subtree
candidates (\cref{sec:mass2}) may ignore the groups they produce.

\begin{lemma}\label{lem:mass1-classes}
\begin{enumerate}[label=(\alph*)]
\item Every nonroot top unit has $n_v\ge6$.
\item Every kid of a child block of a top unit is top or a small root.
\item Every small root $u$ has $|W_u|\le30$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) holds by definition. (b) Let $x$ be a kid of a child block of a top unit $u$. If $x$ were a
strict descendant of a small unit $y$, then $y=u$, which is not small, or $y$ is a strict ancestor
of $u$, which would make $u$ inner. So $x$ is not inner, and it is top or a small root.
(c) Apply the small-boundary property of reduced graphs (\cref{def:reduced,lem:smallbdry}) to
$W=W_u$ and $S=V(u)$: $W_u$ is connected (\cref{lem:mass1-piececonn}), $2|W_u|\le n$ by (B4),
$V(u)\subseteq W_u$ is connected by (U4) with $|V(u)|\le5$, and $\partial W_u\subseteq V(u)$ by
(B5). Hence $|W_u|\le30$.
\end{proof}

\begin{definition}[Requirements]\label{def:mass1-req}
Let $U$ be a unit of length $k$ with $d$ repeated visits, $F$ a number and $r$ a result. The
\emph{requirement of the rest of the tree} $\ReqTop(U,F,r)$ is:
\begin{itemize}
\item if $U$ is exceptional: $r$ has type (A) and $\beta(r)\le\frac43k+F+\frac43-\frac23d$;
\item otherwise: $\eff(r)\le\frac43k+F-\frac d9$.
\end{itemize}
For a small root $u$, the \emph{small-subtree requirement} $\ReqSm(u,r)$ is:
\begin{itemize}
\item if some descendant of $u$ is exceptional: $\beta(r)\le2|W_u|$;
\item otherwise: $\eff(r)\le\frac43L(W_u)-\frac19[W_u\text{ has a marked unit}]$, and in the cycle
  case, if no descendant of $u$ is marked, $r$ has type (A).
\end{itemize}
\end{definition}

$\ReqTop(U,F,r)$ is monotone in $F$. The term $\frac43k+F$ is the budget of a unit whose groups
have total charge $F$; $\ReqTop$ asks a nonexceptional unit to save its repeated visits at rate
$1/9$, and allows an exceptional unit $\frac43-\frac23d$ above its budget, which its surcharge
pays. $\ReqSm$ asks a small subtree without exceptional units for one saving of $1/9$ when it has
a mark, and allows a small subtree with an exceptional unit the bound $2|W_u|$ of a doubled tree.

\subsection{The unit menu}\label{sec:mass1-menu}

The result of a nonroot unit is the first candidate of a short list that passes the exact test of
its requirement, and the tree-credit result if none does. We first describe the candidates.

\paragraph{Ring candidates.} Let $w$ be a unit with $d=0$. Its walk visits $k=n_v$ distinct
vertices, so no step is a loop, and it is a simple cycle of $\Gh$ of length $k\ge4$ by (U1); if $w$
is nonexceptional, it is a cycle of $G$ (\cref{lem:mass1-unitfacts}). For groups
$\Gamma$ at $w$, the \emph{ring input} consists of this cycle with its edges, the outer incidences
of $W_w$, the groups of $\Gamma$ with the networks of the fixed groups removed (a fixed group is
determined by its vertex set and its multiset), and the tag of $w$. The ring algorithm of
\cref{sec:ring} returns a list of results. It is called only if every variable group of $\Gamma$
passes the runtime test of step (3) of the pass. When $\Gamma$ is admissible at $w$ the ring input
is valid: the cycle is simple of length at least four, the groups are valid at the cycle and their
vertex sets are disjoint from it and from each other, the incidences have their ports on the cycle,
and every edge leaving $W_w$ is an incidence. What we use from \cref{sec:ring}
is the following consequence of \cref{thm:ring-outcome}. Every
candidate is valid for $W_w$, its incidences are the outer incidences of $W_w$, and its names are
fresh names of $w$ or names of the groups. Moreover, writing $F=\chg(\Gamma)$, there is
$F'\le F$ such that, with $B'=\frac43k+F'$:
\begin{enumerate}[label=(R\arabic*)]
\item some candidate of type (A) has network value at most $B'-\frac43$;
\item either some candidate of type (A) has a closed solution of size at most $B'-2$, or, if
  $k\ge6$ and the outer incidences have at least two distinct ports, some candidate of type (S) or
  (P) has budget at most $B'$.
\end{enumerate}
The two halves of (R1) and of the first alternative of (R2) may come from different candidates. For
results $r_1,r_2$ of type (A) for the same piece, the \emph{mixture} $r_1\triangleleft r_2$ has the
network of $r_1$ and the closed solution of $r_2$; it is valid when both are, and
$\beta(r_1\triangleleft r_2)=\max(\val(N(r_1))+\frac43,|Z(r_2)|+2)$. The \emph{ring candidates}
$\mathrm{ring}(w,\Gamma)$ are the normalized results of the ring algorithm and of all their
mixtures of two results of type (A).

\paragraph{Split, pendant and small-subtree candidates.} These come from \cref{sec:mass2}. Let $w$
be a nonexceptional unit with $d\in\{1,2\}$. Its walk is a \emph{doubled pendant edge} if it
consists of a cycle through all actual vertices but one, $z$, together with an edge $xz$, $x$ on the
cycle, traversed there and back (then $d=1$). The \emph{split candidate} $\mathrm{split}(w,\Gamma)$
is $\nrm(\closeres(\mathrm{SW}_w\oplus\Gamma))$, where $\mathrm{SW}_w$ is the split-walk network of
the unit with incidences $I_w\cdot L_\Gamma$, offered only if the decomposition of the walk into
closed constituent walks passes its runtime test; otherwise there is no split candidate. The
\emph{pendant candidates} $P(w,\Gamma)$ and the \emph{small-subtree candidates} $S(w,\Gamma)$ are
the candidate lists of \cref{lem:pendant} and \cref{lem:smallsubtree}. Precisely, we use the
following statements from \cref{sec:mass2}, for $G$ reduced with parameter $K\ge30$, a cover of
either case, the tree of blocks of \cref{lem:blocktree}, a nonroot unit $w$ of length $k$ with $d$
repeated visits, and groups $\Gamma$ admissible at $w$ with $F=\chg(\Gamma)$.
\begin{enumerate}[label=(C\arabic*)]
\item\label{it:mass1-split} (\cref{lem:splitwalk}) Whenever the decomposition of the walk of $w$
  passes its runtime test, for every list $I$ of incidences leaving $V(w)$ with ports in $V(w)$ the
  split-walk network on $V(w)$ with incidences $I$ (with fresh names from the tag of $w$) is well
  formed and sound on $V(w)$ in $\Gh$, and has a bridgeless auxiliary multigraph and zero
  incidence coefficients. If $w$ is nonexceptional with $k\ge7$ and $1\le d\le2$, and its walk is
  not a doubled pendant edge, then the decomposition passes its runtime test, and this network has
  value at most $\frac43k-\frac73$.
\item\label{it:mass1-pendant} (\cref{lem:pendant}) Every result in $P(w,\Gamma)$ is admissible for
  $w$. If $w$ is top and nonexceptional with $d\in\{1,2\}$, and its walk is a doubled pendant
  edge, some $r\in P(w,\Gamma)$ satisfies $\ReqTop(w,F,r)$.
\item\label{it:mass1-small} (\cref{lem:smallsubtree}, which rests on \cref{lem:smallpieces})
  Every result in $S(w,\Gamma)$ is admissible for $w$. If $w$ is a small root, some
  $r\in S(w,\Gamma)$ satisfies $\ReqSm(w,r)$.
\end{enumerate}
\Cref{sec:mass2} also shows that $P$, $S$ and the split-walk network are computed in polynomial time
and that their results obey the size bound of \cref{lem:mass1-size}.

\begin{definition}[The menu]\label{def:mass1-menu}
Let $w$ be a nonroot unit, $\Gamma$ a list of groups at $w$ and $F=\chg(\Gamma)$. The menu result
$\menu(w,\Gamma)$ is:
\begin{enumerate}[label=(M\arabic*)]
\item if $w$ is top, nonexceptional and $d=0$: the first $r\in\mathrm{ring}(w,\Gamma)$ with
  $\ReqTop(w,F,r)$;
\item if $w$ is top, nonexceptional and $d\in\{1,2\}$: the first $r$ in $P(w,\Gamma)$ followed by
  $\mathrm{split}(w,\Gamma)$ with $\ReqTop(w,F,r)$;
\item if $w$ is a small root: the first $r\in S(w,\Gamma)$ with $\ReqSm(w,r)$;
\end{enumerate}
and $\tcres(w,\Gamma)$ in all other cases and whenever no candidate passes the test. The tests are
exact comparisons of rational numbers and of types.
\end{definition}

So exceptional units and units with $d\ge3$ of the rest of the tree, and all inner units, get the
tree-credit result.

\begin{lemma}\label{lem:mass1-menuadm}
For every nonroot unit $w$ and every $\Gamma$ admissible at $w$, $\menu(w,\Gamma)$ is admissible
for $w$.
\end{lemma}

\begin{proof}
The menu returns a candidate or $\tcres(w,\Gamma)$, so it suffices that all candidates are
admissible. Tree credit is admissible by \cref{lem:treecredit}. The ring algorithm's results are
admissible as recalled above, mixtures keep validity and the network, and normalization keeps
admissibility. A split candidate is offered only when the decomposition passes its test, and then,
by the first part of \ref{it:mass1-split}, the split-walk network is a unit network for
$(w,\Gamma)$ with bridgeless auxiliary multigraph and zero incidence coefficients; so the split
candidate is admissible by \cref{lem:mass1-combine,lem:mass1-close}. Pendant and small-subtree
candidates are admissible by \ref{it:mass1-pendant} and \ref{it:mass1-small}.
\end{proof}

\begin{lemma}[Passing the child savings]\label{lem:pass}
Let $w$ be a nonroot top unit with length $k$ and $d$ repeated visits, $\Gamma$ admissible at $w$,
and $F=\chg(\Gamma)$. Then $r=\menu(w,\Gamma)$ is admissible for $w$ and satisfies
$\ReqTop(w,F,r)$: if $w$ is exceptional, $r$ has type (A) and
$\beta(r)\le\frac43k+F+\frac43-\frac23d$; otherwise $\eff(r)\le\frac43k+F-\frac d9$.
\end{lemma}

\begin{proof}
Admissibility is \cref{lem:mass1-menuadm}. By \cref{lem:mass1-classes}(a), $n_v\ge6$. Since the menu
returns the first candidate passing the exact test of $\ReqTop(w,F,\cdot)$, it suffices to
exhibit one candidate that passes, or to show that the tree-credit result passes when the menu
returns it.

\emph{Exceptional units, and $d\ge3$.} Cases (M1) and (M2) do not apply, and $w$ is not a small
root, so the menu returns $\tcres(w,\Gamma)$, which satisfies $\ReqTop$ by \cref{lem:treecredit}.

\emph{Nonexceptional, $d=0$.} The walk is a simple cycle of length $k=n_v\ge6$, and
$|W_w|\ge n_v\ge2$, so $\partial W_w$, the set of ports of the outer incidences, has at least two
vertices by (B6). Take $F'\le F$ and $B'=\frac43k+F'$ from (R1) and (R2), and a candidate $r_1$ of
type (A) with $\val(N(r_1))\le B'-\frac43$. If some candidate $r_2$ of type (A) has
$|Z(r_2)|\le B'-2$, the mixture $r_1\triangleleft r_2$ is a ring candidate with
$\eff=\beta\le B'\le\frac43k+F$. Otherwise, as $k\ge6$ and there are two ports, some candidate
$r$ of type (S) or (P) has $\eff(r)\le\beta(r)\le B'\le\frac43k+F$. Normalization does not increase
$\eff$. Since $d=0$, this is $\ReqTop(w,F,\cdot)$.

\emph{Nonexceptional, $d\in\{1,2\}$.} Here $k=n_v+d\ge7$. If the walk is a doubled pendant edge,
\ref{it:mass1-pendant} gives a passing candidate in $P(w,\Gamma)$. Otherwise, by
\ref{it:mass1-split}, the split candidate exists and $\mathrm{SW}_w$ is a unit network for
$(w,\Gamma)$ with bridgeless auxiliary multigraph, zero incidence coefficients and value at most
$\frac43k-\frac73$. By \cref{lem:mass1-combine,lem:mass1-close}, the split candidate has type (A)
and
\[
  \eff=\beta\le\tfrac43k-\tfrac73+F+2=\tfrac43k+F-\tfrac13\le\tfrac43k+F-\tfrac d9,
\]
since $d\le2$.
\end{proof}

\begin{lemma}\label{lem:mass1-small}
For every small root $w$ and every $\Gamma$ admissible at $w$, $\ReqSm(w,\menu(w,\Gamma))$ holds.
\end{lemma}

\begin{proof}
A small root is not top, so the menu is in case (M3). By \ref{it:mass1-small} some candidate of
$S(w,\Gamma)$ satisfies $\ReqSm(w,\cdot)$, and the menu returns the first one.
\end{proof}

\subsection{The accounting}\label{sec:mass1-account}

The invariant compares the effective budget of a result with the following bound. For a unit $u$
let
\[
  \mbd(u)=\tfrac43L(W_u)+21\,\mexc(W_u)-S(W_u)=\sum_{x}\Bigl(\tfrac43k(x)+21[x\text{ exceptional}]
  -\mshare(x)\Bigr),
\]
the sum over the descendants $x$ of $u$. By \eqref{eq:mass1-piece},
\begin{equation}\label{eq:mass1-bdrec}
  \mbd(u)=\tfrac43k(u)+21[u\text{ exceptional}]-\mshare(u)+\sum_b\sum_{x\in\mathrm{kids}(b)}\mbd(x),
\end{equation}
the first sum over the child blocks $b$ of $u$.

\begin{theorem}[Accounting]\label{thm:mass1-accounting}
Let $\mathrm{res}(u)$ be a result for every nonroot unit $u$, and $F(u)$ a number for every unit
$u$, such that:
\begin{enumerate}[label=(\roman*)]
\item $F(u)\le\sum_b\sum_{x\in\mathrm{kids}(b)}\eff(\mathrm{res}(x))$ for every unit $u$, the first
  sum over the child blocks $b$ of $u$;
\item $\ReqTop(u,F(u),\mathrm{res}(u))$ for every nonroot top unit $u$;
\item $\ReqSm(u,\mathrm{res}(u))$ for every small root $u$.
\end{enumerate}
Then $\eff(\mathrm{res}(u))\le\mbd(u)$ for every nonroot unit $u$ that is top or a small root.
Moreover, if a number $z$ satisfies $z\le\frac43k(r)+F(r)-\frac23(d(r)+1)$ at the root $r$, then
\[
  z\le\mbd(r)\le\tfrac43L+21h-\begin{cases}(L-n)/270&\text{in the walk case},\\
  p/54&\text{in the cycle case}.\end{cases}
\]
\end{theorem}

\begin{proof}
We prove the invariant by induction from the leaves of the tree of units.

\emph{Small roots.} Let $u$ be a small root and $m=|W_u|$; then $m\le30$ by
\cref{lem:mass1-classes}(c), and $m\le L(W_u)$ since $n_v\le k$ for every unit. Suppose first that
some descendant of $u$ is exceptional, so $\mexc(W_u)\ge1$. By \cref{lem:mass1-shares}(b),
$S(W_u)\le\sum_xn_v(x)/90=m/90$. Hence
\[
  \mbd(u)\ge\tfrac43m+21-\tfrac{m}{90}=2m+21-\tfrac{61}{90}m\ge2m\ge\beta(\mathrm{res}(u))
  \ge\eff(\mathrm{res}(u)),
\]
using $\frac{61}{90}\cdot30<21$ and (iii). Suppose now that no descendant of $u$ is exceptional, so
$\mexc(W_u)=0$. If no descendant is marked, all shares in the subtree vanish by
\cref{lem:mass1-shares}(c), and (iii) gives $\eff(\mathrm{res}(u))\le\frac43L(W_u)=\mbd(u)$. If
some descendant is marked, $S(W_u)\le m/270\le\frac19$ by \cref{lem:mass1-shares}(b), and (iii)
gives $\eff(\mathrm{res}(u))\le\frac43L(W_u)-\frac19\le\mbd(u)$.

\emph{Nonroot top units.} Let $u$ be a nonroot top unit, of length $k$ with $d$ repeated visits;
$n_v(u)\ge6$ by \cref{lem:mass1-classes}(a). We first show
\begin{equation}\label{eq:mass1-local}
  \eff(\mathrm{res}(u))\le\tfrac43k+21[u\text{ exceptional}]-\mshare(u)+F(u).
\end{equation}
If $u$ is nonexceptional, (ii) gives $\eff\le\frac43k+F(u)-\frac d9$ and $\mshare(u)\le d/9$ by
\cref{lem:mass1-shares}(b). If $u$ is exceptional, (ii) gives
$\eff\le\beta\le\frac43k+F(u)+\frac43-\frac23d$, and
$\frac43-\frac23d\le21-\frac d{270}\le21-\mshare(u)$. The kids of the child blocks of $u$ are top
or small roots (\cref{lem:mass1-classes}(b)), and nonroot, so by (i) and induction
$F(u)\le\sum_b\sum_x\eff(\mathrm{res}(x))\le\sum_b\sum_x\mbd(x)$. Together with
\eqref{eq:mass1-local} and \eqref{eq:mass1-bdrec} this gives $\eff(\mathrm{res}(u))\le\mbd(u)$.

\emph{The root.} The root is top, so the kids of its child blocks are top or small roots, and as
above $F(r)\le\sum_b\sum_x\mbd(x)$. By \cref{lem:mass1-shares}(b),
$\mshare(r)\le\frac23(d(r)+1)$. Hence
\[
  z\le\tfrac43k(r)-\mshare(r)+F(r)\le\tfrac43k(r)+21[r\text{ exceptional}]-\mshare(r)
  +\sum_b\sum_x\mbd(x)=\mbd(r).
\]
Finally $W_r=V(G)$, so $L(W_r)=L$, $\mexc(W_r)\le h$ by (U8), and $S(W_r)$ is the total share,
given by \cref{lem:mass1-shares}(a).
\end{proof}

\subsection{The algorithm and the proof of the rounding theorem}\label{sec:mass1-proof}

To bound the running time on every input, the unit results are clamped to a size budget. Fix a
measure $\|\cdot\|$ of results and of lists of groups: the encoding length plus sixteen times the
encoding length of the attachment lists of the networks, the measure in which the growth bounds of
the block algorithm (\cref{lem:block}) and of the ring algorithm (\cref{sec:ring}) are additive. For
a unit $w$ let $s_w$ be the encoding length of $(G,\mathcal C,\mathcal T)$ plus $w$.

\begin{lemma}[Sizes]\label{lem:mass1-size}
There are constants $K_0,D_0$ such that, for $G$ reduced with parameter $K\ge30$, a cover of either
case, its tree of blocks, every nonroot unit $w$, and every $\Gamma$ admissible at $w$ whose fixed
multisets have multiplicities at most $2$,
\[\|\menu(w,\Gamma)\|\le\|\Gamma\|+K_0(s_w+2)^{D_0}.\]
\end{lemma}

\begin{proof}
The menu returns one of its candidates or the tree-credit result, so it suffices to bound every
candidate in this form. A combination $N\oplus\Gamma$ copies the networks of the variable groups
without renaming, turns the two attachments of each link into one auxiliary edge, and adds one rule
per link and one constant rule per fixed group. Its measure is therefore at most $\|\Gamma\|$ plus a
polynomial in the size of $N$, the number of links and the total size of the fixed multisets; the
attachment weights in $\|\cdot\|$ pay for the attachments of the links, which are written once more
into the auxiliary multigraph. With fixed multiplicities at most $2$, and the links being distinct
edges, the last two quantities are polynomial in $|E(\Gh)|$. The tree-credit network and the
split-walk network are computed in polynomial time from $(G,\mathcal C,\mathcal T,w)$ and the
incidences, which are edges of $\Gh$; and the closed solution after normalization is a list of
$|E(\Gh)|$ multiplicities at most $2$. This bounds the tree-credit and split candidates. The ring
algorithm's growth bound bounds each of its results by the measure of its groups, at most
$\|\Gamma\|$, plus a polynomial in the rest of its input; a mixture changes only the closed
solution, again a normalized list of length $|E(\Gh)|$. The pendant and small-subtree candidates
obey bounds of this form by \cref{sec:mass2}.
\end{proof}

\paragraph{The algorithm.} Let $K_0,D_0$ be as in \cref{lem:mass1-size}, and let $r_\emptyset$ be
the result of type (A) with the empty network and no closed solution. On input
$(\omega,G,\mathcal C)$:
\begin{enumerate}[label=(\arabic*)]
\item compute the host graph $\Gh$ and the tree of blocks $\mathcal T$ (\cref{lem:blocktree});
\item run the pass of \cref{sec:mass1-pass} with the unit rule
  \[
    \rho(w,\Gamma)=\begin{cases}\menu(w,\nrm(\Gamma))&\text{if }\|\menu(w,\nrm(\Gamma))\|\le
    \|\Gamma\|+K_0(s_w+2)^{D_0},\\ r_\emptyset&\text{otherwise},\end{cases}
  \]
  where $\nrm(\Gamma)$ normalizes the multisets of the fixed groups, and the menu uses the walk case
  or the cycle case according to $\omega$;
\item let $Z$ be the closed solution of $\tcres(r,\Gamma_r)$ at the root $r$ (normalized, as
  every tree-credit result);
\item remove the artificial edges from $Z$ (\cref{lem:cov-dropart}) and output the result $F$.
\end{enumerate}
The classes of units and the sums over subtrees are computed through descendant sets obtained by a
bounded closure (add the kids of the blocks whose parent is already present, once per unit); on a
valid tree they are the descendants.

\begin{proof}[Proof of \cref{thm:rounding}]
Let $G$ be reduced with parameter $K\ge30$ and $\mathcal C$ a cover of the case given by the bit.
The tree of blocks satisfies (B1)--(B6) by \cref{lem:blocktree}.

\emph{The clamp does not act.} Let $w$ be a nonroot unit and $\Gamma$ admissible at $w$. Then
$\nrm(\Gamma)$ is admissible at $w$, has fixed multiplicities at most $2$, total charge at most
$\chg(\Gamma)$ and measure at most $\|\Gamma\|$. By \cref{lem:mass1-size},
$\rho(w,\Gamma)=\menu(w,\nrm(\Gamma))$, which is admissible for $w$ by \cref{lem:mass1-menuadm}.

\emph{The pass.} By \cref{lem:mass1-fold}, for every unit $u$ the list $\Gamma_u$ of groups at $u$
is admissible at $u$, and $F(u)=\chg(\Gamma_u)$ satisfies hypothesis (i) of
\cref{thm:mass1-accounting} with $\mathrm{res}(x)=\rho(x,\Gamma_x)$. For a nonroot top unit $u$,
\cref{lem:pass} applied to $\nrm(\Gamma_u)$ gives $\ReqTop(u,\chg(\nrm(\Gamma_u)),\mathrm{res}(u))$,
hence $\ReqTop(u,F(u),\mathrm{res}(u))$ by monotonicity, which is (ii). For a small root $u$,
\cref{lem:mass1-small} gives (iii).

\emph{The root.} By \cref{lem:treecredit} applied at the root, where $W_r=V(G)$ and there is no
outer incidence, the closed solution $Z$ of $\tcres(r,\Gamma_r)$ is a multiset of edges of $\Gh$
connecting $V(G)$, with all degrees even, of size at most $\frac43k(r)-\frac23(d(r)+1)+F(r)$.
By \cref{thm:mass1-accounting},
\[
  |Z|\le\tfrac43L+21h-\sigma,\qquad\sigma=\tfrac{L-n}{270}\text{ (walk case)},\quad
  \sigma=\tfrac{p}{54}\text{ (cycle case)}.
\]

\emph{Removing the artificial edges.} The removal of \cref{lem:cov-dropart} turns a multiset on
$\Gh$ whose support connects $V(G)$ into a multiset $F$ on $G$ whose support connects $V(G)$, with
$|F|\le|Z|+2|A|$ and $|\odd(F)|\le|\odd(Z)|+2|A|$. As $|A|\le4h$ and $Z$ has no odd vertex,
$|\odd(F)|\le8h\le16h$ and
\[
  |F|\le\tfrac43L+29h-\sigma\le\tfrac43L+37h-\sigma.
\]

\emph{Running time.} See \cref{sec:mass1-time}.
\end{proof}

\subsection{Running time}\label{sec:mass1-time}

Each subroutine runs in polynomial time in its input: the tree of blocks (\cref{lem:blocktree}), the
block algorithm (\cref{lem:block}), the ring algorithm (\cref{sec:ring}), the pendant and
small-subtree candidates and the split-walk network (\cref{sec:mass2}), the minimum even edge sets
of \cref{lem:mass1-close} (Edmonds' algorithm through \cref{thm:join}), and the removal of
artificial edges (\cref{lem:cov-dropart}). The tests of the menu are comparisons of rationals of
polynomial bit length: constants and incidence coefficients are multiples of $1/3$, so the sums
formed when networks are combined stay short, and auxiliary coefficients are copied, never added.
It remains to bound the sizes of the intermediate objects on every input, valid or not. This is
what the safeguards of the algorithm are for.
\begin{itemize}
\item \emph{The clamp.} By construction $\|\rho(w,\Gamma)\|\le\max(\|\Gamma\|+K_0(s_w+2)^{D_0},
  \|r_\emptyset\|)$ on every input. On valid inputs the clamp never acts, as shown above.
\item \emph{Normalization.} Fixed multisets are normalized before a unit is rounded and closed
  solutions are normalized, so multiplicities are at most $2$; without this, multiplicities could
  grow along the tree.
\item \emph{Runtime tests.} The block algorithm is called only on kids whose networks have
  constants and incidence coefficients in thirds and auxiliary vertices named after their pieces,
  and the ring algorithm only on such variable groups; these are the inputs on which their growth
  bounds hold. The split candidate is
  offered only when the decomposition passes its test.
\item \emph{Descendants.} The descendants are computed by a closure with one round per unit, so
  the classification of units is polynomial even if the input is not a tree.
\end{itemize}
Let $\Phi$ be the sum of $\|\Gamma\|$ over the entries of the state of the pass. At a block $b$ the
entries of the kids are removed, which lowers $\Phi$ by $\sum_x\|\Gamma_x\|$, each entry being
counted once since the kids are deduplicated; the kids' results have measure at most
$\|\Gamma_x\|+K_0(s_x+2)^{D_0}+\|r_\emptyset\|$; and the groups returned by the block algorithm have
measure at most that of the kids' results plus a polynomial in the size of the block input without
the results. So each block raises $\Phi$ by at most a polynomial in the input size, and since the
number of blocks is at most the input size, $\Phi$ stays polynomial. Hence every call of a
subroutine receives an input of polynomial size, there are polynomially many calls, and the whole
algorithm runs in polynomial time on every input.

\section{Saving on repeated visits and in small pieces}\label{sec:mass2}

This section supplies the candidates of the menu of \cref{sec:mass1} that save at two kinds of
units, and proves the statements \ref{it:mass1-split}--\ref{it:mass1-small} of
\cref{sec:mass1-menu}. The first kind are the units whose walk visits a vertex more than once.
We split such a walk into closed walks with distinct vertices (\cref{lem:splitwalk}); the one
shape where this does not save enough, a cycle with a doubled pendant edge, gets three separate
constructions (\cref{lem:pendant}). The second kind are the small roots, whose pieces have at
most thirty vertices. There the algorithm computes exact tables of the pieces and reruns the pass
inside the subtree, and meets the small-subtree requirement at the root
(\cref{lem:smallpieces,lem:smallsubtree}).

\subsection{Setting}\label{sec:mass2-setting}

We keep the setting and the notation of \cref{sec:mass1}: $K\ge30$, $G$ is reduced with parameter
$K$, $\mathcal C$ is a cover of the walk case or of the cycle case, $\Gh$ is the host graph and
the tree of blocks satisfies (B1)--(B6) of \cref{sec:mass1-units}. Results, their budgets $\beta$
and effective budgets $\eff$, and groups are those of \cref{def:blk-result,def:blk-group}. For a
nonroot unit $w$ and a list $\Gamma$ of groups admissible at $w$ (\cref{def:mass1-admissible}) we
write $F=\chg(\Gamma)$, use unit networks for $(w,\Gamma)$, the combination $N\oplus\Gamma$
(\cref{def:mass1-combine,lem:mass1-combine}), the closing $\closeres$ (\cref{lem:mass1-close}),
the normalization $\nrm$, the mixture $r_1\triangleleft r_2$ of two results of type (A), and the
requirements $\ReqTop$ and $\ReqSm$ (\cref{def:mass1-req}). Inner units, small roots and top units
are as in \cref{def:mass1-classes}, and marked units as in \cref{def:mass1-shares}.

\paragraph{Units.} A unit $u$ has the closed walk $x_0\to x_1\to\dots\to x_{k-1}\to x_0$ with
steps $e_0,\dots,e_{k-1}$, where $e_i$ is the fixed edge of $\Gh$ of the step from $x_i$ to
$x_{i+1}$ (indices modulo $k$); $V(u)$, $n_v$ and $d=k-n_v$ are as in \cref{sec:mass1-units}. By
\cref{lem:mass1-unitfacts}, the steps of a nonexceptional unit are edges of $G$ and no step is a
loop; in the walk case it has $n_v\ge4$, and in the cycle case it is a cycle of $G$ of length
$k\ge5$, so $d=0$. The \emph{kids} of $u$ are the kids of its child blocks. We write
$L_u=L(W_u)$, so that $L_u=k+\sum_yL_y$ over the kids $y$ of $u$ by \eqref{eq:mass1-piece}, and
$\mu_u\in\{0,1\}$ for the indicator that some descendant of $u$ is marked; thus $\mu_u=1$ if and
only if $u$ is marked or $\mu_y=1$ for some kid $y$.

If $u$ is not the root, the outer incidences of $W_u$ have their ports in $V(u)$, and their ports
are exactly the vertices of $\partial W_u$; if $|W_u|\ge2$ there are at least two of them (B6).
For a connected set $W$ we use the exact costs $c_W(X)$ and the prices $u(W)$ and $\ell(W)$ of
\cref{def:red-prices}. A \emph{prescription} of $W$ is a set $X\subseteq\partial W$ of even size,
so $u(W)$ is the largest $c_W(X)$ over the prescriptions. Artificial edges join actual vertices of
one exceptional unit, so if no descendant of $u$ is exceptional, then no artificial edge has an end
in $W_u$: the outer incidences of $W_u$ are the edges of $G$ leaving $W_u$, and multisets of edges
of $\Gh$ inside $W_u$ are multisets of edges of $G$. In this case we compute $c_{W_u}$ in $G$.

\paragraph{The small requirement.} Inside a small subtree we use the following form of $\ReqSm$.
A result $r$ meets the \emph{small requirement at $(B,\mu)$}, for a number $B$ and
$\mu\in\{0,1\}$, if $\eff(r)\le B-\frac\mu9$, and, in the cycle case with $\mu=0$, $r$ has type
(A). For a small root $w$ without exceptional descendants, $\ReqSm(w,r)$ is the small requirement
at $(\frac43L_w,\mu_w)$.

\paragraph{The ring outcome.} The ring algorithm of \cref{sec:ring} receives a host, a simple cycle
$Z$ of the host of length $k\ge4$, groups valid at $V(Z)$ with pairwise disjoint vertex sets
avoiding $V(Z)$, the edges leaving the union $W$ of $V(Z)$ and the vertex sets of the groups as
incidences, with ports on $Z$, and a tag. Let $F$ be the total charge of the groups. We recall its
outcome (\cref{thm:ring-outcome}), of which (R1) and (R2) of \cref{sec:mass1-menu} are a
part. Every candidate is valid for $W$ in the host, with the given
incidences, and there is $F'\le F$ such that, with $B'=\frac43k+F'$:
\begin{enumerate}[label=(O\arabic*)]
\item\label{it:mass2-O1} some candidate of type (A) has network value at most $B'-\frac43$;
\item\label{it:mass2-O2} either some candidate of type (A) has a closed solution of size at most
  $B'-2$, or there is an integer $C$ with $B'-C\in\{\frac43,\frac53\}$ such that
  \begin{enumerate}[label=(\alph*)]
  \item\label{it:mass2-O2a} some candidate of type (A) has a closed solution of size at most $C$;
  \item\label{it:mass2-O2b} if $k\ge6$ and the incidences have at least two distinct ports, some
    candidate of type (S) or (P) has $\beta\le B'$;
  \item\label{it:mass2-O2c} if $k\le5$, the \emph{row facts} hold: $c_W(X)\le C$ for every
    even set $X$ of ports, $c_W(\{p,q\})\le C-1$ for every two ports $p,q$ consecutive on $Z$,
    and $B'-C=\frac43$ only if $k=4$ (the costs taken in the host).
  \end{enumerate}
\end{enumerate}
By \ref{it:mass2-O1} and the first case of \ref{it:mass2-O2}, the mixture of the two candidates
has $\beta\le B'$. For a unit $u$ with $d=0$ and $\Gamma$ admissible at $u$, the
ring input of \cref{sec:mass1-menu} is of this kind, with the host $\Gh$, the cycle of $u$, the
groups of $\Gamma$, the outer incidences of $W_u$ and $F=\chg(\Gamma)$.

\subsection{Walks with repeated vertices}\label{sec:mass2-split}

\paragraph{The cycle decomposition.}
Let $\pi=(x_0,\dots,x_{k-1})$ be a closed walk with steps $e_0,\dots,e_{k-1}$ and
$x_i\ne x_{i+1}$ for all $i$. If its vertices are distinct, its \emph{cycle decomposition}
$\mathcal D(\pi)$ is $(\pi)$. Otherwise let $b$ be the least index with
$x_b\in\{x_0,\dots,x_{b-1}\}$ and $a<b$ the index with $x_a=x_b$. Then $\mathcal D(\pi)$ consists
of the closed walk $(x_a,\dots,x_{b-1})$ with steps $e_a,\dots,e_{b-1}$, followed by
$\mathcal D(\pi')$ for the closed walk $\pi'=(x_0,\dots,x_{a-1},x_b,\dots,x_{k-1})$ with steps
$e_0,\dots,e_{a-1},e_b,\dots,e_{k-1}$. The elements of $\mathcal D(\pi)$ are its
\emph{constituents}.

\begin{lemma}\label{lem:mass2-decomp}
The constituents of a closed walk $\pi$ as above are closed walks of length at least two with
distinct vertices: each is a \emph{$2$-cycle} (an edge traversed there and back) or a cycle. Their
steps partition the steps of $\pi$, so their lengths add up to $k$; their vertices lie in $V(\pi)$,
and their steps connect $V(\pi)$. If some vertex of $\pi$ is repeated, there are at least two
constituents.
\end{lemma}

\begin{proof}
By the choice of $b$, the vertices $x_0,\dots,x_{b-1}$ are distinct, so the cut-out walk has
distinct vertices; it is closed because $x_b=x_a$, and $b-a\ge2$ because $x_{a+1}\ne x_a$. The
remaining walk $\pi'$ is closed, since its step $e_{a-1}$ (or $e_{k-1}$ if $a=0$) now ends at
$x_b=x_a$, and consecutive vertices of $\pi'$ are still distinct. Its length is $k-(b-a)\ge2$, as
a closed walk of length one would be a loop. Induction on $k$ gives the first three claims, and
the steps connect $V(\pi)$ because together they are the steps of $\pi$. If a vertex repeats, the
first cut happens, and both parts contribute constituents.
\end{proof}

\paragraph{Realizing a closed walk.}
Let $c$ be a closed walk of $\Gh$ of length $j\ge2$ with distinct vertices, and $Y$ a set of its
steps (the \emph{selected} steps). Its realization $R_c(Y)$ is the multiset of steps given by the
rule of the circle network (\cref{lem:blk-circle}): if $|Y|\ge j/2$, each selected step is used
once and each other step twice, except the first unselected step (in the order of the walk), which
is not used; if $|Y|<j/2$, each unselected step is used once and each selected step twice, except
the first selected step, which is not used.

\begin{lemma}\label{lem:mass2-circle}
Let $c$ and $Y$ be as above. Then $R_c(Y)$ connects the vertices of $c$, and at every vertex $v$
of $c$ its degree has the parity of the number of steps of $Y$ at $v$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item if $j\ge4$, then $|R_c(Y)|\le2j-4+(\frac4j-1)|Y|$;
\item if $j\le3$, then $|R_c(Y)|\le j$, and $|R_c(Y)|\le j-1$ if $Y$ is neither empty nor all
  steps;
\item if $j=4$, then $|R_c(Y)|\le4$, and $|R_c(Y)|=3$ if $|Y|$ is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
At most one step is unused, and the other steps of a closed walk connect its vertices. A step used
an even number of times does not change parities. If $|Y|\ge j/2$ the steps used an odd number of
times are those of $Y$; otherwise they are the unselected ones, and since every vertex of $c$ is the
end of exactly two steps, the number of unselected steps at $v$ has the parity of the number of
selected ones. For $j\ge4$ this rule is the circle network of \cref{lem:blk-circle} at the selection
$Y$, whose realization has size at most its cost $2j-4+(\frac4j-1)|Y|$ for every selection, even or
not, by \cref{lem:blk-circle}(a); this is (i). Parts (ii) and (iii) follow by listing the cases: for
$Y$ empty or all steps the size is $j$; for $j=2$ and $|Y|=1$ it is $1$; for $j=3$ and
$|Y|\in\{1,2\}$ it is $2$; for $j=4$ it is $3$, $4$, $3$ for $|Y|=1,2,3$.
\end{proof}

\paragraph{The split-walk network.}
Let $w$ be a unit and $D$ a list of closed walks of $\Gh$ with distinct vertices, all inside
$V(w)$, whose steps connect $V(w)$. Let $I$ be a list of incidences valid for $V(w)$ (on distinct
edges of $\Gh$ leaving $V(w)$, with ports in $V(w)$). The \emph{split-walk network} $N_D(I)$ has as
auxiliary multigraph the multigraph on $V(w)$ with one auxiliary edge for every step of every walk
of $D$, with a fresh name from the tag of $w$, and the incidences $I$, each attached at its port
with coefficient $0$. A walk $c\in D$ of length $j$ contributes $2j-4$ to the constant and the
coefficient $\frac4j-1$ to each of its steps if $j\ge4$; if $j\le3$ it contributes $j$ to the
constant and its steps have coefficient $0$. The realization of a selection $y$ is
$\sum_{c\in D}R_c(Y_c)$, where $Y_c$ is the set of selected steps of $c$.

\begin{lemma}\label{lem:mass2-swnet}
The network $N_D(I)$ is well formed and sound on $V(w)$ in $\Gh$, its auxiliary multigraph is
bridgeless, its incidence coefficients are zero, and
\[
  \val(N_D(I))=\sum_{c\in D}\Bigl(\frac43j_c-\frac13\min(4,j_c)\Bigr),
\]
where $j_c$ is the length of $c$. A walk of length $j\le4$ contributes exactly $j$, and its steps
have coefficient $0$.
\end{lemma}

\begin{proof}
Let $y$ be even. At $v\in V(w)$ the number of selected steps has the parity of the number of
selected incidences at $v$, and by \cref{lem:mass2-circle} the degree of the realization at $v$
has the parity of the number of selected steps at $v$, summed over the walks. Each $R_c(Y_c)$
connects the vertices of $c$ and lies inside $V(w)$, and the steps of $D$ connect $V(w)$, so the
realization connects $V(w)$. Its size is at most the cost by \cref{lem:mass2-circle}(i),(ii),
since incidences cost $0$. Every auxiliary edge lies on the closed walk of its step, so no
auxiliary edge is a bridge (a $2$-cycle gives two parallel edges), and the auxiliary multigraph is
connected. The value of a walk of length $j\ge4$ is $2j-4+\frac23j(\frac4j-1)=\frac43j-\frac43$,
and that of a shorter walk is $j$; for $j=4$ the coefficient $\frac44-1$ vanishes. The names are
fresh and distinct, and the incidences are valid, so the network is well formed.
\end{proof}

\begin{definition}[Split candidate]\label{def:mass2-split}
Let $w$ be a unit with walk $\pi$. Its \emph{split set} $D^*$ is $\mathcal D(\pi)$ if
$\sum_{c\in\mathcal D(\pi)}\min(4,j_c)\ge7$, and the constituents of length at least three
otherwise. (The recursive definition of $\mathcal D(\pi)$ applies to every closed walk; a loop step
becomes a constituent of length one, which is not a closed walk of $\Gh$.) The decomposition
\emph{passes its runtime test} if $D^*$ is a list of closed walks of $\Gh$ with distinct vertices
inside $V(w)$ whose steps connect $V(w)$. Then, for $\Gamma$ admissible at $w$,
$\mathrm{SW}_w=N_{D^*}(I_w\cdot L_\Gamma)$ is the split-walk network of the unit, and the
\emph{split candidate} is $\mathrm{split}(w,\Gamma)=\nrm(\closeres(\mathrm{SW}_w\oplus\Gamma))$;
otherwise there is none.
\end{definition}

Here $I_w$ are the outer incidences of $W_w$ and $L_\Gamma$ the link incidences of $\Gamma$, as in
\cref{sec:mass1-combine}.

\paragraph{The doubled pendant edge.} As in \cref{sec:mass1-menu}, the walk of a unit $w$ is a
\emph{doubled pendant edge} if it consists of a cycle $C$ through all actual vertices but one, $z$,
together with an edge $xz$, $x$ on $C$, traversed there and back. Then $n_v=k-1$ and $d=1$; we call
$z$ the \emph{pendant vertex}. Wherever the walk starts, its first repeated vertex closes either
the $2$-cycle on $xz$ or the cycle $C$, so $\mathcal D(\pi)$ consists of these two constituents.
Conversely, if $\mathcal D(\pi)$ consists of a $2$-cycle on an edge $xz$ and a cycle $C$ of length
$k-2$ with $x\in C$ and $z\notin C$, the walk is a doubled pendant edge. The algorithm tests this
condition on the decomposition.

\begin{lemma}[Split walks]\label{lem:splitwalk}
Let $w$ be a unit.
\begin{enumerate}[label=(\alph*)]
\item Suppose that the walk of $w$ has no loop step (for instance, $w$ is nonexceptional), that
  $k\ge7$ and $d\ge1$, and that the walk is not a doubled pendant edge. Then the decomposition
  passes its runtime test, and for every list $I$ of incidences valid for $V(w)$ the split-walk
  network $N_{D^*}(I)$ has value at most $\frac43k-\frac73$.
\item If moreover $w$ is not the root and $\Gamma$ is admissible at $w$, then
  $\mathrm{split}(w,\Gamma)$ exists, is admissible for $w$, has type (A), and
  \[
    \beta(\mathrm{split}(w,\Gamma))\le\tfrac43k+F-\tfrac13 .
  \]
  In particular it satisfies $\ReqTop(w,F,\cdot)$ if $w$ is nonexceptional with $d\le2$, and it
  meets the small requirement at $(B,\mu)$ for every $B\ge\frac43k+F$ and every $\mu$.
\item In general, whenever the decomposition passes its runtime test, for every list $I$ of
  incidences valid for $V(w)$ the network $N_{D^*}(I)$ is well formed and sound on $V(w)$ in
  $\Gh$, and has a bridgeless auxiliary multigraph and zero incidence coefficients; and if $w$ is
  not the root and $\Gamma$ is admissible at $w$, then $\mathrm{split}(w,\Gamma)$ is admissible
  for $w$, has type (A), and $\beta(\mathrm{split}(w,\Gamma))\le\val(\mathrm{SW}_w)+F+2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) If the test passes, $D^*$ satisfies the hypotheses of the split-walk network, and
\cref{lem:mass2-swnet} gives the properties of $N_{D^*}(I)$. For $\Gamma$ admissible at a nonroot
$w$, the list $I_w\cdot L_\Gamma$ is valid for $V(w)$, so $\mathrm{SW}_w$ is a unit network for
$(w,\Gamma)$. By \cref{lem:mass1-combine}, $\mathrm{SW}_w\oplus\Gamma$ is sound on $W_w$, has
the outer incidences of $W_w$ (valid for $W_w$), nonnegative incidence coefficients, a bridgeless
auxiliary multigraph and value $\val(\mathrm{SW}_w)+F$. By \cref{lem:mass1-close} its closing is
valid of type (A) with $\beta\le\val(\mathrm{SW}_w)+F+2$, and normalization keeps this; so the split
candidate is admissible.

(a) By \cref{lem:mass2-decomp} there are at least two constituents, of lengths $j_c\ge2$ with
$\sum_cj_c=k$. If $\sum_c\min(4,j_c)\ge7$, then $D^*=\mathcal D(\pi)$, which passes the test by
\cref{lem:mass2-decomp}, and by \cref{lem:mass2-swnet}
$\val(N_{D^*}(I))=\frac43k-\frac13\sum_c\min(4,j_c)\le\frac43k-\frac73$. (This part holds for every
$k$.) Otherwise there are exactly two constituents and one of them is a $2$-cycle: three
constituents would give $\sum_c\min(4,j_c)\ge6$, with equality only if all three are $2$-cycles,
and then $k=6$; four would give at least $8$; and with two constituents of lengths $j_1+j_2=k\ge7$
and $\min(4,j_1)+\min(4,j_2)\le6$, one length is at most two. So $\mathcal D(\pi)$ consists of a
$2$-cycle on an edge $xz$ and a cycle $C$ of length $k-2\ge5$, sharing a vertex. If $z\notin C$,
then $V(w)=V(C)\cup\{z\}$ and the walk is a doubled pendant edge, which is excluded. So both ends
of the $2$-cycle lie on $C$, $C$ passes through all actual vertices, and $D^*=(C)$ passes the test,
with value $\frac43(k-2)-\frac43=\frac43k-4$.

(b) By (a), the decomposition passes its test and $\val(\mathrm{SW}_w)\le\frac43k-\frac73$, so
by (c) the split candidate exists, is admissible, has type (A) and
$\beta\le\frac43k+F-\frac13$. For $d\le2$, $\frac13\ge\frac d9$, and for $B\ge\frac43k+F$,
$\beta\le B-\frac13\le B-\frac19$, with a result of type (A).
\end{proof}

\subsection{The doubled pendant edge}\label{sec:mass2-pendant}

Throughout this subsection $w$ is a nonroot unit whose walk has no loop step, with $k\ge7$, whose
walk is a doubled pendant edge: a cycle $C$ of length $j=k-2\ge5$, an edge $xz$ with $x\in C$, and
the pendant vertex $z\notin C$. Let $\Gamma$ be admissible at $w$, with $F=\chg(\Gamma)$. Every link
of a variable group ends in $V(w)=V(C)\cup\{z\}$. Call $\Gamma$ \emph{mixed} if some variable group
has a link at $z$ and a link at another vertex. The split-walk network $N_{(C,xz)}$ of both
constituents has value $(\frac43j-\frac43)+2=\frac43k-2$ by \cref{lem:mass2-swnet}, so its closing
only reaches the budget $\frac43k+F$, while $\ReqTop$ asks for $\frac43k+F-\frac19$. The
\emph{pendant candidates} are the following.
\begin{enumerate}[label=(\alph*)]
\item The \emph{pendant split}: $\nrm(\closeres(N_{(C,xz)}(I_w\cdot L_\Gamma)\oplus\Gamma))$.
\item If $\Gamma$ is mixed, the \emph{edge candidate}:
  $\nrm(\closeres(N_b\oplus\Gamma))$, where $N_b$ is the unit network on $V(w)$, with incidences
  $I_w\cdot L_\Gamma$ attached at their ports with coefficient $0$, whose auxiliary multigraph
  consists of the steps of $C$ and one auxiliary edge $s$ joining $x$ and $z$. The cycle $C$
  contributes as in the split-walk network; $s$ has coefficient $-1$ and adds $2$ to the constant;
  the realization adds the edge $xz$ once if $s$ is selected and twice otherwise.
\item If $\Gamma$ is not mixed, the \emph{ring candidates} of the pendant edge, defined below.
\end{enumerate}

\begin{definition}[Pendant candidates]\label{def:mass2-P}
Let $w$ be a nonroot unit and $\Gamma$ admissible at $w$. If the walk of $w$ has no loop step,
$k\ge7$ and $d\ge1$, then $P(w,\Gamma)$ is the list of the candidates (a)--(c) above if the walk is
a doubled pendant edge, and the split candidate otherwise. In all other cases $P(w,\Gamma)$ is
empty.
\end{definition}

\begin{lemma}\label{lem:mass2-pendab}
\begin{enumerate}[label=(\roman*)]
\item The pendant split is admissible for $w$, has type (A) and $\beta\le\frac43k+F$.
\item If all groups of $\Gamma$ are fixed, it has $\beta\le\frac43k+F-\frac19$.
\item If $\Gamma$ is mixed, the edge candidate is admissible for $w$, has type (A) and
  $\beta\le\frac43k+F-\frac23$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The walks $C$ and $xz$ are closed walks of $\Gh$ with distinct vertices inside $V(w)$ whose
steps connect $V(w)$, so by \cref{lem:mass2-swnet} the network $N_{(C,xz)}(I_w\cdot L_\Gamma)$ is
a unit network for $(w,\Gamma)$ with bridgeless auxiliary multigraph and zero incidence
coefficients. By \cref{lem:mass1-combine,lem:mass1-close}, as in the proof of
\cref{lem:splitwalk}(c), the closing is admissible of type (A), with
$\beta\le\val(N_{(C,xz)})+F+2=\frac43k+F$.

(ii) If all groups are fixed, $\Gamma$ has no link, and the combination adds to every realization
the multisets of the groups, of total size $F$, even at every vertex, and adds $F$ to the constant.
The selection of all steps is even, since every vertex is the end of an even number of steps; its
cost is $j+2+F=k+F$ by \cref{lem:mass2-swnet}. The closing selects a least-weight even edge set of
the auxiliary multigraph and no incidence (\cref{lem:mass1-close}), so its closed solution has size
at most $k+F$, and
\[
  \beta\le\max\bigl(\tfrac43k-2+F+\tfrac43,\;k+F+2\bigr)\le\tfrac43k+F-\tfrac19,
\]
because $k+2\le\frac43k-\frac19$ for $k\ge7$.

(iii) Soundness of $N_b$ on $V(w)$: in an even selection, $s$ is the only auxiliary edge at $z$,
so it is selected if and only if an odd number of incidences at $z$ is selected. The realization of
$C$ has at $x$ the parity of the selected steps of $C$ there, and adding $xz$ once when $s$ is
selected gives the parity of all selected auxiliary edges at $x$, and the right parity at $z$.
Adding $xz$ once or twice connects $z$ to $C$, and the size is at most the cost
$2j-4+(\frac4j-1)|Y_C|+2-[s\text{ selected}]$. The value is
$\frac43j-\frac43+2-\frac23=\frac43j=\frac43k-\frac83$. The edge $s$ is a bridge of the auxiliary
multigraph of $N_b$, which is connected. By \cref{lem:mass1-combine}(c), the auxiliary multigraph
of $N_b\oplus\Gamma$ is connected and its edges outside $H(N_b)$ lie on cycles; the steps of $C$
lie on $C$; and $s$ lies on a cycle too: a variable group with links at $z$ and at a vertex of $C$
is glued at both, and its own auxiliary multigraph is connected (\cref{def:blk-group}), so it
joins $z$ to $C$ by a path avoiding $s$. So the auxiliary multigraph of $N_b\oplus\Gamma$ is
bridgeless. By \cref{lem:mass1-combine,lem:mass1-close}, the closing is admissible with
$\beta\le\frac43k-\frac83+F+2=\frac43k+F-\frac23$.
\end{proof}

\paragraph{The ring candidates of the pendant edge.}
Suppose now that $\Gamma$ is not mixed. Split it into $\Gamma_R$, the variable groups with no link
at $z$, all of whose links end on $C$; $\Gamma_Z$, the variable groups with a link at $z$, all of
whose links end at $z$; and $\Gamma_F$, the fixed groups. Their charges $F_R,F_Z,F_F$ add up to
$F$. Let $W=W_w$, let $W'$ be the union of $V(C)$ and the vertex sets of the groups of $\Gamma_R$,
and $W_z=W\setminus W'$, the union of $\{z\}$ and the vertex sets of the groups of
$\Gamma_Z$ and $\Gamma_F$.
\begin{enumerate}[label=(\roman*)]
\item \emph{The outside multiset.} Let $N_z$ be the network on $\{z\}$ with no auxiliary edge,
  constant $0$, and the links of $\Gamma_Z$ as incidences, and let $M_z$ be the closed solution of
  $\closeres(N_z\oplus\Gamma_Z)$. Let $M$ be $M_z$ plus the multisets of the fixed groups, and
  $c_z=|M|$.
\item \emph{The auxiliary host.} $G'$ has the vertices of $\Gh$ and a new vertex $\nu$, and one edge
  for each edge $f=uv$ of $\Gh$, with the same index: if $f$ has exactly one end in $W$, the edge
  $f$ with its end $z$, if any, replaced by $x$; otherwise, if an end of $f$ lies in $W_z$, the
  edge $z\nu$; otherwise $uv$.
\item \emph{The ring input.} The ring algorithm is called in $G'$ with the cycle $C$, the groups
  $\Gamma_R$, the outer incidences of $W$ with those at $z$ moved to $x$, and the tag of $w$.
\item \emph{Translation.} For a candidate $r$ of the ring algorithm, its translation $\hat r$ has
  the same type, auxiliary multigraph, coefficients, rules, sides or compatible pairs, and closed
  solution, changed as follows: the incidences that came from $z$ have port $z$ again; the constant
  grows by $c_z+2$; the realization of every selection gains $M$ and the edge $xz$, once if the
  number of selected incidences at $z$ is odd and twice otherwise; and for type (A) the closed
  solution gains $M$ and two copies of $xz$.
\item \emph{The split result.} If every outer incidence of $W$ has its port in $\{x,z\}$ and both
  occur, then for every candidate $r$ of type (A) with closed solution $K$, the split result of
  $r$ is the result of type (S) whose network has two auxiliary vertices, $x'$ carrying the
  incidences at $x$ and $z'$ carrying those at $z$, joined by an auxiliary edge $s$ of coefficient
  $-1$ with a fresh name; constant $|K|+c_z+2$; and realization $K+M$ plus $xz$ once if $s$ is
  selected and twice otherwise.
\end{enumerate}
The \emph{ring candidates of the pendant edge} are the translations of all candidates of the ring
algorithm, the split results, and the mixtures of all pairs of these of type (A), all normalized.

\begin{lemma}\label{lem:mass2-ringc}
In the situation above:
\begin{enumerate}[label=(\roman*)]
\item $M$ is an even multiset of edges inside $W$, it links every vertex of $W_z$ to $V(w)$, and
  $c_z\le F_Z+F_F$;
\item the edges of $G'$ leaving $W'$ are the outer incidences of $W$, with the end $z$ replaced by
  $x$; the edges of $G'$ inside $W'$ are the edges of $\Gh$ inside $W'$; hence the ring input is
  valid in $G'$, with total charge $F_R$;
\item for every candidate $r$ of the ring algorithm, $\hat r$ is a valid result for $W$ in $\Gh$
  whose incidences are the outer incidences of $W$; it has the type of $r$, and its network value,
  its constant and, for type (A), the size of its closed solution exceed those of $r$ by $c_z+2$.
  Every split result is a valid result of type (S) for $W$, with the outer incidences of $W$ and
  $\beta=|K|+c_z+2+\frac43$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The network $N_z$ is sound on $\{z\}$: an even selection selects an even number of
incidences, all at $z$, and realizes the empty multiset at cost $0$. Its auxiliary multigraph, a
single vertex, is bridgeless. The groups of $\Gamma_Z$ are valid at $\{z\}$, since all their links
end at $z$, so \cref{lem:mass1-combine} applies with $V=\{z\}$; with \cref{lem:mass1-close},
$M_z$ is an even
multiset inside $\{z\}\cup\bigcup_{\gamma\in\Gamma_Z}U(\gamma)$ that connects this set, and
$|M_z|\le\val(N_z)+F_Z=F_Z$. The multiset of a fixed group is even, connects its vertex set,
contains an edge to $V(w)$, and has size equal to its charge.

(ii) An edge leaving $W$ has its end in $W$ in $V(w)$; after replacing $z$ by $x$ this end lies in
$V(C)\subseteq W'$, and its other end lies outside $W\supseteq W'$. An edge with both ends in $W$
and an end in $W_z$ becomes $z\nu$, which has no end in $W'$. An edge with both ends in $W'$ is
kept. An edge with no end in $W$ is kept and has no end in $W'$. Thus the cycle $C$, the groups of
$\Gamma_R$ (whose vertices, realizations and links lie in $W'$, since their links avoid $z$) and the
edges leaving $W'$ are as the ring input requires.

(iii) Let $y$ be an even selection of $\hat r$, which is also one of $r$. The realization $R$ of
$y$ in $r$ is a multiset of edges of $G'$ inside $W'$, hence of edges of $\Gh$; it connects $W'$,
and its odd vertices are the ports, in $G'$, with an odd number of selected incidences. Ports other
than $x$ and $z$ are unchanged; at $x$, the incidences at $x$ and at $z$ are counted together.
Adding $xz$ once exactly when the number of selected incidences at $z$ is odd corrects the parities
at $x$ and $z$, and adding $M$ keeps all parities. The result connects $W$: $xz$ joins $z$ to $C$,
and $M$ links every vertex of $W_z$ to $V(w)$. Its size grows by at most $c_z+2$, as does the cost.
The closed solution gains the even multiset $M+2xz$ and still connects $W$. The conditions of
\cref{def:blk-result} for types (S) and (P) concern the auxiliary multigraph, the coefficients,
the sides and the compatible pairs, which are kept; two incidences at distinct ports of $G'$ are at
distinct ports of $\Gh$, since $z$ is not a port in $G'$; and the realization of a compatible pair
grows by at most $c_z+2$, like the constant.

For the split result, an even selection selects $s$ if and only if an odd number of incidences at
$z$ is selected, and then also an odd number at $x$. The realization $K+M+xz$ has odd vertices
$x$ and $z$, the realization $K+M+2xz$ is even, both connect $W$, and the size is the cost
$|K|+c_z+2-[s\text{ selected}]$. The incidence coefficients are $0$, and the two sides are
nonempty by assumption.
\end{proof}

\begin{lemma}[Doubled pendant edge]\label{lem:pendant}
Let $w$ be a nonroot unit and $\Gamma$ admissible at $w$, with $F=\chg(\Gamma)$.
\begin{enumerate}[label=(\roman*)]
\item Every result in $P(w,\Gamma)$ is admissible for $w$.
\item If $w$ is nonexceptional with $k\ge7$ and its walk is a doubled pendant edge (so $d=1$), then
  some $r\in P(w,\Gamma)$ has $\eff(r)\le\frac43k+F-\frac19$, that is, $\ReqTop(w,F,r)$ holds.
  This applies to every top nonexceptional unit with $d\in\{1,2\}$ whose walk is a doubled pendant
  edge.
\item In the situation of (ii), the pendant split belongs to $P(w,\Gamma)$, has type (A) and
  $\beta\le\frac43k+F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) When $P(w,\Gamma)$ is the split candidate, it is admissible by \cref{lem:splitwalk}(b),
whose hypotheses are those of \cref{def:mass2-P}. The pendant split and the edge candidate are
admissible by
\cref{lem:mass2-pendab}. The translations and the split results are valid for $W_w$ with the
outer incidences of $W_w$ by \cref{lem:mass2-ringc}, mixtures keep validity, and normalization
keeps admissibility.

(ii) A top nonexceptional unit with $d\in\{1,2\}$ has $n_v\ge6$ by \cref{lem:mass1-classes}(a),
so $k=n_v+d\ge7$; this gives the last sentence. If all groups are fixed or $\Gamma$ is mixed, we
conclude with \cref{lem:mass2-pendab}(ii) or (iii). Otherwise the ring candidates of the pendant
edge belong to $P(w,\Gamma)$. Let $F'\le F_R$, $B'=\frac43j+F'$ and the candidates be as in the
ring outcome for the ring input in $G'$ (\cref{lem:mass2-ringc}(ii)). With $k=j+2$ and
$c_z\le F_Z+F_F$,
\[
  \tfrac43k+F-\tfrac19\ \ge\ B'+\tfrac83+c_z-\tfrac19\ \ge\ B'+c_z+\tfrac73 ,
\]
so it suffices to find a ring candidate of the pendant edge with $\eff\le B'+c_z+\frac73$. Let
$r_1$ be a candidate as in \ref{it:mass2-O1}.

If some candidate $r_2$ of type (A) has a closed solution of size at most $B'-\frac53$, the
mixture $\hat r_1\triangleleft\hat r_2$ has, by \cref{lem:mass2-ringc}(iii),
\[
  \beta\le\max\bigl(B'-\tfrac43+c_z+2+\tfrac43,\;B'-\tfrac53+c_z+2+2\bigr)=B'+c_z+\tfrac73 .
\]
This covers the first case of \ref{it:mass2-O2} and the case $B'-C=\frac53$ of the second.

It remains that $B'-C=\frac43$, with a candidate $r_2$ of type (A) whose closed solution $K$ has
size at most $C$. Then $j\ge6$: we have $j\ge5$, and for $j=5$ the row facts \ref{it:mass2-O2c}
would give $j=4$. The piece $W$ has at least two ports by (B6). If the ring input has two distinct
ports, then by \ref{it:mass2-O2b} some candidate $r_3$ of type (S) or (P) has $\beta(r_3)\le B'$,
and $\eff(\hat r_3)\le\beta(\hat r_3)=\beta(r_3)+c_z+2\le B'+c_z+2$. Otherwise all ports of the
ring input are equal; since only $z$ was moved to $x$, every outer incidence of $W$ has its port in
$\{x,z\}$ and both occur. Then the split result of $r_2$ is offered and has
$\eff=\beta\le C+c_z+2+\frac43=B'+c_z+2$.

(iii) A nonexceptional unit has no loop step, so this is \cref{lem:mass2-pendab}(i).
\end{proof}

The proof of (ii) uses only that $w$ is a nonroot nonexceptional unit with $k\ge7$, not that $w$
is top; we use it inside small subtrees as well.

\subsection{Exact tables of small pieces}\label{sec:mass2-exact}

Let $W$ be a connected set of vertices with at most five boundary vertices and at most $435$ edges
of $G$ inside, such that no artificial edge of $\Gh$ has an end in $W$; since $G$ is simple, the
bound on the edges holds if $|W|\le30$, as $\binom{30}2=435$. The capped exact solver of
\cref{lem:prelim-exact}, with cap $435$, computes for every prescription $X$ a multiset
$\mathrm{sol}(X)$ of edges of $G$ inside $W$ that connects $W$, has odd set $X$, has
multiplicities at most $2$ and has size $c_W(X)$. These form the \emph{exact table} of $W$; it has
at most $16$ rows. Let $t=\max_Xc_W(X)=u(W)$.
\begin{itemize}
\item The \emph{exact (A) result}: one auxiliary vertex carrying all outer incidences of $W$ with
  coefficient $0$, constant $t$, and the rule that a selection whose set of ports with an odd
  number of selected incidences is $X$ realizes $\mathrm{sol}(X)$; closed solution
  $\mathrm{sol}(\emptyset)$. Then $\beta=\max(t+\frac43,\,c_W(\emptyset)+2)$.
\item For a set $Y$ of ports with $\emptyset\ne Y\ne\partial W$, the \emph{exact (S) result}: two
  auxiliary vertices joined by an auxiliary edge of coefficient $-1$, the incidences at ports in
  $Y$ attached to one of them and the others to the other, the same rules, and constant
  $t_Y=\max\bigl(t,\max\{c_W(X)+1:|X\cap Y|\text{ odd}\}\bigr)$. Then $\beta=t_Y+\frac43$.
\item For $b\in\{t,t+1\}$, if there are at least two incidences and the graph on the incidences
  whose edges are the pairs at distinct ports $p,q$ with $c_W(\{p,q\})\le b-1$ is connected, the
  \emph{exact (P) result} with one auxiliary vertex, constant $b$, the same rules, and these pairs
  as compatible pairs. Then $\beta=b+\frac53$.
\end{itemize}
These at most $33$ results form the \emph{exact menu} of $W$.

\begin{lemma}\label{lem:mass2-exact}
Every result of the exact menu is valid for $W$ in $\Gh$, with the outer incidences of $W$. Let
$C$ be an integer with $c_W(X)\le C$ for every prescription $X$. Then:
\begin{enumerate}[label=(\roman*)]
\item the exact (A) result has $\beta\le C+2$, and $\beta\le C+\frac43$ if
  $c_W(\emptyset)\le C-1$;
\item if a set $Y$ of ports with $\emptyset\ne Y\ne\partial W$ satisfies $c_W(X)\le C-1$ for every
  prescription $X$ with $|X\cap Y|$ odd, then the exact (S) result for $Y$ has
  $\beta\le C+\frac43$;
\item if $|\partial W|\ge2$ and the graph on $\partial W$ whose edges are the pairs $\{p,q\}$ with
  $c_W(\{p,q\})\le C-1$ is connected, then the exact menu contains an exact (P) result with
  $\beta\le C+\frac53$.
\end{enumerate}
\end{lemma}

\begin{proof}
Validity. In the exact (A) and (P) networks a selection is even if and only if an even number of
incidences is selected, so its set $X$ of odd ports is a prescription, and $\mathrm{sol}(X)$ is
inside $W$, connects $W$, has odd set $X$ and size $c_W(X)\le t\le b$. The auxiliary multigraph has
no edge, hence is bridgeless, and $\mathrm{sol}(\emptyset)$ is an even multiset that connects $W$.
A compatible pair, selected alone, realizes $\mathrm{sol}(\{p,q\})$ of size at most $b-1$. In the
exact (S) network the auxiliary edge is selected exactly when an odd number of incidences at ports
of $Y$ is selected, that is, when $|X\cap Y|$ is odd; then the cost is $t_Y-1\ge c_W(X)$, and
otherwise $t_Y\ge c_W(X)$. Both sides carry incidences.

(i) $t\le C$. (ii) $t_Y\le C$. (iii) Let $b=t$ if $t=C$ and $b=t+1\le C$ otherwise. Every pair
with $c_W(\{p,q\})\le C-1$ also has $c_W(\{p,q\})\le b-1$: if $b=C$ this is the hypothesis, and
otherwise $c_W(\{p,q\})\le t=b-1$. The graph of these port pairs is connected and has at least two
vertices, so every port has a neighbor, and the graph on incidences is connected: two incidences
at the same port are both joined to every incidence at a neighboring port. So the exact (P) result
at $b$ is offered, with $\beta=b+\frac53\le C+\frac53$.
\end{proof}

The budget $B=\frac43L_u$ of a piece and an integer $C$ differ by a multiple of $\frac13$, so
$\frac43\le B-C<\frac73$ means $B-C\in\{\frac43,\frac53,2\}$, and $B-C>\frac43$ means
$B-C\ge\frac53$.

\begin{lemma}[Table step]\label{lem:mass2-table}
Let $u$ be a nonexceptional unit with $d=0$ and $k\le5$, a descendant of a small root without
exceptional descendants, with cycle $Z$, piece $W=W_u$, $L=L_u$, $B=\frac43L$ and
$\mu\in\{0,1\}$. Suppose that the walk case holds or $\mu=1$, and that $\mu=0$ if $k=5$ and $L=9$.
Let $C$ be an integer with $c_W(X)\le C$ for every prescription $X$ of $W$, $c_W(\{p,q\})\le C-1$
for every two ports $p,q$ consecutive on $Z$, $B-C\ge\frac43$, $B-C=\frac43$ only if $k=4$, and
$B-C\ge\frac53$ if $\mu=1$. Then the exact menu of $W$ contains a valid result meeting the small
requirement at $(B,\mu)$.
\end{lemma}

\begin{proof}
If $B-C\ge\frac73$, or $B-C=2$ and $\mu=0$, the exact (A) result has $\beta\le C+2\le B-\frac\mu9$
by \cref{lem:mass2-exact}(i). Otherwise $B-C\in\{\frac43,\frac53,2\}$, and $B-C=2$ only if
$\mu=1$, in which case $L\ne9$ if $k=5$. The piece $W$ satisfies the hypotheses of the port test
(\cref{lem:porttest}): $Z$ is a cycle of $G$ of length four or five, $W\supseteq V(Z)$ is connected
(\cref{lem:mass1-piececonn}), $2|W|\le n$ (B4), its boundary lies on $Z$ (B5) and has at least two
vertices (B6), and either $W=V(Z)$ and $L=k$, or $u$ has a kid and $L\ge k+4$. The port test gives
one of three outcomes.
\begin{itemize}
\item $c_W(\emptyset)\le C-1$: the exact (A) result has $\beta\le C+\frac43\le B-\frac\mu9$, since
  $B-C\ge\frac53$ if $\mu=1$.
\item $B-C=\frac43$ and a set $Y$ as in \cref{lem:mass2-exact}(ii): then $\mu=0$, hence the walk
  case holds, and the exact (S) result has $\beta\le C+\frac43=B$.
\item $B-C\ne\frac43$ and the graph of the pairs with $c_W(\{p,q\})\le C-1$ is connected: then
  $B-C\ge\frac53$, and an exact (P) result has $\eff\le C+\frac53-\frac19\le B-\frac19$.
\end{itemize}
In the last two cases a result of type (S) or (P) is allowed, because the walk case holds or
$\mu=1$.
\end{proof}

\subsection{Small configurations}\label{sec:mass2-config}

In this subsection $u$ is a unit with $1\le d\le2$, a descendant of a small root without
exceptional descendants, with walk $\pi$, piece $W=W_u$, and $\Gamma$ admissible at $u$ with
$F=\chg(\Gamma)$. Then $u$ is nonexceptional, the walk case holds (in the cycle case nonexceptional
units have $d=0$), and $u$ is marked; $n_v\ge4$, so $k\ge5$. Suppose that every constituent of
$\mathcal D(\pi)$ has length at most four, and let $N=N_{\mathcal D(\pi)}(I_u\cdot L_\Gamma)$. By
\cref{lem:mass2-swnet}, all coefficients of $N$ are $0$ and its constant is $k$, so every selection
costs exactly $k$; but its realization can be smaller. For a selection $\sigma$ of the steps of
$u$, write $s(\sigma)$ for the size of the realization of $N$ (which depends only on the bits of the
steps) and $\pi_\sigma(v)\in\{0,1\}$ for the parity of the number of selected steps at $v$. Let
$C_0=\lfloor k+F\rfloor$.

\begin{lemma}[Central discount]\label{lem:mass2-rows}
There is a selection $\sigma^*$ of the steps of $u$ such that for every prescription $X$ of $W$
there is a selection $\sigma_X$ of the steps with $\pi_{\sigma_X}(v)\equiv\pi_{\sigma^*}(v)+[v\in
X]\pmod2$ for all $v$, and
\[
  c_W(X)\le s(\sigma_X)+F .
\]
In particular $c_W(X)\le C_0$ for every prescription $X$, and $c_W(X)\le C_0-1$ if
$s(\sigma_X)\le k-1$.
\end{lemma}

\begin{proof}
The network $N$ is a unit network for $(u,\Gamma)$ with bridgeless auxiliary multigraph and zero
incidence coefficients (\cref{lem:mass2-decomp,lem:mass2-swnet}). By
\cref{lem:mass1-combine,lem:mass1-close}, $N\oplus\Gamma$ has an even selection $\hat y$ that
selects no outer incidence and costs at most $\val(N\oplus\Gamma)=k+F$. Let $\sigma^*$ be its
restriction to the steps. For an even selection $y$ of $N\oplus\Gamma$ let
$c'(y)=\cost(y)-\cost_N(y_N)$, with $y_N$ as in \cref{lem:mass1-combine}(b): it depends only on
the bits of the links and of the auxiliary edges of the group networks, and the realization of $y$
is the realization of $y_N$ in $N$ plus a multiset of size at most $c'(y)$. As every selection of
$N$ costs $k$, $c'(\hat y)\le F$.

Let $X$ be a prescription. Since $X\subseteq\partial W\subseteq V(u)$ has even size and the steps
connect $V(u)$, there is a set $\rho$ of steps whose odd vertices form $X$ (combine paths that pair
up $X$). Let $y'$ agree with $\hat y$ except that the bits of the steps in $\rho$ are flipped and
one outer incidence at each $p\in X$ is selected. At every vertex of $V(u)$ the parity changes
twice or not at all, so $y'$ is even, and $\sigma_X=\sigma^*\triangle\rho$ is its restriction to
the steps. By soundness of $N\oplus\Gamma$ on $W$, the realization of $y'$ is inside $W$, connects
$W$ and has odd set exactly $X$, and its size is at most $s(\sigma_X)+c'(y')=s(\sigma_X)+c'(\hat
y)\le s(\sigma_X)+F$. Hence $c_W(X)\le s(\sigma_X)+F$. Since $c_W(X)$ is an integer and
$s(\sigma_X)\le k$, we get $c_W(X)\le C_0$; and if $s(\sigma_X)\le k-1$, then $c_W(X)+1\le k+F$,
hence $c_W(X)\le C_0-1$.
\end{proof}

We check the requirement through the following bound. Under the hypothesis \ref{it:mass2-sp1} of
\cref{lem:smallpieces} below, $F\le\frac43(L_u-k)$, so a result with $\eff\le\frac43k+F-\frac19$
has $\eff\le\frac43L_u-\frac19$ and meets the small requirement at $(\frac43L_u,\mu_u)$, as
$\mu_u=1$ and the walk case allows every type. Since $C_0\le k+F$ and $k\ge5$,
\begin{equation}\label{eq:mass2-AP}
  C_0+\tfrac43\le\tfrac43k+F-\tfrac19,\qquad C_0+\tfrac53-\tfrac19\le\tfrac43k+F-\tfrac19 .
\end{equation}
So it suffices to find in the exact menu a result of type (A) with $\beta\le C_0+\frac43$ or of
type (P) with $\beta\le C_0+\frac53$. When $n_v\le5$, as in the two lemmas below, the exact menu
of $W$ is offered: $|W|\le30$ by \cref{lem:mass1-classes}(c), as $W$ lies in the piece of a small
root; $\partial W\subseteq V(u)$ has at most $n_v\le5$ vertices; and no artificial edge has an end
in $W$.

\begin{lemma}[Three configurations]\label{lem:mass2-three}
If $n_v\le5$ and every constituent has length at most three (for $k\le6$ the lengths are $2,3$: a
triangle with a doubled pendant edge; $2,2,2$: a doubled tree; or $3,3$: two triangles), the exact
menu of $W$ contains a result with $\eff\le\frac43k+F-\frac19$.
\end{lemma}

\begin{proof}
If $\pi_\sigma(v)=1$ for some $v$, some constituent $c$ through $v$ has exactly one of its two
steps at $v$ selected, so its selection is neither empty nor full, and $s(\sigma)\le k-1$ by
\cref{lem:mass2-circle}(ii). If $\pi_{\sigma^*}(v)=1$ for some $v$, then $\sigma_\emptyset$ has
the same parities, so $c_W(\emptyset)\le C_0-1$ by \cref{lem:mass2-rows}, and the exact (A)
result has $\beta\le C_0+\frac43$ by \cref{lem:mass2-exact}(i). Otherwise, for two ports $p\ne q$,
$\pi_{\sigma_{\{p,q\}}}(p)=1$, so $c_W(\{p,q\})\le C_0-1$: the graph of cheap pairs is complete,
$W$ has at least two ports (B6), and \cref{lem:mass2-exact}(iii) gives an exact (P) result with
$\beta\le C_0+\frac53$. Conclude with \eqref{eq:mass2-AP}.
\end{proof}

\begin{lemma}[Doubled pendant edge on a square]\label{lem:mass2-square}
If $d=1$, $\mathcal D(\pi)$ consists of a $2$-cycle and a square, and $F$ satisfies
\ref{it:mass2-sp1} of \cref{lem:smallpieces}, then the exact menu of $W$ contains a result with
$\eff\le\frac43L_u-\frac19$.
\end{lemma}

\begin{proof}
Here $k=6$ and $n_v=5$, so the $2$-cycle joins a vertex $b_0$ of the square $b_0b_1b_2b_3$ to a
vertex $z$ off the square. By \cref{lem:mass2-circle}, $s(\sigma)\le k-1$ if $\pi_\sigma(z)=1$
(the $2$-cycle is then half selected) or if the number of selected steps of the square is odd.
Every step of the square has exactly one end in $\{b_1,b_3\}$, and these vertices are not on the
$2$-cycle, so that number has the parity of $\pi_\sigma(b_1)+\pi_\sigma(b_3)$. Hence
$s(\sigma)\le k-1$ whenever $\pi_\sigma(z)=1$ or $\pi_\sigma(b_1)\ne\pi_\sigma(b_3)$.

If $\sigma^*$ has this property, $c_W(\emptyset)\le C_0-1$ and the exact (A) result suffices, as
before. Otherwise $\pi_{\sigma^*}(z)=0$ and $\pi_{\sigma^*}(b_1)=\pi_{\sigma^*}(b_3)$, and a pair
$\{p,q\}$ of ports has $c_W(\{p,q\})\le C_0-1$ if it contains $z$, or if one of $p,q$ lies in
$\{b_1,b_3\}$ and the other in $\{b_0,b_2\}$. If $z$ is a port, every other port is joined to $z$;
if the ports meet both $\{b_0,b_2\}$ and $\{b_1,b_3\}$, the pairs across form a connected graph. In
both cases \cref{lem:mass2-exact}(iii) gives an exact (P) result with $\beta\le C_0+\frac53$, and
\eqref{eq:mass2-AP} applies.

There remains the case that the ports are an opposite pair $\{p,q\}$ of the square, $\{b_0,b_2\}$
or $\{b_1,b_3\}$ (there are at least two ports by (B6)); let $r$ be a vertex of the square adjacent
to both. The prescriptions are $\emptyset$ and $\{p,q\}$. If one of them costs at most $C_0-1$, the
exact (A) or the exact (P) result (the pair graph is a single edge) suffices as before. If
$C_0+2\le\frac43L_u-\frac19$, the exact (A) result has $\beta\le C_0+2$ by
\cref{lem:mass2-exact}(i). We show that the remaining case, $c_W(\emptyset)=c_W(\{p,q\})=C_0$ and
$C_0+2>\frac43L_u-\frac19$, is impossible. The second condition gives $3C_0+6\ge4L_u$, as both
sides are integers, while $C_0\le6+F$ and $F\le\frac43(L_u-6)$ give $3C_0\le4L_u-6$. Hence
$3C_0+6=4L_u$, and $u(W)=C_0$.

\emph{$u$ has a kid.} Then $L_u\ge10$ and $C_0\ge12$. Let $m$ be a multiset attaining $\ell(W)$.
Its odd set is $\emptyset$ or $\{p,q\}$, and each of its components meets $\{p,q\}$, so adding the
path $prq$ gives a multiset inside $W$ that connects $W$ and whose odd set is the other of the two
prescriptions. Hence $C_0\le\ell(W)+2$. The set $W$ is connected and proper with
$2\le|W|\le30$, so $131\,\ell(W)<100\,u(W)$ by \cref{def:reduced}; this gives
$131(C_0-2)<100\,C_0$, that is, $C_0<9$, a contradiction.

\emph{$u$ has no kid.} Then $L_u=6$, $C_0=6$, $W=\{z,b_0,b_1,b_2,b_3\}$, and $z$ is not a port.
Since $G$ has no cut vertex and $2|W|\le n$, the vertex $z$ has a neighbor other than $b_0$, and
this neighbor lies in $W$ because $z$ is not a port. If $z$ is adjacent to $b_1$, then
$zb_1b_2b_3b_0z$ is a Hamiltonian cycle of $G[W]$ and $c_W(\emptyset)\le5$; likewise for $b_3$.
So $z$ is adjacent to $b_2$ and to neither $b_1$ nor $b_3$. If the ports are $\{b_1,b_3\}$, the
path $b_1b_0zb_2b_3$ gives $c_W(\{b_1,b_3\})\le4$. If the ports are $\{b_0,b_2\}$ and $b_1$ is
adjacent to $b_3$, the cycle $b_0b_1b_3b_2zb_0$ gives $c_W(\emptyset)\le5$. Otherwise $z$, $b_1$
and $b_3$ are pairwise nonadjacent and not ports. In a multiset attaining $\ell(W)$ each of them
has even and positive degree, so degree at least two, and no edge joins two of them; hence
$\ell(W)\ge6$ and $131\cdot6\le131\,\ell(W)<100\,u(W)=600$, a contradiction. Each of the other
cases contradicts $c_W(\emptyset)=c_W(\{p,q\})=6$.
\end{proof}

\subsection{Small pieces}\label{sec:mass2-small}

\begin{definition}[Small menu]\label{def:mass2-smallmenu}
For a nonroot unit $u$ and groups $\Gamma$ admissible at $u$, the \emph{small menu} of $u$ is the
list of: the tree-credit result $\tcres(u,\Gamma)$ (\cref{lem:treecredit}); the split candidate
$\mathrm{split}(u,\Gamma)$, if it exists; the pendant candidates $P(u,\Gamma)$; if $d=0$, the ring
candidates $\mathrm{ring}(u,\Gamma)$, together with, if all groups are fixed, the
\emph{circle-once} result and its mixtures with the ring candidates; and, if $W_u$ has at most five
boundary vertices, at most $435$ edges of $G$ inside, and no artificial edge with both ends in
$W_u$, the exact menu of $W_u$. The circle-once result is the closed solution that uses every step
of the cycle once together with the multisets of the fixed groups.
\end{definition}

The circle-once solution is even, since every vertex of the cycle meets two of its steps, and it
connects $W_u$, since the multiset of a fixed group connects its vertex set and has an edge to the
cycle; its size is at most $k+F$. It enters the menu only through mixtures with a network of type
(A).

\begin{lemma}\label{lem:mass2-smalladm}
For every nonroot unit $u$ and every $\Gamma$ admissible at $u$, every result of the small menu of
$u$ is admissible for $u$.
\end{lemma}

\begin{proof}
Tree credit, the split candidate and the ring candidates are admissible by \cref{lem:treecredit},
\cref{lem:splitwalk}(c) and \cref{sec:mass1-menu}, and the pendant candidates by
\cref{lem:pendant}(i). A mixture with the circle-once solution keeps the network of a ring
candidate and has an even closed solution inside $W_u$ that connects $W_u$. When the exact menu is
offered, $W_u$ is connected (\cref{lem:mass1-piececonn}), so every prescription has a row; and since
artificial edges never leave a piece and none has both ends in $W_u$, no artificial edge has an end
in $W_u$, and the outer incidences of $W_u$ in $\Gh$ are the edges of $G$ leaving it. So the exact
menu is admissible by \cref{lem:mass2-exact}. Normalization keeps admissibility.
\end{proof}

Inside a small subtree without exceptional units, the bound
$F\le\sum_y(\frac43L_y-\frac{\mu_y}9)$ over the kids $y$ of $u$ and $L_u=k+\sum_yL_y$ give
\begin{equation}\label{eq:mass2-chi}
  \tfrac43k+F\le\tfrac43L_u,\qquad\text{and}\qquad\tfrac43k+F\le\tfrac43L_u-\tfrac19\ \text{ if
  some kid has }\mu_y=1 .
\end{equation}

\begin{lemma}[Small pieces]\label{lem:smallpieces}
Let $w$ be a small root without exceptional descendants, $u$ a descendant of $w$ (possibly $w$),
and $\Gamma$ admissible at $u$ with $F=\chg(\Gamma)$, such that
\begin{enumerate}[label=(\arabic*)]
\item\label{it:mass2-sp1} $F\le\sum_y\bigl(\frac43L_y-\frac{\mu_y}9\bigr)$, the sum over the kids
  $y$ of $u$, and
\item\label{it:mass2-sp2} in the cycle case, if $\mu_y=0$ for every kid $y$ of $u$, all groups of
  $\Gamma$ are fixed.
\end{enumerate}
Then some result $r$ of the small menu of $u$, which is admissible for $u$ by
\cref{lem:mass2-smalladm}, meets the small requirement at $(\frac43L_u,\mu_u)$:
$\eff(r)\le\frac43L_u-\frac{\mu_u}9$, and $r$ has type (A) if the cycle case holds and $\mu_u=0$.
\end{lemma}

\begin{proof}
The unit $u$ is nonroot and nonexceptional. We distinguish cases by $d$.

\emph{$d\ge3$.} Then the walk case holds and $u$ is marked, so $\mu_u=1$. By
\cref{lem:treecredit} the tree-credit result has $\beta\le\frac43k+F+\frac43-\frac23d\le
\frac43k+F-\frac23$, and by \eqref{eq:mass2-chi} this is at most $\frac43L_u-\frac19$.

\emph{$d=0$ and $k\ge6$.} The unit $u$ is not marked, so $\mu_u=1$ only if some kid has
$\mu_y=1$. If the walk case holds or $\mu_u=1$, the ring outcome for $u$, with at least two ports
by (B6), gives a ring candidate with $\eff\le\frac43k+F\le\frac43L_u-\frac{\mu_u}9$ by
\eqref{eq:mass2-chi}, as in the proof of \cref{lem:pass}; every type is allowed. If the cycle case
holds and $\mu_u=0$, no kid is marked, so all groups are fixed by \ref{it:mass2-sp2}. The mixture
of the candidate of \ref{it:mass2-O1} with the circle-once solution has type (A) and
$\beta\le\max(\frac43k+F,\;k+F+2)=\frac43k+F\le\frac43L_u$.

\emph{$d=0$ and $k\le5$.} The cycle of $u$ is a square or a pentagon. The exact menu of $W_u$ is
offered: $|W_u|\le|W_w|\le30$ by \cref{lem:mass1-classes}(c), so $G$ has at most $435$ edges inside
$W_u$; $\partial W_u\subseteq V(u)$; and no artificial edge has an end in $W_u$.
\begin{itemize}
\item \emph{A lone marked pentagon:} the cycle case holds and no kid is marked. Then $k=5$, $u$ is
  marked, $\mu_u=1$, and all groups are fixed by \ref{it:mass2-sp2}, so $F$ is the integer size of
  their multisets and $W_u$ is $V(u)$ together with their vertex sets. Let $C=5+F$. Every even set
  of vertices of the pentagon is the odd set of a connected multiset of at most five of its edges:
  the cycle for the empty set, and otherwise a Hamiltonian path of the pentagon, with one more copy
  of one of its edges if needed; two consecutive vertices are the ends of a Hamiltonian path, of
  four edges. Adding the fixed multisets, which are even and link the vertices of the groups to
  $V(u)$, gives $c_W(X)\le C$ for every prescription and $c_W(\{p,q\})\le C-1$ for consecutive
  ports. By \eqref{eq:mass2-chi}, $B-C\ge\frac{20}3+F-5-F=\frac53$. In the cycle case every unit
  below $u$ has length at least five, so $L_u\ne9$. \Cref{lem:mass2-table} applies.
\item \emph{Otherwise} the walk case holds or some kid is marked. In both cases, if $\mu_u=1$ then
  some kid is marked: in the walk case $u$ itself is not marked, since $d=0$. Let $F'$ and
  $B'=\frac43k+F'\le\frac43k+F$ be as in the ring outcome, so $B'\le B-\frac{\mu_u}9$ with
  $B=\frac43L_u$, by \eqref{eq:mass2-chi}. In the first case of \ref{it:mass2-O2} the mixture of
  two ring candidates has type (A) and $\beta\le B'$. In the second, the row facts
  \ref{it:mass2-O2c} hold for $C$, and $B-C\ge B'-C\ge\frac43$; if $B-C=\frac43$ then $B=B'$ and
  $B'-C=\frac43$, so $k=4$; if $\mu_u=1$ then $B-C\ge\frac43+\frac19$, so $B-C\ge\frac53$. If $k=5$
  and $L_u=9$, a single unit of length $4$ lies below $u$; this is impossible in the cycle case,
  and in the walk case that unit is nonexceptional with $n_v\ge4$, so $d=0$ and it is not marked;
  hence $\mu_u=0$. \Cref{lem:mass2-table} applies.
\end{itemize}

\emph{$d\in\{1,2\}$.} Then the walk case holds and $u$ is marked, so we need
$\eff\le\frac43L_u-\frac19$. By \eqref{eq:mass2-chi} it suffices to find a result with
$\eff\le\frac43k+F-\frac19$, or with $\eff\le\frac43k+F$ if some kid is marked. Also $k\ge5$.
\begin{itemize}
\item $k\ge7$. If the walk is not a doubled pendant edge, the split candidate has
  $\beta\le\frac43k+F-\frac13$ by \cref{lem:splitwalk}(b). Otherwise \cref{lem:pendant}(ii) gives a
  pendant candidate with $\eff\le\frac43k+F-\frac19$.
\item $k\le6$, $d=2$ and some kid is marked: by \cref{lem:treecredit} tree credit has
  $\beta\le\frac43k+F+\frac43-\frac43=\frac43k+F$.
\item $k\le6$ otherwise. There are at least two constituents, of lengths at least two adding up to
  $5$ or $6$: they are $(2,3)$, $(2,4)$, $(3,3)$ or $(2,2,2)$. For $(2,4)$ with $d=2$ the square
  passes through all four actual vertices, and as in the proof of \cref{lem:splitwalk}(a) the split
  set is the square, which passes the test, of value $\frac43k-4$: by \cref{lem:splitwalk}(c) the
  split candidate has $\beta\le\frac43k+F-2$. For $(3,3)$ with a marked kid, the split set consists
  of both triangles, which pass the test, of value $6=\frac43k-2$, so the split candidate has
  $\beta\le\frac43k+F$. The remaining cases are $(2,3)$, $(2,2,2)$, $(3,3)$
  without a marked kid, and $(2,4)$ with $d=1$; here $n_v\le5$, and
  \cref{lem:mass2-three,lem:mass2-square} give an exact result as required.\qedhere
\end{itemize}
\end{proof}

\subsection{Small subtrees}\label{sec:mass2-subtree}

\begin{definition}[Small-subtree candidates]\label{def:mass2-S}
Let $w$ be a nonroot unit and $\Gamma$ a list of groups at $w$. The list $S(w,\Gamma)$ consists of
the following candidates; it does not depend on $\Gamma$.
\begin{itemize}
\item The \emph{exceptional candidate}, if $W_w$ has at most five boundary vertices and the capped
  exact solver of \cref{lem:prelim-exact}, with cap $435$, solves every prescription of $W_w$ in
  $G$: the exact (A) result of $W_w$, computed in $G$.
\item The \emph{small-pass candidate}, if at most thirty blocks have their parent among the
  descendants of $w$: run the pass of \cref{sec:mass1-pass} over these blocks, in their order,
  with the unit rule that gives every unit $u$ the first result of its small menu that meets the
  small requirement at $(\frac43L_u,\mu_u)$, and the tree-credit result if none does. The candidate
  is the result of this unit rule at $w$, for the groups collected at $w$.
\end{itemize}
\end{definition}

The tests of the unit rule are exact comparisons of rationals and of types. The groups that the
main pass collects at $w$ are not used: the small-pass candidate recomputes the groups below $w$
with its own unit rule.

\begin{lemma}[Small subtrees]\label{lem:smallsubtree}
Let $w$ be a nonroot unit and $\Gamma$ admissible at $w$.
\begin{enumerate}[label=(\roman*)]
\item Every result in $S(w,\Gamma)$ is admissible for $w$.
\item If $w$ is a small root, then $|W_w|\le30$, and some $r\in S(w,\Gamma)$ satisfies
  $\ReqSm(w,r)$. More precisely, if some descendant of $w$ is exceptional, the exceptional
  candidate is offered, has type (A) and $\beta\le2|W_w|$; otherwise the small-pass candidate is
  offered and meets the small requirement at $(\frac43L_w,\mu_w)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The exceptional candidate: $W_w$ is connected in $G$ (\cref{lem:mass1-piececonn}), and the rows
of its table are multisets of edges of $G$ inside $W_w$, hence of $\Gh$. Artificial edges never
leave a piece, so the outer incidences of $W_w$ in $\Gh$ are the edges of $G$ leaving $W_w$, and the
proof of \cref{lem:mass2-exact} applies. The small-pass candidate: let $\rho_S$ be its unit rule. By
\cref{lem:mass2-smalladm,lem:treecredit}, $\rho_S(u,\Gamma')$ is admissible for $u$ whenever $u$ is
a nonroot unit and $\Gamma'$ is admissible at $u$. Compare the restricted pass, over the blocks
whose parent is a descendant of $w$, with the full pass of \cref{sec:mass1-pass} over all blocks
with the same unit rule $\rho_S$. A block whose parent is a descendant of $w$ has only descendants
of $w$ as kids, and comes before the block having $w$ as a kid, by (B2) applied along the path from
its parent up to $w$. A block whose parent is not a descendant of $w$ and that comes before the
block of $w$ has no descendant of $w$ as a kid, by (B1), since every descendant $x\ne w$ is a kid of
a block whose parent is a descendant; so it neither adds nor removes an entry whose key is a
descendant of $w$. Hence, by induction over the blocks, after the restricted pass its state is the
state of the full pass just before the block of $w$, restricted to the entries whose key is a
descendant of $w$, and the groups the restricted pass collects at a descendant $u$ of $w$ are the
groups $\Gamma_u$ of the full pass. By \cref{lem:mass1-fold} for the full pass with the unit rule
$\rho_S$, for every descendant $u$ of $w$ the list $\Gamma_u$ is admissible at $u$, and
$\chg(\Gamma_u)\le\sum_y\eff(r_y)$ over the kids $y$ of $u$, where $r_y=\rho_S(y,\Gamma_y)$. In
particular the result at $w$ is admissible for $w$.

(ii) The bound $|W_w|\le30$ is \cref{lem:mass1-classes}(c).

\emph{Some descendant of $w$ is exceptional.} The boundary of $W_w$ lies in $V(w)$, which has at
most five vertices; $G$ has at most $435$ edges inside $W_w$; and every prescription is solvable
since $W_w$ is connected. So the exceptional candidate is offered. By \cref{lem:red-prices}(a)
every entry of its table is at most $2(|W_w|-1)$, so
$\beta\le\max(2(|W_w|-1)+\frac43,\,2(|W_w|-1)+2)=2|W_w|$, which is $\ReqSm(w,\cdot)$ in this case.

\emph{No descendant of $w$ is exceptional.} Each block whose parent is a descendant of $w$ has a
first kid, a strict descendant of $w$; by (B1) these kids are distinct, and their sets of actual
vertices are nonempty, disjoint and contained in $W_w$. So there are at most $|W_w|\le30$ such
blocks, and the small-pass candidate is offered. We show by induction along the pass, kids before
parents, that every descendant $u$ of $w$ receives a result meeting the small requirement at
$(\frac43L_u,\mu_u)$. Let $u$ be a descendant of $w$ and assume this for its kids. By (i),
$\Gamma_u$ is admissible at $u$ and $\chg(\Gamma_u)\le\sum_y(\frac43L_y-\frac{\mu_y}9)$, which is
\ref{it:mass2-sp1}. In the cycle case, if $\mu_y=0$ for every kid $y$, every kid's result has type
(A), so all groups at $u$ are fixed by \cref{lem:block}\ref{it:blk-allA}, which is
\ref{it:mass2-sp2}. By \cref{lem:smallpieces} some result of the small menu of $u$ meets the small
requirement, so the first one that passes the test meets it. At $u=w$ this is $\ReqSm(w,\cdot)$.
\end{proof}

\begin{remark}[Running time and sizes]\label{rem:mass2-time}
All candidates of this section are computed in polynomial time on every input. The cycle
decomposition and the runtime tests (no loop step, the test of the decomposition, the doubled
pendant edge, mixed groups, the ports in $\{x,z\}$, the guards of the exact menu and of the two
small-subtree candidates) are direct scans. Each closing is one minimum even edge set, computed
with Edmonds' algorithm (\cref{thm:join}). The ring candidates of the pendant edge need one call of
the ring algorithm on the auxiliary host, which has one more vertex than $\Gh$, one closing for
$\Gamma_Z$, and quadratically many mixtures. An exact table has at most $16$ rows, each solved by
the capped exact solver with cap $435$ (\cref{lem:prelim-exact}), and the exact menu has at most
$33$ results. The pass of the small-pass candidate is truncated to thirty blocks, each rounded by
the block algorithm (\cref{lem:block}), and each unit evaluates its small menu once. Every result
is normalized, so its closed solution has multiplicities in $\{0,1,2\}$. The results of
$P(w,\Gamma)$ and $S(w,\Gamma)$ obey bounds of the form of \cref{lem:mass1-size}: when the fixed
multisets of $\Gamma$ have multiplicities at most $2$, their measure exceeds $\|\Gamma\|$ by at most
a polynomial in $s_w$. For $P$ this follows as for the split candidate in the proof of
\cref{lem:mass1-size}, with the growth bound of the ring algorithm for the ring candidates. The list
$S(w,\Gamma)$ does not use $\Gamma$, and it is computed in polynomial time from
$(G,\mathcal C,\mathcal T,w)$ alone; so each of its results has measure at most a polynomial in
$s_w$.
\end{remark}

\section{From few odd vertices to a tour}\label{sec:par}

The candidates of the main algorithm are multisets of edges that may have a few odd vertices
and several components. This section turns such multisets into tours. The transfer theorem
(\cref{thm:transfer}) converts a solver whose outputs have few odd vertices and a small price
into a tour algorithm, at the loss of an arbitrarily small factor. The repair theorem
(\cref{thm:repair}) converts one given multiset into a tour and pays a constant for each odd
vertex.

Two odd vertices can be far apart, so pairing the odd vertices by shortest paths may cost a
linear number of edges. Both theorems therefore rest on a decomposition of the graph
(\cref{lem:par-decomp}). A sparse \emph{skeleton} is reached within a bounded distance from
every vertex outside some \emph{parts}. Each part has bounded size and meets the rest of the
graph only in two \emph{sides}, and it is solved exactly for both parities across it. One
minimum join chooses these parities consistently, and a second one fixes the remaining odd
vertices near the skeleton. The two proofs share the completion lemma
(\cref{lem:par-complete}).

\paragraph{Conventions.} In this section $G$ is a simple connected graph with $n\ge2$ vertices
and $T=\tsp(G)$. Multisets are multisets of edges of $G$. For a multiset $F$, $|F|$ is its size
(copies counted), $\supp F$ the set of edges it uses, $\deg_F(v)$ the degree of $v$, and
$\odd(F)$, $c(F)$ and $\price(F)=|F|+2(c(F)-1)$ are as in \cref{def:price}. For
$U\subseteq V(G)$, $c_U(F)$ is the number of components of the graph $(V(G),\supp F)$ that
contain a vertex of $U$, so $c(F)=c_{V(G)}(F)$. The distance in $G$ is $\dist(u,v)$, and
$\dist(v,U)=\min_{u\in U}\dist(v,u)$. A walk $v_0v_1\dots v_\ell$ has length $\ell$. Adding it
to a multiset means adding one copy of each edge $v_{i-1}v_i$; this changes the parity of the
degree at $v_0$ and at $v_\ell$ if $v_0\ne v_\ell$, and nowhere else. A \emph{join} of a vertex
set $X$ in a multigraph is a set of its edges whose odd-degree vertices are exactly $X$.
Minimum-weight joins are computed with \cref{thm:join}. By \cref{lem:euler}, a tour yields a
closed walk of the same length, so it suffices to output tours. \emph{Connecting at price}
(\cref{lem:prelim-price}\ref{it:prelim-price-connect}) adds to a multiset $X$ two copies of each
of $c(X)-1$ edges and
gives a connected multiset $X'$ with $|X'|=\price(X)$ and $\odd(X')=\odd(X)$; if $X$ has no odd
vertex, $X'$ is a tour, so $T\le\price(X)$. Finally, $n\le T$ by \cref{lem:prelim-tspbounds},
and some tour of size $T$ uses every edge at most twice by \cref{lem:prelim-two}.

The two theorems of this section follow.

\begin{theorem}[Transfer]\label{thm:transfer}
For every rational $\xi>0$ there are a rational $\eta>0$ and a transformation
$\mathcal A\mapsto\mathcal A^\sharp$ of solvers, that is, of algorithms that map each graph to a
multiset of its edges, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\mathcal A$ runs in polynomial time, so does $\mathcal A^\sharp$.
\item $\mathcal A^\sharp$ runs $\mathcal A$ only on simple connected graphs with at least two
  vertices.
\item Let $\alpha$ be rational with $1\le\alpha\le2$. Suppose that $\mathcal A$ has the box
  guarantee $(\alpha,\eta)$ (\cref{def:red-box}) on all simple connected graphs with at least
  two vertices. Then on every simple connected graph $G$ with $n\ge2$ vertices,
  $\mathcal A^\sharp$ outputs a tour of $G$ of size at most $(\alpha+\xi)\tsp(G)$.
\end{enumerate}
One can take $\eta=q/(10C_q)$, where $q=\min(\xi/42,1/20)$ and $C_q$ is the constant of
\cref{lem:par-decomp}.
\end{theorem}

\begin{theorem}[Repair]\label{thm:repair}
For every rational $0<q<1/10$ there is a polynomial-time algorithm that, given a simple connected
graph $G$ with $n\ge2$ vertices and any multiset $F$ of edges of $G$, outputs a tour of $G$ of
size at most
\begin{equation}\label{eq:par-repair}
  \price(F)+(\tsp(G)-n)+35qn+10C_q|\odd(F)|,
\end{equation}
where $C_q\ge1$ is the integer constant of \cref{lem:par-decomp}, which depends only on $q$.
\end{theorem}

The transformation of \cref{thm:transfer} does not depend on $\alpha$, and $\mathcal A^\sharp$
calls $\mathcal A$ at most once.

\subsection{The decomposition}\label{sec:par-decomp}

\begin{definition}[Decomposition]\label{def:par-decomp}
Let $q>0$ and let $C\ge1$ be an integer. A \emph{$(q,C)$-decomposition} of $G$ consists of
\begin{itemize}
\item an integer $r$, the \emph{scale};
\item $p\ge0$ \emph{parts} $(I_j,\partial_j^-,\partial_j^+)$, $1\le j\le p$, where
  $I_j\subseteq V(G)$ and the \emph{sides} $\partial_j^-,\partial_j^+$ are subsets of $I_j$;
\item a subgraph $\Sigma$ of $G$, the \emph{skeleton};
\item for every vertex $v$, a sequence of vertices $W_v$; its last vertex $\tau(v)$ is the
  \emph{target} of $v$.
\end{itemize}
Write $I_j^\circ=I_j\setminus(\partial_j^-\cup\partial_j^+)$ for the \emph{interior} of part $j$,
$I^\circ=\bigcup_jI_j^\circ$, $\partial=\bigcup_j(\partial_j^-\cup\partial_j^+)$ for the
\emph{boundary}, $b=|\partial|$, and $R=V(G)\setminus I^\circ$. The conditions are:
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{it:par-P1} $1\le r\le C$; the sets $I_j$ are pairwise disjoint and $|I_j|\le C$;
  the sides $\partial_j^-$ and $\partial_j^+$ are disjoint and nonempty.
\item\label{it:par-P2} Every neighbor of a vertex of $I_j^\circ$ lies in $I_j$.
\item\label{it:par-P3} $rb\le qn$.
\item\label{it:par-P4} $|E(\Sigma)|\le qn$, and $\Sigma$ has at most $1+p$ components.
\item\label{it:par-P5} For every $v\in R$, $W_v$ is a walk in $G$ that starts at $v$, has length
  at most $10r$, and ends at $\tau(v)\in V(\Sigma)$.
\item\label{it:par-P6} For every $j$, the targets of the vertices of $\partial_j^-$ lie in one
  component of $\Sigma$, and so do the targets of the vertices of $\partial_j^+$.
\end{enumerate}
\end{definition}

By \ref{it:par-P1} the sides of all parts are pairwise disjoint, so
$b=\sum_j(|\partial_j^-|+|\partial_j^+|)\ge2p$, and a vertex of a side of part $j$ lies in no
interior, so $\partial\subseteq R$.

\begin{lemma}[Decomposition]\label{lem:par-decomp}
Let $q$ be rational with $0<q<1/10$. Put $K_q=\lceil100/q\rceil$, $D_q=\lceil1000K_q/q\rceil$,
$H_q=\lceil1000D_q/q\rceil$, $\delta_q=q/(1000D_q)$, $m_q=\lceil1/\delta_q\rceil$ and
\[
  C_q=K_qD_q(H_q+1)^{m_q}.
\]
There is a polynomial-time algorithm that computes a $(q,C_q)$-decomposition of every simple
connected graph with at least two vertices.
\end{lemma}

The rest of this subsection describes the algorithm and proves \cref{lem:par-decomp}. Fix $q$
and $G$. Since $q<1/10$ we have $K_q\ge1000$ and $D_q\ge10^4K_q$. In a round with scale $r$
(below) the \emph{block length} is $\Lambda=D_qr$ and the \emph{window} is
$s=\lfloor\Lambda/K_q\rfloor$. Then
\begin{equation}\label{eq:par-consts}
  s\ge10^4r,\qquad \Lambda\ge K_qs\ge1000s,\qquad q(s+1)>1000r,
\end{equation}
the last because $(s+1)K_q>\Lambda=D_qr\ge1000K_qr/q$. In particular $20r<\Lambda$.

\paragraph{Trees.} A \emph{tree of $G$} is a subgraph of $G$ that is a tree. For a tree
$\mathcal T$ we write $\dist_{\mathcal T}$ for its distance and $\mathcal T[x,y]$ for its path
from $x$ to $y$; clearly $\dist\le\dist_{\mathcal T}$. For a forest of $G$ and a nonempty vertex
set $Z$ inside one of its components, the \emph{span} of $Z$ is the union of the paths from the
first vertex of $Z$ to the others. It is the smallest subtree containing $Z$, and its leaves
lie in $Z$.

Let $\mathcal S$ be a tree of $G$ and $Z\subseteq V(\mathcal S)$ nonempty, such that all leaves
of $\mathcal S$ lie in $Z$. A vertex of $\mathcal S$ is \emph{marked} if it lies in $Z$ or has
degree at least three in $\mathcal S$. An unmarked vertex has degree exactly two, since it is
not a leaf. An \emph{unmarked path} is a path of $\mathcal S$ with at least two vertices whose
inner vertices are unmarked. A \emph{violation} is a tuple $(x,y,i,j)$ with
$x,y\in V(\mathcal S)$ and $0\le i<j\le\ell$, where $\mathcal S[x,y]=u_0u_1\dots u_\ell$, such
that $u_{i+1},\dots,u_{j-1}$ are unmarked and $j-i>2\dist(x,y)$.

\paragraph{The shortening step.} Given a violation $(x,y,i,j)$, let $a=j-i$ and
$d=\dist(x,y)$. Delete the $a$ edges $u_iu_{i+1},\dots,u_{j-1}u_j$ from $\mathcal S$. Let
$\mathcal S_x$ and $\mathcal S_y$ be the components of $x$ and of $y$ in the remaining forest,
and let $Q$ be a shortest $x$--$y$ path in $G$. Let $x'$ be the last vertex of $Q$ in
$\mathcal S_x$ and $y'$ the first vertex of $Q$ after $x'$ in $\mathcal S_y$. Add the subpath
$Q[x',y']$ to the forest and replace the result by the span of $Z$ in it.

\begin{lemma}[One step]\label{lem:par-step}
The step yields a tree $\mathcal S'$ of $G$ with $Z\subseteq V(\mathcal S')$ and all leaves in
$Z$, such that $|E(\mathcal S')|+a\le|E(\mathcal S)|+d$ and
$|E(\mathcal S')\setminus E(\mathcal S)|\le d<a/2$.
\end{lemma}

\begin{proof}
The vertices $u_{i+1},\dots,u_{j-1}$ have degree two in $\mathcal S$ and both their edges are
deleted, so they become isolated. Since $\mathcal S$ is a tree, the rest splits into exactly
the two trees $\mathcal S_x\ni u_i$ and $\mathcal S_y\ni u_j$, which together contain $Z$ because
unmarked vertices are not in $Z$. The vertex $x'$ exists since $x\in\mathcal S_x$, and $y'$
exists since $y\in\mathcal S_y$ is the last vertex of $Q$. The inner vertices of $Q[x',y']$ lie
in neither $\mathcal S_x$ nor $\mathcal S_y$, so they have no edge in the forest. Adding the path
$Q[x',y']$, which joins $\mathcal S_x$ to $\mathcal S_y$, therefore gives a tree containing $Z$,
with at most $|E(\mathcal S)|-a+d$ edges. Taking the span keeps $Z$, makes every leaf a vertex
of $Z$, and only removes edges. The new edges lie on $Q$, so there are at most $d$ of them, and
$d<a/2$ by the definition of a violation.
\end{proof}

\paragraph{Shortening.} Repeat the step, with the first violation found by searching all
tuples $(x,y,i,j)$, until no violation is left. By \cref{lem:par-step} each step removes at
least $a-d>a/2>0$ edges, so the loop stops within $|E(\mathcal S)|<n$ steps; the algorithm runs
it with the bound $n$ on the number of steps.

\begin{lemma}[Shortening]\label{lem:par-shorten}
Shortening yields a tree $\mathcal S^*$ of $G$ that contains $Z$, has all leaves in $Z$, has no
violation, and has $|E(\mathcal S^*)|\le|E(\mathcal S)|$. Moreover, for every finite set $X$ of
edges, if $|X\setminus E(\mathcal S)|+2|E(\mathcal S)|\le2|X|$ then
$|X\setminus E(\mathcal S^*)|+2|E(\mathcal S^*)|\le2|X|$.
\end{lemma}

\begin{proof}
It suffices to check the last claim for one step $\mathcal S\to\mathcal S'$. Since
$|E(\mathcal S)\setminus E(\mathcal S')|=|E(\mathcal S)|-|E(\mathcal S')|+
|E(\mathcal S')\setminus E(\mathcal S)|$, \cref{lem:par-step} gives
\[
  |X\setminus E(\mathcal S')|+2|E(\mathcal S')|
  \le|X\setminus E(\mathcal S)|+|E(\mathcal S)|+|E(\mathcal S')|+d
  \le|X\setminus E(\mathcal S)|+2|E(\mathcal S)|+2d-a,
\]
and $2d<a$.
\end{proof}

\begin{lemma}[Segment inequality]\label{lem:par-segment}
If $\mathcal S$ has no violation, then for every unmarked path $P$ and all
$x,y\in V(\mathcal S)$,
\[
  |E(P)\cap E(\mathcal S[x,y])|\le2\dist(x,y).
\]
\end{lemma}

\begin{proof}
In a tree, two paths intersect in a path, so the common edges of $P$ and $\mathcal S[x,y]$ are
the edges of a subpath $u_i\dots u_j$ of $\mathcal S[x,y]$ that is also a subpath of $P$. Its
inner vertices are inner vertices of $P$, hence unmarked. Since $(x,y,i,j)$ is no violation,
$j-i\le2\dist(x,y)$.
\end{proof}

\paragraph{Rounds.} Start with a spanning tree $\mathcal T$ of $G$, computed by Kruskal's greedy
algorithm, and $r=1$. A \emph{round} with tree $\mathcal T$ and scale $r$ does the following.
\begin{enumerate}
\item Let $Z$ be a maximal set of vertices of $\mathcal T$ at pairwise tree distance greater than
  $H_qr$, chosen greedily in a fixed order of $V(\mathcal T)$.
\item Let $\mathcal S$ be the result of shortening the span of $Z$ in $\mathcal T$.
\item If $|E(\mathcal T)|-|E(\mathcal S)|>\delta_qn$, the round \emph{fails} and the next round
  starts with tree $\mathcal S$ and scale $(H_q+1)r$. Otherwise the round is \emph{final}.
\end{enumerate}
The algorithm performs at most $m_q+1$ such rounds; if all of them fail, one more round is
taken as final without the test. By the next lemma this never happens.

\begin{lemma}[Rounds]\label{lem:par-rounds}
Fewer than $1/\delta_q$ rounds fail, so a final round $(\mathcal T,\mathcal S,Z,r)$ is reached.
It satisfies:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathcal T$ and $\mathcal S$ are trees of $G$, $Z\subseteq V(\mathcal T)\cap V(\mathcal S)$
  is nonempty, all leaves of $\mathcal S$ lie in $Z$, and $\mathcal S$ has no violation;
\item $r=(H_q+1)^m$ for some $m\le m_q$, so $1\le r\le(H_q+1)^{m_q}$;
\item every vertex of $G$ is within distance $r$ of $V(\mathcal T)$;
\item the vertices of $Z$ are at pairwise distance greater than $H_qr$ in $\mathcal T$, every
  vertex of $\mathcal T$ is within tree distance $H_qr$ of $Z$, and if $|Z|\ge2$ then
  $|Z|H_qr<2n$;
\item $|E(\mathcal T)\setminus E(\mathcal S)|\le2\delta_qn$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first tree has $n-1<n$ edges, and a failed round passes on a tree with more than
$\delta_qn$ fewer edges. After $m$ failed rounds the current tree has fewer than $n-m\delta_qn$
edges, so $m<1/\delta_q\le m_q$. Hence fewer than $m_q$ rounds fail, the untested round is
never reached, and the last round performed is final; (b) holds.

(a) The span of $Z$ in $\mathcal T$ is a tree with all leaves in $Z$, and \cref{lem:par-shorten}
keeps these properties and removes all violations.

(d) The first two claims hold by the greedy choice. Let $|Z|\ge2$ and $\rho=\lfloor H_qr/2\rfloor$.
The balls of radius $\rho$ in $\mathcal T$ around the vertices of $Z$ are disjoint. Each contains
at least $\rho+1$ vertices, namely the first ones on the tree path to another vertex of $Z$,
which is longer than $H_qr\ge\rho$. So $|Z|(\rho+1)\le n$, and $H_qr<2(\rho+1)$.

(c) For the spanning tree and $r=1$ this is clear. Suppose it holds for a round with tree
$\mathcal T$ and scale $r$. A vertex $v$ is within distance $r$ of some $t\in V(\mathcal T)$, $t$
is within tree distance $H_qr$ of some $z\in Z$ by (d), and $z\in V(\mathcal S)$. Since
$\dist\le\dist_{\mathcal T}$, $v$ is within distance $(H_q+1)r$ of $V(\mathcal S)$, which is the
invariant for the next round.

(e) Let $\mathcal S_0$ be the span of $Z$ in $\mathcal T$. Since
$E(\mathcal S_0)\subseteq E(\mathcal T)$, we have
$|E(\mathcal T)\setminus E(\mathcal S_0)|+2|E(\mathcal S_0)|=|E(\mathcal T)|+|E(\mathcal S_0)|\le
2|E(\mathcal T)|$. By \cref{lem:par-shorten} with $X=E(\mathcal T)$,
$|E(\mathcal T)\setminus E(\mathcal S)|\le2(|E(\mathcal T)|-|E(\mathcal S)|)$, which is at most
$2\delta_qn$ in the final round.
\end{proof}

From now on $(\mathcal T,\mathcal S,Z,r)$ is the final round, $z_0$ is the first vertex of $Z$,
and $O=V(\mathcal T)\setminus V(\mathcal S)$.

\paragraph{The forest of far vertices.} Let $E_J$ be the set of edges of $\mathcal T$ with an end
in $O$. The \emph{depth} of a vertex is its distance from $V(\mathcal T)\cap V(\mathcal S)$ in the
graph $(V(G),E_J)$. Every $v\in O$ has finite positive depth: on the path of $\mathcal T$ from $v$
to $z_0$, all edges before the first vertex of $V(\mathcal S)$ lie in $E_J$. The \emph{parent} of
$v\in O$ is its first neighbor in $E_J$ of depth one less, and its \emph{root} is reached by
following parents. The parent edges form a forest $J$ whose trees are rooted at vertices of
$V(\mathcal T)\cap V(\mathcal S)$. A root is \emph{marked} if its tree contains at least $r$
vertices of $O$. Let $M$ be the set of marked roots and $J_M$ the set of parent edges of the
vertices of $O$ whose root is marked.

A vertex $v$ is \emph{ordinary} if $\dist(v,V(\mathcal S))\le2r$. Let $z(v)$ be the first vertex
of $V(\mathcal S)$ nearest to $v$ and $y(v)$ the first vertex of $V(\mathcal T)$ nearest to $v$.
Let $Y$ be a maximal set of vertices $y(v)$, $v$ not ordinary, at pairwise tree distance greater
than $r$ in $\mathcal T$, chosen greedily.

\begin{lemma}[Far vertices]\label{lem:par-far}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $|O|\le2\delta_qn$ and $r|M|\le|O|$.
\item If $v$ is not ordinary, then $\dist(v,y(v))\le r$, $y(v)\in O$, the root of $y(v)$ is
  marked, and the parent edge of $y(v)$ lies in $J_M$.
\item $|Y|(\lfloor r/2\rfloor+1)\le|O|$, so $r|Y|\le2|O|$.
\item If $v$ is ordinary and has a neighbor that is not ordinary, then
  $\dist(z(v),Y)\le5r$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The parent edges of the vertices of $O$ are distinct, since the two ends of a parent edge
have different depths and the edge determines its child as the end of larger depth. They are
edges of $\mathcal T$ with an end outside $V(\mathcal S)$, so
$|O|\le|E(\mathcal T)\setminus E(\mathcal S)|\le2\delta_qn$ by \cref{lem:par-rounds}(e). The trees
of the marked roots are disjoint and each contains at least $r$ vertices of $O$.

(b) By \cref{lem:par-rounds}(c), $\dist(v,y(v))\le r$, so
$\dist(y(v),V(\mathcal S))>2r-r=r$; in particular $y(v)\in O$. The path in $J$ from a vertex to
its root is a walk in $G$ that ends in $V(\mathcal S)$, so the depth of $y(v)$ exceeds $r$. The
vertices of this path other than the root lie in $O$ and have the root of $y(v)$, so that
root is marked.

(c) Let $u\in Y$. By (b), $\dist(u,V(\mathcal S))>r$. The path of $\mathcal T$ from $u$ to $z_0$
has length at least $\dist(u,z_0)>r$; its first $\lfloor r/2\rfloor+1$ vertices are within
distance $r/2$ of $u$, hence outside $V(\mathcal S)$, hence in $O$. For different $u\in Y$ these
sets are disjoint, since they lie in tree balls of radius $\lfloor r/2\rfloor$ around vertices
at tree distance greater than $r$.

(d) Let $w$ be the neighbor. By maximality of $Y$ there is $u\in Y$ with
$\dist_{\mathcal T}(u,y(w))\le r$. By (b),
$\dist(u,z(v))\le r+\dist(y(w),w)+\dist(w,v)+\dist(v,z(v))\le r+r+1+2r\le5r$.
\end{proof}

\paragraph{Segments and blocks.} For a marked vertex $m\ne z_0$ of $\mathcal S$, the
\emph{segment} of $m$ is the path of $\mathcal S$ from $m$ towards $z_0$, up to and including the
next marked vertex. Positions on a segment are counted from $m$.

\begin{lemma}[Segments]\label{lem:par-segs}
Every segment is an unmarked path whose ends are marked. Every edge of $\mathcal S$ lies on
exactly one segment, and an inner vertex of a segment lies on no other segment. There is no
segment if $|Z|=1$, and there are at most $2|Z|-3$ segments if $|Z|\ge2$.
\end{lemma}

\begin{proof}
Root $\mathcal S$ at $z_0$. An unmarked vertex has exactly one child. Let $v\ne z_0$. Follow
children from $v$ until the first marked vertex $m$; this ends since all leaves are marked. The
edge from $v$ to its parent lies on the segment of $m$, and on no other segment, since a segment
runs upwards from its marked vertex through unmarked vertices only. An inner vertex of a
segment has degree two and both its edges lie on that segment, while any segment through it
would contain one of these edges. There is one segment for each marked vertex other than $z_0$.
If $|Z|=1$, then $\mathcal S$ is the single vertex $z_0$. If $|Z|\ge2$, then $\mathcal S$ has at
least two vertices, and by the handshake lemma it has at least two more leaves than vertices of
degree at least three. Its leaves lie in $Z$, so it has at most $|Z|-2$ vertices of degree at
least three and at most $2|Z|-2$ marked vertices.
\end{proof}

A segment with $\ell$ edges has $\lfloor\ell/\Lambda\rfloor$ \emph{blocks}: block $i$ consists of
the vertices at positions $i\Lambda,\dots,(i+1)\Lambda$, so it is an unmarked path with
$\Lambda+1$ vertices. Positions in a block $P$ are counted from its first vertex,
$P=(P[0],\dots,P[\Lambda])$, and its \emph{strict interior} consists of $P[1],\dots,P[\Lambda-1]$.
The blocks other than the first and the last of their segment are \emph{inner}. Every vertex of
an inner block is at position at least $\Lambda$ from both ends of its segment.

For an unmarked path $P=(P[0],\dots,P[\lambda])$, its \emph{coordinate} $g_P$ on $V(\mathcal S)$
is $g_P(P[t])=t$, $g_P(x)=0$ if $x\notin P$ lies in the component of $P[0]$ in
$\mathcal S-E(P)$, and $g_P(x)=\lambda$ for the other $x\notin P$.

\begin{lemma}[Coordinates]\label{lem:par-coord}
For every unmarked path $P$ and all $x,y\in V(\mathcal S)$,
$g_P(x)\le g_P(y)+2\dist(x,y)$.
\end{lemma}

\begin{proof}
Along an edge of $P$, $g_P$ changes by one. Along an edge $uv$ of $\mathcal S$ not in $P$ it is
constant. Indeed, if $u,v\notin P$, they lie in the same component of $\mathcal S-E(P)$.
Otherwise one of them, say $u$, lies on $P$. Then $u$ is an end of $P$, since inner vertices of
$P$ have degree two in $\mathcal S$ with both edges on $P$; and $v\notin P$, since otherwise $uv$
and $P$ would close a cycle. So $v$
is in the component of $u$ in $\mathcal S-E(P)$, which contains $P[0]$ if and only if $u=P[0]$
($\mathcal S$ is a tree). Hence along $\mathcal S[x,y]$ the coordinate changes by at most
$|E(P)\cap E(\mathcal S[x,y])|\le2\dist(x,y)$, by \cref{lem:par-segment}.
\end{proof}

\begin{lemma}[Inner blocks]\label{lem:par-inner}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The strict interiors of distinct inner blocks are disjoint. Hence, if $N$ is the number of
  inner blocks, $N(\Lambda-1)\le n$.
\item For every vertex $w$, at most two inner blocks contain a vertex within distance $5r$ of
  $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Within a segment this is clear from the positions. A vertex of the strict interior of an
inner block is an inner vertex of its segment, which lies on no other segment by
\cref{lem:par-segs}.

(b) Let $u$ and $u'$ be vertices of inner blocks with $\dist(u,u')\le10r$, and let $\sigma$ be
the segment of $u$, at position $t$. If $u'\notin\sigma$, then $g_\sigma(u')$ is $0$ or the
length of $\sigma$, so $|g_\sigma(u)-g_\sigma(u')|\ge\Lambda>20r\ge2\dist(u,u')$, contradicting
\cref{lem:par-coord}. So $u'\in\sigma$. As $u'$ is an inner vertex of its own segment, that
segment is $\sigma$ by \cref{lem:par-segs}, and $|t-t'|\le20r<\Lambda$ for its position $t'$, by
\cref{lem:par-coord} again. Now suppose three inner blocks contain vertices within distance $5r$
of $w$. These vertices are pairwise within distance $10r$, so the blocks lie on one segment and
the positions of the vertices differ pairwise by less than $\Lambda$. Two of the three block
indices differ by at least two, and then the positions differ by at least $\Lambda$, a
contradiction.
\end{proof}

\paragraph{Selected blocks and parts.} An inner block $P$ is \emph{near} if some vertex of $P$ is
within distance $5r$ of $Y\cup M$. Its \emph{eligible set} $\el(P)$ is the set of ordinary
vertices $v$ with $z(v)$ in the strict interior of $P$, and $P$ is \emph{heavy} if
$|\el(P)|>K_q\Lambda$. The \emph{selected} blocks are the inner blocks that are neither near nor
heavy. For a selected block $P$ define $f_P\colon V(G)\to\{0,\dots,\Lambda\}$ by
\[
  f_P(v)=\min\Bigl(\Lambda,\ \min_{x\in V(\mathcal S)}\bigl(g_P(x)+2\dist(x,v)\bigr)\Bigr),
\]
and let $N_P(t)$ be the number of $v\in\el(P)$ with $f_P(v)=t$. Let $\ell^-\in[s,2s]$ minimize
$N_P(\ell)+N_P(\ell+1)$ and $\ell^+\in[\Lambda-2s,\Lambda-s]$ minimize $N_P(\ell-1)+N_P(\ell)$, the
first minimizers in each case. The \emph{part} of $P$ is
\[
  I_P=\{v\in\el(P):\ell^-\le f_P(v)\le\ell^+\},
\]
with sides $\partial_P^-=\{v\in I_P:f_P(v)\in\{\ell^-,\ell^-+1\}\}$ and
$\partial_P^+=\{v\in I_P:f_P(v)\in\{\ell^+-1,\ell^+\}\}$. The \emph{deleted} edges of $P$ are the
edges of $P[\ell^-],\dots,P[\ell^+]$, and its deleted vertices are $P[\ell^-+1],\dots,
P[\ell^+-1]$. By \eqref{eq:par-consts}, $1\le\ell^-$, $\ell^-+4\le\ell^+$ and $\ell^+\le\Lambda-1$.

\paragraph{Skeleton and walks.} The edges of $\Sigma$ are the edges of $\mathcal S$ that are not
deleted edges of a selected block, together with the edges of $J_M$. The vertices of $\Sigma$ are
the vertices of $\mathcal S$ that are not deleted vertices of a selected block, together with the
ends of the edges of $J_M$. The walk $W_v$ is:
\begin{itemize}
\item the trivial walk $v$ if $v$ lies in the interior of a part;
\item otherwise, if $v$ is not ordinary, a shortest path from $v$ to $y(v)$;
\item otherwise, if $v\in\partial_P^-$ (or $v\in\partial_P^+$) for a selected block $P$, a
  shortest path from $v$ to $z(v)$ followed by the path along $P$ from $z(v)$ to $P[\ell^-]$
  (to $P[\ell^+]$);
\item otherwise, if $z(v)$ is a deleted vertex of a selected block $P$, a shortest path from $v$ to
  $z(v)$ followed by the path along $P$ to $P[\ell^-]$ if $f_P(v)<\ell^-$ and to $P[\ell^+]$
  otherwise;
\item otherwise, a shortest path from $v$ to $z(v)$.
\end{itemize}
The output is the scale $r$, the parts of the selected blocks, the skeleton $\Sigma$, and the
walks. The blocks $P$ in the third and fourth cases are unique: eligible sets of different
inner blocks are disjoint by \cref{lem:par-inner}(a).

\begin{lemma}\label{lem:par-fP}
Let $P$ be a selected block. Then $f_P(u)\le f_P(v)+2\dist(u,v)$ for all vertices $u,v$;
$f_P=g_P$ on $V(\mathcal S)$; and $|f_P(v)-f_P(z(v))|\le4r$ for every ordinary $v$.
\end{lemma}

\begin{proof}
The first claim holds for any function of the form $\min(\Lambda,\min_x(g(x)+2\dist(x,\cdot)))$,
by the triangle inequality. For $x\in V(\mathcal S)$, taking $x$ itself gives $f_P(x)\le g_P(x)$,
and $g_P(x)\le\Lambda$ together with \cref{lem:par-coord} gives $f_P(x)\ge g_P(x)$. The last
claim follows from the first, since $\dist(v,z(v))\le2r$.
\end{proof}

\begin{proof}[Proof of \cref{lem:par-decomp}]
We check the conditions of \cref{def:par-decomp} with $C=C_q$; the parts are indexed by the
selected blocks, so $p$ is their number.

\ref{it:par-P1}. By \cref{lem:par-rounds}(b), $1\le r\le(H_q+1)^{m_q}\le C_q$. Let $P$ be
selected. A vertex $x=P[t]$ with $1\le t\le\Lambda-1$ is ordinary, $z(x)=x$ (it is the only
vertex of $V(\mathcal S)$ at distance zero), so $x\in\el(P)$, and $f_P(x)=g_P(x)=t$ by
\cref{lem:par-fP}. Hence $P[\ell^-]\in\partial_P^-$ and $P[\ell^+]\in\partial_P^+$. The sides
are disjoint since $\ell^-+1<\ell^+-1$. Parts of distinct selected blocks are disjoint since
their eligible sets are. Finally $|I_P|\le|\el(P)|\le K_q\Lambda=K_qD_qr\le C_q$, as $P$ is not
heavy.

\ref{it:par-P2}. Let $v\in I_P^\circ$, so $\ell^-+2\le f_P(v)\le\ell^+-2$, and let $w$ be a
neighbor of $v$. If $w$ were not ordinary, then by \cref{lem:par-far}(d) the vertex $z(v)$ of
$P$ would be within distance $5r$ of $Y$, and $P$ would be near. So $w$ is ordinary. By
\cref{lem:par-fP}, $|f_P(w)-f_P(v)|\le2$, so $\ell^-\le f_P(w)\le\ell^+$, and
$g_P(z(w))=f_P(z(w))$ lies in $[\ell^--4r,\ell^++4r]\subseteq[s-4r,\Lambda-s+4r]\subseteq
[1,\Lambda-1]$. As $g_P$ takes the values $0$ and $\Lambda$ off $P$, the vertex $z(w)$ is in the
strict interior of $P$. Thus $w\in\el(P)$ and $w\in I_P$.

\ref{it:par-P3}. Let $P$ be selected. Each $v\in\el(P)$ is counted in $N_P(\ell)+N_P(\ell+1)$
for at most two values $\ell\in[s,2s]$, so the minimum is at most $2|\el(P)|/(s+1)$, and
$|\partial_P^-|\le N_P(\ell^-)+N_P(\ell^-+1)$. With the same bound for $\partial_P^+$,
$(s+1)(|\partial_P^-|+|\partial_P^+|)\le4|\el(P)|$. Summing over the selected blocks, whose
eligible sets are disjoint, $(s+1)b\le4n$, and by \eqref{eq:par-consts}
$rb\le q(s+1)b/1000\le4qn/1000\le qn$.

\ref{it:par-P4}. An edge of $\mathcal S$ with a deleted end is a deleted edge, since a deleted
vertex has degree two in $\mathcal S$ with both edges deleted. So $\Sigma$ is a subgraph of $G$.
We bound $|E(\Sigma)|\le k_S+|J_M|$, where $k_S$ counts the kept edges of $\mathcal S$, and
$|J_M|\le|O|$. Let $N$ be the number of inner blocks, $N_{\mathrm{sel}}$, $N_{\mathrm{near}}$ and
$N_{\mathrm{heavy}}$ the numbers of selected, near and heavy ones, and $N_{\mathrm{seg}}$ the
number of segments. A segment with $\ell$ edges has $\lfloor\ell/\Lambda\rfloor$ blocks, at most
two of which are not inner, so $\ell<\Lambda(\lfloor\ell/\Lambda\rfloor+1)\le
\Lambda\cdot\#\{\text{its inner blocks}\}+3\Lambda$. By \cref{lem:par-segs},
$|E(\mathcal S)|\le\Lambda N+3\Lambda N_{\mathrm{seg}}$. Each selected block loses
$\ell^+-\ell^-\ge\Lambda-4s$ edges, and these edge sets are disjoint, so
\[
  k_S\le\Lambda N+3\Lambda N_{\mathrm{seg}}-(\Lambda-4s)N_{\mathrm{sel}}
  \le4sN_{\mathrm{sel}}+\Lambda N_{\mathrm{near}}+\Lambda N_{\mathrm{heavy}}
  +3\Lambda N_{\mathrm{seg}}.
\]
We bound the four terms. First, $sK_q\le\Lambda\le2(\Lambda-1)$ and \cref{lem:par-inner}(a)
give $4sN_{\mathrm{sel}}\le8N(\Lambda-1)/K_q\le8n/K_q$. Second, heavy blocks have disjoint
eligible sets of more than $K_q\Lambda$ vertices, so $\Lambda N_{\mathrm{heavy}}\le n/K_q$. Third,
by \cref{lem:par-inner}(b), $N_{\mathrm{near}}\le2(|Y|+|M|)$, so by \cref{lem:par-far}(a,c),
$\Lambda N_{\mathrm{near}}\le2D_q(r|Y|+r|M|)\le6D_q|O|$. Fourth, if $|Z|\ge2$, then
\cref{lem:par-segs,lem:par-rounds}(d) give
$3\Lambda N_{\mathrm{seg}}\le6D_qr|Z|<12D_qn/H_q$; if $|Z|=1$ there are no segments. With
$|O|\le2\delta_qn$, $K_q\ge100/q$, $H_q\ge1000D_q/q$ and $D_q\delta_q=q/1000$,
\[
  |E(\Sigma)|\le\frac{9n}{K_q}+12D_q\delta_qn+\frac{12D_qn}{H_q}+2\delta_qn
  \le(0.09+0.012+0.012+0.002)\,qn\le qn.
\]
For the components, we show that every vertex of $\Sigma$ is joined in $\Sigma$ to $z_0$ or to
$P[\ell^-]$ for a selected block $P$; these $1+p$ vertices lie in $\Sigma$, since $z_0\in Z$ is
marked and $P[\ell^-]$ is not deleted. Let $v$ be a vertex of $\mathcal S$ that is not deleted,
and go from $v$ towards $z_0$ in $\mathcal S$. Positions on segments, and so on blocks, increase
towards $z_0$. If no edge on the way is deleted, $v$ is joined to $z_0$. Otherwise the first
deleted edge on the way is $P[t]P[t+1]$ for a selected $P$ and $\ell^-\le t<\ell^+$, and $P[t]$ is
joined to $v$ by kept edges, hence not deleted (an edge with a deleted end is deleted), so
$t=\ell^-$. The other vertices of $\Sigma$ lie on trees of $J$ with marked roots
and are joined in $J_M$ to their root. A marked root $x$ is a vertex of $\mathcal S$ and is not
deleted: a selected block containing $x$ would be within distance $0$ of $M$, hence near.

\ref{it:par-P5}. Let $v\in R$. If $v$ is not ordinary, $W_v$ has length $\dist(v,y(v))\le r$, and
$y(v)\in V(\Sigma)$ as an end of an edge of $J_M$ (\cref{lem:par-far}(b)). Let $v$ be ordinary,
so $\dist(v,z(v))\le2r$. In the last case of the definition, $z(v)$ is a vertex of $\mathcal S$
that is not deleted, so it lies in $\Sigma$. If $v\in\partial_P^-$, then $z(v)=P[i]$ for some
$i$, $f_P(z(v))=i$, and by \cref{lem:par-fP}, $|i-\ell^-|\le|f_P(z(v))-f_P(v)|+1\le4r+1$. The
walk has length at most $2r+4r+1\le10r$ and ends at $P[\ell^-]$, which lies in $\Sigma$. The case
$v\in\partial_P^+$ is symmetric. In the fourth case, $z(v)=P[i]$ with $\ell^-<i<\ell^+$, so
$v\in\el(P)$. As $v\in R$ is on no side, $v\notin I_P$, so $f_P(v)<\ell^-$ or $f_P(v)>\ell^+$. In
the first case $\ell^-<i\le f_P(v)+4r<\ell^-+4r$, and the walk ends at $P[\ell^-]\in V(\Sigma)$
after fewer than $2r+4r$ steps; the second case is symmetric.

\ref{it:par-P6}. By the construction in \ref{it:par-P5}, all vertices of $\partial_P^-$ have the
target $P[\ell^-]$, and all vertices of $\partial_P^+$ have the target $P[\ell^+]$. (The third case
of the definition applies to them: they lie in $R$, they are ordinary, and $P$ is the only
selected block whose part contains them.)

\emph{Running time.} For fixed $q$, the numbers $m_q$, $H_q$, $r\le(H_q+1)^{m_q}$, $\Lambda$ and
$s$ are constants. Distances and shortest paths are computed by breadth-first search. There are
at most $m_q+2$ rounds. A round computes $Z$ greedily, a span, and at most $n$ shortening steps,
each of which searches the polynomially many tuples $(x,y,i,j)$. The final round computes $J$
by breadth-first search, the sets $Y$ and $M$, the at most $n$ segments, their blocks, the
functions $f_P$ (a minimum over $V(\mathcal S)$), the levels (a minimum over $s+1$ values), the
parts, $\Sigma$, and $n$ shortest paths. All of this takes polynomial time.
\end{proof}

\subsection{Completing a core multiset}\label{sec:par-complete}

In this subsection we fix a $(q,C)$-decomposition of $G$, with the notation of
\cref{def:par-decomp}. An edge is a \emph{core edge} if both its ends lie in $R$, and a
\emph{part edge} of part $j$ if one of its ends lies in $I_j^\circ$. For a multiset $X$, let
$X^{\mathrm c}$ be its restriction to the core edges and $X_j$ its restriction to the part edges
of part $j$.

\begin{lemma}\label{lem:par-edges}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Both ends of a part edge of part $j$ lie in $I_j$.
\item Every edge is either a core edge or a part edge of exactly one part. Hence
  $X=X^{\mathrm c}+\sum_jX_j$ for every multiset $X$.
\item Every edge at a vertex of $R\setminus\partial$ is a core edge, and a vertex of
  $R\setminus\partial$ lies in no $I_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \ref{it:par-P2}. (b) An edge that is not a core edge has an end in some $I_j^\circ$. If it
had ends in $I_j^\circ$ and in $I_{j'}^\circ$ with $j\ne j'$, both ends would lie in $I_j$ by (a),
against the disjointness of $I_j$ and $I_{j'}$. A core edge has no end in $I^\circ$. (c) A vertex
of $I_j\cap R$ lies on a side of part $j$, hence in $\partial$. So a vertex $v\in R\setminus
\partial$ lies in no $I_j$, and by (a) no part edge is incident with $v$.
\end{proof}

\paragraph{Solving the parts.} Let $1\le j\le p$. A multiset $X$ of part edges of part $j$ is
\emph{feasible} for $j$ if every vertex of $I_j^\circ$ has even degree in $X$ and is joined by
$\supp X$ to a vertex of $\partial_j^-\cup\partial_j^+$. Its \emph{bit} is the parity of
$\sum_{v\in\partial_j^-}\deg_X(v)$. Both ends of every edge of $X$ lie in $I_j$, so the degrees
of $X$ over $I_j$ sum to $2|X|$; as they are even on $I_j^\circ$, the bit is also the parity of
$\sum_{v\in\partial_j^+}\deg_X(v)$.

\begin{lemma}\label{lem:par-tourparts}
For every tour $F$ of $G$ and every $j$, the restriction $F_j$ is feasible for $j$.
\end{lemma}

\begin{proof}
At $v\in I_j^\circ$ every edge is a part edge of $j$, so $\deg_{F_j}(v)=\deg_F(v)$ is even. Let
$w\in\partial_j^-$. As $F$ is a tour, $\supp F$ contains a path from $v$ to $w$. Its first vertex
off $I_j^\circ$ lies in $I_j$ by \ref{it:par-P2}, hence on a side, and all edges before it are
part edges of $j$.
\end{proof}

The \emph{table} of the parts is computed as follows. For each $j$ and each bit
$\gamma\in\{0,1\}$: if part $j$ has at most $C^2$ part edges, enumerate all multisets of part
edges of $j$ with multiplicities in $\{0,1,2\}$, keep the feasible ones with bit $\gamma$, and
let $X_j(\gamma)$ be the first one of least size; the entry is \emph{unavailable} if there is
none or if part $j$ has more than $C^2$ part edges. Write $t_j(\gamma)=|X_j(\gamma)|$ for an
available entry.

\begin{lemma}\label{lem:par-table}
If $X$ is feasible for $j$, has bit $\gamma$ and multiplicities at most two, then $X_j(\gamma)$
is available and $t_j(\gamma)\le|X|$.
\end{lemma}

\begin{proof}
By \cref{lem:par-edges}(a) and since $G$ is simple, part $j$ has at most
$|I_j|^2\le C^2$ part edges, so the enumeration is run, and it contains $X$.
\end{proof}

\paragraph{Nodes.} Let $\approx$ be the equivalence relation on $V(\Sigma)$ generated by
$u\approx v$ for the edges $uv$ of $\Sigma$, and $\tau(u)\approx\tau(v)$ for the core edges $uv$;
the latter is defined since $\tau(R)\subseteq V(\Sigma)$ by \ref{it:par-P5}. Its classes are the
\emph{nodes}, and the node of $v\in R$ is the class $\nd(v)$ of $\tau(v)$. By \ref{it:par-P6} all
vertices of $\partial_j^-$ have the same node $\nd_j^-$, and all vertices of $\partial_j^+$ the
same node $\nd_j^+$. For bits $\gamma\in\{0,1\}^p$ and a node $x$ let
\[
  e_\gamma(x)=\sum_{j=1}^p\gamma_j\bigl([\nd_j^-=x]+[\nd_j^+=x]\bigr),
\]
the number of part ends at $x$ among the parts with bit one. The bits $\gamma$ are
\emph{node-even} if $e_\gamma(x)$ is even for every node $x$.

\begin{lemma}[Node parity]\label{lem:par-nodeparity}
Let $X^0$ be a multiset of core edges, and for each $j$ let $X_j$ be a multiset of part edges of
$j$ with even degrees on $I_j^\circ$ and bit $\gamma_j$. Let $U=X^0+\sum_jX_j$. Then for every node
$x$, the number of odd vertices $v\in R$ of $U$ with $\nd(v)=x$ has the parity of $e_\gamma(x)$.
\end{lemma}

\begin{proof}
We compute the parity of $\sum\deg_U(v)$ over $v\in R$ with $\nd(v)=x$. A core edge $uv$ has both
ends in $R$ and $\nd(u)=\nd(v)$, so it contributes $0$ or $2$. The part edges of $j$ have both ends
in $I_j$ by \cref{lem:par-edges}(a), and $I_j\cap R=\partial_j^-\cup\partial_j^+$. So $X_j$
contributes $\sum_{v\in\partial_j^-}\deg_{X_j}(v)$ if $\nd_j^-=x$ plus
$\sum_{v\in\partial_j^+}\deg_{X_j}(v)$ if $\nd_j^+=x$, each of parity $\gamma_j$.
\end{proof}

\paragraph{Choosing the bits.} The bits $\gamma$ are \emph{available} if every entry
$X_j(\gamma_j)$ is available, and then their \emph{cost} is $\sum_jt_j(\gamma_j)$. The algorithm
chooses bits as follows. The \emph{cheap} bit $\gamma^0_j$ of part $j$ is the bit of the smaller
available entry ($1$ if $t_j(1)<t_j(0)$, $0$ on ties), the available bit if only one is
available, and $0$ if none is. A part is \emph{toggleable} if both its entries are available and
$\nd_j^-\ne\nd_j^+$. Let $N$ be the multigraph on the nodes of the sides with one edge
$\nd_j^-\nd_j^+$ of weight $|t_j(1)-t_j(0)|$ for each toggleable part $j$. Compute with
\cref{thm:join} a minimum-weight join $\Theta$ in $N$ of the set of nodes $x$ with $e_{\gamma^0}(x)$
odd, and let $\gamma^\sharp_j$ be $\gamma^0_j$ toggled if the edge of $j$ is in $\Theta$ (and
$\gamma^\sharp=\gamma^0$ if no join exists).

\begin{lemma}[Bits]\label{lem:par-bits}
If some bits $\gamma$ are available and node-even, then $\gamma^\sharp$ is available and
node-even, and its cost is at most that of $\gamma$.
\end{lemma}

\begin{proof}
Let $\gamma'$ agree with $\gamma$ on the toggleable parts and with $\gamma^0$ elsewhere. If
$\gamma_j\ne\gamma'_j$, part $j$ is not toggleable, and both of its entries are available, since
$\gamma_j$ is available and differs from the cheap bit; so $\nd_j^-=\nd_j^+$, and changing the bit
of $j$ changes $e(\nd_j^-)$ by $\pm2$. Hence $\gamma'$ is node-even, it is available, and its cost
is at most that of $\gamma$, because a cheap bit costs at most any available bit. Let $\Theta'$
be the set of edges of $N$ of the toggleable parts with $\gamma'_j\ne\gamma^0_j$. Toggling part
$j$ changes $e$ by $\pm1$ at each of its two distinct end nodes. So $e_{\gamma'}(x)\equiv
e_{\gamma^0}(x)+\deg_{\Theta'}(x)$ modulo two, and $\Theta'$ is a join of the nodes with
$e_{\gamma^0}$ odd. Therefore $\Theta$ exists and its weight is at most that of $\Theta'$. For
the same reason $\gamma^\sharp$ is node-even; it is available since only toggleable parts change.
On a toggleable part, the cost of the other bit is the cost of the cheap bit plus the weight of
its edge, so the cost of $\gamma^\sharp$ is the cost of $\gamma^0$ plus the weight of $\Theta$,
which is at most the cost of $\gamma^0$ plus the weight of $\Theta'$, the cost of $\gamma'$.
\end{proof}

\paragraph{Links.} A node may consist of several components of $\Sigma$, merged along the
targets of core edges. The next lemma bounds the cost of pairing up vertices within nodes.

\begin{lemma}[Links]\label{lem:par-links}
Let $X\subseteq V(\Sigma)$ meet every node in an even number of vertices. Then $G$ has a set of at
most $|E(\Sigma)|+p(20r+1)$ edges whose odd-degree vertices are exactly $X$.
\end{lemma}

\begin{proof}
Start from $\Sigma$, which has at most $1+p$ components by \ref{it:par-P4}, and go through the
core edges $uv$ in a fixed order. Accept $uv$ if $\tau(u)$ and $\tau(v)$ lie in different
components of $\Sigma$ together with the pairs $\tau(u')\tau(v')$ of the core edges accepted so
far. Each accepted edge lowers this number of components by one, so at most $p$ core edges
$u_1v_1,\dots,u_kv_k$ are accepted. A core edge that is not accepted has $\tau(u)$ and $\tau(v)$
in one component already. So the components of the graph on $V(\Sigma)$ with the edges of
$\Sigma$ and the pairs $\tau(u_i)\tau(v_i)$ are exactly the nodes. Since $u_i,v_i\in R$, the
walks $W_{u_i}$ and $W_{v_i}$ end at $\tau(u_i)$ and $\tau(v_i)$. Let $N'$ be the set of edges of
$\Sigma$ and of the walks $W_{u_i}$ and $W_{v_i}$, together with the edges $u_iv_i$. By
\ref{it:par-P5}, $|N'|\le|E(\Sigma)|+k(20r+1)$, and in $(V(G),N')$ the vertices $\tau(u_i)$
and $\tau(v_i)$ are connected. So every node lies in one component of $(V(G),N')$, and every
component meets $X$ in a union of intersections of $X$ with nodes, which has even size. Pair
the vertices of $X$ within each component, choose a path in $N'$ for each pair, and take the
edges used an odd number of times.
\end{proof}

\paragraph{The completion.} Given a multiset $F^{\mathrm c}$ of core edges, the
\emph{completion} computes:
\begin{enumerate}
\item the table of the parts, with the cap $C^2$;
\item the bits $\gamma^\sharp$;
\item $U=F^{\mathrm c}+\sum_jX_j(\gamma^\sharp_j)$, where unavailable entries count as empty;
\item $U_1=U+\sum_{v\in\odd(U)}W_v$, adding the walk of every odd vertex;
\item $U_2=U_1+\Theta_1$, where $\Theta_1$ is a minimum join of $\odd(U_1)$ in $G$ with unit
  weights, computed with \cref{thm:join};
\item $U_3$, obtained by connecting $U_2$ at price (\cref{lem:prelim-price}).
\end{enumerate}
If $U_3$ is a tour it is the output; otherwise the output is a doubled spanning tree of $G$.

\begin{lemma}[Completion]\label{lem:par-complete}
On every connected graph $G$ and for all inputs, the completion outputs a tour of $G$. Let now
$G$ be simple and connected with $n\ge2$ vertices, let the decomposition satisfy
\ref{it:par-P1}--\ref{it:par-P6}, let $F^{\mathrm c}$ be a multiset of core edges, and let
$F^\star$ be a tour of $G$ that uses every edge at most twice. Then the completion outputs a tour
of size at most
\begin{equation}\label{eq:par-complete}
  |F^{\mathrm c}|+\sum_{j=1}^p|F^\star_j|+2c_R(F^{\mathrm c})-2
  +10r\bigl(|\odd(F^{\mathrm c})\cap(R\setminus\partial)|+b\bigr)+|E(\Sigma)|+p(20r+1).
\end{equation}
\end{lemma}

\begin{proof}
The first claim holds because of the final test. Assume the hypotheses of the second claim.

\emph{The bits.} Let $\gamma^\star_j$ be the bit of $F^\star_j$. By \cref{lem:par-tourparts} and
\cref{lem:par-table}, $\gamma^\star$ is available with cost at most $\sum_j|F^\star_j|$.
Applying \cref{lem:par-nodeparity} to $F^\star=F^{\star\mathrm c}+\sum_jF^\star_j$, which has no odd
vertex, shows that $\gamma^\star$ is node-even. By \cref{lem:par-bits}, $\gamma^\sharp$ is
available and node-even with cost at most $\sum_j|F^\star_j|$. Write $X_j=X_j(\gamma^\sharp_j)$.

\emph{The multiset $U$.} We have $|U|\le|F^{\mathrm c}|+\sum_j|F^\star_j|$. At a vertex of
$I_j^\circ$ the degree of $U$ is that of $X_j$, which is even, so $\odd(U)\subseteq R$. At a
vertex of $R\setminus\partial$ the degree of $U$ is that of $F^{\mathrm c}$, by
\cref{lem:par-edges}(c). Hence $|\odd(U)|\le|\odd(F^{\mathrm c})\cap(R\setminus\partial)|+b$.
Every vertex of $I_j^\circ$ is joined by $\supp X_j$ to a side, which lies in $R$, so every
component of $U$ contains a component of $F^{\mathrm c}$ that meets $R$, and
$c(U)\le c_R(F^{\mathrm c})$. By \cref{lem:par-nodeparity} and since $\gamma^\sharp$ is
node-even, for every node $x$ the number of $v\in\odd(U)$ with $\nd(v)=x$ is even.

\emph{The walks.} The walk $W_v$ changes the parity of the degree at $v$ and at $\tau(v)$ if they
differ. Since $\odd(U)\subseteq R$, for every vertex $w$
\[
  \deg_{U_1}(w)\equiv\bigl|\{v\in\odd(U):\tau(v)=w\}\bigr|\pmod2.
\]
So $\odd(U_1)\subseteq V(\Sigma)$, and every node $x$ contains an even number of vertices of
$\odd(U_1)$, as $\sum_{w\in x}|\{v\in\odd(U):\tau(v)=w\}|$ is the number of $v\in\odd(U)$ with
$\nd(v)=x$. By \ref{it:par-P5}, $|U_1|\le|U|+10r|\odd(U)|$.

\emph{The joins.} By \cref{lem:par-links}, $\odd(U_1)$ has a join in $G$ with at most
$|E(\Sigma)|+p(20r+1)$ edges. So $\Theta_1$ exists, $|\Theta_1|\le|E(\Sigma)|+p(20r+1)$, and $U_2$
has no odd vertex.

\emph{Connecting.} By \cref{lem:prelim-price}, $U_3$ is a tour, so it is the output, and
$|U_3|=|U_2|+2(c(U_2)-1)$. Adding edges does not increase the number of components, so
$c(U_2)\le c(U)\le c_R(F^{\mathrm c})$. Collecting the bounds proves \eqref{eq:par-complete}.
\end{proof}

\subsection{Proof of the repair theorem}\label{sec:par-repair}

The algorithm of \cref{thm:repair} computes the decomposition of \cref{lem:par-decomp} with
parameter $q$ and outputs the completion of $F^{\mathrm c}$ with $C=C_q$.

\begin{proof}[Proof of \cref{thm:repair}]
By \cref{lem:par-complete} the output is a tour. Let $F^\star$ be a tour of size $T$ that uses
every edge at most twice (\cref{lem:prelim-two}). We bound the terms of
\eqref{eq:par-complete}.

\emph{Parts of $F^\star$.} By \cref{lem:par-edges}(b),
$\sum_j|F^\star_j|=T-|F^{\star\mathrm c}|$. Since $F^\star$ is a tour and $n\ge2$, every
vertex has positive even degree in $F^\star$, so at least two. At a vertex of $R\setminus\partial$
all edges are core edges by \cref{lem:par-edges}(c). Core edges have both ends in $R$, so
$2|F^{\star\mathrm c}|=\sum_{v\in R}\deg_{F^{\star\mathrm c}}(v)\ge2|R\setminus\partial|$, and
$\sum_j|F^\star_j|\le T-|R\setminus\partial|$.

\emph{Components.} Let $e$ be the number of edges of $\supp F$ that are not core edges, so
$|F^{\mathrm c}|+e\le|F|$. The vertices of $I^\circ$ are isolated in $(V(G),\supp F^{\mathrm c})$,
so $c(F^{\mathrm c})=c_R(F^{\mathrm c})+|I^\circ|$, and deleting $e$ edges from $\supp F$ creates
at most $e$ new components, so $c(F^{\mathrm c})\le c(F)+e$. A component of $F^{\mathrm c}$ that
meets $R$ has all its vertices in $R$. If it contains no vertex of $\partial$, then all edges of
$F$ at its vertices are core edges (\cref{lem:par-edges}(c)), so it is a component of $F$. Hence
$c_R(F^{\mathrm c})\le b+c(F)$. Adding the two bounds,
$2c_R(F^{\mathrm c})\le2c(F)+e+b-|I^\circ|$.

\emph{Odd vertices.} At a vertex of $R\setminus\partial$, $F^{\mathrm c}$ and $F$ have the same
degree, so $|\odd(F^{\mathrm c})\cap(R\setminus\partial)|\le|\odd(F)|$.

Since $n=|I^\circ|+|R\setminus\partial|+b$, substituting into \eqref{eq:par-complete} bounds the
size of the output by
\[
  \price(F)+(T-n)+2b+10r|\odd(F)|+10rb+|E(\Sigma)|+p(20r+1).
\]
By $r\ge1$ and $2p\le b$, we have $2b+10rb+p(20r+1)\le(2+10+10+\tfrac12)rb\le22.5qn$ by
\ref{it:par-P3}. Moreover $|E(\Sigma)|\le qn$ by \ref{it:par-P4} and $r\le C_q$ by
\ref{it:par-P1}. So the size is at most $\price(F)+(T-n)+23.5qn+10C_q|\odd(F)|$, which implies
\eqref{eq:par-repair}. The running time is polynomial by \cref{lem:par-decomp} and
\cref{sec:par-time}.
\end{proof}

\subsection{Proof of the transfer theorem}\label{sec:par-transfer}

Fix a $(q,C)$-decomposition of $G$. Let $G_\partial$ be the graph with vertex set $R$ whose
edges are the core edges of $G$ and, for every two distinct vertices of $\partial$ that are not
adjacent in $G$, a new \emph{artificial} edge between them. The \emph{pull-back} of a multiset
$Y$ of edges of $G_\partial$ is the multiset $Y^G$ of core edges of $G$ obtained by deleting the
artificial edges.

\begin{lemma}\label{lem:par-clique}
Assume \ref{it:par-P1}--\ref{it:par-P6}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $G_\partial$ is simple and connected, has at least two vertices, and any two vertices of
  $\partial$ are adjacent in it.
\item For every tour $F$ of $G$, $\tsp(G_\partial)\le|F^{\mathrm c}|+3b$.
\item For every multiset $Y$ of edges of $G_\partial$, $|Y^G|\le|Y|$,
  $|\odd(Y^G)\cap(R\setminus\partial)|\le|\odd(Y)|$ and $c_R(Y^G)\le b+c(Y)$, where $c(Y)$ counts
  components in $G_\partial$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The graph $G[R]$ is simple, and the artificial edges join distinct non-adjacent vertices.
If $p\ge1$, the sides $\partial_1^-$ and $\partial_1^+$ provide two distinct vertices of
$\partial\subseteq R$; if $p=0$, then $R=V(G)$. For connectivity, let $u\in R$ and let $K$ be the
set of vertices joined to $u$ by core edges. If $K$ contains no vertex of $\partial$, then
$K\subseteq R\setminus\partial$, every edge of $G$ at a vertex of $K$ is a core edge by
\cref{lem:par-edges}(c), and $K=V(G)$ as $G$ is connected. So either every vertex of $R$ is joined
by core edges to the clique $\partial$, or $K=V(G)=R$ for some $u$; in both cases $G_\partial$ is
connected.

(b) View $F^{\mathrm c}$ as a multiset of $G_\partial$. Its odd vertices lie in $\partial$, since
at a vertex of $R\setminus\partial$ its degree is that of $F$. As in the proof of
\cref{thm:repair}, a component of $F^{\mathrm c}$ in $G_\partial$ without a vertex of $\partial$
is a component of $F$, so $F^{\mathrm c}$ has at most $b+1$ components in $G_\partial$. Pair its
odd vertices by at most $b/2$ edges of $G_\partial$ between them, using (a). The result has no odd
vertex and at most $b+1$ components, so by \cref{lem:prelim-price},
$\tsp(G_\partial)\le|F^{\mathrm c}|+b/2+2b$.

(c) Deleting edges does not increase the size. Artificial edges have both ends in $\partial$,
so degrees at $R\setminus\partial$ do not change. A component of $Y^G$ meeting $R$ that contains no
vertex of $\partial$ meets no artificial edge of $Y$, so it is a component of $Y$ in $G_\partial$.
\end{proof}

Given a rational $\xi>0$, let $q=\min(\xi/42,1/20)$, so $q$ is rational with $0<q<1/10$, and let
$\eta=q/(10C_q)$, which is rational. For an algorithm
$\mathcal A$, the algorithm $\mathcal A^\sharp$ does the following on a graph $G$: compute the
decomposition of \cref{lem:par-decomp} with parameter $q$; build $G_\partial$; if $G_\partial$ is
simple, connected and has at least two vertices, let $Y$ be the output of $\mathcal A$ on
$G_\partial$, and otherwise $Y=\emptyset$; output the completion of $Y^G$ with $C=C_q$.

\begin{proof}[Proof of \cref{thm:transfer}]
(i) The decomposition and the completion run in polynomial time (\cref{lem:par-decomp} and
\cref{sec:par-time}). The graph $G_\partial$ has at most $n$ vertices and at most
$|E(G)|+\binom n2$ edges, and $\mathcal A$ is called at most once. (ii) holds by the test before
the call.

(iii) Let $G$ be simple and connected with $n\ge2$ vertices. By \cref{lem:par-clique}(a), $Y$ is
the output of $\mathcal A$ on $G_\partial$, so $|\odd(Y)|\le\eta|R|\le\eta n$ and
$\price(Y)\le\alpha\tsp(G_\partial)+\eta n$. Let $F^\star$ be a tour of size $T$ that uses every
edge at most twice. By \cref{lem:par-complete} with $F^{\mathrm c}=Y^G$, by
\cref{lem:par-clique}(c), and since $\sum_j|F^\star_j|=T-|F^{\star\mathrm c}|$, the output is a
tour of size at most
\[
  \price(Y)+T-|F^{\star\mathrm c}|+2b+10r|\odd(Y)|+10rb+|E(\Sigma)|+p(20r+1).
\]
By \cref{lem:par-clique}(b), $\price(Y)\le\alpha|F^{\star\mathrm c}|+3\alpha b+\eta n$. As
$\alpha\ge1$ and $|F^{\star\mathrm c}|\le T$, we have
$\alpha|F^{\star\mathrm c}|+T-|F^{\star\mathrm c}|\le\alpha T$, and $3\alpha b\le6b$ as
$\alpha\le2$. With $r\ge1$, $2p\le b$, \ref{it:par-P3} and \ref{it:par-P4}, the size is at most
\[
  \alpha T+(6+2+10+10+\tfrac12)rb+qn+(1+10r)\eta n\le\alpha T+28.5qn+qn+1.1qn,
\]
where $(1+10r)\eta\le11C_q\eta=1.1q$ since $1\le r\le C_q$. Finally
$30.6qn\le42qn\le\xi n\le\xi T$ by \cref{lem:prelim-tspbounds}.
\end{proof}

\subsection{Running time}\label{sec:par-time}

For fixed $q$, the decomposition takes polynomial time by \cref{lem:par-decomp}, and $C=C_q$ is a
constant, although an enormous one. In the completion, the table enumerates at most $3^{C^2}$
multisets for each part and bit, each checked in polynomial time, and there are at most $n$
parts. The nodes are the classes of a union--find structure on $V(\Sigma)$. The bits and
$\Theta_1$ are minimum joins computed with \cref{thm:join}, the walks have total length at most
$10rn$ by \ref{it:par-P5}, and connecting at price and the final tour test are polynomial.

Some steps exist only to make the running time and the output provable on every input, including
inputs where the decomposition fails some condition. The enumeration of a part is skipped when it
has more than $C^2$ part edges; under \ref{it:par-P1} this never happens. The final tour test with
the doubled spanning tree as fallback makes the completion output a tour on every connected
graph; under the hypotheses of \cref{lem:par-complete} the test always passes. In
$\mathcal A^\sharp$, the box $\mathcal A$ is called only after testing that $G_\partial$ is simple,
connected and has at least two vertices, which holds by \cref{lem:par-clique}(a). The loops of the
decomposition run with explicit bounds, $n$ shortening steps per round and $m_q+1$ tested
rounds, which are never reached (\cref{lem:par-rounds}). Finally, the completion never computes
the links of \cref{lem:par-links}: it takes a minimum join of $\odd(U_1)$ in all of $G$, which is
no larger.

\section{Paths through six-cycles}\label{sec:six}

This section proves the six-cycle theorem, the last ingredient of the reduced solver. Let $G$
be a simple connected graph with $n$ vertices, almost all of which lie on $N$ vertex-disjoint
six-cycles, and suppose that $\tsp(G)$ is close to $n$. Keeping every six-cycle and joining it
to the rest by a doubled edge costs eight edges per cycle, about $\frac43n$ in total. To do
better we thread paths through many six-cycles at a time. On such a path a cycle is entered and
left at two ports; it can be traversed between them in at most six steps unless the ports are
opposite, and together with the edge to the next cycle this costs seven instead of eight. A
path lemma, proved with a lazy random walk, shows that the graph of the cycles either contains
long paths with many such good turns, or splits into small groups with few edges between them.
In the second case an optimal tour shows that small groups of cycles can be visited cheaply, and
a greedy search finds such cheap replacements.

A \emph{family of vertex-disjoint six-cycles} of a graph $G$ is a list $\mathcal C=(C_1,\dots,
C_N)$ of lists $C_i=(c_i(0),\dots,c_i(5))$ of vertices of $G$ such that
$c_i(a)c_i(a+1)\in E(G)$ for all $i$ and $a$ (positions are taken modulo $6$) and the $6N$
vertices $c_i(a)$ are distinct. The cycles need not be induced.

\begin{theorem}[Graphs almost covered by six-cycles]\label{thm:six}
There are rational numbers $t_0>0$ and $\sigma>0$, an integer $n_0$ and a polynomial-time
algorithm $\mathrm{Six}$ with the following properties. The input of $\mathrm{Six}$ is a simple
connected graph $G$ with $n\ge2$ vertices together with a list $\mathcal C$ of lists of
vertices, and its output is a tour of $G$. If $n>n_0$, $\mathcal C$ is a family of $N$
vertex-disjoint six-cycles of $G$, $6N\ge(1-t_0)n$ and $\tsp(G)\le(1+t_0)n$, then the output
has at most $(\frac43-\sigma)n$ edges.
\end{theorem}

The proof is completed in \cref{sec:six-proof}. Besides the path lemma it uses the repair
theorem, \cref{thm:repair}, in the following form: for every rational $0<q<1/10$ there are an
integer $C_q\ge1$ and a polynomial-time algorithm $R_q$ that maps every multiset $U$ of edges
of a simple connected graph $G$ with $n\ge2$ vertices to a tour $R_q(U)$ of $G$ with
\begin{equation}\label{eq:six-repair}
  |R_q(U)|\le\price(U)+(\tsp(G)-n)+35qn+10C_q|\odd(U)|.
\end{equation}
Here $\price(U)=|U|+2(c(U)-1)$ is the price of \cref{def:price}.

\subsection{Labeled graphs and the path lemma}\label{sec:six-labeled}

\begin{definition}[Labeled graphs and good turns]\label{def:six-labeled}
A \emph{labeled graph} is a simple graph $Q$ on a finite set $V$ together with a map
$\ell\colon V\times V\to\Z/6\Z$; we read $\ell(y,x)$ as the label at $y$ of the edge $yx$, and
only its values on adjacent pairs matter. A \emph{path} of $Q$ is a nonempty sequence
$p=(p_0,\dots,p_r)$ of distinct vertices with $p_{i-1}p_i\in E(Q)$ for $1\le i\le r$; it has
$r+1$ vertices. For $0<i<r$ the \emph{turn} of $p$ at $p_i$ is \emph{good} if
$\ell(p_i,p_{i-1})-\ell(p_i,p_{i+1})\ne3$ in $\Z/6\Z$, and $\gtn(p)$ denotes the number of good
turns of $p$. For $S\subseteq V$ let $\partial S$ be the number of edges of $Q$ with exactly one
end in $S$. For an integer $K\ge1$ and a real $d\ge0$, the graph $Q$ is
\emph{$(K,d)$-expanding} if $\partial S>d|S|$ for every nonempty $S\subseteq V$ with
$|S|\le K$.
\end{definition}

The only property of the labels that we use is the following. If $a,b,c\in\Z/6\Z$ satisfy
$a-b=3$ and $a-c=3$, then $b-c=0\ne3$. So among the three turns $x\to y\to x'$,
$x\to y\to x''$ and $x'\to y\to x''$ through a vertex $y$, at least one is good.

\begin{lemma}[Path lemma]\label{lem:pathlemma}
Let $D\ge1$ be an integer and $0<d\le D$. There are $\gamma>0$ and an integer $L_0$ such that,
for every integer $L\ge L_0$ and $K=2\cdot10^4(L+1)^4$, every labeled graph on a nonempty set
that has maximum degree at most $D$ and is $(K,d)$-expanding has a path with at most $L+1$
vertices and at least $\gamma L$ good turns. One can take $\gamma=1/(64J)$ and $L_0=32J$ for
any integer $J\ge2$ with
\begin{equation}\label{eq:six-J}
  \sum_{j\ge J}(2j+1)^4\rho^j\le\frac1{25},\qquad\text{where }
  \rho=\Bigl(1-\frac{d^2}{4D^2}\Bigr)^{1/2}.
\end{equation}
\end{lemma}

Such a $J$ exists: $0\le\rho<1$ because $0<d\le D$, so the series converges. The
proof occupies \cref{sec:six-decay,sec:six-comb,sec:six-fork,sec:six-surgery}, and the lemma is
proved at the end of \cref{sec:six-surgery}. We map a comb, a long path with short arms, into
$Q$ by a lazy random walk. Expansion makes the walk forget its position quickly, so for each
fork of the comb, with probability at least $19/20$, parts of the comb that are far apart have
distinct images. At such a fork the three arms leave a small ball through three distinct exits;
a tree inside the ball joins them, and one of the three turns at its median is good. By the
symmetry of the three arms the turn between the two arms along the main path is good with
probability at least $1/3$. Averaging gives one comb map with good turns at a quarter of its
forks, and rerouting its main walk through the trees and erasing loops gives the path.
Probabilities are only a manner of speaking here: every statement below is about finite sums
with nonnegative weights that sum to one.

\subsection{Return probabilities}\label{sec:six-decay}

Throughout \cref{sec:six-decay,sec:six-comb,sec:six-fork,sec:six-surgery} we fix an integer
$D\ge1$ and a labeled graph $(V,Q,\ell)$ with $V\ne\emptyset$ and maximum degree at most $D$.
We write $x\sim y$ for adjacency in $Q$, $\deg(x)$ for the degree, and $A$ for the set of
ordered pairs $(x,y)$ with $x\sim y$; every edge gives two pairs in $A$.

The \emph{walk matrix} $P\in\R^{V\times V}$ is $P=I-\frac1{2D}L_Q$, where $L_Q$ is the
Laplacian of $Q$:
\[
  P(x,y)=\tfrac1{2D}\ \text{if }x\sim y,\qquad P(x,x)=1-\tfrac{\deg(x)}{2D},\qquad
  P(x,y)=0\ \text{otherwise}.
\]
Since $\deg(x)\le D$, $P$ is symmetric with nonnegative entries, every row and every column
sums to one, and $P(x,y)\ne0$ only if $x=y$ or $x\sim y$. The powers $P^j$ are again symmetric
and nonnegative with rows summing to one. For $f\colon V\to\R$ let
$\|f\|^2=\sum_xf(x)^2$, let $E(f)=\sum_{(x,y)\in A}(f(x)-f(y))^2$, and let $\supp f$ be the set
of $x$ with $f(x)\ne0$.

\begin{lemma}\label{lem:six-energy}
\begin{enumerate}[label=(\alph*)]
\item For every $f\colon V\to\R$, $\|Pf\|^2\le\|f\|^2-E(f)/(4D)$.
\item \emph{(Coarea by peeling.)} Let $K\ge1$ and $d\ge0$, and suppose that $\partial S\ge d|S|$
  for every nonempty $S\subseteq V$ with $|S|\le K$. Then
  $2d\sum_xh(x)\le\sum_{(x,y)\in A}|h(x)-h(y)|$ for every $h\ge0$ with $|\supp h|\le K$.
\item Under the hypothesis of (b), $d^2\|g\|^2\le D\,E(g)$ for every $g\ge0$ with
  $|\supp g|\le K$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $(L_Qf)(x)=\sum_{y\sim x}(f(x)-f(y))$, so that $Pf=f-\frac1{2D}L_Qf$ and
\[
  \|Pf\|^2=\|f\|^2-\frac1D\sum_xf(x)(L_Qf)(x)+\frac1{4D^2}\|L_Qf\|^2.
\]
The middle sum is $\sum_{(x,y)\in A}f(x)(f(x)-f(y))$; averaging it with the same sum after the
swap $(x,y)\mapsto(y,x)$ of $A$ shows that it equals $E(f)/2$. By Cauchy--Schwarz,
$(L_Qf)(x)^2\le\deg(x)\sum_{y\sim x}(f(x)-f(y))^2$, so $\|L_Qf\|^2\le D\,E(f)$. Hence
$\|Pf\|^2\le\|f\|^2-E(f)/(2D)+E(f)/(4D)$.

(b) Induction on $|\supp h|$; the case $h=0$ is trivial. Otherwise let $S=\supp h$, let
$c>0$ be the least value of $h$ on $S$, and let $h'=h-c$ on $S$ and $h'=0$ outside $S$. Then
$h'\ge0$, the support of $h'$ misses a minimizer of $h$, and $\sum h=\sum h'+c|S|$. For
$(x,y)\in A$ one checks in the four cases of membership of $x,y$ in $S$ that
$|h(x)-h(y)|=|h'(x)-h'(y)|+c\,([x\in S,y\notin S]+[y\in S,x\notin S])$. Summing over $A$ and
using the induction hypothesis,
\[
  \sum_{A}|h(x)-h(y)|=\sum_A|h'(x)-h'(y)|+2c\,\partial S\ge2d\sum h'+2cd|S|=2d\sum h.
\]

(c) Apply (b) to $h=g^2$, which has the same support. Since $g\ge0$,
$|g(x)^2-g(y)^2|=|g(x)-g(y)|(g(x)+g(y))$, and Cauchy--Schwarz over $A$ gives
\[
  2d\|g\|^2\le E(g)^{1/2}\Bigl(\sum_A(g(x)+g(y))^2\Bigr)^{1/2}.
\]
Moreover $\sum_A(g(x)+g(y))^2\le2\sum_A(g(x)^2+g(y)^2)=4\sum_x\deg(x)g(x)^2\le4D\|g\|^2$.
Squaring, $4d^2\|g\|^4\le4D\,E(g)\|g\|^2$, which gives the claim (trivially if $g=0$).
\end{proof}

\begin{lemma}[Return bound]\label{lem:six-decay}
Let $K\ge1$ and $0\le d\le D$, suppose that $Q$ is $(K,d)$-expanding, and let
$\theta=1-d^2/(4D^2)$ and $\rho=\theta^{1/2}$.
\begin{enumerate}[label=(\alph*)]
\item For every $f\ge0$ with $\sum_xf(x)=1$, $\|Pf\|^2\le\theta\|f\|^2+2(1-\theta)/K$.
\item For all $j\ge0$ and $x\in V$, $P^j(x,x)\le\rho^j+\sqrt{2/K}$. In particular
  $|V|^{-1}\sum_uP^j(u,u)\le\rho^j+\sqrt{2/K}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $g=\max(f-1/K,0)$. Every $x\in\supp g$ has $f(x)>1/K$, so $|\supp g|\le K$. For every
$x$ we have $g(x)^2\ge f(x)^2-\frac2Kf(x)$: if $f(x)\le1/K$ then $f(x)^2\le\frac2Kf(x)$, and
otherwise $g(x)^2=f(x)^2-\frac2Kf(x)+\frac1{K^2}$. Summing, $\|g\|^2\ge\|f\|^2-2/K$. The map
$t\mapsto\max(t-1/K,0)$ is $1$-Lipschitz, so $E(g)\le E(f)$. By
\cref{lem:six-energy},
\[
  \|Pf\|^2\le\|f\|^2-\frac{E(g)}{4D}\le\|f\|^2-\frac{d^2}{4D^2}\|g\|^2
  \le\|f\|^2-(1-\theta)\Bigl(\|f\|^2-\frac2K\Bigr).
\]
(b) Let $f_j=P^j(x,\cdot)$. By symmetry $f_{j+1}=Pf_j$, each $f_j$ is nonnegative with sum
one, and $\|f_0\|^2=1$. By (a) and induction, $\|f_j\|^2\le\theta^j+2/K$, because
$\theta(\theta^j+2/K)+2(1-\theta)/K=\theta^{j+1}+2/K$. A single entry is at most the Euclidean
norm, so $P^j(x,x)=f_j(x)\le\|f_j\|\le(\theta^j+2/K)^{1/2}\le\rho^j+\sqrt{2/K}$.
\end{proof}

\subsection{Weighted combs and spiders}\label{sec:six-comb}

In this subsection $P$ may be any symmetric nonnegative matrix whose rows sum to one; we use
only the walk matrix.

\begin{definition}[Combs and comb maps]\label{def:six-comb}
Let $J\ge1$ and $m\ge0$ be integers and $M=4J(m+1)$. The \emph{comb} $\Lambda=\Lambda_{J,m}$
is the tree with \emph{main vertices} $\langle p\rangle$, $0\le p\le M$, forming a path in this
order, and for each $k\in\{0,\dots,m-1\}$ an \emph{arm} $\langle k,1\rangle,\dots,\langle
k,2J\rangle$ forming a path attached by $\langle k,1\rangle$ to the \emph{fork}
$\langle f_k\rangle$, where $f_k=4J(k+1)$. We also write $\langle k,0\rangle=\langle
f_k\rangle$. A comb vertex $a$ has an attachment position $\mathrm{pos}(a)$ and a depth
$\mathrm{dep}(a)$: $(p,0)$ for $\langle p\rangle$ and $(f_k,s)$ for $\langle k,s\rangle$; the
two determine $a$. The tree distance is $\dist(a,b)=|\mathrm{dep}(a)-\mathrm{dep}(b)|$ if
$\mathrm{pos}(a)=\mathrm{pos}(b)$, and $\mathrm{dep}(a)+\mathrm{dep}(b)+|\mathrm{pos}(a)-
\mathrm{pos}(b)|$ otherwise. The comb has $|\Lambda|=M+1+2Jm$ vertices, and
$4J\le f_k\le M-4J$.

A \emph{comb map} is a map $\varphi\colon\Lambda\to V$, and its weight is
\[
  \omega(\varphi)=|V|^{-1}\prod_{ab\in E(\Lambda)}P(\varphi(a),\varphi(b)),
\]
which does not depend on the orientation of the edges since $P$ is symmetric. Its \emph{main
walk} is $(w_0,\dots,w_M)$ with $w_p=\varphi\langle p\rangle$.
\end{definition}

\begin{definition}[Spiders]\label{def:six-spider}
A \emph{spider} $\psi=(r;\psi_0,\psi_1,\psi_2)$ consists of a root $r\in V$ and three legs
$\psi_i\colon\{0,\dots,2J\}\to V$ with $\psi_i(0)=r$. Its weight is
$\omega_{\mathrm{sp}}(\psi)=|V|^{-1}\prod_{i=0}^2\prod_{s<2J}P(\psi_i(s),\psi_i(s+1))$. The
\emph{spider of $\varphi$ at fork $k$} is $\psi^k(\varphi)$ with root $\varphi\langle
f_k\rangle$ and legs $\psi_0(s)=\varphi\langle f_k-s\rangle$, $\psi_1(s)=\varphi\langle
f_k+s\rangle$ and $\psi_2(s)=\varphi\langle k,s\rangle$. For a permutation $\pi$ of
$\{0,1,2\}$ let $\psi\circ\pi=(r;\psi_{\pi(0)},\psi_{\pi(1)},\psi_{\pi(2)})$.
\end{definition}

The comb vertex at time $s$ of leg $i$ of the spider at fork $k$ is $\langle f_k-s\rangle$,
$\langle f_k+s\rangle$ or $\langle k,s\rangle$. Because $2J\le f_k\le M-2J$, two such vertices,
at times $s$ and $s'$ of legs $i$ and $i'$, are at comb distance $|s-s'|$ if $i=i'$ and $s+s'$
otherwise, and the first is at distance $s$ from the fork.

\begin{lemma}[Marginals]\label{lem:six-comb}
\begin{enumerate}[label=(\alph*)]
\item $\omega\ge0$ and $\sum_\varphi\omega(\varphi)=1$.
\item For comb vertices $a,b$ and functions $g,h\colon V\to\R$,
  \[
    \sum_\varphi\omega(\varphi)\,g(\varphi(a))\,h(\varphi(b))
    =|V|^{-1}\sum_{u,w\in V}g(u)\,P^{\dist(a,b)}(u,w)\,h(w).
  \]
  In particular $\sum_\varphi\omega(\varphi)[\varphi(a)=\varphi(b)]=|V|^{-1}\sum_u
  P^{\dist(a,b)}(u,u)$.
\item For every fork $k$ and every $F$ defined on spiders,
  $\sum_\varphi\omega(\varphi)F(\psi^k(\varphi))=\sum_\psi\omega_{\mathrm{sp}}(\psi)F(\psi)$.
\item $\omega_{\mathrm{sp}}(\psi\circ\pi)=\omega_{\mathrm{sp}}(\psi)$ for every spider $\psi$
  and permutation $\pi$.
\item If $P$ is the walk matrix and $\omega(\varphi)\ne0$, then $\varphi(a)=\varphi(b)$ or
  $\varphi(a)\sim\varphi(b)$ for every edge $ab$ of $\Lambda$.
\end{enumerate}
\end{lemma}

\begin{proof}
For a subtree $\Lambda'$ of $\Lambda$ define $\omega_{\Lambda'}$ on maps $\Lambda'\to V$ by the
same formula. If $z\notin\Lambda'$ is a leaf of a subtree $\Lambda''\supseteq\Lambda'$ with
neighbor $z'$, then summing $\omega_{\Lambda''}$ over the value at $z$ removes the factor
$P(\varphi(z'),\varphi(z))$, because the rows of $P$ sum to one. A tree that strictly
contains a subtree $\Lambda'$ has a leaf outside $\Lambda'$ (take a vertex farthest from
$\Lambda'$), so summing $\omega$ over the values outside $\Lambda'$ leaves $\omega_{\Lambda'}$.
For (a) take $\Lambda'$ a single vertex: $\sum_{x\in V}|V|^{-1}=1$. For (b) take $\Lambda'$ the
path $a=v_0,\dots,v_\ell=b$ of $\Lambda$, $\ell=\dist(a,b)$; summing
$|V|^{-1}g(\varphi(v_0))\prod_iP(\varphi(v_{i-1}),\varphi(v_i))h(\varphi(v_\ell))$ over the
inner vertices gives the matrix power. For (c) take $\Lambda'$ the subtree formed by the main
vertices $\langle p\rangle$ with $|p-f_k|\le2J$ and the arm at $k$; its weight is
$\omega_{\mathrm{sp}}$ of the spider at $k$. Part (d) is a permutation of the factors, and (e)
holds because every factor is nonzero.
\end{proof}

\subsection{Separation and the turn at a fork}\label{sec:six-fork}

\begin{definition}[Separation]\label{def:six-sep}
Let $J\ge1$. A comb map $\varphi$ is \emph{separated at} a comb vertex $v$ if
$\varphi(a)\ne\varphi(b)$ for all comb vertices $a,b$ with $\dist(a,b)\ge J$ and
$\dist(a,v)\le\dist(a,b)$. A spider $\psi$ is \emph{locally separated} if
$\psi_i(s)\ne\psi_{i'}(s')$ whenever $s,s'\le2J$, $\delta\ge J$ and $s\le\delta$, where
$\delta=|s-s'|$ if $i=i'$ and $\delta=s+s'$ otherwise. A spider is \emph{lazy} if
$\psi_i(s+1)=\psi_i(s)$ or $\psi_i(s+1)\sim\psi_i(s)$ for all $i$ and $s<2J$.
\end{definition}

By the distance formulas after \cref{def:six-spider}, if $\varphi$ is separated at
$\langle f_k\rangle$ then $\psi^k(\varphi)$ is locally separated. By \cref{lem:six-comb}(e), if
$\omega(\varphi)\ne0$ then the main walk of $\varphi$ is lazy (consecutive entries are equal or
adjacent) and so is every spider of $\varphi$.

\begin{lemma}[Separation fails rarely]\label{lem:six-sep}
Let $P$ be the walk matrix, let $K\ge1$ and $0\le d\le D$, let $Q$ be $(K,d)$-expanding, and let
$\rho$ be as in \cref{lem:six-decay}. Let $J\ge1$ and $m\ge0$ satisfy
$\sum_{j\ge J}(2j+1)^4\rho^j\le1/25$ and $K\ge2\cdot10^4|\Lambda_{J,m}|^4$. Then for every comb
vertex $v$, $\sum_\varphi\omega(\varphi)\,[\varphi\text{ is not separated at }v]\le1/20$.
\end{lemma}

\begin{proof}
Let $\Pi$ be the set of pairs $(a,b)$ of comb vertices with $\dist(a,b)\ge J$ and
$\dist(a,v)\le\dist(a,b)$. Then $[\varphi\text{ not separated at }v]\le\sum_{(a,b)\in\Pi}
[\varphi(a)=\varphi(b)]$. Multiplying by $\omega(\varphi)$, summing, and using
\cref{lem:six-comb}(b) and \cref{lem:six-decay}(b), the left side is at most
$\sum_{(a,b)\in\Pi}(\rho^{\dist(a,b)}+\sqrt{2/K})$.

Since $2/K\le10^{-4}|\Lambda|^{-4}$, the second terms add up to at most
$|\Lambda|^2\sqrt{2/K}\le1/100$. For the first terms, a ball of radius $j$ in the comb has at
most $(2j+1)^2$ vertices: if $\dist(a,b)\le j$ then $|\mathrm{pos}(b)-\mathrm{pos}(a)|\le j$,
and $\mathrm{dep}(b)$ lies in $[\mathrm{dep}(a)-j,\mathrm{dep}(a)+j]$ if the positions agree and
in $[0,j]$ otherwise, and $b$ is determined by its position and depth. Hence at most
$(2j+1)^4$ pairs $(a,b)$ have $\dist(a,v)\le j$ and $\dist(a,b)=j$, and the first terms add up
to at most $\sum_{j\ge J}(2j+1)^4\rho^j\le1/25$. In total we get $1/25+1/100=1/20$.
\end{proof}

\paragraph{The construction at a spider.} Fix $J\ge1$ and a choice function $\mathrm{pick}$
that selects an element of every nonempty subset of $V$. For every spider
$\psi=(r;\psi_0,\psi_1,\psi_2)$ define the following.
\begin{itemize}
\item $X=X(\psi)=\{\psi_i(s):i\in\{0,1,2\},\ 0\le s\le J\}$, the vertices visited in the first
  $J$ steps; $|X|\le3J+1$. For $u\in X$ let $\tau(u)$ be the least $s\le J$ with $u=\psi_i(s)$
  for some $i$; only $r$ has $\tau=0$.
\item The parent $\mathrm{par}(u)$ of $u\in X$ is $\mathrm{pick}\{v\in X:\tau(v)<\tau(u),
  v\sim u\}$ if this set is nonempty, and $r$ otherwise. A vertex $a$ is an \emph{ancestor} of
  $u$ if $\mathrm{par}^n(u)=a$ for some $n\ge0$.
\item $\lambda_i=\max\{s\le2J:\psi_i(s)\in X\}\ge J$ is the last visit of leg $i$ to $X$; let
  $x_i=\psi_i(\lambda_i)$, and let $z_i=\psi_i(\lambda_i+1)$ if $\lambda_i<2J$ and $z_i=r$
  otherwise.
\item The \emph{median} $\mu$ is $\mathrm{pick}$ of the set of vertices of largest $\tau$ among
  the vertices of $X$ that are ancestors of $x_i$ and of $x_{i'}$ for some $i\ne i'$ (and
  $\mu=r$ if there are none).
\item The \emph{first vertex} $y_i$ from $\mu$ towards $x_i$ is $z_i$ if $\mu=x_i$; it is
  $\mathrm{par}^{n-1}(x_i)$ if $\mu\ne x_i$ and $n$ is least with $\mathrm{par}^n(x_i)=\mu$;
  and it is $\mathrm{par}(\mu)$ if $\mu$ is not an ancestor of $x_i$.
\item The turn of $\psi$ between legs $i$ and $i'$ is \emph{good} if
  $\ell(\mu,y_i)-\ell(\mu,y_{i'})\ne3$.
\end{itemize}
The set $X$, the function $\tau$, the parents, the ancestor relation and the median depend on
$\psi$ only through $X$, $\tau$ and the triple $(x_0,x_1,x_2)$ up to permutation. Hence for every
permutation $\pi$ the spider $\psi\circ\pi$ has the same median, its first vertices are
$y_{\pi(0)},y_{\pi(1)},y_{\pi(2)}$, and its turn between legs $i,i'$ is good if and only if the
turn of $\psi$ between legs $\pi(i),\pi(i')$ is good. By the remark after
\cref{def:six-labeled}, for every spider at least one of its turns between legs $0,1$, legs
$0,2$ and legs $1,2$ is good.

\begin{lemma}[The tree at a spider]\label{lem:six-tree}
Let $\psi$ be a lazy spider.
\begin{enumerate}[label=(\alph*)]
\item For $u\in X\setminus\{r\}$, $\mathrm{par}(u)\in X$, $\tau(\mathrm{par}(u))<\tau(u)$ and
  $\mathrm{par}(u)\sim u$. So the parents form a tree on $X$ with root $r$ whose edges are
  edges of $Q$, the \emph{first-visit tree}. Let $\pi_\psi$ be its path from $x_0$ to $x_1$,
  up to their lowest common ancestor and down; it is a path of $Q$ with vertices in $X$ and at
  most $3J+1$ vertices.
\item The sequence $(z_0,\pi_\psi,z_1)$ contains $y_0,\mu,y_1$ as three consecutive entries.
\item If $\psi$ is also locally separated, then for each $i$, $J\le\lambda_i<2J$, $z_i\notin X$
  and $x_i\sim z_i$; and $x_0,x_1,x_2$ are distinct.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $u\in X\setminus\{r\}$, $t=\tau(u)>0$ and $u=\psi_i(t)$. Then $v=\psi_i(t-1)\in X$
has $\tau(v)\le t-1$, and $v\ne u$ by the minimality of $t$, so $v\sim u$ by laziness. Thus the
set defining $\mathrm{par}(u)$ is nonempty, and the properties follow. Since $\tau$ decreases
strictly along parents, the ancestors of $u$ form a chain ending at $r$.

(b) The root is an ancestor of every vertex of $X$, so the set defining $\mu$ is nonempty and
$\mu$ is an ancestor of at least one of $x_0,x_1$. Let $c$ be the lowest common ancestor of
$x_0$ and $x_1$; it is a candidate for $\mu$, so $\tau(c)\le\tau(\mu)$. If $\mu$ is an ancestor
of both $x_0$ and $x_1$, then $\mu$ is an ancestor of $c$, and $\tau(\mu)\ge\tau(c)$ forces
$\mu=c$. On $\pi_\psi$ the neighbors of $c$ are its children towards $x_0$ and $x_1$, or the
ends $z_0$, $z_1$ of the extended sequence when $c=x_0$ or $c=x_1$; these are $y_0$ and $y_1$.
If $\mu$ is an ancestor of $x_0$ but not of $x_1$, then $\mu$ and $c$ are both ancestors of
$x_0$, hence comparable, and $\tau(\mu)\ge\tau(c)$ with $\mu\ne c$ makes $\mu$ a proper
descendant of $c$. So $\mu$ lies on the ascending part of $\pi_\psi$; its predecessor in
$(z_0,\pi_\psi,z_1)$ is $z_0$ if $\mu=x_0$ and its child towards $x_0$ otherwise, which is
$y_0$, and its successor is $\mathrm{par}(\mu)=y_1$. The remaining case is symmetric.

(c) If $\psi_i(2J)=\psi_{i'}(s')$ with $s'\le J$, then the times $s'$ on leg $i'$ and $2J$ on
leg $i$ have $\delta\ge J$ and $s'\le\delta$, against local separation; so $\psi_i(2J)\notin X$
and $\lambda_i<2J$. By the maximality of $\lambda_i$, $z_i\notin X$, so $z_i\ne x_i$ and
$x_i\sim z_i$ by laziness. For $i\ne i'$ the times $\lambda_i,\lambda_{i'}\in[J,2J)$ on
different legs have $\delta=\lambda_i+\lambda_{i'}\ge J$ and $\lambda_i\le\delta$, so
$x_i\ne x_{i'}$.
\end{proof}

\begin{lemma}[Good separated forks]\label{lem:six-fork}
Under the hypotheses of \cref{lem:six-sep}, for every fork $k$,
\[
  \sum_\varphi\omega(\varphi)\,[\varphi\text{ is separated at }\langle f_k\rangle\text{ and the
  turn of }\psi^k(\varphi)\text{ between legs }0,1\text{ is good}]\ge\frac14.
\]
Consequently there is a comb map $\varphi$ with $\omega(\varphi)>0$ that is separated, with a
good turn between legs $0$ and $1$ of its spider, at at least $m/4$ forks.
\end{lemma}

\begin{proof}
For a pair $\{i,i'\}$ let $\Sigma_{ii'}$ be the spider weight of the spiders whose turn between
legs $i,i'$ is good. Since $\psi\mapsto\psi\circ\pi$ is a bijection of the spiders that preserves
the weight (\cref{lem:six-comb}(d)) and permutes the good turns as described above, the three
sums $\Sigma_{01},\Sigma_{02},\Sigma_{12}$ are equal. Every spider has a good turn among the
three pairs, and the spider weights sum to one by \cref{lem:six-comb}(a,c), so
$3\Sigma_{01}\ge1$. By \cref{lem:six-comb}(c) the comb weight of the maps whose spider at $k$
has a good turn between legs $0,1$ is $\Sigma_{01}\ge1/3$. By \cref{lem:six-sep} the maps not
separated at $\langle f_k\rangle$ have total weight at most $1/20$, and $1/3-1/20\ge1/4$.

Summing over the $m$ forks, $\sum_\varphi\omega(\varphi)\,c(\varphi)\ge m/4$, where $c(\varphi)$
counts the good separated forks of $\varphi$. Since the weights are nonnegative and sum to one,
some $\varphi$ with $\omega(\varphi)>0$ has $c(\varphi)\ge m/4$: this is existence by
averaging.
\end{proof}

\subsection{Rerouting and loop erasure}\label{sec:six-surgery}

\paragraph{Loop erasure.} The \emph{loop erasure} $\LE(w)$ of a finite sequence $w$ of vertices
is computed by reading $w$ from left to right and maintaining a sequence $\sigma$, initially
empty: when the next entry $v$ already occurs in $\sigma$, $\sigma$ is cut back to end at that
occurrence; otherwise $v$ is appended to $\sigma$.

\begin{lemma}[Loop erasure]\label{lem:six-erase}
\begin{enumerate}[label=(\alph*)]
\item $\LE(w)$ has distinct entries, all of them entries of $w$, and $|\LE(w)|\le|w|$; if $w$
  is nonempty, $\LE(w)$ has the same first and the same last entry as $w$.
\item If consecutive entries of $w$ are equal or adjacent in $Q$, then $\LE(w)$ is a path of
  $Q$ (or empty).
\item If $B,C,A$ are sequences no two of which have a common vertex, and the entries of $C$ are
  distinct, then $\LE(BCA)=\LE(B)\,C\,\LE(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both operations keep $\sigma$ without repetition and make the entry just read its last
entry; neither changes the first entry of a nonempty $\sigma$. (b) Inductively $\sigma$ is a
path ending at the entry $u$ read last. If the next entry $v$ occurs in $\sigma$, the cut is a
prefix of a path; otherwise $v\ne u$, so $u\sim v$ and appending keeps a path. (c) After $B$ the
state is $\LE(B)$, whose entries lie in $B$. The entries of $C$ are new when read, so they are
appended. While reading $A$, the state has the form $\LE(B)\,C\,\sigma'$ with $\sigma'$ the
state of the erasure of the part of $A$ read so far: an entry of $A$ never occurs in
$\LE(B)\,C$, so every cut happens inside $\sigma'$.
\end{proof}

\paragraph{The rerouted walk.} Let $J\ge1$, $m\ge0$, and let $\varphi$ be a comb map with
$\omega(\varphi)>0$ for the walk matrix. Let $\mathcal F$ be a set of forks at which $\varphi$
is separated. For $k<m$ write $X^k$, $\lambda^k_i$, $x^k_i$, $z^k_i$, $\mu^k$, $y^k_i$ and
$\pi^k=\pi_{\psi^k}$ for the objects of the spider $\psi^k=\psi^k(\varphi)$. For $k\in\mathcal F$
the spider is lazy and locally separated, so by \cref{lem:six-tree}(c) the \emph{window}
$[f_k-\lambda^k_0,\,f_k+\lambda^k_1]$ lies in $(f_k-2J,f_k+2J)$ and has at least $2J+1$
positions. On the main walk, $w_{f_k-s}=\psi^k_0(s)$ and $w_{f_k+s}=\psi^k_1(s)$, so
$w_{f_k-\lambda_0^k}=x_0^k$, $w_{f_k+\lambda_1^k}=x_1^k$, $w_{f_k-\lambda_0^k-1}=z_0^k$ and
$w_{f_k+\lambda_1^k+1}=z_1^k$. The windows are disjoint since $f_{k+1}-f_k=4J$. The
\emph{rerouted walk} $W^*$ is obtained from the main walk $(w_0,\dots,w_M)$ by replacing, for
every $k\in\mathcal F$, the entries in the window of $k$ by the tree path $\pi^k$.

Two observations about images of comb vertices are used repeatedly. By the definition of $X^k$
and the distance formulas, \emph{(W1)} every vertex of $X^k$ is $\varphi(a)$ for a comb vertex
$a$ with $\dist(a,\langle f_k\rangle)=s\le J$ and $|\mathrm{pos}(a)-f_k|\le s$. Let $\varphi$ be
separated at $\langle f_k\rangle$. \emph{(W2)} If $a$ is as in (W1) and
$|\mathrm{pos}(b)-f_k|>2J$, then $\dist(a,b)\ge2J+1-s\ge\max(J,s)$, so $\varphi(a)\ne\varphi(b)$.
\emph{(W3)} If $\mathrm{pos}(a)<f_k<\mathrm{pos}(b)$ and $\mathrm{pos}(b)-\mathrm{pos}(a)\ge J$,
then $\dist(a,b)\ge J$ and $\dist(a,\langle f_k\rangle)=\mathrm{dep}(a)+f_k-\mathrm{pos}(a)\le
\dist(a,b)$, so $\varphi(a)\ne\varphi(b)$.

\begin{lemma}[Rerouting]\label{lem:six-surgery}
\begin{enumerate}[label=(\alph*)]
\item Consecutive entries of $W^*$ are equal or adjacent in $Q$, the first entry of $W^*$ is
  $w_0$, and $|W^*|\le M+1+Jm$.
\item For every $k\in\mathcal F$, $W^*=B\,\pi^k A$ where $B$ ends with $z^k_0$, $A$ begins with
  $z^k_1$, and no two of $B$, $\pi^k$, $A$ have a common vertex.
\item For distinct $j,k\in\mathcal F$, $X^j\cap X^k=\emptyset$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The main walk is lazy, the tree paths are paths of $Q$, and at the junctions
$z_0^k\sim x_0^k$ and $x_1^k\sim z_1^k$ by \cref{lem:six-tree}(c). Between two windows, and
before the first and after the last, at least one entry of the main walk remains, and $w_0$
is not in a window. Each window has at least $2J+1$ entries and is replaced by at most
$|X^k|\le3J+1$ entries, so each replacement adds at most $J$ entries.

(b) The entries of $B$ are entries $w_p$ with $p<f_k-\lambda^k_0$ and vertices of $X^j$ for
$j\in\mathcal F$ with $j<k$; those of $A$ are entries $w_p$ with $p>f_k+\lambda^k_1$ and
vertices of $X^j$ for $j\in\mathcal F$ with $j>k$; the last entry of $B$ is
$w_{f_k-\lambda_0^k-1}=z_0^k$ and the first entry of $A$ is $z_1^k$. The entries of $\pi^k$ are
distinct and lie in $X^k$. We show $B\cap X^k=\emptyset$; the argument for $A$ is symmetric.
If $f_k-2J\le p<f_k-\lambda^k_0$, then $w_p=\psi^k_0(f_k-p)$ with $\lambda^k_0<f_k-p\le2J$, which
is not in $X^k$ by the maximality of $\lambda^k_0$. If $p<f_k-2J$, apply (W2) with
$b=\langle p\rangle$. A vertex of $X^j$ with $j<k$ is $\varphi(b)$ with $|\mathrm{pos}(b)-f_j|
\le J$ by (W1), so $\mathrm{pos}(b)\le f_k-3J$, and (W2) applies again. Finally, every entry of
$B$ is the image of a comb vertex with position at most $f_k-J-1$ (as $\lambda^k_0\ge J$), and
every entry of $A$ that of a comb vertex with position at least $f_k+J+1$, so $A\cap
B=\emptyset$ by (W3).

(c) A vertex of $X^j$ is $\varphi(b)$ with $|\mathrm{pos}(b)-f_j|\le J$, so
$|\mathrm{pos}(b)-f_k|\ge3J$, and (W2) at $k$ shows that it is not in $X^k$.
\end{proof}

\begin{proof}[Proof of \cref{lem:pathlemma}]
Let $J$ satisfy \eqref{eq:six-J}, $\gamma=1/(64J)$ and $L_0=32J$. Let $L\ge L_0$,
$K=2\cdot10^4(L+1)^4$, and let $(V,Q,\ell)$ be as in the lemma, with walk matrix $P$. Put
$q=\lfloor L/(8J)\rfloor\ge4$, $m=q-1$ and consider the comb $\Lambda=\Lambda_{J,m}$, with
$M=4Jq$. From $8Jq\le L<8J(q+1)$ we get
\[
  |\Lambda|=4Jq+1+2J(q-1)\le L+1,\qquad 4Jq+3Jm\le L,\qquad
  \frac m4=\frac{q-1}4\ge\frac{L}{64J},
\]
the last because $L<8J(q+1)\le16J(q-1)$ for $q\ge3$. So $K\ge2\cdot10^4|\Lambda|^4$, and
\cref{lem:six-fork} applies (with $0<d\le D$, so that the hypotheses of \cref{lem:six-sep}
hold). It gives $\varphi$ with $\omega(\varphi)>0$ and a set $\mathcal F$ of at least $m/4$
forks at which $\varphi$ is separated and the turn of $\psi^k(\varphi)$ between legs $0,1$ is
good. Let $W^*$ be the rerouted walk and $p^*=\LE(W^*)$.

By \cref{lem:six-erase}(a,b) and \cref{lem:six-surgery}(a), $p^*$ is a path of $Q$ (nonempty,
since it starts with $w_0$) with at most $M+1+Jm\le L+1$ vertices. Let $k\in\mathcal F$ and
$W^*=B\,\pi^kA$ as in \cref{lem:six-surgery}(b). By \cref{lem:six-erase}(c),
$p^*=\LE(B)\,\pi^k\LE(A)$, and by \cref{lem:six-erase}(a), $\LE(B)$ ends with $z_0^k$ and
$\LE(A)$ begins with $z_1^k$. So $(z_0^k,\pi^k,z_1^k)$ is a block of consecutive entries of
$p^*$, and by \cref{lem:six-tree}(b) so is $(y_0^k,\mu^k,y_1^k)$. The turn of $p^*$ at
$\mu^k$ is therefore the good turn of the spider at $k$. The vertices $\mu^k\in X^k$ are
distinct for distinct $k\in\mathcal F$ by \cref{lem:six-surgery}(c), and they occupy distinct
positions of $p^*$. Hence $\gtn(p^*)\ge|\mathcal F|\ge m/4\ge\gamma L$.
\end{proof}

\subsection{The partition corollary}\label{sec:six-partition}

\begin{corollary}[Paths or a partition]\label{cor:six-partition}
Let $D\ge0$ be an integer and $d>0$. There are $\gamma>0$ and an integer $L_0$ such that for
every integer $L\ge L_0$ there is an integer $K$ with the following property. Let $(V,Q,\ell)$
be a labeled graph and $W\subseteq V$ a set in which every vertex has at most $D$ neighbors in
$W$. Then
\begin{enumerate}[label=(\roman*)]
\item\label{it:six-cor-path} $Q$ has a path with all vertices in $W$, at most $L+1$ vertices
  and at least $\gamma L$ good turns, or
\item\label{it:six-cor-part} there is a map $\mathrm{part}\colon W\to\N$ whose classes have at
  most $K$ elements each, such that at most $2d|W|$ ordered pairs $(x,y)\in W\times W$ with
  $x\sim y$ have $\mathrm{part}(x)\ne\mathrm{part}(y)$.
\end{enumerate}
The constants $\gamma$ and $L_0$ depend only on $D$ and $d$, and $K$ only on $L$.
\end{corollary}

\begin{proof}
Let $D'=\max(D,1)$ and $d'=\min(d,1)\le D'$, let $\gamma$ and $L_0$ be given by
\cref{lem:pathlemma} for $D'$ and $d'$, and for $L\ge L_0$ let $K=2\cdot10^4(L+1)^4$. We prove
the dichotomy for every $W'\subseteq W$ in place of $W$, with $2d'|W'|$ crossing pairs, by
induction on $|W'|$. For $W'=\emptyset$ take any map. Otherwise consider the induced labeled
graph $Q[W']$; its maximum degree is at most $D'$. If it is $(K,d')$-expanding, the path lemma
gives a path of $Q[W']$, which is a path of $Q$ inside $W$ with the same good turns. If not,
some nonempty $S\subseteq W'$ with $|S|\le K$ has at most $d'|S|$ edges to $W'\setminus S$. By
induction, $W'\setminus S$ gives a path, and we are done, or a map on $W'\setminus S$ with
at most $2d'|W'\setminus S|$ crossing pairs; make $S$ a new class. The new crossing pairs have
one end in $S$ and the other in $W'\setminus S$, and there are at most $2d'|S|$ of them. In
total there are at most $2d'|W'|\le2d|W'|$.
\end{proof}

\subsection{Walks, ports and the two searches}\label{sec:six-alg}

From now on $G$ is a simple connected graph with $n\ge2$ vertices and $T=\tsp(G)$. A
\emph{walk} of $G$ is a nonempty sequence $w=(w_0,\dots,w_r)$ of vertices with
$w_{i-1}w_i\in E(G)$; it has $|w|=r+1$ entries and $r$ steps, and it is \emph{open} if
$w_0\ne w_r$. For a list $\mathcal W$ of walks let $U(\mathcal W)$ be the multiset of the steps
of all its walks, and let its \emph{charge} be $\chi(\mathcal W)=\sum_{w\in\mathcal
W}(|w|+1)$.

\begin{lemma}[Walks as solutions]\label{lem:six-walks}
If every vertex of $G$ lies on a walk of $\mathcal W$, then $\price(U(\mathcal W))\le
\chi(\mathcal W)$, and $|\odd(U(\mathcal W))|$ is at most twice the number of open walks of
$\mathcal W$.
\end{lemma}

\begin{proof}
$U(\mathcal W)$ has $\sum_w(|w|-1)$ edges. The steps of a walk connect its entries and every
vertex lies on a walk, so $c(U(\mathcal W))\le|\mathcal W|$ and $\price(U(\mathcal W))\le
\sum_w(|w|-1)+2|\mathcal W|-2\le\chi(\mathcal W)$. A walk adds two to the degree of a vertex
for each inner occurrence and one for each end; the two ends of a closed walk coincide.
So a vertex of odd degree is an end of an open walk.
\end{proof}

Let $\mathcal C=(C_1,\dots,C_N)$ be a family of vertex-disjoint six-cycles of $G$. The closed
walk $(c_i(0),\dots,c_i(5),c_i(0))$ of $C_i$ has charge $8$, and a vertex outside the cycles,
as a walk with one entry, has charge $2$. The list of all of these has charge
$8N+2(n-6N)=2n-4N$; when $6N\approx n$ this is about $\frac43n$, and it is the amount the two
searches below must beat.

\paragraph{Port walks.} For $k\in\{0,\dots,5\}$ the \emph{port walk} $\varpi_k$ is the following
sequence of positions of a six-cycle:
\[
\begin{array}{lll}
  \varpi_0=(0,1,2,3,4,5,0),&\varpi_1=(0,5,4,3,2,1),&\varpi_2=(0,1,0,5,4,3,2),\\
  \varpi_3=(0,1,2,1,0,5,4,3),&\varpi_4=(0,5,0,1,2,3,4),&\varpi_5=(0,1,2,3,4,5).
\end{array}
\]
By inspection, $\varpi_k$ starts at $0$, ends at $k$, contains every position, moves between
cyclically adjacent positions, and has $7,6,7,8,7,6$ entries for $k=0,\dots,5$; so it has at
most $7$ entries unless $k=3$, and exactly $6$ for $k=1$. For a six-cycle $C$ and ports
$a,b\in\{0,\dots,5\}$, the \emph{piece} of $C$ from $a$ to $b$ is the sequence of the vertices
$c(a+i)$ for the entries $i$ of $\varpi_{(b-a)\bmod 6}$; it is a walk of $G$ from $c(a)$ to $c(b)$
through all six vertices of $C$.

\paragraph{The graph of the cycles.} For $i\ne j$, if some edge of $G$ joins $C_i$ and $C_j$,
the \emph{representative edge} between them is given by a pair of positions: for $i<j$ the
lexicographically least pair $(a,b)$ with $c_i(a)c_j(b)\in E(G)$, and for $i>j$ the reversed
pair of the representative edge between $C_j$ and $C_i$, so that both cycles read the same edge.
Let $\Gamma$ be the graph on $\{1,\dots,N\}$ in which $i\sim j$ if such an edge exists, and let
$\ell(i,j)\in\Z/6\Z$ be the position on $C_i$ of the representative edge to $C_j$ ($0$ if there is
none). This makes $(\Gamma,\ell)$ a labeled graph. The turn of a path of $\Gamma$ at $C_j$ from
$C_i$ to $C_k$ is good exactly when its entry port $\ell(j,i)$ and exit port $\ell(j,k)$ are not
opposite on $C_j$.

\paragraph{Path walks.} Let $p=(p_0,\dots,p_{s-1})$ be a path of $\Gamma$ with $s\ge2$. Its entry
ports are $a_k=\ell(p_k,p_{k-1})$ for $k\ge1$ and its exit ports $b_k=\ell(p_k,p_{k+1})$ for
$k\le s-2$; at the two ends put $a_0=b_0-1$ and $b_{s-1}=a_{s-1}+1$ (modulo $6$). The
\emph{path walk} $w_p$ is the concatenation of the pieces of $C_{p_k}$ from $a_k$ to $b_k$,
$k=0,\dots,s-1$.

\begin{lemma}[Path walks]\label{lem:six-pathwalk}
Let $p$ be a path of $\Gamma$ with $s\ge2$ cycles. Then $w_p$ is a walk of $G$ through all
vertices of $C_{p_0},\dots,C_{p_{s-1}}$, and $|w_p|+4+\gtn(p)\le8s$; in particular
$\chi(w_p)\le8s-\gtn(p)$.
\end{lemma}

\begin{proof}
Each piece is a walk through its cycle. The last entry $c_{p_k}(b_k)$ of a piece and the first
entry $c_{p_{k+1}}(a_{k+1})$ of the next are the two ends of the representative edge between
$C_{p_k}$ and $C_{p_{k+1}}$, hence adjacent. The two end pieces have $(b-a)\bmod6=1$ and $6$
entries each. An inner piece has at most $8$ entries, and at most $7$ when the turn at $p_k$
is good, since then $(b_k-a_k)\bmod6\ne3$. Hence $|w_p|\le12+8(s-2)-\gtn(p)$.
\end{proof}

\paragraph{The algorithm.} The algorithm has parameters: integers $L$, $K$, $g_0\ge1$ and
$\kappa\ge1$, and two polynomial-time algorithms $R_0$, $R_1$ that turn multisets of edges into
tours. On input $(G,\mathcal C)$ it does the following.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Validation.} If $\mathcal C$ is not a family of vertex-disjoint six-cycles of $G$,
  replace it by the empty family. Let $N=|\mathcal C|$, and call the vertices on no cycle
  \emph{outside} vertices.
\item\label{it:six-alg-paths} \emph{Path search.} Start with all indices \emph{alive} and no
  selected path. In each round, take the first list, in a fixed order, of at most $L+1$ alive
  indices that is a path of $\Gamma$ with at least $g_0$ good turns; if there is one, select it
  and make its indices not alive, and otherwise stop. Let $\mathcal W_A$ consist of the path
  walks of the selected paths, the closed walks of the alive cycles and the outside vertices.
\item\label{it:six-alg-repl} \emph{Replacement search.} A \emph{candidate} is a pair
  $(S,\mathcal U)$ of a list $S$ of at most $K$ indices and a list $\mathcal U$ of at most $K$
  lists of at most $6K$ vertices of $V(S)=\bigcup_{i\in S}V(C_i)$. Given a set $\mathrm{Cov}$
  of \emph{covered} indices, the candidate is \emph{allowed} if $S$ is nonempty without
  repetition, every list in $\mathcal U$ is a walk of $G$, every vertex of $V(S)$ lies on one
  of them, $\kappa|\mathcal U|\le|S|$, and
  \begin{equation}\label{eq:six-allowed}
    |S|+\chi(\mathcal U)\le8\,|S\setminus\mathrm{Cov}|.
  \end{equation}
  Start with $\mathrm{Cov}=\emptyset$. In each round, take the first allowed candidate in a
  fixed order; if there is one, accept it and add the indices of $S$ to $\mathrm{Cov}$, and
  otherwise stop. Let $\mathcal W_B$ consist of the walks of all accepted candidates, the
  closed walks of the cycles not in $\mathrm{Cov}$ and the outside vertices.
\item Compute $R_1(U(\mathcal W_A))$ and $R_0(U(\mathcal W_B))$ and output the one with fewer
  edges, the first one on a tie.
\end{enumerate}

\paragraph{Running time.} For fixed parameters each step is polynomial. Validation is a direct
check, and $\Gamma$ with its labels needs $36N^2$ adjacency tests. Every round of the path
search removes at least one alive index, so there are at most $N$ rounds, each examining at
most $(N+1)^{L+1}$ lists. An allowed candidate has $|S\setminus\mathrm{Cov}|\ge1$ by
\eqref{eq:six-allowed}, so the replacement search has at most $N$ rounds; each recomputes and
scans the candidates, of which there are at most $(N+1)^K$ choices of $S$ times a number of
choices of $\mathcal U$ that depends on $K$ only, since $|V(S)|\le6K$. In the formalization both
loops run with fuel $N+1$, which suffices by these counts. Finally $R_0$ and $R_1$ run in
polynomial time. A path walk has at most $8(L+1)$ entries and a walk of a candidate at most
$6K$, so all intermediate objects have polynomial size.

\begin{lemma}[The two searches]\label{lem:six-search}
Let $\mathcal C$ be a family of $N$ vertex-disjoint six-cycles of $G$, so that validation keeps
it, and let $g_0\ge1$ and $\kappa\ge1$.
\begin{enumerate}[label=(\alph*)]
\item\label{it:six-search-a} At the end of the path search, no list of at most $L+1$ alive
  indices is a path of $\Gamma$ with at least $g_0$ good turns.
\item\label{it:six-search-b} Let $\mathcal P$ be the set of selected paths, $\Theta=\sum_{p\in
  \mathcal P}\gtn(p)$ and $\mathrm{sel}=\sum_{p\in\mathcal P}|p|$, and let $N_{\mathrm{al}}$ be the
  number of alive indices. Then $\mathrm{sel}+N_{\mathrm{al}}=N$,
  \begin{gather*}
    \price(U(\mathcal W_A))+\Theta+4N\le2n,\qquad|\odd(U(\mathcal W_A))|\le2|\mathcal P|,\\
    g_0|\mathcal P|\le\Theta,\qquad g_0\,\mathrm{sel}\le(L+1)\Theta.
  \end{gather*}
\item\label{it:six-search-c} At the end of the replacement search no candidate is allowed.
\item\label{it:six-search-d} Let $s=\sum|S|$ over the accepted candidates $(S,\mathcal U)$.
  Then
  \[
    \price(U(\mathcal W_B))+s+4N\le2n,\qquad\kappa\,|\odd(U(\mathcal W_B))|\le2s,\qquad
    |\mathrm{Cov}|\le s.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (c) hold because the searches stop only when nothing is found, and the counts in the
running-time paragraph show that they do stop within their fuel.

(b) The selected paths and the alive indices partition $\{1,\dots,N\}$. A selected path $p$ has
at most $L+1$ cycles and $\gtn(p)\ge g_0\ge1$, so it has at least three cycles, and
$\chi(w_p)\le8|p|-\gtn(p)$ by \cref{lem:six-pathwalk}. The walks of $\mathcal W_A$ pass through
every vertex, and by \cref{lem:six-walks}
\[
  \price(U(\mathcal W_A))\le\chi(\mathcal W_A)\le8\,\mathrm{sel}-\Theta+8N_{\mathrm{al}}+2(n-6N)
  =2n-4N-\Theta.
\]
Only the path walks can be open. The last two inequalities hold path by path, as
$g_0\le\gtn(p)$ and $|p|\le L+1$.

(d) When $(S,\mathcal U)$ is accepted, \eqref{eq:six-allowed} holds for the covered set at that
time, and the numbers $|S\setminus\mathrm{Cov}|$ add up to the final $|\mathrm{Cov}|$. Hence
$\sum\chi(\mathcal U)\le8|\mathrm{Cov}|-s$, and $|\mathrm{Cov}|\le s$. The walks of $\mathcal W_B$
pass through every vertex: the accepted walks cover $V(S)$, and the closed walks cover the
other cycles. By \cref{lem:six-walks},
\[
  \price(U(\mathcal W_B))\le8|\mathrm{Cov}|-s+8(N-|\mathrm{Cov}|)+2(n-6N)=2n-4N-s.
\]
Only accepted walks can be open, and an accepted candidate has at most $|S|/\kappa$ walks, so
$|\odd(U(\mathcal W_B))|\le2s/\kappa$.
\end{proof}

\paragraph{Few selected paths.} The next lemma is the heart of the analysis. It shows that when
the path search selects few cycles, an optimal tour gives many cheap replacements, so the
replacement search covers many cycles.

\begin{lemma}[Few paths]\label{lem:six-few}
Let $\mathcal C$ be a family of $N$ vertex-disjoint six-cycles of $G$, let $\kappa\ge1$,
$\gamma>0$, $d\ge0$, $g_0=\lceil\gamma L\rceil$, and suppose that the conclusion of
\cref{cor:six-partition} holds for $D=12$ and these $\gamma,d,L,K$. Let $N_{\mathrm{al}}$ be the
number of alive indices after the path search and $\mathrm{Cov}$ the covered set after the
replacement search. Then there is an integer $w$ with $6w\le T$,
\[
  N_{\mathrm{al}}\le w+(T-n)\qquad\text{and}\qquad
  w\le8|\mathrm{Cov}|+\kappa\bigl(1+(T-6w)+12dw\bigr).
\]
\end{lemma}

\begin{proof}
By \cref{lem:euler} there is a closed walk $o=(o_0,\dots,o_{T-1})$ of $G$ (with $o_{T-1}o_0\in
E(G)$) that visits every vertex. Every vertex occurs at least once in $o$, so the excess
$\sum_v(\#\text{occurrences of }v-1)$ equals $T-n$. Call a cycle $C_i$ \emph{single} if each of
its six vertices occurs exactly once in $o$. A cycle that is not single contains a vertex that
contributes at least one to the excess, and the cycles are disjoint, so at most $T-n$ cycles
are not single. Let $\mathcal S$ be the set of alive single cycles and $w=|\mathcal S|$; then
$N_{\mathrm{al}}\le w+(T-n)$. The vertices of the cycles in $\mathcal S$ occur exactly $6w$ times in
$o$; in particular $6w\le T$.

We use only the $T-1$ \emph{steps} $(o_r,o_{r+1})$, $0\le r<T-1$, of $o$. Let $Q$ be the graph
on $\{1,\dots,N\}$ in which $i\ne j$ are adjacent if some step has one end in $C_i$ and the
other in $C_j$. Every step is an edge of $G$, so $Q$ is a subgraph of $\Gamma$; we label it by
the labels $\ell$ of $\Gamma$. A single cycle has at most $12$ neighbors in $Q$: each of its
six occurrences is the first entry of at most one step and the second entry of at most one step.
So the hypothesis of \cref{cor:six-partition} with $D=12$ holds for $W=\mathcal S$. Its first
alternative is impossible: a path of $Q$ inside $\mathcal S$ with at most $L+1$ vertices and at
least $\gamma L$ good turns is a path of $\Gamma$ of alive cycles whose number of good turns, an
integer at least $\gamma L$, is at least $g_0$; this contradicts
\cref{lem:six-search}\ref{it:six-search-a}. So there is a map $\mathrm{part}$ on $\mathcal S$
with classes of at most $K$ cycles and a set $F$ of at most $2dw$ ordered pairs $(i,j)$ of
$Q$-adjacent cycles in different classes.

Let $S$ be a class. A \emph{run} of $S$ is a maximal block of consecutive entries of $o$ (in
the linear order $o_0,\dots,o_{T-1}$) that lie in $V(S)$. Each run is a walk of $G$ with
vertices in $V(S)$, and every vertex of $V(S)$ occurs in exactly one run, once; so the runs of
$S$ have $6|S|$ entries in total. Let $\mathrm{runs}(S)$ be their number. We claim
\begin{equation}\label{eq:six-part}
  |S|\le\kappa\,\mathrm{runs}(S)+8|S\cap\mathrm{Cov}|.
\end{equation}
Otherwise let $\mathcal U$ be the list of runs of $S$. Since $\kappa\ge1$, we have
$\mathrm{runs}(S)+8|S\cap\mathrm{Cov}|<|S|\le K$, so $\mathcal U$ has at most $K$ walks of at most
$6|S|\le6K$ entries from $V(S)$, covering $V(S)$, and $\kappa|\mathcal U|\le|S|$. Moreover
$\chi(\mathcal U)=6|S|+\mathrm{runs}(S)$, so
$|S|+\chi(\mathcal U)=7|S|+\mathrm{runs}(S)\le8|S|-8|S\cap\mathrm{Cov}|=8|S\setminus\mathrm{Cov}|$.
Thus $(S,\mathcal U)$, with $S$ listed in any order, is an allowed candidate at the end of the
replacement search, contradicting \cref{lem:six-search}\ref{it:six-search-c}.

Now we count runs. A run of $S$ begins at $o_0$ or right after a step $(o_r,o_{r+1})$ that
\emph{enters} $S$, that is, $o_r\notin V(S)$ and $o_{r+1}\in V(S)$. The entry $o_0$ lies in at
most one class, and a step enters at most one class. Let a step enter $S$. If $o_r$ is on no
cycle of $\mathcal S$, it is one of the $T-6w$ entries of $o$ outside $V(\mathcal S)$. Otherwise
$o_r\in C_i$ and $o_{r+1}\in C_j$ with $i,j\in\mathcal S$ in different classes, and $(i,j)\in
F$ because the step makes $i$ and $j$ adjacent in $Q$; for each $(i,j)\in F$ at most six steps
have their first entry in the single cycle $C_i$. Hence
\[
  \sum_S\mathrm{runs}(S)\le1+(T-6w)+6|F|\le1+(T-6w)+12dw.
\]
Every cycle of $\mathrm{Cov}$ lies in at most one class, so $\sum_S|S\cap\mathrm{Cov}|\le
|\mathrm{Cov}|$. Summing \eqref{eq:six-part} over the classes gives the second inequality.
\end{proof}

\subsection{Proof of the six-cycle theorem}\label{sec:six-proof}

\paragraph{The constants.} They are chosen in the following order, before any input is seen.
\begin{enumerate}[label=(\arabic*)]
\item \Cref{thm:repair} at $q_0=10^{-6}$ gives $C_0\ge1$ and the algorithm $R_0$. Let
  $\kappa=40C_0$ and $d=1/(10^4\kappa)$, so that $\kappa d=10^{-4}$ and $d\le10^{-4}$.
\item \Cref{cor:six-partition} at $D=12$ and $d$ gives $\gamma>0$ and $L_0$.
\item Choose a rational $q_1$ with $0<q_1<\min(\gamma d/10^4,1/10)$; \cref{thm:repair} at $q_1$
  gives $C_1\ge1$ and the algorithm $R_1$.
\item Let $L=L_0+\lceil40C_1/\gamma\rceil+1$, let $K$ be given by \cref{cor:six-partition} for
  this $L$, and let $g_0=\lceil\gamma L\rceil$. Then $L\ge1$ and $g_0\ge\gamma L\ge40C_1\ge40$.
\item Choose rationals $t_0$ and $\sigma$ with $0<t_0<\min(\gamma d/1000,d/10)$ and
  $0<\sigma<\min(1/1000,\gamma d/56)$, and let $n_0=700\kappa$.
\end{enumerate}
The algorithm $\mathrm{Six}$ is the algorithm of \cref{sec:six-alg} with the parameters $L$,
$K$, $g_0$ and $\kappa$ and the repair algorithms $R_0$ and $R_1$. It runs in polynomial time,
and its output is a tour because $R_0$ and $R_1$ always return tours.

\begin{proof}[Proof of \cref{thm:six}]
Let $n>n_0$, let $\mathcal C$ be a family of $N$ vertex-disjoint six-cycles with
$6N\ge(1-t_0)n$, and let $T\le(1+t_0)n$. Validation keeps $\mathcal C$, and the output has at
most $\min(|R_1(U(\mathcal W_A))|,|R_0(U(\mathcal W_B))|)$ edges. We use $T-n\le t_0n$,
$t_0\le d/10\le10^{-5}$, and $n\le6N+t_0n$, so $n\le7N$. Let $N_{\mathrm{al}}$ be the number of
alive indices.

\emph{Many paths: $N_{\mathrm{al}}\le(1-d)N$.} Then $\mathrm{sel}=N-N_{\mathrm{al}}\ge dN$. With the
notation of \cref{lem:six-search}\ref{it:six-search-b} and $40C_1\le g_0$,
$10C_1|\odd(U(\mathcal W_A))|\le20C_1|\mathcal P|\le\frac12g_0|\mathcal P|\le\frac12\Theta$.
By \eqref{eq:six-repair} for $R_1$,
\[
  |R_1(U(\mathcal W_A))|\le2n-4N-\tfrac12\Theta+t_0n+35q_1n.
\]
Since $g_0\ge\gamma L$ and $L+1\le2L$, we have $\gamma L\,dN\le g_0\,\mathrm{sel}\le(L+1)\Theta
\le2L\Theta$, so $\Theta\ge\gamma dN/2$. Using $6N\ge(1-t_0)n$,
\[
  |R_1(U(\mathcal W_A))|\le2n-\Bigl(4+\frac{\gamma d}4\Bigr)N+t_0n+35q_1n
  \le\frac43n-\frac{\gamma d}{24}(1-t_0)n+\frac53t_0n+35q_1n.
\]
By the choice of $t_0$, $q_1$ and $\sigma$,
$\frac53t_0+35q_1+\sigma\le\gamma d\bigl(\frac1{600}+\frac7{2000}+\frac1{56}\bigr)<
\frac{3\gamma d}{80}\le\frac{\gamma d}{24}(1-t_0)$, so the output has at most
$(\frac43-\sigma)n$ edges.

\emph{Few paths: $N_{\mathrm{al}}>(1-d)N$.} Let $N_{\mathrm{cov}}=|\mathrm{Cov}|$; we first show
that $N\le50N_{\mathrm{cov}}$. \Cref{lem:six-few} applies, since $g_0=\lceil\gamma L\rceil$,
$\kappa\ge1$, and \cref{cor:six-partition} holds for $D=12$, $d$, $\gamma$, $L$ and $K$; let $w$
be as there and $x=T-6w\ge0$. Suppose that $N>50N_{\mathrm{cov}}$. From $N_{\mathrm{al}}>(1-d)N$ and
$N_{\mathrm{al}}\le w+(T-n)$,
\[
  w>(1-d)N-t_0n\ge(1-10^{-4}-7\cdot10^{-5})N>0.999N,
\]
and therefore $x=T-6w<7T-6n-6(1-d)N\le(n+7t_0n)-6(1-d)N\le8t_0n+6dN$, using
$n\le6N+t_0n$. With $\kappa d=10^{-4}$, $\kappa t_0\le\kappa d/10=10^{-5}$ and
$\kappa<n/700$, the second inequality of \cref{lem:six-few} gives
\begin{align*}
  (1-12\cdot10^{-4})\,w&\le8N_{\mathrm{cov}}+\kappa+\kappa x\\
  &<8N_{\mathrm{cov}}+\frac n{700}+8\cdot10^{-5}n+6\cdot10^{-4}N<0.16N+0.012N,
\end{align*}
using $N_{\mathrm{cov}}<N/50$ and $n\le7N$. This contradicts $w>0.999N$. Hence
$N\le50N_{\mathrm{cov}}$.

Now let $s$ be as in \cref{lem:six-search}\ref{it:six-search-d}, so $s\ge N_{\mathrm{cov}}\ge N/50$.
Since $\kappa=40C_0$, $10C_0|\odd(U(\mathcal W_B))|\le\frac{10C_0}{\kappa}2s=\frac s2$. By
\eqref{eq:six-repair} for $R_0$,
\[
  |R_0(U(\mathcal W_B))|\le2n-4N-\frac s2+t_0n+35\cdot10^{-6}n
  \le2n-\frac{401}{100}N+t_0n+35\cdot10^{-6}n.
\]
With $6N\ge(1-t_0)n$ this is at most
$\bigl(\frac{799}{600}+\frac{1001}{600}t_0+35\cdot10^{-6}\bigr)n
\le\bigl(\frac43-\frac1{600}+2\cdot10^{-5}+35\cdot10^{-6}\bigr)n\le(\frac43-\frac1{1000})n
\le(\frac43-\sigma)n$.
\end{proof}

\paragraph{Remarks.} The algorithm makes no case distinction; it outputs the shorter of the two
repaired solutions, and only the analysis distinguishes many from few selected paths. The
replacement search may accept overlapping candidates; \eqref{eq:six-allowed} charges only the
newly covered cycles, which is why the price bound of \cref{lem:six-search}\ref{it:six-search-d}
holds without disjointness. Finally, the path lemma enters the algorithm only through the
constants $\gamma$, $L$ and $K$: the comb maps, spiders and partitions are used in the analysis
alone.

\section{Proof of the main theorem}\label{sec:final}

We now combine the parts. Throughout this section $H$ is a simple connected graph with
$n=|V(H)|\ge2$ vertices, $T=\tsp(H)$ and $D=T-n$. A tour visits all $n$ vertices and has even
degrees, so $T\ge n$ and $D\ge0$; a doubled spanning tree is a tour with $2(n-1)$ edges, so
$T\le2n$. A multiset $F$ of edges of $H$ is \emph{connected} if its support connects all vertices
of $H$; then $c(F)=1$ and $\price(F)=|F|$.

\begin{theorem}[Main theorem]\label{thm:main}
There are a constant $\eps>0$ and a deterministic polynomial-time algorithm that, on every
connected simple graph $G$ with at least two vertices, outputs a closed walk in $G$ that visits
every vertex and has length at most $(4/3-\eps)\tsp(G)$.
\end{theorem}

\subsection{The constants}\label{sec:final-constants}

The constants are chosen in the following order.
\begin{enumerate}[label=(\arabic*)]
\item \Cref{thm:six} provides $t_0,\sigma>0$, an integer $n_0$ and the six-cycle algorithm.
  Put $t=\min(t_0,1/1000)$, $a=t/20$, $g=a/54$ and $q=g/200$.
\item \Cref{thm:repair} at $q$ (note that $q$ is rational and $0<q<1/10$) provides an integer
  $C\ge1$ and the repair algorithm. Put
  \[
    \delta=\frac{g}{4(84+320C)},\qquad \nu=\min\Bigl(\frac{\delta}{270},\frac g2,\sigma\Bigr),
    \qquad \alpha=\frac43-\frac\nu2,\qquad \xi=\frac\nu4.
  \]
\item \Cref{thm:transfer} at the rational $\xi$ provides a rational $\eta_A>0$ and the transfer
  algorithm. Put
  \[
    \eta=\frac{\eta_A}4,\qquad\zeta=\frac{\eta}{44},\qquad
    K=\max\Bigl(30,\Bigl\lceil10+\frac{128}{\eta_A}\Bigr\rceil,n_0\Bigr).
  \]
\item \Cref{lem:reduce} at $K$ provides the reduction, \cref{prop:walkcover} at $\zeta$ the walk
  cover, \cref{prop:sqfree} at $\delta$ the square-free $2$-matching, and \cref{thm:rounding} the
  rounding algorithm, which does not depend on any constant.
\end{enumerate}
Finally $\eps=\nu/4$. No constant depends on a later one. We record the facts that the analysis
uses; each is immediate from the definitions:
\begin{equation}\label{eq:final-facts}
\begin{gathered}
  0<t\le\min(t_0,\tfrac1{1000}),\qquad 19a\le t,\qquad a=54g,\qquad 35q\le\tfrac g4,\qquad
  (84+320C)\,\delta=\tfrac g4,\qquad\delta\le t,\\
  0<\nu\le\tfrac{\delta}{270},\qquad\nu\le\tfrac g2,\qquad\nu\le\sigma,\qquad 39\zeta\le\eta,
  \qquad \tfrac{131}{100}\le\alpha\le2.
\end{gathered}
\end{equation}
For instance $35q=\frac{7}{40}g\le\frac g4$, $\delta\le g\le t$, and $\alpha\ge\frac43-\frac g4
\ge\frac43-\frac{1}{4320000}$ because $g\le\frac1{1080000}$.

\subsection{The reduced solver}\label{sec:final-solver}

Let $\mathrm{WC}$ be the walk cover algorithm of \cref{prop:walkcover} at $\zeta$, $\mathrm{SQ}$
the square-free $2$-matching algorithm of \cref{prop:sqfree} at $\delta$, $\mathrm{CC}$ the cycle
cover algorithm of \cref{lem:cyclecover}, $\mathrm{Round}$ the rounding algorithm of
\cref{thm:rounding} (in its walk and cycle versions), $\mathrm{Rep}$ the repair algorithm of
\cref{thm:repair} at $q$, and $\mathrm{Six}$ the algorithm of \cref{thm:six}. For a $2$-matching
$M$ let $F_M$ be the multiset of its edges (each edge of a cycle or a path once).

\begin{definition}[The reduced solver]\label{def:final-solver}
On a graph $H$ the reduced solver $S$ computes $M=\mathrm{SQ}(H)$ and the four candidates
\begin{align*}
  c_0&=\mathrm{Round}(H,\mathrm{WC}(H)) &&\text{(the walk cover, rounded)},\\
  c_1&=\mathrm{Rep}\bigl(H,\mathrm{Round}(H,\mathrm{CC}(H,M))\bigr)
    &&\text{(the cycle cover of $M$, rounded and repaired)},\\
  c_2&=\mathrm{Rep}(H,F_M) &&\text{(the $2$-matching, repaired)},\\
  c_3&=\mathrm{Six}(H,\mathcal S_M) &&\text{(a tour through the six-cycles $\mathcal S_M$ of $M$)}.
\end{align*}
A candidate $F$ \emph{passes the check} if it is connected and $|\odd(F)|\le\eta n$. The output
is the first candidate of least size among those that pass the check, and a doubled spanning
tree of $H$ if none does.
\end{definition}

The check is exact: $\eta$ is a fixed rational number $r/s$, and the test is
$s\,|\odd(F)|\le r\,n$. The solver makes no case distinction; only its analysis does. Since the
four algorithms run in polynomial time on every input, so does $S$: it runs them, computes the
size, the support connectivity and the number of odd vertices of each answer, and selects.

\begin{lemma}[Selection]\label{lem:final-select}
Let $\alpha'\ge0$. If one of the candidates on $H$ passes the check and has size at most
$\alpha'T+\eta n$, then $F=S(H)$ satisfies $|\odd(F)|\le\eta n$ and
$\price(F)\le\alpha'T+\eta n$.
\end{lemma}

\begin{proof}
Some candidate passes the check, so $F$ is a candidate that passes it and no larger than any
other candidate that passes it. Hence $|\odd(F)|\le\eta n$, $F$ is connected, and
$\price(F)=|F|\le\alpha'T+\eta n$.
\end{proof}

\begin{lemma}\label{lem:final-alpha}
If $X\le\frac43T-\nu n+\eta n$ then $X\le\alpha T+\eta n$.
\end{lemma}

\begin{proof}
$\alpha T=\frac43T-\frac\nu2T\ge\frac43T-\nu n$, since $T\le2n$.
\end{proof}

For a $2$-matching $M$ of $H$ with long cycles (\cref{sec:cov-cycle}), let $c$ be its number of
cycles, $m$ its number of paths (a single vertex is a path), $p$ the number of its cycles of
length five, $s=|\mathcal S_M|$ the number of its cycles of length six, $v_0$ the number of
vertices on its paths, and $Y=\sum_Z(|Z|-6)$ over its cycles $Z$ of length at least seven.

\begin{lemma}[Counting]\label{lem:final-count}
Let $M$ be a $2$-matching of $H$ with long cycles. Then
\begin{enumerate}[label=(\alph*)]
\item\label{it:final-count-a} $\sum_Z|Z|+v_0=n$ and $\sum_Z|Z|+p=6c+Y$, the sums over the
  cycles $Z$ of $M$;
\item\label{it:final-count-b} $\sum_Z|Z|\le6s+5p+7Y$;
\item\label{it:final-count-c} $\price(F_M)=n+2c+m-2$ and $|\odd(F_M)|\le2m$;
\item\label{it:final-count-d} the six-cycles of $M$ are vertex-disjoint six-cycles of $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:final-count-a} The cycles and paths partition $V(H)$. A cycle of length $j\ge5$
contributes $j$ to $\sum_Z|Z|$, and $j+[j=5]=6+(j-6)_+$.
\ref{it:final-count-b} A cycle of length $j$ contributes $j$ to the left and $5$, $6$ or at least
$7(j-6)\ge j$ to the right, as $j=5$, $j=6$ or $j\ge7$.
\ref{it:final-count-c} is \cref{lem:cov-price}. \ref{it:final-count-d} holds because the cycles
of $M$ are cycles of $H$ with pairwise disjoint vertex sets.
\end{proof}

\begin{proposition}[The reduced solver]\label{prop:final-solver}
On every reduced graph $H$ (\cref{def:reduced}, with the constant $K$ of
\cref{sec:final-constants}) the output $F=S(H)$ satisfies $|\odd(F)|\le\eta n$ and
$\price(F)\le\alpha T+\eta n$.
\end{proposition}

\begin{proof}
A reduced graph is simple and connected and has $n>3K+10\ge100$ vertices, so the contracts of
\cref{prop:walkcover,prop:sqfree,lem:cyclecover} apply, and so does \cref{thm:rounding}, since
$K\ge30$. By \cref{lem:final-select,lem:final-alpha} it suffices to find a candidate that passes
the check and has size at most $\frac43T-\nu n+\eta n$. Tours are connected and have no odd
vertices, so they pass the check. We use the facts \eqref{eq:final-facts} throughout.

\emph{Case 1: $D\ge\delta n$.} Let $W=\mathrm{WC}(H)$, a walk cover with $h\le\zeta n$ defects
and total length $L\le T+\zeta n$. By \cref{thm:rounding}, $c_0$ is connected,
$|\odd(c_0)|\le16h\le16\zeta n\le\eta n$, and
\[
  |c_0|\le\tfrac43L+37h-\tfrac{L-n}{270}=\tfrac{359}{270}L+\tfrac{n}{270}+37h.
\]
The right-hand side increases with $L$, so
\[
  |c_0|\le\tfrac{359}{270}(T+\zeta n)+\tfrac n{270}+37\zeta n
  \le\tfrac43T-\tfrac{D}{270}+39\zeta n\le\tfrac43T-\tfrac{\delta n}{270}+\eta n
  \le\tfrac43T-\nu n+\eta n.
\]

In the remaining cases $D<\delta n$. Let $M=\mathrm{SQ}(H)$. By \cref{prop:sqfree}, $M$ is a
$2$-matching of $H$ with long cycles and $m\le D+\delta n<2\delta n$ paths.

\emph{Case 2: $D<\delta n$ and $p\ge an$.} Let $Z=\mathrm{CC}(H,M)$. By \cref{lem:cyclecover},
$Z$ is a cycle cover with $h=m$ defects, total length $L\le n+3m$ and $p$ pentagons. By
\cref{thm:rounding}, $u=\mathrm{Round}(H,Z)$ is connected, $|\odd(u)|\le16m$ and
$|u|\le\frac43L+37m-\frac p{54}\le\frac43n+41m-\frac p{54}$. By \cref{thm:repair}, $c_1$ is a tour
with
\[
  |c_1|\le|u|+D+35qn+10C\cdot16m\le\tfrac43n+D+(41+160C)m-\tfrac p{54}+35qn.
\]
Here $\frac43n+D\le\frac43T$ since $D\ge0$; $(41+160C)m\le(82+320C)\delta n\le\frac g4n$;
$\frac p{54}\ge\frac{an}{54}=gn$; and $35qn\le\frac g4n$. So $|c_1|\le\frac43T-\frac g2n\le
\frac43T-\nu n$.

\emph{Case 3: $D<\delta n$, $p<an$ and $Y+v_0\ge2an$.} By
\cref{lem:final-count}\ref{it:final-count-a}, $6c=n-v_0+p-Y$, so
$2c=\frac13\bigl(n+p-(Y+v_0)\bigr)\le\frac n3-\frac{an}3$. By
\cref{lem:final-count}\ref{it:final-count-c} and \cref{thm:repair}, $c_2$ is a tour with
\[
  |c_2|\le(n+2c+m-2)+D+35qn+10C\cdot2m\le\tfrac43n+D-\tfrac{an}3+(1+20C)m+35qn.
\]
As before $\frac43n+D\le\frac43T$, $(1+20C)m\le(2+40C)\delta n\le\frac g4n$ and
$35qn\le\frac g4n$, while $\frac{an}3=18gn$. So $|c_2|\le\frac43T-17gn\le\frac43T-\nu n$.

\emph{Case 4: $D<\delta n$, $p<an$ and $Y+v_0<2an$.} By
\cref{lem:final-count}\ref{it:final-count-a} and~\ref{it:final-count-b},
\[
  6s\ge n-v_0-5p-7Y\ge n-7(Y+v_0)-5p>n-14an-5an=(1-19a)n\ge(1-t)n\ge(1-t_0)n,
\]
and $T=n+D<(1+\delta)n\le(1+t_0)n$. Moreover $n>3K+10>n_0$, and by
\cref{lem:final-count}\ref{it:final-count-d} the six-cycles of $M$ are vertex-disjoint six-cycles
of $H$. So \cref{thm:six} applies: $c_3$ is a tour with
$|c_3|\le(\frac43-\sigma)n\le\frac43T-\sigma n\le\frac43T-\nu n$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}}{the main theorem}}\label{sec:final-proof}

By \cref{prop:final-solver}, the reduced solver $S$ has the box guarantee $(\alpha,\eta)$ on
every reduced graph, and $\frac{131}{100}\le\alpha\le2$. By \cref{lem:reduce}, the transformed
solver $S'$ obtained from $S$ by the reduction runs in polynomial time and has the box guarantee
$(\alpha,2\eta+\frac{64}{K-10})$ on every simple connected graph with at least two vertices.
Since $K\ge10+\frac{128}{\eta_A}$ we have $\frac{64}{K-10}\le\frac{\eta_A}2$, and
$2\eta=\frac{\eta_A}2$, so $S'$ has the box guarantee $(\alpha,\eta_A)$ on these graphs. By
\cref{thm:transfer} at $\xi$, which applies because $1\le\alpha\le2$, the transfer algorithm
around $S'$ runs in polynomial time and outputs on every simple connected graph with at least
two vertices a tour of size at most
\[
  (\alpha+\xi)\,T=\Bigl(\frac43-\frac\nu2+\frac\nu4\Bigr)T=\Bigl(\frac43-\eps\Bigr)T.
\]

The algorithm of \cref{thm:main} reads the input graph $G$, runs the transfer algorithm around
$S'$ on it, and turns the resulting tour, a connected multigraph with even degrees, into a closed
walk that traverses each of its edges once (\cref{lem:euler}). The walk visits every vertex,
since the tour is connected and spanning, and its length is the size of the tour, at most
$(4/3-\eps)\tsp(G)$. Each step runs in polynomial time. \qed

\begin{remark}
The six-cycle theorem enters only in Case~4, the repair theorem only in Cases~2 and~3, and the
walk cover only in Case~1. The value of $\eps$ is governed by $\nu$, hence by the constant $C$ of
the repair theorem, by $\sigma$ and $t_0$ of the six-cycle theorem, and by the factor $270$ in the
saving of the walk case of \cref{thm:rounding}.
\end{remark}

\appendix
\section{The formalization}\label{app:lean}

The formalization is the folder \lean{GraphicTSP} of the repository
\url{https://github.com/epfl-thl2/graph-tsp-lean}, about $130{,}000$ lines of Lean~4
in $312$ files, written with Mathlib~\cite{Mathlib}. Machines and running times are those of CSLib
and cslib-frontier, and the input and output encodings are those of
\lean{Background/Encoding.lean}. \Cref{thm:main} is stated in \lean{GraphicTSP/Challenge.lean} and
proved in \lean{GraphicTSP/Solution.lean}. The command
\begin{verbatim}
lake comparator --inadvisably-no-sandbox --config comparator.json
\end{verbatim}
checks that the proof establishes exactly the stated theorem, and it uses only the axioms
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}. A reader who wants to know what is
proved needs to read only \lean{Challenge.lean}, the multitape Turing machines of CSLib, and
Mathlib. \lean{Challenge.lean} imports nothing else: it restates the definitions of
\lean{Model.lean} and the encodings of \lean{Background/Encoding.lean}, and \lean{lake comparator}
checks that these copies are identical to the definitions the proof uses.

\paragraph{The statement.} \Cref{thm:main} is \lean{GraphicTSP.approximation}: there are a real
$\eps>0$ and a function \lean{A} from inputs to lists of natural numbers with
\lean{RunsInPolyTime encGraphInput encVertexList A}, such that for every $n\ge2$ and every
connected \lean{G : SimpleGraph (Fin n)} the output \lean{A (graphInput G)} is a tour of
\lean{G} (\lean{IsTourOutput}) of length at most $(4/3-\eps)\,\lean{tsp G}$. The input
\lean{graphInput G} is $n$ together with one adjacency bit for each pair $i<j$. A tour
(\lean{IsTour}) is a nonempty list of vertices that contains every vertex and in which
consecutive entries, cyclically, are adjacent; it describes a closed walk whose length is the
length of the list, and \lean{tsp G} is the least such length. \lean{RunsInPolyTime} asks for a
binary multitape Turing machine with finitely many states that computes \lean{A} within
$c(N+2)^d$ steps and work-tape cells on inputs of encoded length $N$, for constants $c,d$.

\paragraph{Organization.} The proof is divided into parts that match the sections of this
paper: \lean{Found} (\cref{sec:prelim}), \lean{Reduce} (\cref{sec:red}), \lean{Covers}
(\cref{sec:cov}), \lean{Block} (\cref{sec:blk}), \lean{Ring} (\cref{sec:ring}), \lean{Mass}
(\cref{sec:mass1,sec:mass2}), \lean{Parity} (\cref{sec:par}), \lean{Six} (\cref{sec:six}) and
\lean{Main} (\cref{sec:final}). Each part states what it provides in a file \lean{Spec.lean},
as a proposition such as \lean{ReduceSpec} or \lean{MassSpec}; \lean{Main} derives the statement
of \cref{thm:main} from these propositions (\lean{approximation_of_specs}), and
\lean{Solution.lean} supplies the theorems that prove them. Inside the proof a graph is a
multigraph given by a list of vertex numbers and a list of edges, and a multiset of edges is a
list of multiplicities aligned with the edges.

\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Part & Files & Lines & Content \\
\midrule
\lean{Found} & 75 & 30{,}400 & model, tools of \cref{sec:prelim}, Edmonds' algorithm \\
\lean{Reduce} & 18 & 5{,}400 & reductions \\
\lean{Covers} & 31 & 10{,}500 & covers and $2$-matchings \\
\lean{Block} & 23 & 18{,}700 & parity networks, rounding one block \\
\lean{Ring} & 22 & 14{,}000 & closing a walk with its groups \\
\lean{Mass} & 79 & 28{,}100 & the rounding theorem \\
\lean{Parity} & 36 & 14{,}000 & transfer and repair \\
\lean{Six} & 25 & 8{,}300 & six-cycles \\
\lean{Main} & 4 & 1{,}000 & the final combination \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What is proved there and cited here.} The formalization proves its own versions of
the algorithmic tools of \cref{sec:prelim}: Edmonds' weighted perfect matching algorithm with a
dual certificate and costs in binary, minimum $X$-joins with signed weights and fixed edges built
on it, the $2/3$ theorem, disjoint paths for a bounded number of terminals, the tree of blocks,
Euler tours, and the exact solvers for constant-size instances. Its running-time proofs are
certificates of polynomial time on multitape Turing machines for every function of the
algorithm, on every input, with vertex numbers, multiplicities and counts in unary and weights in
binary. In a few places the algorithm contains a safeguard whose only purpose is to make the
running time provable on every input, such as a clamp on the size of a result or a check with a
fallback; these are mentioned in the running-time paragraphs of the sections.

\paragraph{Correspondence.} \Cref{tab:lean} lists the Lean declarations that prove the statements
of this paper. Names are relative to the namespace \lean{GraphicTSP}.

\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}
    >{\raggedright\arraybackslash}p{0.75\textwidth}@{}}
\caption{Statements of the paper and their Lean declarations.}\label{tab:lean}\\
\toprule
Statement & Lean declarations \\
\midrule
\endfirsthead
\toprule
Statement & Lean declarations \\
\midrule
\endhead
\bottomrule
\endfoot
\cref{thm:main} & \lean{approximation} (statement in \lean{Challenge.lean}, proof in
  \lean{Solution.lean}), \lean{approximation_of_specs} \\
Model & \lean{IsTour}, \lean{tsp}, \lean{graphInput}, \lean{IsTourOutput},
  \lean{RunsInPolyTime} \\
Constants, \eqref{eq:final-facts} & \lean{Main.tC}, \lean{Main.aC}, \lean{Main.gC},
  \lean{Main.qC}, \lean{Main.δC}, \lean{Main.νC}, \lean{Main.αC}, \lean{Main.Chain},
  \lean{Main.chain} \\
\cref{def:final-solver} & \lean{Main.SolverAlgs.cands}, \lean{Main.SolverAlgs.reducedSolver},
  \lean{Main.okB}, \lean{Main.pickBest}, \lean{Main.SolverAlgs.reducedSolver_polytime} \\
\cref{lem:final-select,lem:final-alpha} & \lean{Main.boxGuarantee_pickBest},
  \lean{Main.SolverAlgs.le_alpha} \\
\cref{lem:final-count} & \lean{Main.cycleVerts_add_pathVerts}, \lean{Main.cycleVerts_add_pent},
  \lean{Main.cycleVerts_le}, \lean{TwoMatching.toSol_spec}, \lean{Main.isSixFamily_hexes} \\
\cref{prop:final-solver} & \lean{Main.SolverAlgs.boxGuarantee_reducedSolver} \\
\cref{sec:final-proof} & \lean{Main.reduce_err_le}, \lean{Main.finalAlg}, \lean{Main.finalAlg_spec},
  \lean{Main.finalAlg_polytime} \\
\midrule
% Lean table rows for sec:prelim (Model.lean, Challenge.lean, Found/).
\cref{def:tour} & \lean{MGraph.IsTour}, \lean{MGraph.tsp},
  \lean{IsTour}, \lean{tsp}, \lean{IsTourOutput},
  \lean{MGraph}, \lean{MGraph.WF}, \lean{ofSimpleGraph},
  \lean{MGraph.NoBridge}, \lean{MGraph.IsBridgeless},
  \lean{MGraph.Nonsep} \\
\cref{lem:euler} & \lean{MGraph.exists_isTour_iff_exists_isTourWalk},
  \lean{MGraph.IsTourWalk.exists_isTour}, \lean{MGraph.eulerWalk},
  \lean{MGraph.isTourWalk_eulerWalk}, \lean{MGraph.length_eulerWalk},
  \lean{MGraph.isWalk_eulerWalk}, \lean{tsp_ofSimpleGraph},
  \lean{isTourOutput_iff_isTourWalk}, \lean{isTourOutput_eulerWalk},
  \lean{PolyTime.eulerWalk_polytime_binary} \\
\cref{lem:prelim-two} & \lean{MGraph.reduce}, \lean{MGraph.IsTour.reduce},
  \lean{MGraph.exists_isTour_size_eq_tsp_le_two} \\
\cref{lem:prelim-tspbounds} & \lean{MGraph.card_le_tsp},
  \lean{MGraph.tsp_le_two_mul} \\
\cref{def:price} & \lean{MGraph.price}, \lean{MGraph.oddSet},
  \lean{MGraph.numComponents}, \lean{MGraph.IsPartial} \\
\cref{lem:prelim-price} & \lean{MGraph.size_le_price},
  \lean{MGraph.price_eq_size_iff}, \lean{MGraph.price_add_le},
  \lean{MGraph.mem_oddSet_add}, \lean{MGraph.oddSet_add_two_smul},
  \lean{MGraph.even_oddCount}, \lean{MGraph.card_le_price_add_one},
  \lean{MGraph.price_zero}, \lean{MGraph.connectAtPrice},
  \lean{MGraph.size_connectAtPrice}, \lean{MGraph.oddSet_connectAtPrice},
  \lean{MGraph.isPartial_connectAtPrice},
  \lean{MGraph.connectAtPrice_le_two}, \lean{MGraph.tsp_le_price} \\
\cref{def:prelim-cw} & \lean{MGraph.IsConnOdd}, \lean{MGraph.cW} \\
\cref{sec:prelim-time} & \lean{graphInput}, \lean{adjBits},
  \lean{encGraphInput}, \lean{encVertexList},
  \lean{RunsInPolyTime}, \lean{runsInPolyTime_of_computableInPolyTime},
  \lean{encMGraph}, \lean{encSol}, \lean{Input.numVerts},
  \lean{Input.mgraphOfInput}, \lean{Input.mgraphOfInput_graphInput},
  \lean{Input.mgraphOfInput_polytime}, \lean{Tree.evalTree},
  \lean{Tree.evalTree_spec}, \lean{Tree.evalTree_polytime} \\
\cref{lem:prelim-weakdual} & \lean{Matching.IsDualFeasible},
  \lean{Matching.IsCertFor}, \lean{Matching.total_le_weight},
  \lean{Matching.IsCertFor.weight_le}, \lean{Matching.three_mul_total_le},
  \lean{Matching.IsCertFor.three_mul_weight_le} \\
\cref{thm:prelim-edmonds} & \lean{Matching.edmondsAlg},
  \lean{Matching.edmondsAlg_spec}, \lean{Matching.edmondsAlg_polytimeBin},
  \lean{Matching.edmondsAlg_isCertPMAlgBin}, \lean{IsCertPMAlgBin} \\
\cref{thm:join} & \lean{JoinQuery}, \lean{JoinQuery.Feasible},
  \lean{IsMinJoinAlg}, \lean{minJoin}, \lean{isMinJoinAlg_minJoin},
  \lean{joinCandidate_spec}, \lean{minJoin_polytime},
  \lean{isMinJoinAlg_minJoin_edmondsAlg}, \lean{exists_isMinJoinAlg} \\
\cref{lem:prelim-signs} & \lean{TJoin.baseB}, \lean{TJoin.freeGraph},
  \lean{TJoin.target}, \lean{TJoin.tJoin_restrictJ},
  \lean{TJoin.cost_eq_restrictJ}, \lean{TJoin.feasible_outList},
  \lean{TJoin.cost_outList}, \lean{TJoin.feasibleB_iff} \\
\cref{lem:prelim-gadget} & \lean{TJoin.gadget}, \lean{TJoin.parity_restrictG},
  \lean{TJoin.isPerfectMatching_extendG}, \lean{TJoin.weight_gadgetCost} \\
\cref{thm:twothirds} & \lean{TwoThirdsSpec}, \lean{twoThirdsSpec},
  \lean{MGraph.EvenOn}, \lean{MGraph.IsEvenSet},
  \lean{MGraph.wsum},
  \lean{TwoThirds.exists_even_le}, \lean{TwoThirds.exists_evenOn_le},
  \lean{TwoThirds.exists_evenOn_bit}, \lean{TwoThirds.exists_fix} \\
\cref{lem:prelim-trunc} & \lean{Matching.trunc},
  \lean{Matching.trunc_isCubic},
  \lean{Matching.isVJoin_restrict},
  \lean{Matching.exists_isPerfectMatching_trunc},
  \lean{TwoThirds.three_le_card_crosses'} \\
\cref{lem:prelim-cubic} & \lean{TwoThirds.exists_vJoin_ge},
  \lean{TwoThirds.exists_even_cubic} \\
\cref{lem:prelim-inflate} & \lean{TwoThirds.inflate},
  \lean{TwoThirds.deg_ne_one},
  \lean{TwoThirds.inflate_isCubic}, \lean{TwoThirds.noBridge_inflate},
  \lean{TwoThirds.even_restrict} \\
\cref{cor:prelim-mineven} & \lean{Net.minSel}, \lean{Net.minSel_spec},
  \lean{Net.minSel_cost_le_value}, \lean{Net.minSel_polytime} \\
\cref{thm:paths} & \lean{MGraph.PathFrom}, \lean{MGraph.Separates},
  \lean{IsDisjointPathsAlg}, \lean{MGraph.exists_disjoint_pathFrom_iff},
  \lean{Paths.disjointPaths}, \lean{Paths.disjointPaths_spec},
  \lean{Paths.prune_spec}, \lean{Paths.readOff_spec},
  \lean{Paths.disjointPaths_polytime},
  \lean{Paths.isDisjointPathsAlg_disjointPaths} \\
\cref{lem:prelim-blocks} & \lean{BlocksOK}, \lean{IsBlocksAlg},
  \lean{blocks}, \lean{isBlocksAlg_blocks}, \lean{Blocks.Dom},
  \lean{Blocks.dom_total}, \lean{Blocks.idom}, \lean{Blocks.cls},
  \lean{Blocks.nonsep_block} \\
\cref{lem:prelim-bfs} & \lean{IsShortestPathAlg}, \lean{IsCompLabelAlg},
  \lean{bfsPath}, \lean{isShortestPathAlg_bfsPath},
  \lean{compLabels}, \lean{isCompLabelAlg_compLabels},
  \lean{MGraph.mem_ball}, \lean{MGraph.dist}, \lean{MGraph.tdist},
  \lean{MGraph.tdist_eq_min}, \lean{MGraph.bfsPath_length} \\
\cref{lem:prelim-exact} & \lean{IsExactConnAlg}, \lean{exactConn},
  \lean{isExactConnAlg_exactConn}, \lean{exactConn_polytime},
  \lean{size_exactConn_eq_cW}, \lean{Exact.isConnOdd_reduce},
  \lean{Exact.exists_isConnOdd_size_eq_cW}, \lean{Search.capMin},
  \lean{Search.capMin_spec} \\
\cref{lem:prelim-search} & \lean{Search.lsStep}, \lean{Search.localSearch},
  \lean{Search.IsLocalOpt}, \lean{Search.localSearch_spec},
  \lean{Search.localSearch_spec_nat}, \lean{Search.localSearch_spec_of_inv},
  \lean{Search.localSearch'}, \lean{Search.localSearch_hamming'},
  \lean{Enum.hammingBall}, \lean{Enum.mem_hammingBall} \\
\cref{sec:prelim} & \lean{FoundSpec}, \lean{foundSpec} \\
\midrule
% Lean table rows for the section on reductions (key red). Every name was checked with #check
% in check-red.lean.
\cref{def:red-prices} & \lean{MGraph.bdry}, \lean{MGraph.ConnSet},
  \lean{MGraph.IsConnOdd}, \lean{MGraph.cW}, \lean{MGraph.uW},
  \lean{MGraph.ellW}, \lean{Reduce.EllFeas} \\
\cref{lem:red-prices} & \lean{Reduce.exists_isConnOdd_le},
  \lean{Reduce.cW_le_two_mul}, \lean{Reduce.uW_le_two_mul},
  \lean{Exact.isConnOdd_reduce}, \lean{Reduce.EllFeas.reduce},
  \lean{Reduce.exists_ellFeas}, \lean{Reduce.ellW_le_uW},
  \lean{Reduce.card_le_ellW_add}, \lean{Reduce.uW_le_ellW_add},
  \lean{Reduce.uW_le_ellW_of_bdry_subset} \\
\cref{def:reduced} & \lean{ReducedProps} \\
\cref{def:red-box} & \lean{BoxGuarantee} \\
\cref{lem:reduce} & \lean{ReduceSpec}, \lean{Reduce.spec},
  \lean{Reduce.reduceSolve}, \lean{Reduce.boxGuarantee_reduceSolve},
  \lean{Reduce.reduceSolve_polytime} \\
\cref{def:red-contract} & \lean{MGraph.contract} \\
\cref{lem:red-contract} & \lean{Reduce.card_contract},
  \lean{Reduce.isSimpleConn_contract}, \lean{Reduce.ellFeas_inside_of_isTour},
  \lean{Reduce.tsp_contract_le}, \lean{Reduce.liftC},
  \lean{Reduce.lift_contract}, \lean{Reduce.lift_contract_of_le} \\
\cref{def:red-split} & \lean{Reduce.IsSplit}, \lean{Reduce.NoSplit},
  \lean{Reduce.NoCheapContraction} \\
\cref{lem:red-split} & \lean{Reduce.isSimpleConn_induce_split},
  \lean{Reduce.card_induce_split}, \lean{Reduce.tsp_side_le},
  \lean{Reduce.tsp_split_le}, \lean{Reduce.unionLift},
  \lean{Reduce.union_split} \\
\cref{lem:red-greedy} & \lean{Reduce.greedySplit},
  \lean{Reduce.greedySplit_spec}, \lean{Reduce.greedy_exact} \\
\cref{lem:red-cut} & \lean{Reduce.le_length_compOf},
  \lean{Reduce.twoConn_of} \\
\cref{lem:smallbdry} & \lean{Reduce.smallBdry_of} \\
\cref{cor:red-stop} & \lean{Reduce.reducedProps_of} \\
\cref{lem:red-search} & \lean{exactConn}, \lean{isExactConnAlg_exactConn},
  \lean{Reduce.ellVal_eq}, \lean{Reduce.uVal_eq},
  \lean{Reduce.findContraction}, \lean{Reduce.findContraction_some},
  \lean{Reduce.findContraction_none}, \lean{Reduce.compsOf},
  \lean{Reduce.findSeparator}, \lean{Reduce.findSeparator_some},
  \lean{Reduce.findSeparator_none} \\
\cref{sec:red-proof} (algorithm) & \lean{Reduce.redExpand},
  \lean{Reduce.redApply}, \lean{Reduce.normL},
  \lean{Reduce.mult_normL}, \lean{Reduce.sanitize},
  \lean{Reduce.exactConn_tour}, \lean{MGraph.connectAtPrice},
  \lean{MGraph.isPartial_connectAtPrice}, \lean{Tree.evalTree} \\
\cref{lem:red-tree} & \lean{Reduce.expand_inv}, \lean{Reduce.split_sq_lt},
  \lean{Reduce.redExpand_sq} \\
\cref{lem:red-invariant} & \lean{Reduce.pot}, \lean{Reduce.beta},
  \lean{Reduce.NodeSpec}, \lean{Reduce.exact_leaf},
  \lean{Reduce.reduced_leaf}, \lean{Reduce.contract_node},
  \lean{Reduce.split_node}, \lean{Reduce.apply_spec},
  \lean{Reduce.nodeSpec_reduceSolve} \\
Proof of \cref{lem:reduce} & \lean{Reduce.final_bound},
  \lean{Tree.nodes_le_sq}, \lean{Reduce.nodes_le} \\
\midrule
% Lean table rows for sec:cov (Covers/).
\cref{def:cov-cover} & \lean{UnitW}, \lean{UnitW.nv},
  \lean{UnitW.d}, \lean{Cover}, \lean{Cover.L},
  \lean{Cover.pent}, \lean{Cover.artEdges}, \lean{CoverOK},
  \lean{WalkCaseOK}, \lean{CycleCaseOK},
  \lean{CoverUnits.mkUnit}, \lean{CoverUnits.artOf} \\
\cref{lem:cov-basic} & \lean{CoverOK.k_le_four_mul_nv},
  \lean{CoverOK.four_le_nv_of_exc_eq_false},
  \lean{CoverOK.d_le_nv_of_exc_eq_false}, \lean{CoverOK.walkCaseOK},
  \lean{CoverOK.sum_nv}, \lean{CoverOK.sum_d},
  \lean{CoverOK.card_le_L} \\
\cref{lem:cov-dropart} & \lean{IsDropArtAlg}, \lean{CoverUnits.dropArt},
  \lean{CoverUnits.dropArt_spec}, \lean{Covers.isDropArtAlg_dropArt},
  \lean{Covers.dropArt_polytime} \\
\cref{sec:cov-search} & \lean{Search.localSearch}, \lean{Search.IsLocalOpt},
  \lean{Search.localSearch_spec_nat_of_inv},
  \lean{Search.localSearch_hamming'}, \lean{Enum.hammingBall} \\
\cref{prop:cov-tf2m} & \lean{Weighted.TF2M}, \lean{Weighted.wsum},
  \lean{Weighted.exists_moves}, \lean{Weighted.tf2m_localOpt_bound},
  \lean{Weighted.card_le_length_of_tf2m}, \lean{Weighted.part_closed} \\
\cref{lem:cov-init} & \lean{Weighted.Inv}, \lean{Weighted.Good},
  \lean{Weighted.OKset}, \lean{Weighted.inv_init} \\
\cref{lem:cov-drop} & \lean{Weighted.Inv.step_pairs} \\
\cref{lem:cov-reduce} & \lean{Weighted.rule1}, \lean{Weighted.R2pre},
  \lean{Weighted.rule2}, \lean{Weighted.rule3},
  \lean{Weighted.Sq.tri_ab}, \lean{Weighted.step} \\
\cref{lem:cov-final} & \lean{Weighted.exists_final},
  \lean{Weighted.exists_maxPairs}, \lean{Weighted.deg_le_two_of_closed},
  \lean{Weighted.good_of_closed} \\
\cref{lem:cov-cut} & \lean{Weighted.exists_cut} \\
\cref{lem:cov-closure} & \lean{WalkMatch.wClos},
  \lean{WalkMatch.exists_order}, \lean{WalkMatch.exists_closure} \\
\cref{lem:cov-walkmatch} & \lean{WalkMatch.walkMatch_bound},
  \lean{WalkMatch.walkMatch_zeta}, \lean{WalkMatch.Mζ},
  \lean{WalkMatch.sζ} \\
\cref{lem:cov-walkunits} & \lean{CoverUnits.walkCover},
  \lean{CoverUnits.walkUnit}, \lean{CoverUnits.unitPos},
  \lean{CoverUnits.expGraph}, \lean{CoverUnits.WHyp.ldeg_expGraph_mod},
  \lean{CoverUnits.WHyp.four_le_of_all_two},
  \lean{CoverUnits.WHyp.connSet_comp}, \lean{CoverUnits.walkCover_spec},
  \lean{Covers.walkCover_polytime} \\
\cref{prop:walkcover} & \lean{Covers.wcSearch}, \lean{Covers.wcPairs},
  \lean{Covers.wcAlg}, \lean{Covers.wcCover},
  \lean{Covers.wcSearch_spec}, \lean{Covers.wcAlg_spec},
  \lean{CoverUnits.walkCover_zeta}, \lean{Covers.wcCover_spec},
  \lean{Covers.wcCover_polytime} \\
\cref{lem:cov-exchange} & \lean{Feas4}, \lean{SquareFree.phi},
  \lean{SquareFree.phi_le}, \lean{SquareFree.card_deficient},
  \lean{SquareFree.feas4_insert}, \lean{SquareFree.feas4_drop_tri},
  \lean{SquareFree.feas4_drop_sq}, \lean{SquareFree.exchange} \\
\cref{lem:cov-indep} & \lean{SquareFree.Indep}, \lean{SquareFree.feas4_four},
  \lean{SquareFree.phi_four}, \lean{SquareFree.indep_of_zone} \\
\cref{lem:cov-rounds} & \lean{SquareFree.card_ball_le},
  \lean{SquareFree.exists_separated}, \lean{SquareFree.ExchAt},
  \lean{SquareFree.round}, \lean{SquareFree.pullback} \\
\cref{lem:cov-improve} & \lean{SquareFree.improve} \\
\cref{prop:cov-sqlocal} & \lean{SquareFree.radius},
  \lean{SquareFree.localOpt_bound}, \lean{feas4_localOpt_bound} \\
\cref{lem:cov-forest} & \lean{SquareFree.walkForest},
  \lean{SquareFree.feas4_walkForest}, \lean{SquareFree.card_walkForest},
  \lean{exists_linearForest} \\
\cref{prop:sqfree} & \lean{TwoMatching}, \lean{TwoMatching.Valid},
  \lean{Covers.sqSearch}, \lean{Covers.sqAlg},
  \lean{SquareFree.localOpt_deficit}, \lean{SquareFree.localSearch_sqFree},
  \lean{CoverUnits.extract}, \lean{CoverUnits.extract_spec},
  \lean{Covers.sqAlg_spec}, \lean{Covers.extract_polytime},
  \lean{Covers.sqAlg_polytime} \\
\cref{lem:cyclecover} & \lean{CoverUnits.cycUnit},
  \lean{CoverUnits.pathUnit}, \lean{CoverUnits.pad4},
  \lean{CoverUnits.cycleCover}, \lean{CoverUnits.cycleCover_spec},
  \lean{Covers.cycleCover_polytime} \\
\cref{lem:cov-price} & \lean{TwoMatching.toSol},
  \lean{TwoMatching.toSol_spec}, \lean{Covers.toSol_polytime} \\
\cref{sec:cov} & \lean{CoversSpec}, \lean{Covers.spec} \\
\midrule
% Lean table rows for the section on parity networks and rounding one block (key blk). Every
% name was checked with #check in check-blk.lean.
\cref{def:blk-rules} & \lean{Clause}, \lean{Clause.holds},
  \lean{Clause.atMost}, \lean{Rule}, \lean{Rule.fires},
  \lean{evalRules} \\
\cref{def:network} & \lean{Net}, \lean{Net.WF}, \lean{Net.EvenSel},
  \lean{Net.cost}, \lean{Net.value}, \lean{Net.Sound},
  \lean{Net.closeAt}, \lean{Net.evenSel_iff_isEvenSet},
  \lean{Net.realizeList_polytime} \\
\cref{lem:blk-opt} & \lean{Net.minSel}, \lean{Net.minSel_spec},
  \lean{Net.minSel_cost_le_value}, \lean{Net.minSel_zero_cost_le},
  \lean{Net.minSel_zero_cost_le_value},
  \lean{Net.minSel_polytime} \\
\cref{def:blk-glue} & \lean{Net.glue}, \lean{Net.GlueOK},
  \lean{Net.onceGlue}, \lean{Net.onceRules} \\
\cref{lem:blk-glue} & \lean{Net.GlueOK.evenSel_glue_iff},
  \lean{Net.GlueOK.cost_glue}, \lean{Net.GlueOK.value_glue},
  \lean{Net.GlueOK.glue_sound}, \lean{Net.GlueOK.glue_sound_once},
  \lean{Net.GlueOK.value_glue_once} \\
\cref{lem:blk-gluebridge} & \lean{Net.GlueOK.closeAt_bridgeless_of_glue},
  \lean{Net.LocalPic.linked} \\
\cref{lem:blk-circle} & \lean{Circle.net}, \lean{Circle.sound_net},
  \lean{Circle.cost_net_missing}, \lean{Circle.value_net},
  \lean{Circle.mult}, \lean{Circle.sum_mult_le},
  \lean{Circle.net_bridgeless}, \lean{Circle.OK.closedSol_spec},
  \lean{Circle.OK.valid_res}, \lean{Circle.OK.beta_res},
  \lean{Circle.ownRes}, \lean{Circle.OK.valid_ownRes} \\
\cref{def:blk-result} & \lean{Res}, \lean{Res.Valid},
  \lean{Res.beta}, \lean{Res.eff}, \lean{Net.IsSplit},
  \lean{Net.IsPair} \\
\cref{def:blk-group} & \lean{Group}, \lean{Group.Valid},
  \lean{Group.charge} \\
\cref{lem:blocktree} & \lean{IsBlockTreeAlg}, \lean{BTree.OK},
  \lean{BTree.piece}, \lean{blockTree},
  \lean{isBlockTreeAlg_blockTree}, \lean{BlockTree.blockTree_ok},
  \lean{BlockTree.treeAt}, \lean{BlockTree.rootOf},
  \lean{BlockTree.centroidOK}, \lean{BlockTree.descSet},
  \lean{BlockTree.desc_iff}, \lean{BlockTree.exists_centroid},
  \lean{BlockTree.cut_subset}, \lean{BlockTree.cross_block},
  \lean{BlockTree.two_le_bdry}, \lean{BlockTree.blockTree_polytime} \\
\cref{def:blk-blockin} & \lean{BlockIn}, \lean{BlockIn.OK} \\
\cref{lem:block} & \lean{IsRoundBlockAlg}, \lean{BlockSpec},
  \lean{Block.spec}, \lean{Block.blockAlg},
  \lean{Block.blockAlg_correct}, \lean{Block.blockAlg_growth},
  \lean{Block.RPT.blockAlg_polytime}, \lean{Round.roundBlock},
  \lean{Round.roundBlock_correct}, \lean{Round.groups} \\
\cref{lem:blk-sq} & \lean{Ears.conn2_nodesQ}, \lean{Round.conn_quot} \\
\cref{def:blk-ear}, \cref{lem:blk-ear} & \lean{Ears.IsEar}, \lean{Ears.RInv},
  \lean{Ears.IsEar.conn2}, \lean{Ears.RInv.add},
  \lean{Ears.RInv.count_add} \\
\cref{lem:blk-blocked} & \lean{Ears.Blocked}, \lean{Ears.Blocked.trans},
  \lean{Ears.routeCore}, \lean{Ears.routeCore_spec} \\
\cref{lem:blk-turn} & \lean{Ears.turnEar}, \lean{Ears.turnEar_spec},
  \lean{Ears.turnEar_exists}, \lean{Ears.exists_unblocked},
  \lean{Ears.exists_compat_unblocked} \\
\cref{lem:blk-extend} & \lean{Ears.extendEar_spec},
  \lean{Ears.extendEar_exists} \\
\cref{lem:blk-complete} & \lean{Ears.completeEar_spec},
  \lean{Ears.completeEar_exists} \\
\cref{lem:blk-stage1} & \lean{Ears.stage1}, \lean{Ears.stage1_spec} \\
\cref{lem:blk-settle} & \lean{Ears.firing}, \lean{Ears.settle},
  \lean{Ears.AppOK}, \lean{Ears.Good}, \lean{Ears.firing_cls},
  \lean{Ears.settle_spec} \\
\cref{lem:blk-stage2} & \lean{Ears.stage2}, \lean{Ears.phi},
  \lean{Ears.phi_lt}, \lean{Ears.stage2_spec} \\
\cref{lem:blk-count} & \lean{Ears.survB}, \lean{Ears.markB},
  \lean{Ears.Good.count_inv}, \lean{Ears.Good.sum_cls_le},
  \lean{Ears.Good.surv_le}, \lean{Ears.Good.earcount} \\
\cref{lem:blk-reach} & \lean{Ears.reach}, \lean{Ears.reach_spec},
  \lean{Ears.reach_nil} \\
\cref{lem:blk-part} & \lean{Ears.spanT_spec}, \lean{Ears.forestT_spec},
  \lean{Round.partNet}, \lean{Round.mkOf},
  \lean{Round.partNet_sound}, \lean{Round.pair_cost},
  \lean{Round.closeAt_noBridge'}, \lean{Round.RF.part_noBridge},
  \lean{Round.RF.kid_bound}, \lean{Round.RF.ty_unreached} \\
\cref{lem:blk-var} & \lean{Round.varNet}, \lean{Round.varGroup},
  \lean{Round.RF.var_sound}, \lean{Round.RF.var_bridgeless},
  \lean{Round.RF.var_H_conn}, \lean{Round.RF.var_valid} \\
\cref{lem:blk-fix} & \lean{Round.fixGroup}, \lean{Round.RF.fix_valid} \\
\cref{sec:blk-charge} & \lean{Round.RF.count_edges},
  \lean{Round.RF.count_res},
  \lean{Round.RF.count_even}, \lean{Round.RF.slack_sum},
  \lean{Round.RF.groups_charge}, \lean{Round.roundBlock_allA} \\
\cref{sec:blk-time} & \lean{Block.safeP}, \lean{Block.safeIn},
  \lean{Block.isDisjointPathsAlg_safeP}, \lean{Block.safeIn_of_ok} \\
\midrule
% Lean table rows for the section on closing a circle (key ring). Every name was checked with
% #check in check-ring.lean.
\cref{def:ring-input} & \lean{RingIn}, \lean{RingIn.OK},
  \lean{RingIn.W}, \lean{RingIn.F}, \lean{RingIn.ports},
  \lean{Group.charge} \\
\cref{lem:ring-attach} & \lean{Ring.grpReal}, \lean{Ring.grpReal_size},
  \lean{Ring.grpReal_mod_two}, \lean{Ring.grpReal_attOn} \\
\cref{lem:ring-circle} & \lean{RingIn.joinOf}, \lean{RingIn.oddJ_joinOf},
  \lean{RingIn.circA}, \lean{RingIn.sum_circA},
  \lean{RingIn.circMin}, \lean{RingIn.sum_circMin},
  \lean{RingIn.circMin_connOn},
  \lean{RingIn.circ_connOn}, \lean{RingIn.circOne},
  \lean{RingIn.twoArc}, \lean{RingIn.sum_twoArc},
  \lean{RingIn.twoArc_connOn} \\
\cref{lem:ring-circlenet} & \lean{Circle.ownNet}, \lean{Ring.genUnit},
  \lean{Circle.realizeOn_net}, \lean{Circle.mult},
  \lean{Circle.sum_mult_le}, \lean{RingIn.circMin_size_le} \\
\cref{def:ring-config} & \lean{Ring.FixPiece}, \lean{Ring.Bin},
  \lean{Ring.Bin.OK}, \lean{Ring.Cfg}, \lean{Ring.Cfg.OK},
  \lean{Ring.Cfg.F}, \lean{Ring.Cfg.Simple} \\
\cref{lem:ring-onesite} & \lean{Ring.selOne_spec}, \lean{Ring.one_fix} \\
\cref{lem:ring-bin} & \lean{Ring.noBridge_splitAt}, \lean{Ring.selTwo_spec},
  \lean{Ring.twoBin_cost}, \lean{Ring.twoBin_ok},
  \lean{Ring.two_fix0} \\
\cref{lem:ring-simplify} & \lean{Ring.addGroup}, \lean{Ring.normCfg_ok},
  \lean{Ring.pairOff_spec}, \lean{Ring.fixPicks_spec},
  \lean{Ring.binLoop}, \lean{Ring.binLoop_spec},
  \lean{Ring.simplify_spec}, \lean{Ring.us_ne_one},
  \lean{Ring.simplifyN}, \lean{Ring.simplifyN_spec} \\
\cref{lem:ring-generic} & \lean{Ring.genUnit}, \lean{Ring.genNet},
  \lean{Mass.combine}, \lean{Ring.GenOK}, \lean{Ring.GenOK.combOK},
  \lean{Ring.GenOK.valid_genericRes}, \lean{Ring.GenOK.value_genericRes},
  \lean{Ring.binNet}, \lean{Ring.binNet_spec} \\
\cref{def:ring-connector} & \lean{Ring.conH}, \lean{Ring.conNet},
  \lean{Ring.Cfg.caseA}, \lean{Ring.Cfg.caseB},
  \lean{Ring.real51} \\
\cref{lem:ring} & \lean{Ring.conNet_value}, \lean{Ring.conH_noBridge},
  \lean{Ring.deg_kc}, \lean{Ring.real51_size},
  \lean{Ring.real51_even}, \lean{Ring.real51_connOn},
  \lean{Net.minSel_zero_cost_le_value}, \lean{Ring.closed51},
  \lean{Ring.lemma51}, \lean{Ring.lemma51_simplify} \\
\cref{lem:twosite} & \lean{Ring.Cfg.twoC}, \lean{Ring.Cfg.closedReal},
  \lean{Ring.closed_spec}, \lean{Ring.twoSite_arith},
  \lean{Ring.twoSite_rat}, \lean{Ring.presc_le_small},
  \lean{Ring.adj_le}, \lean{Ring.square_adj},
  \lean{RingIn.farCirc}, \lean{RingIn.arc_of_not_meets},
  \lean{Ring.farRow}, \lean{Ring.Cfg.FarRow},
  \lean{RingIn.RowFacts}, \lean{Ring.lemma52} \\
\cref{def:ring-far} & \lean{Ring.Far.jF}, \lean{Ring.Far.guards},
  \lean{Ring.Far.net}, \lean{Ring.Far.res} \\
\cref{lem:ring-far} & \lean{Ring.Far.joinOf_far}, \lean{Ring.Far.rowsVal_eq},
  \lean{Ring.Far.farCirc_eq}, \lean{Ring.Far.realizeOn_far},
  \lean{Ring.Far.sound_far}, \lean{Ring.Far.valid_far},
  \lean{Ring.farAlg}, \lean{Ring.FarOK}, \lean{Ring.farOK} \\
\cref{lem:ring-walks} & \lean{RingPort.cW_le_extend},
  \lean{RingPort.cW_pair_le_of_cover}, \lean{RingPort.four_le_size},
  \lean{RingPort.le_size_add_two}, \lean{RingPort.le_size_add_three} \\
\cref{lem:porttest} & \lean{PortTest}, \lean{portTest},
  \lean{RingPort.setup_of}, \lean{RingPort.Setup.false_of_le},
  \lean{RingPort.Setup.two_false}, \lean{RingPort.Setup.three_false},
  \lean{RingPort.sq_classify}, \lean{RingPort.pent_classify},
  \lean{RingPort.sq_color}, \lean{RingPort.sq_opp},
  \lean{RingPort.square_core}, \lean{RingPort.pentagon_core} \\
\cref{thm:ring-outcome} & \lean{RingOutcome}, \lean{IsRingAlg},
  \lean{RingSpec}, \lean{Ring.ringAlg}, \lean{Ring.ringCandsCf},
  \lean{Ring.genC}, \lean{Ring.c51}, \lean{Ring.binCand},
  \lean{Ring.c52}, \lean{Ring.genChk}, \lean{Ring.genChk_of_ok},
  \lean{Ring.farB}, \lean{Mass.normSol},
  \lean{Ring.ringAlg_correct}, \lean{Ring.ringAlg_polytime},
  \lean{Ring.ringAlg_growth}, \lean{Ring.isRingAlg_ringAlg},
  \lean{Ring.spec} \\
\midrule
% Lean table rows for the section on rounding a cover (key mass1). Every name was checked with
% #check in check-mass1.lean and check-mass-review.lean.
\cref{thm:rounding} & \lean{IsRoundAlg}, \lean{MassSpec},
  \lean{Mass.spec}, \lean{Mass.spec_of_parts},
  \lean{Mass.spec_ofK}, \lean{Mass.roundCoverK},
  \lean{Mass.roundCoverK_ok}, \lean{Mass.round_bound},
  \lean{Mass.saving}, \lean{Mass.CaseOK}, \lean{IsDropArtAlg} \\
\cref{lem:mass1-unitfacts} & \lean{Mass.UnitFacts.d_le_three_nv},
  \lean{Mass.UnitFacts.d_le_nv_of_nonexc} \\
\cref{lem:mass1-piececonn} & \lean{Mass.connSet_piece} \\
\cref{lem:mass1-fold} & \lean{Mass.pendOf}, \lean{Mass.bstep},
  \lean{Mass.groupsOf}, \lean{Mass.kidB},
  \lean{Mass.gsAt_pendOf}, \lean{Mass.UOut}, \lean{Mass.UIn},
  \lean{Mass.fold_ok} \\
\cref{def:mass1-combine} & \lean{Mass.combine} \\
\cref{lem:mass1-combine} & \lean{Mass.CombOK}, \lean{Mass.CombOK.wf_combine},
  \lean{Mass.CombOK.value_combine}, \lean{Mass.CombOK.sound_combine},
  \lean{Mass.CombOK.inc_combine}, \lean{Mass.CombOK.incOK_combine},
  \lean{Mass.CombOK.cExt_combine}, \lean{Mass.CombOK.isBridgeless_combine},
  \lean{Mass.SmallCfg.cmb_cost_congr}, \lean{Mass.SmallCfg.cmb_size_slack} \\
\cref{lem:mass1-close} & \lean{Mass.closedRes},
  \lean{Mass.closed_closedRes_le}, \lean{Mass.normM},
  \lean{Mass.normRes} \\
\cref{def:mass1-tcnet} & \lean{Mass.treeNet}, \lean{Mass.fvFlags} \\
\cref{lem:mass1-tcnet} & \lean{Mass.sound_treeNet},
  \lean{Mass.isBridgeless_treeNet}, \lean{Mass.value_treeNet_le} \\
\cref{lem:treecredit} & \lean{Mass.tcNet}, \lean{Mass.tcRes},
  \lean{Mass.uout_tcRes}, \lean{Mass.closed_tcRes_le},
  \lean{Mass.reqTop_tcRes} \\
\cref{def:mass1-shares} & \lean{Mass.share}, \lean{Mass.marked},
  \lean{Mass.subShare} \\
\cref{lem:mass1-shares} & \lean{Mass.subShare_root_walk},
  \lean{Mass.subShare_root_cycle}, \lean{Mass.UnitFacts.share_le_nv},
  \lean{Mass.UnitFacts.share_le_nv'}, \lean{Mass.UnitFacts.share_le_exc},
  \lean{Mass.UnitFacts.share_le_top}, \lean{Mass.UnitFacts.share_le_root},
  \lean{Mass.UnitFacts.marked_of_share_pos} \\
\cref{def:mass1-classes} & \lean{Mass.small}, \lean{Mass.inner},
  \lean{Mass.sroot}, \lean{Mass.top}, \lean{Mass.top_root} \\
\cref{lem:mass1-classes} & \lean{Mass.nv_of_top},
  \lean{Mass.top_or_sroot_kid}, \lean{Mass.subNv_le_30} \\
\cref{def:mass1-req} & \lean{Mass.ReqTop}, \lean{Mass.ReqSmall},
  \lean{Mass.ReqSmallExc}, \lean{Mass.reqTop_mono} \\
\cref{def:mass1-menu} & \lean{Mass.unitRes}, \lean{Mass.ringCands},
  \lean{Mass.groupsB}, \lean{Mass.cleanG}, \lean{Mass.mixA},
  \lean{Mass.mixMenu}, \lean{Mass.splitCands} \\
\cref{lem:mass1-menuadm} & \lean{Mass.PendOK}, \lean{Mass.SmallOK},
  \lean{Mass.uout_unitRes} \\
\cref{lem:pass} & \lean{Mass.reqTop_unitRes}, \lean{Mass.reqTop_ring},
  \lean{Mass.pass_simple}, \lean{Mass.reqTop_simple},
  \lean{Mass.exists_mixA}, \lean{Mass.reqTop_split_unit} \\
\cref{lem:mass1-small} & \lean{Mass.reqSm_unitRes} \\
\cref{thm:mass1-accounting} & \lean{Mass.bound}, \lean{Mass.invariant},
  \lean{Mass.root_bound}, \lean{Mass.bound_root} \\
\cref{lem:mass1-size} & \lean{Mass.resMu}, \lean{Mass.grpMu},
  \lean{Mass.skelU}, \lean{Mass.resMu_unitResP_le_BT} \\
\cref{sec:mass1-proof} & \lean{Mass.normG}, \lean{Mass.uIn_normG},
  \lean{Mass.res0}, \lean{Mass.unitResK},
  \lean{Mass.unitResK_eq_unitRes}, \lean{Mass.rootClosed},
  \lean{Mass.rootClosedNK} \\
\cref{sec:mass1-time} & \lean{Mass.resMu_unitResK_le},
  \lean{Mass.pendOf_size_K}, \lean{Mass.roundCoverK_polytime} \\
\midrule
% Lean table rows for the section on saving on repeated visits and in small pieces (key mass2).
% Every name was checked with #check in check-mass2.lean and check-mass-review.lean.
\cref{sec:mass2-setting} & \lean{RingOutcome}, \lean{RingIn.RowFacts},
  \lean{Mass.ReqSm} \\
\cref{lem:mass2-decomp} & \lean{Mass.decomp}, \lean{Mass.decomp_facts},
  \lean{Mass.swok_decomp} \\
\cref{lem:mass2-circle} & \lean{Circle.mult},
  \lean{Mass.CycOK.degOf_lift_mult}, \lean{Mass.sum_mult_le_three_sub},
  \lean{Mass.SmallCfg.sum_mult_four_odd} \\
\cref{lem:mass2-swnet} & \lean{Mass.swNet}, \lean{Mass.SWOK},
  \lean{Mass.wf_swNet}, \lean{Mass.sound_swNet},
  \lean{Mass.isBridgeless_swNet}, \lean{Mass.cExt_swNet},
  \lean{Mass.value_swNet} \\
\cref{def:mass2-split} & \lean{Mass.splitD}, \lean{Mass.splitCands},
  \lean{Mass.swokB_iff} \\
\cref{lem:splitwalk} & \lean{Mass.splitNet_bound},
  \lean{Mass.split_or_pendant}, \lean{Mass.split_or_pendant'},
  \lean{Mass.split_of_min}, \lean{Mass.PendantOK},
  \lean{Mass.pendPair}, \lean{Mass.uout_splitCands},
  \lean{Mass.reqTop_closedRes_split}, \lean{Mass.reqTop_split_unit} \\
\cref{def:mass2-P} & \lean{Mass.PendU.pCands}, \lean{Mass.PendU.pCore},
  \lean{Mass.Pend.pendCands}, \lean{Mass.Pend.bNet},
  \lean{Mass.Pend.mixedB}, \lean{Mass.PendU.pendOKB_iff} \\
\cref{lem:mass2-pendab} & \lean{Mass.Pend.reqTop_unitRes_fixed},
  \lean{Mass.Pend.isBridgeless_combine_bUnit},
  \lean{Mass.Pend.reqTop_bRes} \\
\cref{lem:mass2-ringc} & \lean{Mass.PendC.zRes}, \lean{Mass.PendC.zL},
  \lean{Mass.PendC.auxHost}, \lean{Mass.PendC.ringInC},
  \lean{Mass.PendC.trRes}, \lean{Mass.PendC.spRes},
  \lean{Mass.PendC.xCore}, \lean{Mass.PendC.X},
  \lean{Mass.PendC.Ctx.zRes_le}, \lean{Mass.PendC.TrOK.valid_trRes},
  \lean{Mass.PendC.TrOK.valid_spRes} \\
\cref{lem:pendant} & \lean{Mass.PendOK}, \lean{Mass.PendU.pendOK_pCands},
  \lean{Mass.PendU.uout_pCore}, \lean{Mass.Pend.pendant_req},
  \lean{Mass.PendC.restReq_gen}, \lean{Mass.PendC.restOK} \\
\cref{lem:mass2-exact} & \lean{Mass.suCap}, \lean{Mass.suTab},
  \lean{Mass.exactMenu}, \lean{Mass.valid_of_mem_exactMenu},
  \lean{Mass.exactMenu_A}, \lean{Mass.exactMenu_A'},
  \lean{Mass.exactMenu_S}, \lean{Mass.exactMenu_P} \\
\cref{lem:mass2-table} & \lean{PortTest}, \lean{Mass.small_table_step},
  \lean{Mass.small_of_rowFacts} \\
\cref{lem:mass2-rows} & \lean{Mass.SmallCfg.unit_rows},
  \lean{Mass.SmallCfg.exists_closedSel}, \lean{Mass.SmallCfg.exists_real} \\
\cref{lem:mass2-three} & \lean{Mass.SmallCfg.partI} \\
\cref{lem:mass2-square} & \lean{Mass.SmallCfg.partII},
  \lean{Mass.SmallCfg.tight_false}, \lean{Mass.SmallCfg.lone_false},
  \lean{RingPort.Setup.two_false}, \lean{Mass.SmallCfg.hsmall_of} \\
\cref{def:mass2-smallmenu} & \lean{Mass.suMenu}, \lean{Mass.suRingCands},
  \lean{Mass.cycFixRes}, \lean{Mass.suExactCands},
  \lean{Mass.suTabB}, \lean{Mass.suArtOutB}, \lean{Mass.suReqB} \\
\cref{lem:mass2-smalladm} & \lean{Mass.uout_suMenu} \\
\cref{lem:smallpieces} & \lean{Mass.small_of_ring},
  \lean{Mass.small_cycle_fixed}, \lean{Mass.small_pentagon_fixed},
  \lean{Mass.sd0_chi}, \lean{Mass.suStep_d0},
  \lean{Mass.sd12_small}, \lean{Mass.suStep_d12},
  \lean{Mass.suD12Gap_of}, \lean{Mass.SuStepK},
  \lean{Mass.suStepK_of_low} \\
\cref{def:mass2-S} & \lean{Mass.smallCands}, \lean{Mass.suExcCands},
  \lean{Mass.suExcRes}, \lean{Mass.suSmallCands},
  \lean{Mass.suGs}, \lean{Mass.suUnit} \\
\cref{lem:smallsubtree} & \lean{Mass.SmallOK}, \lean{Mass.uout_suExcRes},
  \lean{Mass.suExcB_of_sroot}, \lean{Mass.reqSmallExc_suExcRes},
  \lean{Mass.subNv_le_30}, \lean{Mass.su_req_descK},
  \lean{Mass.smallOK_of_stepK}, \lean{Mass.smallOKK},
  \lean{Mass.smallOK_of_gap}, \lean{Mass.small_parts},
  \lean{Mass.suBlocks_eq_take}, \lean{Mass.suGs_eq},
  \lean{Mass.smallOK_out} \\
\cref{rem:mass2-time} & \lean{Mass.PendU.pCands_polytimeR},
  \lean{Mass.PendC.X_polytime}, \lean{Mass.smallCands_polytimeR},
  \lean{Mass.smallCands_sizeR}, \lean{Mass.smallSize_smallCandsR},
  \lean{Mass.PendU.resMu_pCands_le},
  \lean{Mass.PendC.sizeShape_X} \\
\midrule
% Lean table rows for sec:par (Parity/).
\cref{sec:par} & \lean{ParitySpec}, \lean{Parity.spec},
  \lean{Parity.spec_of}, \lean{Parity.joinAlg},
  \lean{Parity.isMinJoinAlg_joinAlg} \\
\cref{thm:transfer} & \lean{TransferSpec}, \lean{BoxGuarantee},
  \lean{Parity.transferSpec_of}, \lean{Parity.transferWith},
  \lean{Parity.transferWith_bound}, \lean{Parity.transferWith_congr},
  \lean{Parity.transferWith_polytime}, \lean{Parity.boxCall},
  \lean{Parity.boxCall_of_isSimpleConn} \\
\cref{thm:repair} & \lean{RepairSpec}, \lean{Parity.repairSpec_of},
  \lean{Parity.repairWith}, \lean{Parity.repairWith_bound},
  \lean{Parity.repairWith_polytime}, \lean{Parity.restrictCore},
  \lean{Parity.card_le_size_resCore}, \lean{Parity.ncls_resCore_le},
  \lean{Parity.numComponents_resCore},
  \lean{Parity.size_resCore_add_le}, \lean{Parity.card_odd_resCore_le},
  \lean{Parity.two_mul_length_parts_le} \\
\cref{def:par-decomp} & \lean{Part}, \lean{PDec},
  \lean{PDec.Valid}, \lean{PDec.tgt}, \lean{PDec.skel},
  \lean{Parity.DecompValid} \\
\cref{lem:par-decomp} & \lean{DecompSpec}, \lean{Decomp.decomp},
  \lean{Decomp.decompOf}, \lean{Decomp.decompC},
  \lean{Decomp.cK}, \lean{Decomp.cD0}, \lean{Decomp.cH},
  \lean{Decomp.cδ}, \lean{Decomp.cR},
  \lean{Parity.one_le_decompC}, \lean{Decomp.decomp_valid},
  \lean{Decomp.decompOf_valid}, \lean{Decomp.decomp_polytime},
  \lean{Decomp.part_valid}, \lean{Decomp.parts_disj},
  \lean{Decomp.sealed_valid}, \lean{Decomp.averaging_a},
  \lean{Decomp.averaging_b}, \lean{Decomp.length_B_le},
  \lean{Decomp.rb_valid}, \lean{Decomp.D_on_valid},
  \lean{Decomp.D_size_valid}, \lean{Decomp.card_eset_S_le},
  \lean{Decomp.length_near_le}, \lean{Decomp.heavy_le},
  \lean{Decomp.segs_le}, \lean{Decomp.D_comp_valid},
  \lean{Decomp.linked_S}, \lean{Decomp.linked_J},
  \lean{Decomp.marked_not_delV}, \lean{Decomp.walkOf_valid},
  \lean{Decomp.tgt_Bm}, \lean{Decomp.tgt_Bp} \\
\cref{lem:par-step} & \lean{Decomp.shortenStep},
  \lean{Decomp.shortenStep_spec} \\
\cref{lem:par-shorten} & \lean{Decomp.shorten}, \lean{Decomp.SInv},
  \lean{Decomp.shorten_spec} \\
\cref{lem:par-segment} & \lean{Decomp.RunFree}, \lean{Decomp.runs_sub},
  \lean{Decomp.segment_bound} \\
\cref{lem:par-rounds} & \lean{Decomp.stree}, \lean{Decomp.greedyZ},
  \lean{Decomp.span}, \lean{Decomp.roundOf},
  \lean{Decomp.roundsAux}, \lean{Decomp.rounds},
  \lean{Decomp.FinalSpec}, \lean{Decomp.stree_spec},
  \lean{Decomp.span_spec}, \lean{Decomp.greedyZ_spec},
  \lean{Decomp.greedyZ_packing}, \lean{Decomp.IsTr.gdist_le_tdist},
  \lean{Decomp.near_step}, \lean{Decomp.roundOf_spec},
  \lean{Decomp.roundsAux_spec}, \lean{Decomp.rounds_spec} \\
\cref{lem:par-far} & \lean{Decomp.length_outS_le_delta},
  \lean{Decomp.markedRoots_mul_le}, \lean{Decomp.marked_of_far},
  \lean{Decomp.Yset_spec}, \lean{Decomp.Yset_packing},
  \lean{Decomp.near_Y_of_nonordinary_nbr} \\
\cref{lem:par-segs} & \lean{Decomp.segs_spec} \\
\cref{lem:par-coord} & \lean{Decomp.crd_lip} \\
\cref{lem:par-inner} & \lean{Decomp.innerBlocks_pairwise},
  \lean{Decomp.inner_le}, \lean{Decomp.block_par},
  \lean{Decomp.near_pair}, \lean{Decomp.card_near_le_two} \\
\cref{lem:par-fP} & \lean{Decomp.fC_lip}, \lean{Decomp.fC_eq} \\
\cref{lem:par-edges} & \lean{Parity.IsCoreE}, \lean{Parity.IsPartE},
  \lean{Parity.IsPartE.ends_mem_I}, \lean{Parity.IsPartE.unique},
  \lean{Parity.isCoreE_or_isPartE}, \lean{Parity.isCoreE_of_incident},
  \lean{Parity.eq_resCore_add_sum} \\
\cref{lem:par-tourparts} & \lean{Parity.PFeas}, \lean{Parity.bitOf},
  \lean{Parity.pfeas_resPE} \\
\cref{lem:par-table} & \lean{Parity.bestPart}, \lean{Parity.bestPart_spec},
  \lean{Parity.bestPart_le}, \lean{Parity.length_partEdges_le} \\
\cref{lem:par-nodeparity} & \lean{Parity.nodeSt}, \lean{Parity.node},
  \lean{Parity.node_parity} \\
\cref{lem:par-bits} & \lean{Parity.joinQuery}, \lean{Parity.chooseBits},
  \lean{Parity.chooseBits_spec} \\
\cref{lem:par-links} & \lean{Parity.node_links},
  \lean{Parity.Tools.ncls}, \lean{Parity.Tools.exists_join},
  \lean{Parity.exists_cheap_join} \\
\cref{lem:par-complete} & \lean{Parity.complete},
  \lean{Parity.complete_isTour}, \lean{Parity.complete_le},
  \lean{Parity.complete_polytime}, \lean{Parity.tourBits_spec},
  \lean{Parity.assemble}, \lean{Parity.wit_spec},
  \lean{Parity.mem_R_of_odd_assembled},
  \lean{Parity.card_odd_assembled_le},
  \lean{Parity.numComponents_assembled_le}, \lean{Parity.addWalks},
  \lean{Parity.degOf_addWalks_mod}, \lean{Parity.size_addWalks_le},
  \lean{Parity.addJoin}, \lean{Parity.addJoin_spec},
  \lean{Parity.finish}, \lean{MGraph.connectAtPrice},
  \lean{MGraph.isTour_connectAtPrice}, \lean{MGraph.size_connectAtPrice},
  \lean{MGraph.isTourB_iff}, \lean{MGraph.doubledTree} \\
\cref{lem:par-clique} & \lean{Parity.coreClique},
  \lean{Parity.coreClique_adj}, \lean{Parity.coreClique_isSimpleConn},
  \lean{Parity.exists_pairJoin}, \lean{Parity.tsp_coreClique_le},
  \lean{Parity.pull}, \lean{Parity.size_pull_le},
  \lean{Parity.card_odd_pull_le}, \lean{Parity.ncls_pull_le} \\
\midrule
% Lean table rows for the section on paths through six-cycles (key six). Every name was checked
% with #check in check-six.lean.
\cref{thm:six} & \lean{SixSpec}, \lean{IsSixFamily},
  \lean{Six.spec}, \lean{SixPrize.six_main},
  \lean{SixPrize.sixAlg}, \lean{SixPrize.SixParams},
  \lean{SixPrize.sixAlg_polytime}, \lean{SixPrize.sixAlg_cases},
  \lean{SixPrize.size_sixAlg_le}, \lean{SixPrize.many_arith},
  \lean{SixPrize.few_arith}, \lean{SixPrize.few_final} \\
\cref{def:six-labeled} & \lean{goodTurn}, \lean{goodTurns},
  \lean{Flight.bdry}, \lean{Flight.Expands},
  \lean{Flight.MaxDeg} \\
\cref{lem:pathlemma} & \lean{Flight.pathLemma}, \lean{Flight.bigK},
  \lean{Flight.card_combV_le}, \lean{Flight.comb_size_le},
  \lean{Flight.fork_count} \\
\cref{lem:six-energy} & \lean{Flight.walkP}, \lean{Flight.energy},
  \lean{Flight.norm_mulVec_sq_le}, \lean{Flight.coarea},
  \lean{Flight.energy_ge} \\
\cref{lem:six-decay} & \lean{Flight.step}, \lean{Flight.decay} \\
\cref{def:six-comb}, \cref{def:six-spider} & \lean{Flight.CombV},
  \lean{Flight.combDist}, \lean{Flight.combWt},
  \lean{Flight.spWt}, \lean{Flight.spiderAt} \\
\cref{lem:six-comb} & \lean{Flight.sum_combWt},
  \lean{Flight.sum_combWt_mul_mul}, \lean{Flight.sum_combWt_eq},
  \lean{Flight.sum_combWt_spider}, \lean{Flight.sum_spWt_perm},
  \lean{Flight.lazy_of_combWt} \\
\cref{def:six-sep} & \lean{Flight.Sep}, \lean{Flight.Local},
  \lean{Flight.local_of_sep} \\
\cref{lem:six-sep} & \lean{Flight.sep_fail}, \lean{Flight.main_step},
  \lean{Flight.card_ball_le}, \lean{Flight.sum_pairs_le},
  \lean{Flight.exists_T} \\
\cref{lem:six-tree} & \lean{Flight.hSet}, \lean{Flight.par},
  \lean{Flight.par_spec}, \lean{Flight.lastVis_lt},
  \lean{Flight.xv_ne}, \lean{Flight.zv_not_mem},
  \lean{Flight.adj_xv_zv}, \lean{Flight.med},
  \lean{Flight.med_spec}, \lean{Flight.first},
  \lean{Flight.med_infix}, \lean{Flight.treePath_nodup},
  \lean{Flight.treePath_isChain}, \lean{Flight.treePath_length_le} \\
\cref{lem:six-fork} & \lean{Flight.good_cases}, \lean{Flight.good_perm},
  \lean{Flight.third}, \lean{Flight.fork_good},
  \lean{Flight.exists_realisation} \\
\cref{lem:six-erase} & \lean{Flight.loopErase},
  \lean{Flight.loopErase_nodup}, \lean{Flight.isChain_loopErase},
  \lean{Flight.loopErase_append₃} \\
\cref{lem:six-surgery} & \lean{Flight.newWalk},
  \lean{Flight.newWalk_isChain}, \lean{Flight.length_newWalk_le},
  \lean{Flight.left_not_mem_hSet}, \lean{Flight.right_not_mem_hSet},
  \lean{Flight.right_ne_left}, \lean{Flight.hSet_disjoint},
  \lean{Flight.surgery} \\
\cref{cor:six-partition} & \lean{PartitionCor}, \lean{Flight.partitionCor},
  \lean{Flight.peel} \\
\cref{lem:six-walks} & \lean{SixPrize.chi}, \lean{SixPrize.price_wsMult_le},
  \lean{SixPrize.oddCount_wsMult_le} \\
\cref{lem:six-pathwalk} & \lean{SixPrize.portWalk},
  \lean{SixPrize.portWalk_spec}, \lean{SixPrize.piece},
  \lean{SixPrize.repPair}, \lean{SixPrize.repPair_swap},
  \lean{SixPrize.lab}, \lean{SixPrize.pathWalk},
  \lean{SixPrize.pathWalk_isChain}, \lean{SixPrize.mem_pathWalk},
  \lean{SixPrize.length_pathWalk_le}, \lean{SixPrize.gtCount_map} \\
\cref{lem:six-search} & \lean{SixPrize.validate}, \lean{SixPrize.validate_eq},
  \lean{SixPrize.greedyPaths}, \lean{SixPrize.greedyRepl},
  \lean{SixPrize.candidates}, \lean{SixPrize.candOK},
  \lean{SixPrize.manyWalks}, \lean{SixPrize.fewWalks},
  \lean{SixPrize.findPath_greedyPaths}, \lean{SixPrize.find_greedyRepl},
  \lean{SixPrize.many_bound}, \lean{SixPrize.few_bound},
  \lean{SixPrize.greedyPaths_polytime}, \lean{SixPrize.greedyRepl_polytime} \\
\cref{lem:six-few} & \lean{SixPrize.few_core}, \lean{SixPrize.Dichotomy},
  \lean{SixPrize.exists_opt_walk}, \lean{SixPrize.Single},
  \lean{SixPrize.card_rep_add_le}, \lean{SixPrize.stepGraph},
  \lean{SixPrize.degree_le}, \lean{SixPrize.no_path},
  \lean{SixPrize.part_bound}, \lean{SixPrize.runsOf},
  \lean{SixPrize.length_runsOf_le}, \lean{SixPrize.sum_ups_le},
  \lean{SixPrize.sum_headIn_le}, \lean{SixPrize.sum_cov_le} \\
\end{longtable}

\end{document}